\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{6bbe245c8d1c3f17827bd65e974e8e9949db411240cce120430e86d41de7481f}
\newcommand{\revB}{31707707a7d318a4efe0400e060ccc88bf78d345f839a57f6719518a5f3de5f7}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\nset}[1]{[#1]}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\mathrm d}
\newcommand{\Exp}{\mathbb E}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\orth}[1]{#1^{\perp}}
\DeclareMathOperator{\conv}{conv}

\newcommand{\gauss}[1]{\gamma_{#1}}
\newcommand{\kap}{\kappa}
\newcommand{\tail}{\overline{\Phi}}
\newcommand{\mills}{R}
\newcommand{\tmean}{\mathsf m}
\newcommand{\gpart}{\Gamma_{0}}
\newcommand{\gtay}[1]{T_{#1}}
\newcommand{\mse}{\mathcal A}
\newcommand{\mae}{\varrho}
\newcommand{\mdr}{\mathcal Q}

\newcommand{\smass}[2]{g_{#1,#2}}
\newcommand{\mass}[1]{\gamma(#1)}
\newcommand{\mom}[1]{b(#1)}
\newcommand{\smom}[1]{B(#1)}
\newcommand{\defic}[1]{\Delta(#1)}
\newcommand{\pcone}[1]{P(#1)}
\newcommand{\PB}[1]{\mathrm{PB}(#1)}
\newcommand{\psec}[2]{S_{#1}(#2)}

\newcommand{\hsup}[1]{h_{#1}}
\newcommand{\ncone}[2]{N_{#1}(#2)}
\newcommand{\pert}[4]{#1^{(#4)}[#2,#3]}
\newcommand{\epi}[2]{C(#1,#2)}
\newcommand{\stsc}[1]{\sigma(#1)}
\newcommand{\stm}[1]{\Lambda_{#1}}

\newcommand{\med}[2]{M(#1,#2)}
\newcommand{\iv}[1]{\mu(#1)}
\newcommand{\obv}{W}
\newcommand{\bsum}[3]{s_{#3}(#1,#2)}
\newcommand{\bv}[2]{V(#1,#2)}
\newcommand{\bbv}[1]{V^{*}(#1)}
\newcommand{\oddsp}[1]{o_{#1}}
\newcommand{\fw}[1]{\omega(#1)}

\newcommand{\wpts}[2]{Y(#1,#2)}
\newcommand{\vang}[2]{\angle(#1,#2)}
\newcommand{\pang}[3]{\angle\,#1\,#2\,#3}
\newcommand{\wdg}[2]{\mathcal W(#1,#2)}
\newcommand{\vlab}[2]{\ell_{#1}(#2)}

\newcommand{\lettered}[1]{\addtocounter{theorem}{-1}\renewcommand{\thetheorem}{#1}%
  \renewcommand{\theHtheorem}{main.#1}}

\title{A sharp lower bound for the Gaussian first moment of a convex cone}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{A sharp lower bound for the Gaussian first moment}

\hypersetup{
  pdftitle={A sharp lower bound for the Gaussian first moment of a convex cone},
  pdfauthor={Yifeng Li},
  pdfsubject={For every d >= 1, every closed convex cone K in R\textasciicircum d satisfies |b| >= sin(pi p)/sqrt(2 pi), where b is the Gaussian first moment and p the Gaussian measure of K; for d >= 2 and every p in (0,1/2] the product of a planar sector of opening angle 2 pi p with R\textasciicircum(d-2) is a closed convex cone of Gaussian measure p that attains equality; as a consequence inside Euclidean geometry, for k >= 1 nonnegative weights w and points x of R\textasciicircum d, the weighted median value is at most V*(w) mu(x), where mu(x) is sqrt(2 pi) times the expected maximum of the inner products of the points with a standard Gaussian vector and V*(w) is a maximum over partitions of the weights into three blocks, with equality for k >= 2 for some configuration of at most three distinct points of the plane; if V*(w) > 0 and mu(x) > 0, equality holds exactly when every x\textunderscore i lies in the convex hull of the points of positive weight and these are either two points whose smaller carried weight is V*(w) or the vertices of a nondegenerate triangle carrying the weights V*(w) cos(alpha\textunderscore j/2), where alpha\textunderscore j are its angles; for 2m+1 unit weights with m >= 1 these are the triangles with vertices y0, y1, y2 carrying m, m and 1 of the points whose angles alpha at y0 and y1 satisfy sin(alpha/2) = 1/(2m); for three unit weights these are exactly the equilateral triangles, and for 2m unit weights with m >= 1 and mu(x) > 0 equality holds exactly for two distinct points carrying m each; for k >= 2 the inequality, its sharpness and the constant for 2m+1 unit weights are contained in Theorem 2.1 of Yan and Gan, stated in a more general setting of spectral spaces; the value for 2m+1 unit weights is also in the work of Liu, and the case of three distinct sites with weights forming a triangle in the work of Alman, Conner, Michalek and Vassilevska Williams; Yan and Gan also state the equality case for one family of three weights},
  pdfkeywords={Gaussian measure, convex cones, Gaussian first moment, Mills ratio, log-concavity, geometric median, Fermat-Weber problem, intrinsic volumes, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $\gauss d$ be the standard Gaussian measure on $\R^d$. We prove that for every $d\ge1$ every
closed convex cone $K\subseteq\R^d$ satisfies
\[
\Bigl\lVert\int_K x\,\dd\gauss d(x)\Bigr\rVert\ge\frac{\sin(\pi\gauss d(K))}{\sqrt{2\pi}} .
\]
For $d\ge2$ and every $p\in(0,1/2]$, the product of a planar sector of opening angle $2\pi p$ with
$\R^{d-2}$ is a closed convex cone of Gaussian measure $p$ that attains equality. The proof is a variational argument over
polyhedral cones that rests on a comparison theorem for the Mills ratio on convex cones. As a
consequence inside Euclidean geometry, applying the inequality to the normal cones of an extremal
configuration, we derive for $k\ge1$ nonnegative weights $w_i$ and points $x_i$ of $\R^d$ the
bound $\inf_z\sum_iw_i\nrm{x_i-z}\le V^*(w)\,\mu(x)$, where
$\mu(x)=\sqrt{2\pi}\,\Exp\max_i\ip{x_i}{G}$ for a standard Gaussian vector $G$ and $V^*(w)$ is a
maximum, over the partitions of the indices into three possibly empty blocks, of an explicit
function of the three block weights; for $k\ge2$ equality holds for some configuration of at most
three distinct points of the plane. If $V^*(w)>0$ and $\mu(x)>0$, equality holds exactly when every
$x_i$ lies in the convex hull of the points of positive weight and these are either two points
whose smaller carried weight is $V^*(w)$ or the vertices of a nondegenerate triangle carrying the
weights $V^*(w)\cos(\alpha_j/2)$, where $\alpha_j$ are its angles; for $2m+1$ unit weights with $m\ge1$
these are the triangles with vertices $y_0,y_1,y_2$ carrying $m$, $m$ and $1$ of the points whose
angles $\alpha$ at $y_0$ and $y_1$ satisfy $\sin(\alpha/2)=1/(2m)$; for three unit weights these
are exactly the equilateral triangles, and for $2m$ unit weights with $m\ge1$ and $\iv x>0$ equality holds exactly for two
distinct points carrying $m$ each. For $k\ge2$ the inequality, its sharpness
and the value $m^2/\sqrt{m^2-1/4}$ of $V^*$ for $2m+1$ unit weights are contained in Theorem~2.1
of Yan and Gan, stated in a more general setting of spectral spaces; the value for $2m+1$ unit
weights is also in the work of Liu, and the case of three distinct sites with weights forming a triangle in the work of Alman,
Conner, Micha{\l}ek and Vassilevska Williams. Yan and Gan also state the
equality case for one family of three weights. The results are formalised in Lean~4 with Mathlib.
\end{abstract}


\section{Introduction}\label{sec:intro}


Let $\gauss d$ be the standard Gaussian measure on $\R^d$ and let $G$ be a random vector with law
$\gauss d$. For a Borel set $K\subseteq\R^d$ we write $\mass K=\gauss d(K)$ for its Gaussian
measure and
\[
\mom K=\int_Kx\,\dd\gauss d(x)=\Exp\bigl[G\,\ind K(G)\bigr]
\]
for its Gaussian first moment. This paper concerns the length of $\mom K$ when $K$ is a closed
convex cone, that is, a closed convex set with $tx\in K$ for all $x\in K$ and $t\ge0$ (the empty
set included, \cref{def:cone}), and an application of it to the weighted geometric median of a
finite set of points.

Several upper bounds for Gaussian first moments are known, for individual sets and for
partitions. Eldan puts, for a measurable set $A$, $v(A)=\int_Ax\,\dd\gauss d(x)$ if this vector is
not zero and $v(A)=e_1$ for a fixed unit vector $e_1$ otherwise, lets
$H(A)=\{x : \ip x{v(A)}\ge\alpha\}$ be the half-space with $\gauss d(H(A))=\gauss d(A)$, and writes
$q(B)=\nrm{\int_Bx\,\dd\gauss d(x)}$ \cite[(1)--(3), p.~3]{Eldan2015}; he proves that
$q(B)\le q(H(B))$ for every measurable set $B$ \cite[Claim~12, (32), p.~14,
with its proof on pp.~15--16]{Eldan2015}. In the analysis of a hypothetical maximising partition with at least five
cells of positive measure for the propeller problem, whose cells are cones, Heilman bounds the
Gaussian measure of each cell from below by functions of the length of its first moment, by a
rearrangement to half-spaces \cite[Lemma~5.1, p.~8]{Heilman2026Propeller} and by Ehrhard's
inequality applied to translates of the cell \cite[Lemma~5.2, p.~9]{Heilman2026Propeller}. Heilman
describes his paper as a simplification and improvement of the proof of the propeller conjecture
by OpenAI \cite[Abstract, p.~1]{Heilman2026Propeller}, where the same bounds, obtained by the same
two arguments, form Lemma~3.1 of its section ``Probability bounds for the cells''
\cite[Section~3, Lemma~3.1, p.~6]{OpenAI2026Propeller}. For partitions of $\R^d$ into $k\ge2$
cells of equal Gaussian measure, Zhang proves that the sum of the squared lengths of the first
moments of the cells is at most $(\Exp\max_{i<k}Z_i)^2/(k-1)$, where $Z_0,\dots,Z_{k-1}$ are
independent standard normal variables \cite[Theorem~1, p.~1]{Zhang2026}, and van Rijn states this
bound with attribution to Zhang \cite[Proposition~2.1, p.~2]{vanRijn2026}. For planar sectors the
first moment is known exactly: Khot and Naor compute, for a cone $A\subseteq\R^2$ of angle
$\alpha$, that $\nrm{\int_Ax\,\dd\gauss2(x)}^2=\sin^2(\alpha/2)/(2\pi)$
\cite[proof of Corollary~3.4, pp.~18--19]{KhotNaor2009}. Page numbers of works that have both an
arXiv version and a journal version refer to the arXiv version.

Theorem~A below is a lower bound in the opposite direction, for closed convex cones, with equality
for the products with $\R^{d-2}$ of planar sectors of Gaussian measure in $(0,1/2]$:
\[
\nrm{\mom K}\ge\frac{\sin(\pi\,\mass K)}{\sqrt{2\pi}}.
\]

The second theme is the weighted geometric median. For $k\in\N$ with $k\ge1$, weights $w\colon\nset k\to\R$
and points $x\colon\nset k\to\R^d$ let
\[
\med wx=\inf_{z\in\R^d}\sum_{i\in\nset k}w_i\nrm{x_i-z},\qquad
\iv x=\sqrt{2\pi}\,\Exp\max_{i\in\nset k}\ip{x_i}G
\]
(\cref{def:median}). For nonnegative weights, the problem of minimising $\sum_iw_i\nrm{x_i-z}$
over $z$ is the classical Fermat--Weber problem; see Kuhn \cite{Kuhn1967}. The quantity $\mu$ is defined here by the formula
above and is used only through it. By a theorem of Sudakov \cite{Sudakov1979}, stated together
with its general form due to Tsirelson \cite{Tsirelson1986} by Kabluchko and Zaporozhets
\cite[Theorems~1.8 and~1.9, p.~5]{KabluchkoZaporozhets2016}, it is the first intrinsic volume of
the convex hull $\conv\{x_0,\dots,x_{k-1}\}$, which is a constant multiple of its mean width
\cite[(2), p.~2]{KabluchkoZaporozhets2016}.

The ratio of $\med wx$ to $\iv x$ arises in recent work on asymptotic tensor rank. Zhou writes the
worst-format exponents of asymptotic rank as suprema of weighted geometric medians over normalised spectral
configurations \cite[Theorem~3.23, p.~59, and Proposition~3.27, p.~64]{Zhou2026}, and every
labelled finite configuration of points of $\R^d$ of positive diameter gives such a normalised
configuration after division by the price $\mu$ \cite[Theorem~3.15(3), p.~55, and (16),
p.~56]{Zhou2026}. He proves that $\sigma_{2m+1}(F)\ge m^2/\sqrt{m^2-1/4}$ for every field $F$ and
every $m\ge1$, from three points of $\R^2$ carrying $m$, $m$ and $1$ of $2m+1$ unit weights
\cite[Theorem~5.23, p.~97]{Zhou2026}, and that $\sigma_{2m}(F)=m$ for every field $F$ and every
$m\ge1$ \cite[Theorem~5.26, p.~100]{Zhou2026}. He asks to determine the asymptotic order of
$\sigma_{2m+1}(F)-m$ as $m\to\infty$, over arbitrary fields, and asks for the sharp value of
$\sigma_3(F)$, and he describes the question as an extremal geometric-median problem over normalised spectral configurations of an odd number of
sites \cite[Problem~8.3, p.~148]{Zhou2026}; here $\sigma_k(F)$ is the worst-format exponent of
asymptotic rank of tensors of order $k$ over $F$ in his notation. For $m=1$ the lower bound is
due to Alman, Micha{\l}ek and Vassilevska Williams, who prove that the universal asymptotic rank
exponent of three-tensors over every field is at least $2/\sqrt3$ by means of the unit equilateral
triangle, for which they compute the minimal sum of distances $\sqrt3$ and the value $3/2$ of
$\mu$ \cite[Theorem~4.1, p.~8]{AlmanMichalekVassilevskaWilliams2026}. Assuming results of other
preprints, which he states as hypotheses in his Section~2.3, Tomar proves that
$\sigma_{2m+1}(F)=m+\Theta(1/m)$ over every field \cite[Corollary~7.5, p.~25]{Tomar2026}, and he
notes that under these hypotheses this answers the first question of Zhou's Problem~8.3
\cite[p.~3]{Tomar2026}. The
inequality $\med wx\le\bbv w\,\iv x$ of Theorem~B below for $k\ge2$ points is contained in a
theorem of Yan and Gan stated in the more general framework of spectral spaces
\cite[Theorem~2.1, p.~9]{YanGan2026},
whose specialisation to points of $\R^d$ uses a theorem of another work; \cref{sec:intro-earlier}
gives the details and the other works concerned.

\subsection{Main results}\label{sec:intro-main}

The notation is that of \cref{sec:defs}. Families are indexed from $0$, with
$\nset k=\{0,\dots,k-1\}$, and $\R^d$ is the space of maps $\nset d\to\R$ with the standard inner
product. For $d\ge2$ and $\theta\in\R$ let
$\psec d\theta=\{x\in\R^d : \abs{x_1}\cos\theta\le x_0\sin\theta\}$ (\cref{def:sector}).

\begingroup\lettered{A}
\begin{theorem}\label{thm:A}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item For every $d\in\N$ with $d\ge1$ and every closed convex cone $K\subseteq\R^d$,
  \[
  \frac{\sin(\pi\,\mass K)}{\sqrt{2\pi}}\le\nrm{\mom K}.
  \]
\item For every $d\in\N$ with $d\ge2$ and every real number $p$ with $0<p\le1/2$,
  \[
  \mass{\psec d{\pi p}}=p\qquad\text{and}\qquad
  \nrm{\mom{\psec d{\pi p}}}=\frac{\sin(\pi p)}{\sqrt{2\pi}}.
  \]
\end{enumerate}
\end{theorem}
\endgroup

For $0<\theta\le\pi/2$ the set $\psec d\theta$ is the closed convex cone of the points
$x\in\R^d$ with $(x_0,x_1)=(r\cos\psi,r\sin\psi)$ for some $r\ge0$ and some $\psi$ with
$\abs\psi\le\theta$; so by (ii) the bound (i) is attained within its class, and for $d\ge2$ and
$0<p\le1/2$ the number $\sin(\pi p)/\sqrt{2\pi}$ is the least length of the first moment of a
closed convex cone of Gaussian measure $p$ (\cref{cor:sector-cone}). The proof gives (i) for every
$d\in\N$ (\cref{thm:cone-bound}) and, for closed convex cones $K\ne\R^d$, an arcsine form
(\cref{cor:arcsin}), whose hypothesis $K\ne\R^d$ cannot be dropped (\cref{cor:whole-space}). In
$\R^1$ the Gaussian measures of closed convex cones are $0$, $1/2$ and $1$, and in every dimension
a closed convex cone of Gaussian measure $1/2$ attains equality in (i) (\cref{cor:dim-one}).

The analytic core of the proof of Theorem~A is the Mills comparison, \cref{thm:mills-comparison},
for the Mills ratio $\mills(t)=\int_0^\infty e^{-u^2/2-tu}\,\dd u$ and $\kap=\sqrt{\pi/2}$. Let $F$
be a closed convex cone in a finite-dimensional real inner product space $H$ with
$\gauss H(F)>0$, let $v\in H$ and $0<c<\kap$, and assume that $\ip vy\ge0$ for every $y\in F$,
that $v\ne0$, and that
$\int_F(\ip vy-c)\ip zy\,\dd\gauss H(y)=0$ for every $z\in H$. Then
\[
\int_F\mills(\ip vy)\,\dd\gauss H(y)\le\gauss H(F)\,\Exp\,\mills\bigl((c/\kap)\abs Z\bigr),
\]
where $Z$ is a standard normal variable (\cref{cor:mills-nonzero}).

For Theorem~B we recall the three-block values of \cref{def:blocks}. For $a,b,c\in\R$ let
$\obv(a,b,c)=\min(a,b+c)$ if $b^2+c^2\le a^2$ and
\[
\obv(a,b,c)=\frac{2abc}{\sqrt{(a+b+c)(-a+b+c)(a-b+c)(a+b-c)}}
\]
otherwise, with the conventions of \cref{sec:conventions} for division by $0$ and square roots of
negative numbers. For $w\colon\nset k\to\R$ and a map $\beta\colon\nset k\to\nset3$, that is, a
partition of $\nset k$ into three labelled and possibly empty blocks, let $s_j$ be the sum of the
$w_i$ with $\beta(i)=j$, let $a$ and $c$ be the largest and the smallest of $s_0,s_1,s_2$ and
$b=s_0+s_1+s_2-a-c$, and put $\bv w\beta=\obv(a,b,c)$. Let $\bbv w$ be the largest of the $3^k$
numbers $\bv w\beta$. For $m\in\N$ let $\oddsp m\colon\nset{2m+1}\to\nset3$ map $i$ to $0$ for
$i<m$, to $1$ for $m\le i<2m$, and $2m$ to $2$.

\begingroup\lettered{B}
\begin{theorem}\label{thm:B}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item For all $d,k\in\N$ with $d\ge1$ and $k\ge1$, every $w\colon\nset k\to\R$ and every
  $x\colon\nset k\to\R^d$, if $w_i\ge0$ for every $i\in\nset k$, then
  \[
  \med wx\le\bbv w\,\iv x.
  \]
\item For every $k\in\N$ with $k\ge2$ and every $w\colon\nset k\to\R$ with $w_i\ge0$ for every
  $i\in\nset k$, there is $\beta\colon\nset k\to\nset3$ with $\bv w\beta=\bbv w$, and there is
  $y\colon\nset3\to\R^2$ such that the family $y\circ\beta\colon\nset k\to\R^2$,
  $i\mapsto y_{\beta(i)}$, satisfies
  \[
  \iv{y\circ\beta}>0\qquad\text{and}\qquad\med w{y\circ\beta}=\bbv w\,\iv{y\circ\beta}.
  \]
\item Let $m\in\N$ with $m\ge1$, and let $\mathbf 1\colon\nset{2m+1}\to\R$ be the family with all
  entries equal to $1$.
  \begin{enumerate}[label=(\alph*)]
  \item For every $d\in\N$ with $d\ge1$ and every $x\colon\nset{2m+1}\to\R^d$,
    \[
    \med{\mathbf 1}x\le\frac{m^2}{\sqrt{m^2-1/4}}\,\iv x.
    \]
  \item There is $y\colon\nset3\to\R^2$ such that the family
    $y\circ\oddsp m\colon\nset{2m+1}\to\R^2$ satisfies $\iv{y\circ\oddsp m}>0$ and
    \[
    \med{\mathbf 1}{y\circ\oddsp m}=\frac{m^2}{\sqrt{m^2-1/4}}\,\iv{y\circ\oddsp m}.
    \]
  \end{enumerate}
\end{enumerate}
\end{theorem}
\endgroup

The inequality (i) holds for points of every finite-dimensional real inner product space and
every $k\ge1$ (\cref{prop:upper}). By (ii) the constant $\bbv w$ in (i) is attained, for every
$k\ge2$ and every $w\ge0$, by a configuration of at most three distinct points of the plane, each
carrying a block of a maximising partition. In (iii) the partition $\oddsp m$ into blocks of $m$,
$m$ and $1$ unit weights is maximising, and $\bbv{\mathbf 1}=m^2/\sqrt{m^2-1/4}$
(\cref{prop:odd}). Theorems~C and~D below determine all configurations with equality in (i) when
$\bbv w>0$ and $\iv x>0$, and in (iii)(a) when $\iv x>0$.

For nonnegative weights, a bound of $\bbv w$ by half the total weight
(\cref{lem:half-weight}(d)) and the resulting consequences of Theorem~B(i) for $\med wx$, among them
$\med{\mathbf 1}x\le m\,\iv x$ for $2m$ unit weights with $m\ge1$, are proved in \cref{sec:median}
(\cref{cor:half-weight}). For nonnegative weights the bound of \cref{lem:half-weight}(d) is attained, and for $k\ge2$ the
constant of \cref{cor:half-weight}(a) is attained by a planar configuration with $\iv x>0$,
exactly when the weights split into two parts of equal sum (\cref{cor:half-sharp}). For three nonnegative weights $\bbv w$ is the value $\obv(a,b,c)$ of the three
weights in decreasing order, and $\bbv{(2,1,0)}=\bbv{(3,1,0)}=1$ (\cref{lem:three-weights}).

Theorems~C and~D use the following notation. For $w\colon\nset k\to\R$ and
$x\colon\nset k\to\R^d$ let $\wpts wx=\{x_i : i\in\nset k,\ w_i>0\}$ be the set of points carrying
positive weight, and for $y\in\R^d$ let $\fw y=\sum_{i\in\nset k,\ x_i=y}w_i$ be the weight
carried by $y$, as in \cref{sec:defs-median}; the sum runs over all $i$ with $x_i=y$, including
those with $w_i=0$. We write $\conv S$ for the convex hull of a set $S$. For $a,b,c\in\R^d$ the
angle at $b$ is
$\pang abc=\arccos\bigl(\ip{a-b}{c-b}/(\nrm{a-b}\,\nrm{c-b})\bigr)\in[0,\pi]$, which is $\pi/2$ if
$a=b$ or $c=b$ by the conventions of \cref{sec:conventions}. A family $y\colon\nset3\to\R^d$ is
affinely independent if the only real numbers $t_0,t_1,t_2$ with $t_0+t_1+t_2=0$ and
$t_0y_0+t_1y_1+t_2y_2=0$ are $t_0=t_1=t_2=0$, that is, if $y_1-y_0$ and $y_2-y_0$ are linearly
independent.

\begingroup\lettered{C}
\begin{theorem}\label{thm:C}
For all $d,k\in\N$, every $w\colon\nset k\to\R$ and every $x\colon\nset k\to\R^d$, if $w_i\ge0$
for every $i\in\nset k$, $\bbv w>0$ and $\iv x>0$, then $\med wx=\bbv w\,\iv x$ if and only if
the following two conditions hold:
\begin{enumerate}[label=(\alph*)]
\item $x_i\in\conv\wpts wx$ for every $i\in\nset k$;
\item either there are $y_1,y_2\in\R^d$ with $\wpts wx=\{y_1,y_2\}$ and
  $\min(\fw{y_1},\fw{y_2})=\bbv w$, or there is an affinely independent $y\colon\nset3\to\R^d$
  with $\wpts wx=\{y_0,y_1,y_2\}$ and
  \[
  \fw{y_j}=\bbv w\cos\bigl(\tfrac12\pang{y_{j+1}}{y_j}{y_{j+2}}\bigr)\qquad\text{for every }j\in\nset3,
  \]
  where $j+1$ and $j+2$ are taken modulo $3$.
\end{enumerate}
\end{theorem}
\endgroup

\begingroup\lettered{D}
\begin{theorem}\label{thm:D}
For all $m,d\in\N$ with $m\ge1$ and every $x\colon\nset{2m+1}\to\R^d$ with $\iv x>0$, where
$\mathbf 1\colon\nset{2m+1}\to\R$ is the family of unit weights,
\[
\med{\mathbf 1}x=\frac{m^2}{\sqrt{m^2-1/4}}\,\iv x
\]
if and only if there is an affinely independent $y\colon\nset3\to\R^d$ such that $x_i=y_0$ for
exactly $m$ indices $i\in\nset{2m+1}$, $x_i=y_1$ for exactly $m$ indices, $x_i=y_2$ for exactly one
index, and
\[
\sin\bigl(\tfrac12\pang{y_1}{y_0}{y_2}\bigr)=\frac1{2m},\qquad
\sin\bigl(\tfrac12\pang{y_0}{y_1}{y_2}\bigr)=\frac1{2m}.
\]
\end{theorem}
\endgroup

The two directions of Theorem~C hold for points of every finite-dimensional real inner product
space (\cref{prop:necessity,prop:sufficiency}), and so does Theorem~D
(\cref{prop:odd-equality}). Configurations with equality in Theorem~B(i) for which $\bbv w>0$ and $\iv x>0$ are planar:
for all $d,k\in\N$, $w\colon\nset k\to\R$
and $x\colon\nset k\to\R^d$ with $w_i\ge0$ for every $i\in\nset k$, $\bbv w>0$, $\iv x>0$ and
$\med wx=\bbv w\,\iv x$, the linear span of the vectors $x_i-x_l$, $i,l\in\nset k$, has dimension
at most $2$ (\cref{cor:coplanar}).

The cases that Theorem~C excludes are trivial: for $w\ge0$, $\bbv w>0$ if and only if two distinct
indices carry positive weight, for $k\ge1$, $\iv x>0$ if and only if the points $x_i$ are not all
equal, and if $\bbv w=0$ or $\iv x=0$, every configuration gives equality
(\cref{cor:trivial-equality}). The triangle of Theorem~D has the angles
$2\arcsin(1/(2m))$ at $y_0$ and $y_1$ and $\pi-4\arcsin(1/(2m))$ at $y_2$, and
$\nrm{y_2-y_0}=\nrm{y_2-y_1}$; for three unit weights the configurations $x$ with $\iv x>0$ and equality are
exactly the vertices of the equilateral triangles (\cref{cor:odd-shape}(a) and~(b)). For $2m$
unit weights, $m\ge1$ and $\iv x>0$, equality $\med{\mathbf 1}x=m\,\iv x$ holds exactly when the
points are two distinct points carrying $m$ indices each (\cref{cor:even-equality}).

\subsection{Comparison with earlier work}\label{sec:intro-earlier}

The inequality of Theorem~A(i) is the main result of this paper. Clause (ii) is
not new: in the plane it is the computation of Khot and Naor
\cite[proof of Corollary~3.4, pp.~18--19]{KhotNaor2009}, and the factor $\R^{d-2}$ does not change
the length of the first moment. We prove it in \cref{lem:sector}(e), so that both clauses of
Theorem~A are proved in this paper.

For Theorem~B we make no claim of priority. For $k\ge2$ points, the inequality
$\med wx\le\bbv w\,\iv x$ for arbitrary nonnegative real weights, its sharpness, and the constant
$m^2/\sqrt{m^2-1/4}$ for $2m+1$ unit weights are contained in Theorem~2.1 of Yan and Gan, posted
on hexagonmath.org as record 2612.05934v1 on 22~December~2026 \cite{YanGan2026}, which is stated
in a more general setting: for every finite list $X$ of $k\ge2$ sites in a complete CAT(0)
spectral space and every $w\in\R^k_{\ge0}$, the minimum over $z$ of $\sum_iw_id(X_i,z)$ is at
most $T(w)\delta(X)$, and for each $w$ equality holds for some list of shared price one on at most
three distinct sites in a spectral Euclidean plane over any field
\cite[Theorem~2.1, p.~9]{YanGan2026}. Here $T(w)$ is the
maximum over the partitions of the sites into three possibly empty parts of a function $\Phi$ of
the three part weights \cite[(1.1), p.~3]{YanGan2026}, and the explicit form of $\Phi(a,b,c)$ for
$a\ge b\ge c\ge0$ given there \cite[p.~3]{YanGan2026} is $\obv(a,b,c)$, so that $T(w)=\bbv w$.
Yan and Gan evaluate $T$ for $2m+1$ unit weights as $\Phi(m,m,1)=2m^2/\sqrt{4m^2-1}$ and for $2m$
unit weights as $m$ \cite[(1.3) and the paragraph containing it, p.~5]{YanGan2026}, and they
reduce the evaluation of $T(w)$ to two subset-sum optimisations and a single triangle and show
that every maximising acute grouping has the three sums of this triangle up to permutation and,
after zero weights are removed, has a singleton as a smallest group
\cite[Proposition~1.3, p.~6]{YanGan2026}. The specialisation of their Theorem~2.1 to finite
families of points of $\R^d$ with the price $\mu$ uses the theorem that every real Hilbert space
carries a compatible system of Euclidean prices in which a finite nonempty set $S$ has the price
$\sqrt{2\pi}\,\Exp\max_{s\in S}\ip gs$, where $g$ is a standard Gaussian vector in the
finite-dimensional linear span of $S$ \cite[Theorem~1.1, p.~2, and the formula preceding it,
p.~1]{OpenAI2026Euclidean}, restated for Euclidean spaces of finite dimension
by Alman, Micha{\l}ek and Vassilevska Williams \cite[Theorem~3.6, p.~8]{AlmanMichalekVassilevskaWilliams2026} and by Zhou
\cite[Theorem~3.15(3), p.~55]{Zhou2026}; Yan and Gan give this price on a Euclidean flat in
\cite[(A.2), p.~83]{YanGan2026}. \Cref{cor:half-weight}(a) is derived here from the inequality
$\med wx\le\bbv w\,\iv x$ with \cref{lem:half-weight}, and the constant $m$ of
\cref{cor:half-weight}(b) for $2m$ unit weights is their value of $T$ for $2m$ unit weights; the
corresponding tensor exponent $\sigma_{2m}(F)=m$ is in Theorem~5.26 of Zhou
\cite[p.~100]{Zhou2026}.

The constant for unit weights is also in the work of Liu, posted on hexagonmath.org as record
2612.05939v1 on 22~December~2026 \cite{Liu2026}. Liu proves that $\sigma_1=0$,
$\sigma_{2m}=m$ and $\sigma_{2m+1}=m^2/\sqrt{m^2-1/4}$ over every field and for every $m\ge1$
\cite[Theorem~1, p.~1]{Liu2026}, and that a format given by at least two positive integers with sum $2m+1$
attains $m^2/\sqrt{m^2-1/4}$ when its indices split into three groups of weights $m$, $m$ and $1$,
and otherwise has exponent at most $m+1/(8m)$ \cite[Theorem~2, p.~1]{Liu2026}; he writes the
exponent of a format $a$ as the supremum of $M_a(X)/\delta(X)$ over lists $X$ in the spectral
spaces of Zhou \cite[(2), p.~2]{Liu2026}, which include $\R^d$ with $\delta=\mu$
\cite[Theorem~3.15(3), p.~55]{Zhou2026}. Read with his equation~(2), Liu's Theorems~1 and~2 thus
state for lists of $2m+1$ sites in complete geodesic CAT(0) spectral spaces, with the price
$\delta$ in place of $\mu$, the bound $M\le(m^2/\sqrt{m^2-1/4})\,\delta$ for unit weights, and
which lists of positive integer weights with sum $2m+1$ make $m^2/\sqrt{m^2-1/4}$ the supremum of
$M/\delta$ \cite[Theorems~1 and~2, p.~1, and (2), p.~2]{Liu2026}.

The case of three distinct sites is in the work of Alman, Conner, Micha{\l}ek and Vassilevska
Williams, posted on hexagonmath.org as record 2612.05793v1 on 22~December~2026
\cite{AlmanConnerMichalekVassilevskaWilliams2026}. They prove that the universal exponent of
asymptotic rank of three-tensors is $2/\sqrt3$ over every field
\cite[Theorem~1.1, p.~3]{AlmanConnerMichalekVassilevskaWilliams2026}, and that for
$a\ge b\ge c\ge0$ the sharp exponent for tensors of format at most $n^a\times n^b\times n^c$ is
$\min\{b+c,U(a,b,c)\}$, where $U(a,b,c)=a$ if $a^2\ge b^2+c^2$ and
$U(a,b,c)=abc/(2\operatorname{Area}(a,b,c))$ otherwise
\cite[Theorem~1.2 and (1.1), p.~4]{AlmanConnerMichalekVassilevskaWilliams2026}; by Heron's formula,
$abc/(2\operatorname{Area}(a,b,c))=2abc/\sqrt{(a+b+c)(-a+b+c)(a-b+c)(a+b-c)}$, the expression in
the second case of $\obv(a,b,c)$. In the proof of Theorems~1.1 and~1.2 \cite[Section~2.3,
pp.~8--10]{AlmanConnerMichalekVassilevskaWilliams2026}, after a descent argument that allows them
to work over an algebraically closed field for the upper bound \cite[Section~2.3,
p.~8]{AlmanConnerMichalekVassilevskaWilliams2026}, they bound, for weights with
$a<b+c$, that is, for weights forming a triangle, the weighted median of the three
positions of a spectral point, extended to a complete geodesic CAT(0) spectral space in which they
have diagonal rate one, by $U(a,b,c)$, with the diagonal rate
$\delta$ in place of $\mu$ \cite[proof of Theorems~1.1 and~1.2,
pp.~8--9]{AlmanConnerMichalekVassilevskaWilliams2026}; the argument is written for rational
weights and passes to real weights by approximation at the end of the proof, for the tensor
exponent \cite[p.~10]{AlmanConnerMichalekVassilevskaWilliams2026}. They give an explicit planar triangle
for which this bound is attained when the triangle with sides $a,b,c$ is acute
\cite[p.~9]{AlmanConnerMichalekVassilevskaWilliams2026}. They note that their identity~(2.6) also underlies the reciprocity
proved by Liu in hexagonmath.org record 2611.00972v1 of 24~November~2026
\cite[p.~9]{AlmanConnerMichalekVassilevskaWilliams2026}: for a Euclidean triangle with vertices
$P_1,P_2,P_3$ and opposite sides $s_1,s_2,s_3$, and weights $w_i\ge0$, Liu writes
$F(w,s)=\min_y\sum_iw_i\nrm{P_i-y}$ and proves that $F(w,s)=F(s,w)$ when both $w$ and $s$ are
triples of side lengths of triangles \cite[Lemma~3.2, p.~3]{Liu2026Uniform}. In the proof of their
Corollary~8.1 they also describe $U(a,b,c)$ for side lengths of a triangle as the least
$D\ge\max(a,b,c)$ with $\arcsin(a/D)+\arcsin(b/D)+\arcsin(c/D)\le\pi$
\cite[p.~26]{AlmanConnerMichalekVassilevskaWilliams2026}; the same description of $\obv(a,b,c)$
for side lengths of a triangle is proved in \cref{lem:W-threshold}.

Tomar \cite{Tomar2026}, hexagonmath.org record 2612.00226v8 of 21~December~2026, whose Lemmas~4.1
and~4.2 are already in version~1 of 2~December~2026, calls $w\in\R^3_{\ge0}$ flat-admissible
if every triangle in $\R^2$, possibly degenerate, whose side lengths are at most $w_1$, $w_2$ and
$w_3$ lies in a closed disc of radius $1/2$, and proves that for every flat-admissible $w$ the
weighted Fermat--Weber minimum of any three points of a Euclidean space is at most half the
perimeter of the triangle they span \cite[Lemma~4.2, p.~13]{Tomar2026}; the weights $(1,a,b)$
with $a,b\in[0,1]$ and $a^2+b^2\le1$ are flat-admissible \cite[Lemma~4.1, p.~13]{Tomar2026}. For
the vertices of a planar polygon, $\mu$ is half the perimeter
\cite[(3.7) and p.~8]{AlmanMichalekVassilevskaWilliams2026}.

On configurations with
equality, the cited works state the following. Yan and Gan give the equality case for one family of three weights: for
$w=(1,a,b)$ with $1\ge a\ge b>0$, $a+b\ge1$ and $a^2+b^2\le1$ and a list $X=(X_1,X_2,X_3)$ of
three sites of shared price one in a complete CAT(0) spectral space, the minimum over $z$ of
$\sum_iw_id(X_i,z)$ equals $1$ exactly when $X_2=X_3$ \cite[Corollary~2.3, p.~10]{YanGan2026}.
The sharpness argument after their Theorem~2.1 uses two sites at unit distance, repeated according to
a maximising cut, or a rescaled triangle dual to a maximising acute grouping, each vertex repeated
on its group \cite[p.~10]{YanGan2026}. In their Section~8.2 Alman, Conner, Micha{\l}ek and
Vassilevska Williams show that if a
tensor of side $n\ge2$ attains the universal bound $n^{2/\sqrt3}$ on asymptotic rank of
three-tensors, then, for a maximising spectral point and a minimising point taken as in their
Section~2.3, the minimising point has equal positive
distances to the three sites, in a complete geodesic CAT(0) spectral space with the diagonal rate
$\delta$ in place of $\mu$; this concerns the case $m=1$ of three unit weights
\cite[Section~8.2, p.~27]{AlmanConnerMichalekVassilevskaWilliams2026}. Liu states in his abstract that summing first-variation inequalities forces a site
of multiplicity $m$ in every extremal configuration above a suitable threshold
\cite[Abstract, p.~1]{Liu2026}; this is his Proposition~4, for integer formats of total weight
$2m+1$ with $m\ge2$ whose exponent exceeds $B_m$, where $B_2$ is the value of
$m^2/\sqrt{m^2-1/4}$ for $m=2$ and $B_m=m+1/(8m)$ for $m\ge3$
\cite[Section~3 and Proposition~4, pp.~3--4]{Liu2026}, and in the same setting he shows that an
extremal configuration with exactly three distinct sites has multiplicities $m$, $m$ and $1$
\cite[paragraph ``Three sites'', p.~5]{Liu2026}. With at least four distinct sites, under the
same assumption, he excludes entries at the median \cite[Section~3.2, pp.~5--6]{Liu2026}, and in
the completion of his proof of Theorems~1 and~2, which assumes that the exponent exceeds
$m^2/\sqrt{m^2-1/4}$, his Sections~5, 7 and~8 rule out the remaining configurations with at least
four distinct sites \cite[Sections~5, 7 and~8, pp.~9--14, and paragraph ``Completion of
Theorems~1 and~2'', p.~14]{Liu2026}. Zhou obtains his lower bound from three points
of $\R^2$ carrying $m$, $m$ and $1$ of the $2m+1$ unit weights, placed at $(-1/2,0)$, $(1/2,0)$
and $(0,h)$, the vertices of an isosceles triangle with base $1$ and height
$h=t/(1-t^2)$, where his optimal parameter is $t=1/(2\sqrt{m^2-1/4})$
\cite[Theorem~5.23 and its proof, pp.~97--98]{Zhou2026}. These three points, carrying $m$, $m$
and $1$ of the unit weights, attain equality in Theorem~B(iii)(a) (\cref{cor:odd-shape}(c)).

The weights in the triangular alternative of Theorem~C occur in the classical literature on the
weighted Fermat--Torricelli problem for three points of the plane. For three points of the plane
that form a triangle and positive weights, the minimising point is one of the three points or a point at which the weighted unit vectors towards
the three points sum to zero, with a criterion for each case, as stated with references by Zachos
\cite[Theorem~1, p.~2]{Zachos2014}, who also expresses the angles at such a point in terms of the
weights \cite[Lemma~2, p.~4]{Zachos2014}. Conversely, for a prescribed point inside a triangle,
Uteshev gives explicit positive weights for which this point is the minimising point, and the
minimum \cite[Theorem~5.1, p.~9]{Uteshev2014}, and Abi-Khuzam proves that a point inside a
triangle is the minimising point for the weights given by the sines of the angles between the
cevians through it \cite[Proposition~4.2, p.~450]{AbiKhuzam2015}; for an acute triangle with
angles $\alpha_i$ and inradius $\rho$ he lists the weights $\cos(\alpha_i/2)$ associated with the
incentre, whose distances to the vertices are $\rho/\sin(\alpha_i/2)$
\cite[Section~4.2, p.~451]{AbiKhuzam2015}. The weights of the triangular alternative of
Theorem~C are the weights $\cos(\alpha_j/2)$ multiplied by $\bbv w$, and Theorem~C determines when
a triangle carrying such weights, or a set of two points, carries all the positive weight of a
configuration with equality.

What this paper contributes for Theorem~B is a proof inside Euclidean geometry, derived from
Theorem~A applied to the normal cones of an extremal configuration. In Theorems~C and~D the
necessity of the stated conditions is derived in the same way, from Theorem~A applied to the
normal cones of the given configuration with equality, at which the first-order condition is
taken, and the converses are proved with explicit dual certificates (\cref{sec:intro-outline}). Theorems~B, C and~D concern finite
families of points of a Euclidean space only; we draw no consequence for tensors, and the results
on tensor rank and the question of Zhou are reported above as the cited works state them.

\subsection{Outline of the proof}\label{sec:intro-outline}

\Cref{sec:defs} fixes the conventions and defines the objects of the proof. \Cref{sec:onedim}
collects one-dimensional Gaussian calculus: the Mills ratio in Laplace form
$\mills(t)=\int_0^\infty e^{-u^2/2-tu}\,\dd u$, which satisfies $\varphi\mills=\tail$, its
monotonicity and convexity, and the convexity of $t\mapsto(\kap-\mills(t))/t$ on $(0,\infty)$,
where $\kap=\sqrt{\pi/2}$ (\cref{lem:mills,lem:mills-deficit}); the Gaussian integrals of planar
sectors (\cref{lem:sector-mass,lem:sector-moment}); explicit numerical bounds
(\cref{lem:constants}); a size-biased Jensen inequality (\cref{lem:jensen}); and two comparison
principles, single crossing and monotone likelihood ratio (\cref{lem:crossing,lem:mlr}).
\Cref{sec:logconcave} proves the one-dimensional Pr\'ekopa--Leindler inequality needed here, for
log-concave input functions that are bounded above (\cref{prop:prekopa}), deduces that Gaussian marginals of bounded measurable log-concave functions are log-concave
(\cref{prop:marginal}), and bounds moments of log-concave Gaussian weights
(\cref{lem:lc-moments,lem:lc-truncated}). \Cref{sec:gaussian} transfers these tools to a
finite-dimensional inner product space: splitting along a unit vector, linear functionals, the
stretch map $\stm a$, which absorbs the weight $\varphi(\ip a\cdot)$ into the Gaussian measure
(\cref{lem:stretch}), the identity $\int_F\nrm y^2\,\dd\gauss H(y)=(\dim H)\,\gauss H(F)$ for cones
$F$ (\cref{lem:radial}), and the properties of the section masses $\smass Ce$: they are
log-concave when $C$ is closed and convex, and nondecreasing when $C$ is a convex cone and
$e\in C$ (\cref{lem:sections}).

\Cref{sec:ratio,sec:comparison} contain the analytic core. For $0<c\le\kap$ the ratio $\mdr(c)$
of \cref{def:ratio} is at most $\mdr(\kap)$ (\cref{prop:ratio-monotone}), and
$\mdr(\kap)<1/1.482$ (\cref{prop:ratio-value}). \Cref{sec:comparison} proves the Mills
comparison, \cref{thm:mills-comparison}, in two cases; \cref{sec:intro-main} states it in the equivalent
form of \cref{cor:mills-nonzero}(b). If
$v\in F$, the section mass of $F$ along $v$ is log-concave and nondecreasing, and two
one-dimensional comparisons with the half-normal law suffice
(\cref{prop:comparison-1d,prop:comparison-mem}). If $v\notin F$, two orthogonal dual directions
and the identity of \cref{lem:radial} give $\nrm{\int_Fy\,\dd\gauss H(y)}\ge\gauss H(F)$
(\cref{lem:two-directions}); a second-moment bound against a truncated normal law, the
Cauchy--Schwarz inequality and the size-biased Jensen inequality for
$t\mapsto(\kap-\mills(t))/t$ reduce the claim to the inequality $1.482\,\mdr(c)<1$
(\cref{prop:comparison-notmem}). The second-moment bound has the factor $1+l$, where $\tmean(l)=1$
for the truncated mean $\tmean$ (\cref{lem:lc-truncated}(c)), and $\tmean(0.482)>1$
(\cref{lem:constants}(g)) gives such an $l$ in $[0,0.482]$; this is the origin of the constant
$1.482$.

\Cref{sec:variation,sec:proofA} prove Theorem~A. A closed convex cone is approximated from outside
by polyhedral cones $\pcone u$, so it suffices to prove $\sin(\pi\,\mass{\pcone u})\le
\nrm{\smom{\pcone u}}$ for families $u$ of unit vectors, where $\smom K=\sqrt{2\pi}\,\mom K$
(\cref{lem:polyhedral}(b)); for such cones with at least one normal this is equivalent to $\defic{\pcone u}\ge0$, where
$\defic K=\arcsin\nrm{\smom K}-\pi\,\mass K$ (\cref{lem:apriori}(c)). If the bound failed, there
would be a family of unit normals of least length whose cone has negative deficit and, among the
families of that length, one that minimises $\Delta$; such a minimiser has distinct normals
(\cref{lem:regularity,prop:polyhedral-bound}). With
$n=\smom K/\nrm{\smom K}$ and $m=\nrm{\smom K}$, such a cone is the epigraph cone $\epi na$ of a
support function $\hsup a$ on $\orth n$ (\cref{def:epigraph}; Steps~2 and~3 of the proof of
\cref{prop:no-minimiser}), whose mass and first moment are integrals over $\orth n$ of functions
of $\hsup a$ (\cref{lem:epigraph}), and moving one generator $a_j$
gives a competitor in the same class. Its first variation (\cref{lem:support,lem:variation})
yields, on each normal cone $\ncone a{a_j}$, the orthogonality of
$\varphi(\hsup a)(\hsup a-\kap\sqrt{1-m^2})$ to all linear functions
(\cref{lem:first-order}). On $\ncone a{a_j}$ the support function is the linear function
$\ip{a_j}\cdot$, and the stretch map $\stm{a_j}$ turns this condition into the hypothesis of the
Mills comparison with $c=\kap\sqrt{1-m^2}$ (\cref{prop:vertex}). Summing over the normal cones and
evaluating the planar integral of \cref{lem:sector-moment} gives $\pi\,\mass K\le\arcsin m$, a
contradiction (\cref{prop:no-minimiser,prop:polyhedral-bound}). This proves Theorem~A(i) in every
dimension (\cref{thm:cone-bound}); Theorem~A(ii) is \cref{lem:sector}(e).

\Cref{sec:blocks,sec:median} prove Theorem~B. \Cref{sec:blocks} proves the convexity of
$\arcsin$ on $[0,1]$ and its superadditivity for nonnegative arguments with sum at most $1$
(\cref{lem:arcsin}), the identity
$\arcsin(a/D)+\arcsin(b/D)+\arcsin(c/D)=\pi$ for an acute triangle with sides $a,b,c$ and
circumdiameter $D$ (\cref{lem:acute}), an arcsine criterion for the three-block value
(\cref{lem:criterion}), and a merging lemma that reduces a family of weights below a candidate
value $\lambda$ with arcsine sum at least $\pi$ to three blocks with the same property, when no
bipartition of the family has both parts of weight at least $\lambda$ (\cref{lem:merge}). \Cref{sec:median} proves the needed properties of
$\mu$ and of $\med wx$, including strong duality for the weighted median (\cref{lem:mu,lem:median}),
and shows that moving all copies of a point $y$ of the family with velocity $u$ changes $\mu$
with derivative $\ip u{\smom{\ncone xy}}$ (\cref{lem:gradient}). For the upper bound (\cref{prop:upper}) in a finite-dimensional inner product
space $E$ the case in which no family $x$ satisfies $x_0=0$ and $\iv x=1$ is immediate; otherwise
one takes such a family $x$ that maximises $\med wx$ under these two conditions. If its value $\lambda$
exceeded $\bbv w$, optimality and duality would give $\lambda\nrm{\smom{\ncone xy}}\le\fw y$ at every
point $y$ of the configuration, where $\fw y$ is the weight carried by $y$; Theorem~A, in the form
of \cref{lem:polyhedral}(b) and \cref{prop:polyhedral-bound}(b), with \cref{lem:apriori}, turns this
into $\pi\,\gauss E(\ncone xy)\le\arcsin(\fw y/\lambda)$. The normal cones of the distinct points
of the configuration cover the space and overlap only in null sets, so the arcsine sum is at least $\pi$, and \cref{lem:merge,lem:criterion}
give $\lambda\le\bbv w$, a contradiction. Equality is attained by explicit planar configurations: two points
in the right or obtuse case, and three points forming a triangle in the acute case. In the
acute case the dual vectors are the sides of a triangle whose side lengths are the block weights,
inscribed in a circle of diameter $\bbv w$, and the edges of the attaining triangle point in the
directions of the vertices of that triangle seen from the centre (\cref{prop:attain}). \Cref{sec:proof-thmB} assembles
Theorem~B.

\Cref{sec:equality} proves Theorems~C and~D. At a configuration with equality, Theorem~A applied
to the normal cones gives a first-order inequality at each point (\cref{prop:first-order-eq}), the
three-block lemmas then leave only a segment or a triangle carrying all the positive weight
(\cref{prop:necessity}), and the converse is proved with explicit dual certificates
(\cref{prop:sufficiency}); for $2m+1$ unit weights the strict convexity of $\arcsin$ on $[0,1]$
forces the counts $m$, $m$ and $1$ (\cref{prop:odd-equality}).

\paragraph{Formal verification.}
In batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0049}{\texttt{B0049}} of the repository
\cite{clarelab2026math}, published by the author, at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, \cref{thm:A}
is the result \texttt{R0107}, with statement \texttt{Statements.ConeFirstMoment}, and
\cref{thm:B} is the result \texttt{R0108}, with statement
\texttt{Statements.MedianFirstIntrinsicVolume}. In batch
\href{https://github.com/clareLab/math/tree/\revB/batches/B0068}{\texttt{B0068}} of the same
repository at commit \href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}},
\cref{thm:C} is the result \texttt{R0144}, with statement
\texttt{Statements.MedianEquality}, and \cref{thm:D} is the result \texttt{R0145}, with statement
\texttt{Statements.OddMedianEquality}; the batch contains an unchanged copy of the modules of
batch \texttt{B0049} that it uses. The Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0015/lean}{\texttt{papers/P0015/lean}},
which imports batch \texttt{B0049}, and
\href{https://github.com/yifen9/math/tree/main/papers/P0015/lean-equality}{\texttt{papers/P0015/lean-equality}},
which imports batch \texttt{B0068}, of the repository of this paper \cite{li2026math} restate
\cref{thm:A,thm:B,thm:C,thm:D} and prove the further statements assigned to them in \cref{app:lean}, which lists the declarations
of every numbered statement. In particular, the proof of
Theorem~B from Theorem~A given in \cref{sec:blocks,sec:median} is formally verified, and so is
the proof of \cref{thm:C,thm:D} in \cref{sec:equality}. The numerical bounds of
\cref{lem:constants}(d), (f) and (g) and of \cref{prop:ratio-value} are verified numerically
inside the formal proof, by comparisons of explicit rational numbers starting from the bounds
$3.141592<\pi<3.141593$ of Mathlib. The modules \texttt{B0049/Verify.lean},
\texttt{B0068/Verify.lean}, \texttt{P0015/Verify.lean} and \texttt{P0015Equality/Verify.lean}
print the axioms of the main results and of the further statements.

\section{Notation and definitions}\label{sec:defs}


This section fixes the conventions of the paper and defines the objects on which the proofs are
built: one-dimensional Gaussian quantities, log-concave functions, the standard Gaussian measure
of a Euclidean space and its section masses, the Gaussian mass and first moment of a set,
polyhedral cones and the planar sector, support functions and normal cones, the stretch map, the
weighted median value, the quantity $\mu$ and the three-block values. Objects that occur in a
single proof are defined where they are used.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$. For $k\in\N$ we write $\nset k=\{0,1,\dots,k-1\}$; finite
families are indexed from $0$, so a family of $k$ points of a set $X$ is a map
$x\colon\nset k\to X$, $i\mapsto x_i$. For $d\in\N$, $\R^d$ is the space of maps $\nset d\to\R$
with the inner product $\ip xy=\sum_{i\in\nset d}x_iy_i$; its points have the coordinates
$x_0,\dots,x_{d-1}$.

Throughout, $E$, $H$ and $V$ denote finite-dimensional real inner product spaces, with inner
product $\ip\cdot\cdot$, norm $\nrm\cdot$ and the Borel $\sigma$-algebra. For $e\in E$ we write
$\orth e$ for the orthogonal complement of the line $\R e$ in $E$, with the restricted inner
product; for $e=0$ it is $E$.

Division by $0$ gives $0$, so $x/0=0$ for every $x\in\R$. The square root of a negative real
number is $0$. The function $\arcsin$ is defined on all of $\R$, with $\arcsin x=-\pi/2$ for
$x\le-1$ and $\arcsin x=\pi/2$ for $x\ge1$. For $x\ge0$ and $\lambda\in\R$, $x^\lambda$ is the real
power, with $0^\lambda=0$ for $\lambda\ne0$. The supremum of a family of real numbers is its least
upper bound if the family is nonempty and bounded above, and $0$ otherwise; the infimum is its
greatest lower bound if the family is nonempty and bounded below, and $0$ otherwise. In
particular the supremum of the empty family is $0$.

A measure $\nu$ is evaluated on every subset $A$ of its space through its outer measure,
$\nu(A)=\inf\{\nu(B) : B\supseteq A\text{ measurable}\}$, and the restriction of $\nu$ to $A$ is
the measure $\nu|_A$ with $\nu|_A(B)=\nu(B\cap A)$ for measurable $B$. For a function $f$ with
values in $\R$ or in $E$ we write $\int_Af\,\dd\nu=\int f\,\dd\nu|_A$. The integral of a function
that is not integrable is $0$. For $x\in\R$, $\int_0^x$ denotes the oriented integral, so
$\int_0^x=-\int_x^0$ for $x<0$. The indicator function of a set $A$ is $\ind A$.

Let $S\subseteq\R$ and $f\colon\R\to\R$. The function $f$ is \emph{convex on $S$} if $S$ is convex
and $f(ax+by)\le af(x)+bf(y)$ for all $x,y\in S$ and all $a,b\ge0$ with $a+b=1$; it is
\emph{nondecreasing on $S$} if $f(x)\le f(y)$ for all $x,y\in S$ with $x\le y$, and
\emph{nonincreasing on $S$} if $f(y)\le f(x)$ for all such $x,y$; without mention of a set, these
words refer to $S=\R$. A set $I\subseteq\R$ is \emph{order-connected}, or an \emph{interval}, if
$[x,y]\subseteq I$ for all $x,y\in I$ with $x\le y$; the empty set, the singletons and the
unbounded intervals are intervals, and a subset of $\R$ is an interval if and only if it is
convex. For $A\subseteq\R$, a function is \emph{integrable on $A$} if it is integrable for
Lebesgue measure restricted to $A$, \enquote{almost everywhere on $A$} refers to the same measure,
and $\int_Af(t)\,\dd t$ is the integral for it.

\subsection{One-dimensional Gaussian quantities}\label{sec:defs-onedim}

\begin{definition}[Gaussian density and tail]\label{def:phi}
For $t,y\in\R$ put
\[
\varphi(t)=\frac{1}{\sqrt{2\pi}}\,e^{-t^2/2},\qquad \tail(y)=\int_{(y,\infty)}\varphi(s)\,\dd s.
\]
The standard normal distribution on $\R$, the Gaussian measure with mean $0$ and variance $1$, is
denoted $\gauss1$, and $Z$ denotes a real random variable with law $\gauss1$, so that
$\Exp f(Z)=\int f\,\dd\gauss1$. We write $\kap=\sqrt{\pi/2}$.
\end{definition}

\begin{definition}[Mills ratio, truncated mean, partial Gaussian integral]\label{def:mills}
For $t\in\R$ the Mills ratio in Laplace form is
\[
\mills(t)=\int_{(0,\infty)}e^{-u^2/2-tu}\,\dd u .
\]
For $l\in\R$ put $\tmean(l)=l+\varphi(l)/\tail(-l)$. For $x\in\R$ and $n\in\N$ put
\[
\gpart(x)=\int_0^xe^{-s^2/2}\,\dd s,\qquad
\gtay n(x)=\sum_{i=0}^{n-1}\frac{(-1/2)^i}{i!}\cdot\frac{x^{2i+1}}{2i+1}.
\]
\end{definition}

\begin{definition}[The functions of the one-dimensional ratio]\label{def:ratio}
For $s,r,c\in\R$ put
\[
\mse(s)=\Exp\Bigl[1-\exp\Bigl(-s\,\frac{\abs Z}{\kap}\Bigr)\Bigr],\qquad
\mae(r)=\Exp\Bigl[\frac{\abs Z}{\kap}\exp\Bigl(r\Bigl(1-\frac{\abs Z}{\kap}\Bigr)\Bigr)\Bigr],
\]
\[
\mdr(c)=\frac{\kap-\Exp\,\mills\bigl((c/\kap)\abs Z\bigr)}{\kap-\mills(c)}.
\]
\end{definition}

\subsection{Log-concave functions}\label{sec:defs-logconcave}

\begin{definition}[Log-concavity]\label{def:logconcave}
Let $X$ be a real vector space, $s\subseteq X$ and $f\colon X\to\R$. The function $f$ is
\emph{log-concave on $s$} if $f(x)\ge0$ for every $x\in s$ and
\[
f(x)^\lambda f(y)^{1-\lambda}\le f(\lambda x+(1-\lambda)y)
\]
for all $x,y\in s$ and every $\lambda\in\R$ with $0<\lambda<1$.
\end{definition}

The set $s$ is not required to be convex, and $f$ may vanish on parts of $s$.

\subsection{Gaussian measures, masses and moments}\label{sec:defs-gaussian}

\begin{definition}[Standard Gaussian measure and section masses]\label{def:gaussian}
Let $n=\dim E$ and let $b_0,\dots,b_{n-1}$ be a fixed orthonormal basis of $E$. The standard
Gaussian measure $\gauss E$ of $E$ is the image of the product measure $\gauss1^{\otimes n}$ on
$\R^n$ under the map $(t_0,\dots,t_{n-1})\mapsto\sum_{i\in\nset n}t_ib_i$; a random vector with
law $\gauss E$ is denoted $G$. For $d\in\N$ we write $\gauss d=\gauss{\R^d}$. For $C\subseteq E$,
$e\in E$ and $t\in\R$, the \emph{section mass} is
\[
\smass Ce(t)=\gauss{\orth e}\bigl(\{w\in\orth e : te+w\in C\}\bigr),
\]
where $\gauss{\orth e}$ is the standard Gaussian measure of the inner product space $\orth e$.
\end{definition}

For $d=1$ the symbol $\gauss1$ thus has two readings: the law on $\R$ of \cref{def:phi} and the
standard Gaussian measure $\gauss{\R^1}$ of the space $\R^1$ of maps $\nset1\to\R$. Which one is
meant is determined by the space on which the measure is evaluated, and $\R^1$ is related to $\R$
by the unique coordinate $x\mapsto x_0$.

\begin{definition}[Closed convex cones, Gaussian mass and first moment]\label{def:cone}
A \emph{closed convex cone} in $E$ is a set $K\subseteq E$ that is closed and convex and satisfies
$tx\in K$ for all $x\in K$ and $t\ge0$; the empty set is a closed convex cone. For every
$K\subseteq E$ put
\[
\mass K=\gauss E(K)\in[0,1],\qquad \mom K=\int_Kx\,\dd\gauss E(x)\in E,\qquad
\smom K=\sqrt{2\pi}\,\mom K,
\]
and $\defic K=\arcsin\nrm{\smom K}-\pi\,\mass K$. We call $\mom K$ the \emph{Gaussian first
moment} of $K$.
\end{definition}

\begin{definition}[Polyhedral cones and the polyhedral bound]\label{def:polycone}
For $N\in\N$ and $u\colon\nset N\to E$ put
\[
\pcone u=\{x\in E : \ip{u_j}x\ge0\text{ for every }j\in\nset N\},
\]
so that $\pcone u=E$ for $N=0$. We write $\PB E$ for the statement that
$\sin(\pi\,\mass{\pcone u})\le\nrm{\smom{\pcone u}}$ for every $N\in\N$ and every
$u\colon\nset N\to E$ with $\nrm{u_j}=1$ for all $j\in\nset N$.
\end{definition}

\begin{definition}[The planar sector]\label{def:sector}
For $d\in\N$ with $d\ge2$ and $\theta\in\R$ put
\[
\psec d\theta=\{x\in\R^d : \abs{x_1}\cos\theta\le x_0\sin\theta\}.
\]
Thus $x\in\psec d\theta$ if and only if $(x_0,x_1)\in\psec2\theta$. For $0<\theta\le\pi/2$ we call $\psec2\theta$ the
\emph{planar sector of half-angle $\theta$}, or of opening angle $2\theta$, and $\psec d\theta$ its
product with $\R^{d-2}$.
\end{definition}

\subsection{Support functions and normal cones}\label{sec:defs-support}

\begin{definition}[Support function, normal cone, moved family]\label{def:support}
Let $k\in\N$ and $x\colon\nset k\to E$. For $g\in E$ put
$\hsup x(g)=\sup_{i\in\nset k}\ip{x_i}g$, so that $\hsup x=0$ for $k=0$. For $p\in E$ the
\emph{normal cone} of $x$ at $p$ is
\[
\ncone xp=\{g\in E : \ip{x_i}g\le\ip pg\text{ for every }i\in\nset k\}.
\]
For $p,u\in E$ and $s\in\R$ the family $\pert xpus\colon\nset k\to E$ is given by
$\pert xpus_i=x_i+su$ if $x_i=p$ and $\pert xpus_i=x_i$ otherwise.
\end{definition}

\begin{definition}[Epigraph cone]\label{def:epigraph}
For $n\in E$, $N\in\N$ and $a\colon\nset N\to\orth n$ put
$\epi na=\pcone{(n-a_j)_{j\in\nset N}}$.
\end{definition}

\subsection{The stretch map}\label{sec:defs-stretch}

\begin{definition}[Stretch]\label{def:stretch}
For $a\in V$ put
\[
\stsc a=\frac{\sqrt{1+\nrm a^2}-1}{\nrm a^2},
\]
so that $\stsc0=0$, and let $\stm a\colon V\to V$ be the continuous linear map
$\stm ax=x+\stsc a\ip ax\,a$. The map $\stm a$ is injective (\cref{lem:stretch}(a)); we also
write $\stm a$ for the linear homeomorphism of $V$ onto itself that it defines.
\end{definition}

\subsection{The weighted median value and the three-block values}\label{sec:defs-median}

\begin{definition}[Weighted median value and the quantity $\mu$]\label{def:median}
Let $k\in\N$, $w\colon\nset k\to\R$ and $x\colon\nset k\to E$. Put
\[
\med wx=\inf_{z\in E}\sum_{i\in\nset k}w_i\nrm{x_i-z},\qquad
\iv x=\sqrt{2\pi}\int\sup_{i\in\nset k}\ip{x_i}g\,\dd\gauss E(g)
=\sqrt{2\pi}\,\Exp\,\hsup x(G).
\]
\end{definition}

The weights in \cref{def:median} are arbitrary real numbers, as in the Lean definition
\texttt{medianValue}, and the infimum follows the convention of \cref{sec:conventions}. Apart from \cref{lem:median}(b) and (d), which hold as
stated for all real weights, every result of this paper on $\med wx$ assumes $w_i\ge0$ for every
$i$.

\begin{definition}[Three-block values]\label{def:blocks}
For $a,b,c\in\R$ put
\[
\obv(a,b,c)=\begin{cases}
\min(a,b+c) & \text{if } b^2+c^2\le a^2,\\[2pt]
\dfrac{2abc}{\sqrt{(a+b+c)(-a+b+c)(a-b+c)(a+b-c)}} & \text{otherwise.}
\end{cases}
\]
Let $k\in\N$, $w\colon\nset k\to\R$ and $\beta\colon\nset k\to\nset3$. For $j\in\nset3$ put
$\bsum w\beta j=\sum_{i\in\nset k,\ \beta(i)=j}w_i$, and with $s_j=\bsum w\beta j$ let
\[
a=\max(s_0,\max(s_1,s_2)),\qquad c=\min(s_0,\min(s_1,s_2)),\qquad b=s_0+s_1+s_2-a-c,
\]
and $\bv w\beta=\obv(a,b,c)$. Put $\bbv w=\max_\beta\bv w\beta$, the maximum over all $3^k$ maps
$\beta\colon\nset k\to\nset3$. For $m\in\N$ let $\oddsp m\colon\nset{2m+1}\to\nset3$ be the map
with $\oddsp m(i)=0$ for $i<m$, $\oddsp m(i)=1$ for $m\le i<2m$ and $\oddsp m(2m)=2$.
\end{definition}

A map $\beta\colon\nset k\to\nset3$ is the same as a partition of $\nset k$ into three labelled,
possibly empty blocks $\beta^{-1}(0)$, $\beta^{-1}(1)$, $\beta^{-1}(2)$, and $\bsum w\beta j$ is
the weight of the block $\beta^{-1}(j)$. For a family $x\colon\nset k\to E$ and $y\in E$ we write
$\fw y=\sum_{i\in\nset k,\ x_i=y}w_i$ when $w$ and $x$ are fixed.

\section{One-dimensional Gaussian calculus}\label{sec:onedim}


This section collects the one-dimensional facts on which the later sections rest. The Mills ratio
$\mills$ of \cref{def:mills} is positive, nonincreasing and convex, and $t\mapsto(\kap-\mills(t))/t$
is convex on $(0,\infty)$ (\cref{lem:mills,lem:mills-deficit}); together with the size-biased
Jensen inequality (\cref{lem:jensen}) and the truncated normal laws (\cref{lem:truncated}) these
are the inputs of the comparison of \cref{sec:comparison}. The Gaussian averages of
\cref{lem:averages} and the bound $\mills(\kap)<0.578$ of \cref{lem:constants} enter
\cref{sec:ratio}. The sector integral (\cref{lem:sector-mass,lem:sector-moment}) computes the
Gaussian mass and first moment of the planar sector in \cref{lem:sector} and turns the variational
inequality into the bound of \cref{thm:A} in \cref{prop:no-minimiser}. The single crossing lemma
(\cref{lem:crossing}) is used in \cref{lem:lc-comparison}, and the comparison of means under a
monotone likelihood ratio (\cref{lem:mlr}) in \cref{prop:ratio-monotone,prop:comparison-1d}.

\subsection{The density and the tail}\label{sec:onedim-phi}

\begin{lemma}\label{lem:phi}
\begin{enumerate}[label=(\alph*)]
\item $\sqrt{2\pi}=2\kap$, $(\sqrt{2\pi})^{-1}(\sqrt{2\pi})^{-1}=(2\pi)^{-1}$ and $\kap>0$.
\item For every $t\in\R$: $\varphi(t)>0$, $\varphi(t)\ge0$, $\varphi(-t)=\varphi(t)$ and
  $\varphi(t)\le\varphi(0)$; moreover $\sqrt{2\pi}\,\varphi(0)=1$. The function $\varphi$ is
  continuous and measurable, and it is differentiable at every $t\in\R$ with derivative
  $-t\varphi(t)$.
\item For every real normed space $F$ and every function $f\colon\R\to F$,
  $\int f\,\dd\gauss1=\int_\R\varphi(t)f(t)\,\dd t$; here, as for real-valued functions, the integral of a function that is not integrable is $0$, and every integral of a function with values in a normed space that is not complete is $0$.
\item For every $n\in\N$ the functions $x\mapsto x^ne^{-x^2/2}$ and $x\mapsto x^n\varphi(x)$ are
  integrable on $\R$; in particular $\varphi$ is integrable on $\R$.
\item $\varphi(t)\to0$ and $t\varphi(t)\to0$ as $t\to\infty$.
\item For every $t\in\R$, $\int_{(t,\infty)}s\varphi(s)\,\dd s=\varphi(t)$ and
  $\int_{[t,\infty)}s\varphi(s)\,\dd s=\varphi(t)$. Moreover $\int_\R\varphi(t)\,\dd t=1$,
  $\int_{(0,\infty)}\varphi(t)\,\dd t=1/2$, $\int_\R t\varphi(t)\,\dd t=0$,
  $\int_\R t^2\varphi(t)\,\dd t=1$, and for every $a\in\R$
  \[
  \int_{(a,\infty)}t^2\varphi(t)\,\dd t=a\varphi(a)+\tail(a).
  \]
\item For all $y,t\in\R$: $\tail(y)=1/2-\int_0^y\varphi(s)\,\dd s$ and
  $\tail(-t)=1/2+\int_0^t\varphi(s)\,\dd s$; $\tail$ is differentiable at every $y$ with
  derivative $-\varphi(y)$, and $\tail$ is continuous; $0\le\tail(y)$, $0<\tail(y)$ and
  $\tail(y)\le1$; $\tail(0)=1/2$.
\item For every $t\in\R$, $\gauss1((t,\infty))=\tail(t)$ and $\gauss1([t,\infty))=\tail(t)$.
\item For every $f\colon\R\to\R$ and all $a,b\in\R$,
  $\int_{(a,\infty)}f(x+b)\,\dd x=\int_{(a+b,\infty)}f(x)\,\dd x$. For every $f\colon\R\to\R$ with
  $f(-x)=f(x)$ for all $x\in\R$, $\int_\R f(x)\,\dd x=2\int_{(0,\infty)}f(x)\,\dd x$. For every
  $b>0$, $\int_{(0,\infty)}xe^{-bx^2}\,\dd x=1/(2b)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $2\pi=4\cdot(\pi/2)$ and $\sqrt4=2$, $\sqrt{2\pi}=2\sqrt{\pi/2}=2\kap$. The second
identity is $(\sqrt{2\pi})^2=2\pi$, and $\kap>0$ because $\pi/2>0$.

(b) $\varphi(t)$ is the product of $(\sqrt{2\pi})^{-1}>0$ and $e^{-t^2/2}>0$, and it depends on
$t$ only through $t^2$. Since $-t^2/2\le0$ and $\exp$ is increasing, $\varphi(t)\le\varphi(0)$.
Since $\varphi(0)=(\sqrt{2\pi})^{-1}$, $\sqrt{2\pi}\,\varphi(0)=1$. Continuity is clear, and
measurability follows from it. By the chain rule the derivative of $e^{-t^2/2}$ is
$-te^{-t^2/2}$, so $\varphi'(t)=-t\varphi(t)$.

(c) The measure $\gauss1$ has the continuous density $\varphi$ with respect to Lebesgue measure.
For a measure with such a density, the integral of every function $f$ equals the Lebesgue integral
of $\varphi f$; if $f$ is not $\gauss1$-integrable, then $\varphi f$ is not Lebesgue integrable and
both sides are $0$. If $F$ is not complete, both sides are $0$ by the convention.

(d) For $n\in\N$ the function $x\mapsto\abs x^ne^{-x^2/4}$ is bounded on $\R$, so
$\abs{x^ne^{-x^2/2}}\le C_ne^{-x^2/4}$ for a constant $C_n$, and $e^{-x^2/4}$ is integrable on
$\R$. The second function is $(\sqrt{2\pi})^{-1}$ times the first, and $n=0$ gives $\varphi$.

(e) As $t\to\infty$, $t^2/2\to\infty$ and $e^{-u}\to0$ as $u\to\infty$, so $\varphi(t)\to0$. For
$s\ge0$ we have $-s^2/2\le1/2-s$, which is $(s-1)^2\ge0$, hence
$0\le s\varphi(s)\le e^{1/2}(\sqrt{2\pi})^{-1}se^{-s}$, and $se^{-s}\to0$; so $s\varphi(s)\to0$.

(f) By (b) the function $s\mapsto-\varphi(s)$ has derivative $s\varphi(s)$, which is integrable on
$(t,\infty)$ by (d), and $-\varphi(s)\to0$ as $s\to\infty$ by (e). The fundamental theorem of
calculus on the half-line $(t,\infty)$ gives $\int_{(t,\infty)}s\varphi(s)\,\dd s=0-(-\varphi(t))
=\varphi(t)$. The point $t$ is Lebesgue-null, so the integral over $[t,\infty)$ is the same. The
function $\varphi$ is the density of the standard normal distribution, so
$\int_\R\varphi=1$. For the half-line, the reflection $x\mapsto-x$ preserves Lebesgue measure and
$\varphi$ is even, so $\int_{(-\infty,0]}\varphi=\int_{(0,\infty)}\varphi$; the two integrals add
up to $\int_\R\varphi=1$, so each is $1/2$. The remaining identities of (f) are proved after (i)
and (g).

(i) Write the left side as $\int_\R\ind{(a,\infty)}(x)f(x+b)\,\dd x$. Since
$\ind{(a,\infty)}(x)=\ind{(a+b,\infty)}(x+b)$, it is the integral of the translate by $b$ of the
function $\ind{(a+b,\infty)}f$, and Lebesgue measure is invariant under translations; this holds
for every function, integrable or not, since the translation is a measure-preserving bijection of
$\R$. For the second identity, $f(x)=f(\abs x)$ for every $x$. The reflection $x\mapsto-x$
preserves Lebesgue measure and maps $(-\infty,0)$ onto $(0,\infty)$; hence $f$ is integrable on
$\R$ if and only if it is integrable on $(0,\infty)$, and in that case
$\int_\R f=\int_{(-\infty,0)}f+\int_{[0,\infty)}f=2\int_{(0,\infty)}f$; otherwise both sides are
$0$. For the third identity, $x\mapsto-e^{-bx^2}/(2b)$ has derivative $xe^{-bx^2}$, the function
$xe^{-bx^2}$ is integrable on $(0,\infty)$ for $b>0$, and $-e^{-bx^2}/(2b)\to0$ as $x\to\infty$
because $-bx^2\to-\infty$; the fundamental theorem of calculus on $(0,\infty)$ gives
$0-(-1/(2b))=1/(2b)$.

(g) Both $\int_{(0,\infty)}\varphi$ and $\int_{(y,\infty)}\varphi$ are finite by (d), and their
difference is the oriented integral $\int_0^y\varphi$. With $\int_{(0,\infty)}\varphi=1/2$ from (f)
this is $\tail(y)=1/2-\int_0^y\varphi$. Applied at $-t$, it gives
$\tail(-t)=1/2-\int_0^{-t}\varphi(s)\,\dd s$, and the substitution $s=-u$ together with
$\varphi(-u)=\varphi(u)$ gives $\int_0^{-t}\varphi(s)\,\dd s=-\int_0^t\varphi(u)\,\dd u$; hence
$\tail(-t)=1/2+\int_0^t\varphi$. Since $\varphi$ is continuous, $y\mapsto\int_0^y\varphi$ has
derivative $\varphi(y)$, so $\tail$ has derivative $-\varphi(y)$ at $y$ and is continuous. The
integrand of $\tail(y)$ is nonnegative, so $\tail(y)\ge0$; it is positive everywhere, it is
integrable, and $(y,\infty)$ has positive Lebesgue measure, so $\tail(y)>0$. Since $\varphi\ge0$,
$\tail(y)=\int_{(y,\infty)}\varphi\le\int_\R\varphi=1$. Finally $\tail(0)=\int_{(0,\infty)}\varphi
=1/2$ by (f).

(f), continued. The function $s\mapsto-s\varphi(s)$ has derivative
$-(\varphi(s)+s\cdot(-s\varphi(s)))=s^2\varphi(s)-\varphi(s)$ by the product rule and (b); this
derivative is integrable on $(a,\infty)$ by (d), and $-s\varphi(s)\to0$ as $s\to\infty$ by (e).
The fundamental theorem of calculus on $(a,\infty)$ gives
$\int_{(a,\infty)}(t^2\varphi(t)-\varphi(t))\,\dd t=a\varphi(a)$; since both terms are integrable,
$\int_{(a,\infty)}t^2\varphi=a\varphi(a)+\int_{(a,\infty)}\varphi=a\varphi(a)+\tail(a)$. For the
first moment, the reflection $t\mapsto-t$ preserves Lebesgue measure, so the function
$g(t)=t\varphi(t)$ satisfies $\int_\R g(-t)\,\dd t=\int_\R g(t)\,\dd t$ (for every function, as in
(i)); since $g(-t)=-g(t)$ by (b), $\int_\R g=-\int_\R g$, hence $\int_\R t\varphi(t)\,\dd t=0$.
For the second moment, $t^2\varphi(t)$ is even, so by (i) and the identity just proved at $a=0$,
$\int_\R t^2\varphi=2(0\cdot\varphi(0)+\tail(0))=2\cdot\tfrac12=1$.

(h) By (c) applied to the indicator function of a Borel set $A$, $\gauss1(A)=\int_A\varphi$; with
$A=(t,\infty)$ this is $\tail(t)$. With $A=\{t\}$ it shows that $\{t\}$ is $\gauss1$-null, so
$[t,\infty)$ has the same measure as $(t,\infty)$.
\end{proof}

\subsection{The Mills ratio}\label{sec:onedim-mills}

The Laplace form of \cref{def:mills} represents $\mills$ as an integral over $u\in(0,\infty)$ of
functions that are positive, nonincreasing and convex in $t$, so these properties pass to
$\mills$; part (c) of the next lemma is the passage of convexity through the integral.

\begin{lemma}\label{lem:mills}
\begin{enumerate}[label=(\alph*)]
\item For every $t\in\R$, the function $u\mapsto e^{-u^2/2-tu}$ is integrable on $\R$,
  $\sqrt{2\pi}\,\tail(t)=e^{-t^2/2}\mills(t)$, and $\varphi(t)\mills(t)=\tail(t)$.
\item $\mills(0)=\kap$; $\mills(t)>0$ for every $t\in\R$; $\mills(b)\le\mills(a)$ for all
  $a\le b$; and $\mills(t)\le\kap$ for every $t\ge0$.
\item Let $(\Omega,\nu)$ be a measure space, $S\subseteq\R$ a convex set and
  $g\colon\Omega\times\R\to\R$. Assume that $u\mapsto g(u,t)$ is $\nu$-integrable for every
  $t\in S$, and that for $\nu$-almost every $u$ the function $t\mapsto g(u,t)$ is convex on $S$.
  Then $t\mapsto\int g(u,t)\,\dd\nu(u)$ is convex on $S$. Moreover, for all $c,d\in\R$ the
  function $t\mapsto e^{c+dt}$ is convex on $\R$.
\item $\mills$ is convex on $\R$.
\item For every $t\in\R$, the function $u\mapsto e^{-u^2/2}(1-e^{-tu})$ is integrable on
  $(0,\infty)$ and
  \[
  \kap-\mills(t)=\int_{(0,\infty)}e^{-u^2/2}\bigl(1-e^{-tu}\bigr)\,\dd u .
  \]
  For every $t>0$, $\mills(t)<\kap$.
\item For every $t\in\R$, $\mills(t)=e^{t^2/2}\bigl(\kap-\gpart(t)\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $-u^2/2-tu=t^2/2-(u+t)^2/2$, the function is $e^{t^2/2}$ times the translate by $t$ of
$e^{-u^2/2}$, which is integrable by \cref{lem:phi}(d). By the definition of $\varphi$,
$\sqrt{2\pi}\,\tail(t)=\int_{(t,\infty)}e^{-s^2/2}\,\dd s$, and by \cref{lem:phi}(i) with $a=0$,
$b=t$ this equals $\int_{(0,\infty)}e^{-(u+t)^2/2}\,\dd u$. Since
$e^{-(u+t)^2/2}=e^{-t^2/2}e^{-u^2/2-tu}$, it equals $e^{-t^2/2}\mills(t)$. Dividing by
$\sqrt{2\pi}$ gives $\tail(t)=(\sqrt{2\pi})^{-1}e^{-t^2/2}\mills(t)=\varphi(t)\mills(t)$.

(b) $\mills(0)=\int_{(0,\infty)}e^{-u^2/2}\,\dd u$. The Gaussian integral
$\int_{(0,\infty)}e^{-bx^2}\,\dd x=\sqrt{\pi/b}/2$ with $b=1/2$ gives $\sqrt{2\pi}/2=\kap$ by
\cref{lem:phi}(a). For every $t$ the integrand of $\mills(t)$ is positive everywhere and
integrable by (a), and $(0,\infty)$ has positive measure, so $\mills(t)>0$. If $a\le b$, then
$-au\ge-bu$ for $u>0$, so $e^{-u^2/2-bu}\le e^{-u^2/2-au}$ on $(0,\infty)$, and integrating gives
$\mills(b)\le\mills(a)$. With $a=0$ this gives $\mills(t)\le\mills(0)=\kap$ for $t\ge0$.

(c) Let $x,y\in S$ and $a,b\ge0$ with $a+b=1$; then $ax+by\in S$. For $\nu$-almost every $u$,
$g(u,ax+by)\le ag(u,x)+bg(u,y)$. Both sides are $\nu$-integrable functions of $u$, so integrating
and using linearity gives
$\int g(u,ax+by)\,\dd\nu\le a\int g(u,x)\,\dd\nu+b\int g(u,y)\,\dd\nu$. For the second statement,
$\exp$ is convex on $\R$ and $c+d(ax+by)=a(c+dx)+b(c+dy)$ when $a+b=1$.

(d) Apply (c) with $\nu$ Lebesgue measure restricted to $(0,\infty)$, $S=\R$ and
$g(u,t)=e^{-u^2/2+(-u)t}$. For each $u$, $t\mapsto g(u,t)$ is convex on $\R$ by the second
statement of (c), and $u\mapsto g(u,t)$ is integrable on $(0,\infty)$ by (a). The resulting
function is $\mills$.

(e) By (b), $\kap-\mills(t)=\mills(0)-\mills(t)$; both integrands are integrable on $(0,\infty)$
by (a), so the difference is the integral of $e^{-u^2/2}-e^{-u^2/2-tu}=e^{-u^2/2}(1-e^{-tu})$,
and this function is integrable on $(0,\infty)$ as a difference of integrable functions. Let
$t>0$. For $u>0$, $tu>0$, so $e^{-tu}<1$, and the integrand is positive at every point of
$(0,\infty)$; it is integrable there, and $(0,\infty)$ has positive measure, so
$\kap-\mills(t)>0$.

(f) By (a) and \cref{lem:phi}(g), $e^{-t^2/2}\mills(t)=\sqrt{2\pi}\,\tail(t)
=\sqrt{2\pi}\bigl(1/2-\int_0^t\varphi\bigr)$. Since $\sqrt{2\pi}/2=\kap$ (\cref{lem:phi}(a)) and
$\sqrt{2\pi}\int_0^t\varphi=\gpart(t)$ (\cref{lem:constants}(c), which follows from the
definitions alone), $e^{-t^2/2}\mills(t)=\kap-\gpart(t)$. Multiplying by $e^{t^2/2}$ and using
$e^{t^2/2}e^{-t^2/2}=1$ gives the claim.
\end{proof}

The deficit $\kap-\mills(t)$ is an integral over $u$ of $e^{-u^2/2}(1-e^{-tu})$, and
$(1-e^{-tu})/t$ is itself an integral of decreasing exponentials in $t$. This gives a second layer
of convexity.

\begin{lemma}\label{lem:mills-deficit}
\begin{enumerate}[label=(\alph*)]
\item For all $t>0$ and $u\ge0$, $\int_{(0,u]}e^{-rt}\,\dd r=(1-e^{-tu})/t$.
\item For every $u\ge0$, the function $t\mapsto(1-e^{-tu})/t$ is convex on $(0,\infty)$.
\item The function $t\mapsto(\kap-\mills(t))/t$ is convex on $(0,\infty)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $r\mapsto-e^{-rt}/t$ has derivative $e^{-rt}$, which is continuous; by the
fundamental theorem of calculus on $[0,u]$ the integral is $-e^{-ut}/t+1/t=(1-e^{-tu})/t$.

(b) Apply \cref{lem:mills}(c) with $\nu$ Lebesgue measure restricted to $(0,u]$,
$S=(0,\infty)$ and $g(r,t)=e^{0+(-r)t}$. For each $r$, $t\mapsto g(r,t)$ is convex on $\R$ by
\cref{lem:mills}(c), hence on the convex subset $(0,\infty)$; for each $t$, $r\mapsto g(r,t)$ is
continuous and so integrable on the bounded interval $(0,u]$. Hence
$t\mapsto\int_{(0,u]}e^{-rt}\,\dd r$ is convex on $(0,\infty)$, and by (a) it coincides there with
$t\mapsto(1-e^{-tu})/t$; a function that coincides on $S$ with a function convex on $S$ is convex
on $S$.

(c) Apply \cref{lem:mills}(c) with $\nu$ Lebesgue measure restricted to $(0,\infty)$,
$S=(0,\infty)$ and $g(u,t)=e^{-u^2/2}\cdot(1-e^{-tu})/t$. For each $t>0$, $u\mapsto g(u,t)$ is
the integrable function of \cref{lem:mills}(e) divided by $t$. For every $u>0$, $t\mapsto g(u,t)$
is the nonnegative multiple $e^{-u^2/2}$ of the function of (b), hence convex on $(0,\infty)$;
this holds for almost every $u$ for the restricted measure. The resulting function is
$t\mapsto\int_{(0,\infty)}e^{-u^2/2}(1-e^{-tu})/t\,\dd u$, which for $t>0$ equals
$(\kap-\mills(t))/t$ by \cref{lem:mills}(e), the constant $1/t$ being taken out of the integral.
\end{proof}

\begin{lemma}\label{lem:averages}
\begin{enumerate}[label=(\alph*)]
\item $\int\max(z,0)\,\dd\gauss1(z)=\varphi(0)$.
\item $\int_{(0,\infty)}\tail(z)\,\dd z=\varphi(0)$.
\item $\int\abs z\,\dd\gauss1(z)=1/\kap$; the functions $z\mapsto\abs z$ and $z\mapsto z^2$ are
  $\gauss1$-integrable.
\item $\int\mills(\abs z)\,\dd\gauss1(z)=1/\kap$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:phi}(c) the integral is $\int_\R\varphi(z)\max(z,0)\,\dd z
=\int_\R\ind{(0,\infty)}(z)\,z\varphi(z)\,\dd z=\int_{(0,\infty)}z\varphi(z)\,\dd z$, which is
$\varphi(0)$ by \cref{lem:phi}(f) with $t=0$.

(b) The identity $z\mapsto z$ is $\gauss1$-integrable, because a Gaussian law has a finite first
moment; hence so is the
nonnegative function $f(z)=\max(z,0)$. The layer cake formula for a nonnegative integrable function
gives $\int f\,\dd\gauss1=\int_{(0,\infty)}\gauss1(\{z : t<f(z)\})\,\dd t$. For $t>0$ we have
$t<\max(z,0)$ if and only if $t<z$, so the set is $(t,\infty)$, of measure $\tail(t)$ by
\cref{lem:phi}(h). By (a) the left side is $\varphi(0)$.

(c) A Gaussian law on $\R$ has finite absolute moments of orders $1$ and $2$, so $\abs z$ and $z^2$
are $\gauss1$-integrable. By \cref{lem:phi}(c) and the evenness of $\varphi(z)\abs z$
(\cref{lem:phi}(b),(i)), $\int\abs z\,\dd\gauss1=2\int_{(0,\infty)}z\varphi(z)\,\dd z=2\varphi(0)$
by \cref{lem:phi}(f), and $2\varphi(0)=2/\sqrt{2\pi}=1/\kap$ by \cref{lem:phi}(a).

(d) By \cref{lem:phi}(c) the integral is $\int_\R\varphi(z)\mills(\abs z)\,\dd z$. The integrand
is even by \cref{lem:phi}(b), so by \cref{lem:phi}(i) it equals
$2\int_{(0,\infty)}\varphi(z)\mills(z)\,\dd z$. For $z>0$, $\varphi(z)\mills(z)=\tail(z)$ by
\cref{lem:mills}(a), so by (b) the integral is $2\varphi(0)=2/\sqrt{2\pi}=1/\kap$.
\end{proof}

\subsection{The sector integral}\label{sec:onedim-sector}

The Gaussian mass of the planar sector reduces to the integral $2\int_0^\infty\varphi(x)\tail(kx)\,\dd x$,
computed by differentiating in the slope $k$; the rescaling $x=z\sin\theta$ then turns the mass into
a Gaussian average of the Mills ratio.

\begin{lemma}\label{lem:sector-mass}
\begin{enumerate}[label=(\alph*)]
\item For every $k\in\R$,
  $\int_{(0,\infty)}\varphi(x)\bigl(-\varphi(kx)x\bigr)\,\dd x=-\dfrac1{2\pi(1+k^2)}$.
\item For every $k\in\R$,
  $2\int_{(0,\infty)}\varphi(x)\tail(kx)\,\dd x=\dfrac12-\dfrac{\arctan k}{\pi}$.
\item For every $\theta\in\R$ with $0<\theta\le\pi/2$,
  $\arctan(\cos\theta/\sin\theta)=\pi/2-\theta$ and
  \[
  2\int_{(0,\infty)}\varphi(x)\,\tail\Bigl(\frac{\cos\theta}{\sin\theta}\,x\Bigr)\dd x=\frac\theta\pi .
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By the definition of $\varphi$ and \cref{lem:phi}(a),
$\varphi(x)\varphi(kx)=(2\pi)^{-1}e^{-x^2/2-k^2x^2/2}=(2\pi)^{-1}e^{-bx^2}$ with
$b=(1+k^2)/2>0$. So the integrand is $-(2\pi)^{-1}xe^{-bx^2}$, and by \cref{lem:phi}(i) the
integral is $-(2\pi)^{-1}\cdot1/(2b)=-1/(2\pi(1+k^2))$.

(b) Let $f(k)$ be the left side and $F(k,x)=\varphi(x)\tail(kx)$. We differentiate under the
integral sign over $(0,\infty)$. For every $k$, $F(k,\cdot)$ is continuous, hence measurable, and
$0\le F(k,x)\le\varphi(x)$ by \cref{lem:phi}(g), so $F(k,\cdot)$ is integrable on $(0,\infty)$.
By the chain rule and \cref{lem:phi}(g), $k\mapsto F(k,x)$ is differentiable with derivative
$\varphi(x)(-\varphi(kx)x)$, and for $x>0$ and every $k$,
$\abs{\varphi(x)\varphi(kx)x}\le\varphi(0)\,x\varphi(x)$ by \cref{lem:phi}(b); the bound is
independent of $k$ and integrable by \cref{lem:phi}(d). By dominated differentiation, $f$ is
differentiable at every $k_0$ with
$f'(k_0)=2\int_{(0,\infty)}\varphi(x)(-\varphi(k_0x)x)\,\dd x=-1/(\pi(1+k_0^2))$ by (a). Since
$\arctan'(k)=1/(1+k^2)$, the function $k\mapsto f(k)-(1/2-\arctan(k)/\pi)$ has derivative $0$ at
every point and is therefore constant. At $k=0$ its value is
$2\tail(0)\int_{(0,\infty)}\varphi-\tfrac12=2\cdot\tfrac12\cdot\tfrac12-\tfrac12=0$ by
\cref{lem:phi}(f),(g), since $\arctan0=0$. Hence $f(k)=1/2-\arctan(k)/\pi$ for every $k$.

(c) If $\theta<\pi/2$, then $\cos\theta>0$ and $\sin\theta>0$, so $\tan\theta>0$ and
$\cos\theta/\sin\theta=(\tan\theta)^{-1}$; the identity $\arctan(x^{-1})=\pi/2-\arctan x$ for
$x>0$ and $\arctan(\tan\theta)=\theta$ for $-\pi/2<\theta<\pi/2$ give
$\arctan(\cos\theta/\sin\theta)=\pi/2-\theta$. If $\theta=\pi/2$, then $\cos\theta=0$ and both
sides are $0$. By (b) with $k=\cos\theta/\sin\theta$, the integral is
$1/2-(\pi/2-\theta)/\pi=\theta/\pi$.
\end{proof}

\begin{lemma}\label{lem:sector-moment}
For every $\theta\in\R$ with $0<\theta<\pi/2$,
\[
\int\mills\bigl(\cos\theta\cdot\abs z\bigr)\,\dd\gauss1(z)=\frac{\sqrt{2\pi}\,\theta}{\pi\sin\theta}.
\]
\end{lemma}

\begin{proof}
Since $0<\theta<\pi$, $\sin\theta>0$. Put $k=\cos\theta/\sin\theta$; then $k\sin\theta=\cos\theta$
and $(1+k^2)\sin^2\theta=\sin^2\theta+\cos^2\theta=1$.

First, $A=\int_\R\varphi(x)\tail(k\abs x)\,\dd x=\theta/\pi$: the integrand is even by
\cref{lem:phi}(b), so by \cref{lem:phi}(i) $A=2\int_{(0,\infty)}\varphi(x)\tail(kx)\,\dd x$, and
this is $\theta/\pi$ by \cref{lem:sector-mass}(c), as $\theta\le\pi/2$.

Second, for every $x\in\R$,
\[
\varphi(x)\tail(k\abs x)=(2\pi)^{-1}e^{-(1+k^2)x^2/2}\,\mills(k\abs x).
\]
Indeed $\tail(k\abs x)=\varphi(k\abs x)\mills(k\abs x)$ by \cref{lem:mills}(a), and
$\varphi(x)\varphi(k\abs x)=(\sqrt{2\pi})^{-2}e^{-x^2/2-(k\abs x)^2/2}=(2\pi)^{-1}e^{-(1+k^2)x^2/2}$
by \cref{lem:phi}(a).

Third, for every function $g\colon\R\to\R$ and every $a\ne0$,
$\int_\R g(az)\,\dd z=\abs a^{-1}\int_\R g(x)\,\dd x$. We apply this with $a=\sin\theta$ and
$g(x)=(2\pi)^{-1}e^{-(1+k^2)x^2/2}\mills(k\abs x)$. Since
$k\abs{z\sin\theta}=k\sin\theta\,\abs z=\cos\theta\,\abs z$ and
$(1+k^2)(z\sin\theta)^2=z^2$,
\[
g(z\sin\theta)=(2\pi)^{-1}e^{-z^2/2}\mills(\cos\theta\,\abs z)
=(\sqrt{2\pi})^{-1}\varphi(z)\mills(\cos\theta\,\abs z),
\]
using \cref{lem:phi}(a). By the second step $\int_\R g=A=\theta/\pi$, hence
$(\sqrt{2\pi})^{-1}\int_\R\varphi(z)\mills(\cos\theta\,\abs z)\,\dd z=(\sin\theta)^{-1}\theta/\pi$.
Multiplying by $\sqrt{2\pi}$ and rewriting the left side by \cref{lem:phi}(c) gives the claim.
\end{proof}

\subsection{Truncated normal laws and numerical constants}\label{sec:onedim-constants}

The next lemma expresses the integrals of $1$, $s$ and $s^2$ against $\varphi(s-l)$ over $(0,\infty)$
through $\tail(-l)$ and the truncated mean $\tmean(l)$ of \cref{def:mills}.

\begin{lemma}\label{lem:truncated}
\begin{enumerate}[label=(\alph*)]
\item $\tmean$ is continuous on $\R$.
\item For every $l\in\R$, $\int_{(0,\infty)}\varphi(s-l)\,\dd s=\tail(-l)$.
\item For every $l\in\R$, $\int_{(0,\infty)}s\varphi(s-l)\,\dd s=\tail(-l)\,\tmean(l)$.
\item For every $l\in\R$, $\int_{(0,\infty)}s^2\varphi(s-l)\,\dd s=\tail(-l)\bigl(1+l\,\tmean(l)\bigr)$.
\item $\tmean(0)=1/\kap$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\tmean(l)=l+\varphi(l)/\tail(-l)$ is built from the continuous functions $\varphi$ and
$l\mapsto\tail(-l)$ (\cref{lem:phi}(b),(g)) by sums and a quotient whose denominator is positive
everywhere (\cref{lem:phi}(g)).

(b) By \cref{lem:phi}(i) with $a=0$ and $b=-l$,
$\int_{(0,\infty)}\varphi(s-l)\,\dd s=\int_{(-l,\infty)}\varphi=\tail(-l)$.

(c) By \cref{lem:phi}(i) with $a=0$, $b=-l$, applied to $u\mapsto(u+l)\varphi(u)$, the integral is
$\int_{(-l,\infty)}(u+l)\varphi(u)\,\dd u$. The functions $u\varphi(u)$ and $\varphi$ are
integrable (\cref{lem:phi}(d)), so this is
$\int_{(-l,\infty)}u\varphi(u)\,\dd u+l\tail(-l)=\varphi(-l)+l\tail(-l)=\varphi(l)+l\tail(-l)$ by
\cref{lem:phi}(f),(b). Since $\tail(-l)>0$, this is $\tail(-l)\bigl(l+\varphi(l)/\tail(-l)\bigr)
=\tail(-l)\tmean(l)$.

(d) In the same way the integral is $\int_{(-l,\infty)}(u+l)^2\varphi(u)\,\dd u$, and expanding
$(u+l)^2=u^2+2lu+l^2$ (all three terms integrable by \cref{lem:phi}(d)) gives
\[
\int_{(-l,\infty)}u^2\varphi+2l\int_{(-l,\infty)}u\varphi+l^2\int_{(-l,\infty)}\varphi
=\bigl(-l\varphi(-l)+\tail(-l)\bigr)+2l\varphi(-l)+l^2\tail(-l)
\]
by \cref{lem:phi}(f). With $\varphi(-l)=\varphi(l)$ the sum is
$\tail(-l)+l\varphi(l)+l^2\tail(-l)=\tail(-l)\bigl(1+l(l+\varphi(l)/\tail(-l))\bigr)
=\tail(-l)(1+l\,\tmean(l))$.

(e) $\tmean(0)=\varphi(0)/\tail(0)=(\sqrt{2\pi})^{-1}/(1/2)=2/\sqrt{2\pi}=1/\kap$ by
\cref{lem:phi}(g),(a).
\end{proof}

The proofs in \cref{sec:ratio,sec:comparison} need two numerical facts, $\mills(\kap)<0.578$
and $\tmean(0.482)>1$; the second amounts to $\varphi(0.482)/\tail(-0.482)>0.518$. Both follow from a
Taylor bound for $\gpart$ (\cref{def:mills}), the classical bounds $3.141592<\pi<3.141593$, and
comparisons of explicit rational numbers. We use the following bound for the exponential function:
for every $y\in\R$ with $\abs y\le1$ and every $n\in\N$ with $n\ge1$,
\begin{equation*}
\Bigl\lvert e^y-\sum_{i<n}\frac{y^i}{i!}\Bigr\rvert\le\abs y^n\,\frac{n+1}{n!\,n}.\tag{$\ast$}
\end{equation*}
It holds because $\abs{\sum_{i\ge n}y^i/i!}\le\sum_{i\ge n}\abs y^i/i!\le
(\abs y^n/n!)\sum_{j\ge0}(n+1)^{-j}=(\abs y^n/n!)(n+1)/n$, using $i!\ge n!\,(n+1)^{i-n}$ and
$\abs y\le1$.

\begin{lemma}\label{lem:constants}
\begin{enumerate}[label=(\alph*)]
\item For every $n\in\N$ and $x\in\R$,
  $\displaystyle\int_0^x\sum_{i<n}\frac{(-s^2/2)^i}{i!}\,\dd s=\gtay n(x)$.
\item For every $n\in\N$ with $n>0$ and every $x\in\R$ with $0\le x$ and $x^2\le2$,
  \[
  \bigl\lvert\gpart(x)-\gtay n(x)\bigr\rvert\le\frac{x^{2n+1}}{2^n(2n+1)}\cdot\frac{n+1}{n!\,n}.
  \]
\item $\gpart(x)\le\gpart(y)$ for all $x\le y$, and $\gpart(x)=\sqrt{2\pi}\int_0^x\varphi(s)\,\dd s$
  for every $x\in\R$.
\item $1.253314<\kap<1.253315$.
\item For every $x\in\R$ with $0\le x\le1$,
  \[
  e^x\le1+x+\frac{x^2}2+\frac{x^3}6+\frac{x^4}{24}+\frac{x^5}{120}+\frac{7x^6}{4320}
  \]
  and
  \[
  1-x+\frac{x^2}2-\frac{x^3}6+\frac{x^4}{24}-\frac{x^5}{120}-\frac{7x^6}{4320}\le e^{-x}.
  \]
\item $\mills(\kap)<0.578$.
\item $1<\tmean(0.482)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Integrate term by term: $(-s^2/2)^i=(-1/2)^is^{2i}$ and $\int_0^xs^{2i}\,\dd s=x^{2i+1}/(2i+1)$,
so the $i$-th term integrates to $((-1/2)^i/i!)\,x^{2i+1}/(2i+1)$.

(b) By (a), $\gpart(x)-\gtay n(x)=\int_0^x\bigl(e^{-s^2/2}-\sum_{i<n}(-s^2/2)^i/i!\bigr)\,\dd s$.
For $0\le s\le x$ we have $s^2\le x^2\le2$, so $\abs{-s^2/2}\le1$, and ($\ast$) with
$y=-s^2/2$ bounds the absolute value of the integrand by $(s^2/2)^n\,c=c\,2^{-n}s^{2n}$, where
$c=(n+1)/(n!\,n)$. Integrating this bound over $[0,x]$ gives
$c\,2^{-n}x^{2n+1}/(2n+1)$, which is the right side.

(c) For $x\le y$, $\gpart(y)=\gpart(x)+\int_x^ye^{-s^2/2}\,\dd s$ and the last integral is
nonnegative. The identity follows from $e^{-s^2/2}=\sqrt{2\pi}\,\varphi(s)$.

(d) Both sides are positive, so it suffices to compare squares; since $\kap^2=\pi/2$, the claim is
$2\cdot1.253314^2<\pi<2\cdot1.253315^2$. Here $2\cdot1.253314^2=3.141591965\ldots<3.141592<\pi$
and $\pi<3.141593<3.141596978\ldots=2\cdot1.253315^2$.

(e) For $0\le x\le1$, ($\ast$) with $n=6$ and $y=x$ gives
$e^x\le\sum_{i<6}x^i/i!+x^6\cdot7/(6!\cdot6)$, and $7/(720\cdot6)=7/4320$; this is the first
inequality. With $y=-x$, ($\ast$) gives
$e^{-x}\ge\sum_{i<6}(-x)^i/i!-x^6\cdot7/4320$, which is the second.

(f) By \cref{lem:mills}(f) and $\kap^2/2=\pi/4$,
$\mills(\kap)=e^{\pi/4}\bigl(\kap-\gpart(\kap)\bigr)$. The second factor is positive, since
$\mills(\kap)>0$ (\cref{lem:mills}(b)) and $e^{\pi/4}>0$. We bound the two factors.
\begin{itemize}
\item Since $\pi<3.141593$, $\pi/4<0.7853983$, so $e^{\pi/4}\le e^{0.7853983}\le P$, where $P$ is
  the polynomial of the first inequality of (e) at $x=0.7853983$.
\item By (d), $\kap<1.253315$ and $1.253314<\kap$, so $\gpart(1.253314)\le\gpart(\kap)$ by (c).
  The point $x=1.253314$ satisfies $0\le x$ and $x^2\le2$, so (b) with $n=6$ gives
  $\gpart(1.253314)\ge\gtay6(1.253314)-r$ with
  $r=1.253314^{13}/(2^6\cdot13)\cdot7/(720\cdot6)$. Hence
  $\kap-\gpart(\kap)\le Q=1.253315-\gtay6(1.253314)+r$.
\end{itemize}
As both factors are nonnegative and $P\ge0$, $\mills(\kap)\le PQ$. Here
$\gtay6(x)=x-x^3/6+x^5/40-x^7/336+x^9/3456-x^{11}/42240$, and $P$ and $Q$ are explicit rational
numbers: $P=2.19329417\ldots$, $\gtay6(1.253314)=0.98997492\ldots$, $r=0.0000366665\ldots$,
$Q=0.26337673\ldots$, and $PQ=0.57766266\ldots<0.578$. The final inequality is a comparison of
rational numbers.

(g) By \cref{lem:phi}(g),(a) and (c),
$\sqrt{2\pi}\,\tail(-0.482)=\sqrt{2\pi}\bigl(1/2+\int_0^{0.482}\varphi\bigr)=\kap+\gpart(0.482)$, and
$\sqrt{2\pi}\,\varphi(0.482)=e^{-w}$ with $w=0.482^2/2=0.116162$. We bound both.
\begin{itemize}
\item The point $x=0.482$ satisfies $0\le x$ and $x^2\le2$, so (b) with $n=6$ gives
  $\gpart(0.482)\le\gtay6(0.482)+r'$ with $r'=0.482^{13}/(2^6\cdot13)\cdot7/(720\cdot6)$.
\item Since $0\le w\le1$, the second inequality of (e) gives $e^{-w}\ge L$, where $L$ is the
  polynomial of that inequality at $x=w$.
\end{itemize}
The rational numbers $\gtay6(0.482)=0.46396944\ldots$, $r'=1.476\ldots\cdot10^{-10}$ and
$L=0.89033097\ldots$ satisfy
$0.518\,(1.253315+\gtay6(0.482)+r')=0.88955334\ldots<L$. With $\kap<1.253315$ from (d) this gives
$0.518\,(\kap+\gpart(0.482))<e^{-w}$, that is,
$\sqrt{2\pi}\cdot0.518\,\tail(-0.482)<\sqrt{2\pi}\,\varphi(0.482)$. Hence
$0.518\,\tail(-0.482)<\varphi(0.482)$, and as $\tail(-0.482)>0$ (\cref{lem:phi}(g)),
$\varphi(0.482)/\tail(-0.482)>0.518$. Therefore
$\tmean(0.482)=0.482+\varphi(0.482)/\tail(-0.482)>0.482+0.518=1$.
\end{proof}

\subsection{Three integral inequalities}\label{sec:onedim-inequalities}

The last three lemmas of this section are inequalities for integrals on the line. The first is a
Jensen inequality for a size-biased measure, the second compares a convex function with a signed
density that changes sign at most twice, and the third compares means under a monotone likelihood
ratio.

\begin{lemma}\label{lem:jensen}
\begin{enumerate}[label=(\alph*)]
\item Let $\psi\colon\R\to\R$ be convex on $(0,\infty)$ and $c>0$. There is $s\in\R$ such that
  $\psi(c)+s(t-c)\le\psi(t)$ for every $t>0$.
\item Let $(\Omega,\nu)$ be a measure space, $T\colon\Omega\to\R$, $\psi\colon\R\to\R$ convex on
  $(0,\infty)$ and $c>0$. Assume that $T>0$ $\nu$-almost everywhere, that $T$, $T^2$ and
  $T\cdot\psi(T)$ are $\nu$-integrable, and that $\int T^2\,\dd\nu=c\int T\,\dd\nu$. Then
  \[
  \psi(c)\int T\,\dd\nu\le\int T\,\psi(T)\,\dd\nu .
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $0<u<c<t$ the slopes of a convex function satisfy
\[
\frac{\psi(c)-\psi(u)}{c-u}\le\frac{\psi(t)-\psi(c)}{t-c},
\]
since $c$ is the convex combination $\frac{t-c}{t-u}u+\frac{c-u}{t-u}t$. Let $\Sigma$ be the set of
the left quotients $(\psi(c)-\psi(u))/(c-u)$, $u\in(0,c)$. It is nonempty ($u=c/2$) and bounded
above, by the right quotient with $t=c+1$. Let $s=\sup\Sigma$. For $0<t<c$, the quotient with
$u=t$ is at most $s$, so $\psi(c)-\psi(t)\le s(c-t)$, which is the claim. For $t=c$ the claim is an
equality. For $t>c$, every element of $\Sigma$ is at most $(\psi(t)-\psi(c))/(t-c)$, so $s$ is too,
and $s(t-c)\le\psi(t)-\psi(c)$ is the claim.

(b) Let $s$ be as in (a). For $\nu$-almost every $x$ we have $T(x)>0$, so
$\psi(T(x))\ge\psi(c)+s(T(x)-c)$, and multiplying by $T(x)>0$ gives
\[
\psi(c)T(x)+s\bigl(T(x)^2-cT(x)\bigr)\le T(x)\psi(T(x)).
\]
The left side is integrable since $T$ and $T^2$ are, and its integral is
$\psi(c)\int T\,\dd\nu+s\bigl(\int T^2\,\dd\nu-c\int T\,\dd\nu\bigr)=\psi(c)\int T\,\dd\nu$ by the
moment hypothesis. Integrating the inequality gives the claim.
\end{proof}

\begin{lemma}\label{lem:crossing}
\begin{enumerate}[label=(\alph*)]
\item Let $I\subseteq\R$, $H\colon\R\to\R$ convex on $I$ and $\alpha<\beta$, and write
  $\ell(t)=H(\alpha)+\frac{H(\beta)-H(\alpha)}{\beta-\alpha}(t-\alpha)$. Then
  $\frac{\beta-t}{\beta-\alpha}\alpha+\frac{t-\alpha}{\beta-\alpha}\beta=t$ for every $t\in\R$. If
  $\alpha,\beta\in I$ and $\alpha\le t\le\beta$, then $H(t)\le\ell(t)$. If $\alpha\in I$, $t\in I$
  and $\beta<t$, then $\ell(t)\le H(t)$. If $\beta\in I$, $t\in I$ and $t<\alpha$, then
  $\ell(t)\le H(t)$.
\item Let $I\subseteq\R$ be order-connected, $J\subseteq I$ order-connected, and
  $D,H\colon\R\to\R$. Assume that $D(t)>0$ for every $t\in J$ and $D(t)\le0$ for every
  $t\in I\setminus J$; that $H$ is convex on $I$; that $D$, $t\mapsto tD(t)$ and
  $t\mapsto H(t)D(t)$ are integrable on $I$; that $\int_ID(t)\,\dd t=0$; and that either
  $\int_ItD(t)\,\dd t=0$, or $\int_ItD(t)\,\dd t\ge0$ and $H$ is nonincreasing on $I$. Then
  \[
  \int_IH(t)D(t)\,\dd t\le0 .
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The identity is checked by clearing the denominator $\beta-\alpha\ne0$. If
$\alpha\le t\le\beta$, the weights $(\beta-t)/(\beta-\alpha)$ and $(t-\alpha)/(\beta-\alpha)$ are
nonnegative with sum $1$, and by the identity convexity gives
$H(t)\le\frac{\beta-t}{\beta-\alpha}H(\alpha)+\frac{t-\alpha}{\beta-\alpha}H(\beta)=\ell(t)$. If
$\beta<t$, then $\beta=\frac{t-\beta}{t-\alpha}\alpha+\frac{\beta-\alpha}{t-\alpha}t$ with
nonnegative weights of sum $1$ and $\alpha,t\in I$, so
$(t-\alpha)H(\beta)\le(t-\beta)H(\alpha)+(\beta-\alpha)H(t)$; after multiplication by
$\beta-\alpha>0$ the claim $\ell(t)\le H(t)$ reads
$(\beta-\alpha)H(\alpha)+(H(\beta)-H(\alpha))(t-\alpha)\le(\beta-\alpha)H(t)$, which is the
previous inequality rearranged. If $t<\alpha$, then
$\alpha=\frac{\beta-\alpha}{\beta-t}t+\frac{\alpha-t}{\beta-t}\beta$ with $t,\beta\in I$, so
$(\beta-t)H(\alpha)\le(\beta-\alpha)H(t)+(\alpha-t)H(\beta)$, and the claim follows in the same
way.

(b) We use three facts on a function $g$ integrable on $I$: if $\int_Ig=0$ and either $g\le0$ or
$g\ge0$ almost everywhere on $I$, then $g=0$ almost everywhere on $I$; for every $c\in\R$ the point
$c$ is null, so $t\ne c$ for almost every $t\in I$, and hence $(t-c)D(t)=0$ almost everywhere on
$I$ implies $D=0$ almost everywhere on $I$; and if $D=0$ almost everywhere on $I$, then
$\int_IHD=0$, so the claim holds.

The set $I$ is an interval, hence measurable. For every $c$, $(t-c)D(t)$ is integrable on $I$ and
$\int_I(t-c)D(t)\,\dd t=\int_ItD-c\int_ID=\int_ItD$. In both alternatives $\int_ItD\ge0$.

Case 1: $J=\emptyset$. Then $D\le0$ on $I$ and $\int_ID=0$, so $D=0$ almost everywhere on $I$.

Let now $j_0\in J$.

Case 2: some $a\in I$ satisfies $a\le t$ for all $t\in J$. Let $\alpha=\inf J$. Then
$a\le\alpha\le j_0$, so $\alpha\in I$ by order-connectedness, and no $t<\alpha$ lies in $J$.

Case 2a: some $b\in I$ satisfies $t\le b$ for all $t\in J$. Let $\beta=\sup J$. Then
$j_0\le\beta\le b$, so $\beta\in I$, no $t>\beta$ lies in $J$, and $\alpha\le\beta$. Every $t$ with
$\alpha<t<\beta$ lies in $J$: there are $j_1,j_2\in J$ with $j_1<t<j_2$, and $J$ is
order-connected.

If $\alpha<\beta$, let $B=(H(\beta)-H(\alpha))/(\beta-\alpha)$ and $\ell(t)=H(\alpha)+B(t-\alpha)$.
For every $t\in I$ with $t\ne\alpha,\beta$, hence for almost every $t\in I$,
$(H(t)-\ell(t))D(t)\le0$: for $t<\alpha$, $H(t)\ge\ell(t)$ by (a) and $D(t)\le0$ as $t\notin J$; for
$\alpha<t<\beta$, $H(t)\le\ell(t)$ by (a) and $D(t)>0$ as $t\in J$; for $t>\beta$,
$H(t)\ge\ell(t)$ by (a) and $D(t)\le0$. The function
$\ell D=(H(\alpha)-B\alpha)D+B\,tD$ is integrable on $I$ and
$\int_I\ell D=(H(\alpha)-B\alpha)\int_ID+B\int_ItD=B\int_ItD$. Hence
$\int_IHD-\int_I\ell D=\int_I(H-\ell)D\le0$, and
$\int_IHD\le B\int_ItD$. In the first alternative $\int_ItD=0$. In the second, $H$ is
nonincreasing on $I$, so $H(\beta)\le H(\alpha)$ and $B\le0$, while $\int_ItD\ge0$. In both cases
$\int_IHD\le0$.

If $\alpha=\beta$, then every $t\in I$ with $t\ne\alpha$ lies outside $J$ (it is either below
$\alpha$ or above $\beta$), so $D\le0$ almost everywhere on $I$; with $\int_ID=0$, $D=0$ almost
everywhere on $I$.

Case 2b: no $b\in I$ satisfies $t\le b$ for all $t\in J$. Then every $t\in I$ with $t>\alpha$ lies in
$J$: there are $j_1\in J$ with $j_1<t$ and $j_2\in J$ with $j_2>t$. In the first alternative,
$(t-\alpha)D(t)\ge0$ for every $t\in I$ (both factors are $\le0$ for $t<\alpha$ and both are
$\ge0$ for $t>\alpha$), and $\int_I(t-\alpha)D=\int_ItD=0$; so $(t-\alpha)D(t)=0$ almost everywhere
on $I$, and $D=0$ almost everywhere on $I$. In the second alternative, $(H(t)-H(\alpha))D(t)\le0$
for every $t\in I$: for $t<\alpha$, $H(t)\ge H(\alpha)$ because $H$ is nonincreasing on $I$, and
$D(t)\le0$; for $t>\alpha$, $H(t)\le H(\alpha)$ and $D(t)>0$. Since
$\int_I(H-H(\alpha))D=\int_IHD-H(\alpha)\int_ID=\int_IHD$, the claim follows.

Case 3: no $a\in I$ satisfies $a\le t$ for all $t\in J$.

Case 3a: some $b\in I$ satisfies $t\le b$ for all $t\in J$. Let $\beta=\sup J$. Every
$t\in I$ with $t<\beta$ lies in $J$ (it lies between two points of $J$), and no $t>\beta$ lies in
$J$. Hence $(t-\beta)D(t)\le0$ for every $t\in I$, so $\int_I(t-\beta)D\le0$; but this integral
equals $\int_ItD\ge0$. So it is $0$, $(t-\beta)D(t)=0$ almost everywhere on $I$, and $D=0$ almost
everywhere on $I$.

Case 3b: no $b\in I$ satisfies $t\le b$ for all $t\in J$. Then every $t\in I$ lies between two
points of $J$, hence in $J$, so $D>0$ on $I$; with $\int_ID=0$, $D=0$ almost everywhere on $I$.
\end{proof}

\begin{lemma}\label{lem:mlr}
Let $I\subseteq\R$ be measurable and $\rho_1,r,D\colon\R\to\R$. Assume that $\rho_1(t)\ge0$ for
every $t\in I$; that $r$ and $D$ are nondecreasing on $I$; that $\rho_1$, $t\mapsto r(t)\rho_1(t)$,
$t\mapsto D(t)\rho_1(t)$ and $t\mapsto D(t)r(t)\rho_1(t)$ are integrable on $I$; and that
$Z_1=\int_I\rho_1(t)\,\dd t>0$ and $Z_2=\int_Ir(t)\rho_1(t)\,\dd t>0$. Then
\[
\frac{\int_ID(t)\rho_1(t)\,\dd t}{Z_1}\le\frac{\int_ID(t)r(t)\rho_1(t)\,\dd t}{Z_2}.
\]
\end{lemma}

\begin{proof}
Put $c=Z_2/Z_1$ and $\delta(t)=\rho_1(t)(r(t)/Z_2-1/Z_1)$. Then
$\delta=Z_2^{-1}r\rho_1-Z_1^{-1}\rho_1$ and $D\delta=Z_2^{-1}Dr\rho_1-Z_1^{-1}D\rho_1$ are integrable
on $I$, $\int_I\delta=1-1=0$, and the difference of the right and the left side of the claim is
$\int_ID\delta$. It remains to show $\int_ID\delta\ge0$. Since $r/Z_2-1/Z_1=(r-c)/Z_2$ and
$\rho_1\ge0$ on $I$, for $t\in I$ we have $\delta(t)\le0$ if $r(t)<c$, $\delta(t)\ge0$ if
$r(t)>c$, and $\delta(t)=0$ if $r(t)=c$.

Let $L=\{t\in I : r(t)<c\}$ and $U=\{t\in I : r(t)>c\}$. Every $t\in L$ and $u\in U$ satisfy
$t<u$: otherwise $u\le t$ and $r(u)\le r(t)$, as $r$ is nondecreasing on $I$, against
$r(t)<c<r(u)$.

If $L=\emptyset$, then $\delta\ge0$ on $I$, and with $\int_I\delta=0$ this gives $\delta=0$
almost everywhere on $I$, so $\int_ID\delta=0$. If $U=\emptyset$, then $\delta\le0$ on $I$ and
the same conclusion holds.

Let $L$ and $U$ be nonempty and $u_0\in U$. For $t\in L$, $t<u_0$ and $D(t)\le D(u_0)$, so
$D(L)$ is bounded above; let $d_0=\sup D(L)$. Then $D(t)\le d_0$ for $t\in L$, and for $u\in U$
every $D(t)$, $t\in L$, is at most $D(u)$, so $d_0\le D(u)$ as $L$ is nonempty. Hence
$(D(t)-d_0)\delta(t)\ge0$ for every $t\in I$: both factors are $\le0$ on $L$, both are $\ge0$ on
$U$, and $\delta(t)=0$ elsewhere in $I$. Therefore
$0\le\int_I(D-d_0)\delta=\int_ID\delta-d_0\int_I\delta=\int_ID\delta$.
\end{proof}

\section{Log-concavity and Gaussian marginals}\label{sec:logconcave}


This section develops the part of the theory of log-concave functions that the proofs need, in
the form of \cref{def:logconcave}, which allows zeros. After the closure properties and the
convexity of superlevel sets (\cref{sec:logconcave-closure}) it proves the Pr\'ekopa--Leindler
inequality on the line (\cref{prop:prekopa}) and deduces from it, one coordinate at a time, that
Gaussian marginals of bounded measurable log-concave functions are log-concave (\cref{prop:marginal}). The
second half concerns one-dimensional densities: two densities whose ratio is log-concave and which
have the same mass and the same mean are compared on convex functions (\cref{lem:lc-comparison}),
and this comparison gives bounds for the variance and the second moment of a Gaussian density
multiplied by a log-concave weight (\cref{lem:lc-moments,lem:lc-truncated}). In
\cref{sec:gaussian} the marginal theorem shows that the section masses of a closed convex set are
log-concave (\cref{lem:sections}), and the moment bounds are applied to these section masses in
\cref{sec:comparison}.

Lebesgue measure on $\R$ is denoted $\mathcal L$; as for every measure, $\mathcal L(C)$ is defined
for every $C\subseteq\R$ (\cref{sec:conventions}).

\subsection{Closure properties and superlevel sets}\label{sec:logconcave-closure}

\begin{lemma}\label{lem:lc-closure}
Let $X$ and $Y$ be real vector spaces.
\begin{enumerate}[label=(\alph*)]
\item If $f,g\colon X\to\R$ are log-concave on $s\subseteq X$, then $x\mapsto f(x)g(x)$ is
  log-concave on $s$.
\item If $f\colon X\to\R$ is log-concave on $t\subseteq X$ and $s\subseteq t$, then $f$ is
  log-concave on $s$.
\item For every $s\subseteq X$ and every convex set $C\subseteq X$, the indicator function
  $\ind C$ is log-concave on $s$.
\item Let $s\subseteq X$ and $\psi\colon X\to\R$ satisfy
  $\lambda\psi(x)+(1-\lambda)\psi(y)\le\psi(\lambda x+(1-\lambda)y)$ for all $x,y\in s$ and every
  $\lambda\in\R$ with $0<\lambda<1$. Then $x\mapsto e^{\psi(x)}$ is log-concave on $s$.
\item Let $s\subseteq X$ and $t\subseteq Y$, let $f\colon Y\to\R$ be log-concave on $t$, and let
  $A\colon X\to Y$ satisfy $A(\lambda x+(1-\lambda)y)=\lambda A(x)+(1-\lambda)A(y)$ for all
  $x,y\in X$ and all $\lambda\in\R$, and $A(x)\in t$ for every $x\in s$. Then $x\mapsto f(A(x))$ is
  log-concave on $s$.
\item If $f\colon X\to\R$ is log-concave on $s\subseteq X$ and $c\ge0$, then $x\mapsto cf(x)$ is
  log-concave on $s$.
\item The function $\varphi$ is log-concave on $\R$.
\item For every $b\ge0$, the function $t\mapsto e^{-bt^2/2}$ is log-concave on $\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
Throughout, $x,y$ are points of the relevant set and $0<\lambda<1$.

(a) The product is nonnegative on $s$. For $a,b\ge0$ we have $(ab)^\lambda=a^\lambda b^\lambda$, so
\[
(f(x)g(x))^\lambda(f(y)g(y))^{1-\lambda}
=\bigl(f(x)^\lambda f(y)^{1-\lambda}\bigr)\bigl(g(x)^\lambda g(y)^{1-\lambda}\bigr),
\]
and the two factors are nonnegative and bounded by $f(\lambda x+(1-\lambda)y)$ and
$g(\lambda x+(1-\lambda)y)$, which are nonnegative as well; multiplying the two inequalities
gives the claim.

(b) Both conditions of \cref{def:logconcave} for $s$ are among those for $t$.

(c) The indicator function is nonnegative. If $x,y\in C$, then $\lambda x+(1-\lambda)y\in C$ by
convexity and both sides of the inequality equal $1$. If $x\notin C$, the left side contains the
factor $0^\lambda=0$; if $y\notin C$, it contains the factor $0^{1-\lambda}=0$, as $1-\lambda>0$.
In both cases the left side is $0$, and the right side is nonnegative.

(d) The function $e^\psi$ is positive, and
$(e^{\psi(x)})^\lambda(e^{\psi(y)})^{1-\lambda}=e^{\lambda\psi(x)+(1-\lambda)\psi(y)}
\le e^{\psi(\lambda x+(1-\lambda)y)}$ because the exponential function is nondecreasing.

(e) For $x\in s$, $f(A(x))\ge0$ because $A(x)\in t$. For $x,y\in s$ the hypothesis on $A$ gives
$f(A(\lambda x+(1-\lambda)y))=f(\lambda A(x)+(1-\lambda)A(y))$, and the inequality of
\cref{def:logconcave} for $f$ at the points $A(x),A(y)\in t$ is the claim.

(f) The constant function $c$ is log-concave on $s$: it is nonnegative and
$c^\lambda c^{1-\lambda}=c^{\lambda+(1-\lambda)}=c$, which holds for $c\ge0$ because the exponents
add up to $1\ne0$. Apply (a) to the constant $c$ and $f$.

(g) For $\psi(t)=-t^2/2$,
\[
\psi(\lambda x+(1-\lambda)y)-\lambda\psi(x)-(1-\lambda)\psi(y)
=\tfrac12\lambda(1-\lambda)(x-y)^2\ge0,
\]
so $t\mapsto e^{-t^2/2}$ is log-concave on $\R$ by (d), and $\varphi$ is its product with the
constant $(2\pi)^{-1/2}\ge0$, which is log-concave by (f).

(h) For $\psi(t)=-bt^2/2$ the same difference equals $\frac b2\lambda(1-\lambda)(x-y)^2\ge0$, and
(d) applies.
\end{proof}

For a function log-concave on a convex set $s$, the strict superlevel sets $\{x\in s : r<f(x)\}$
at levels $r\ge0$ are convex. On the line this makes them intervals, which is what the proof of \cref{prop:prekopa} and the sign
argument of \cref{lem:lc-comparison} use.

\begin{lemma}\label{lem:lc-superlevel}
Let $X$ be a real vector space.
\begin{enumerate}[label=(\alph*)]
\item For real numbers $r,x,y,\lambda$ with $0\le r$, $r<x$, $r<y$ and $0<\lambda<1$,
  $r<x^\lambda y^{1-\lambda}$.
\item Let $f\colon X\to\R$ be log-concave on $s\subseteq X$, let $r\ge0$, let $x,y\in s$ with
  $r<f(x)$ and $r<f(y)$, and let $0<\lambda<1$. Then $r<f(\lambda x+(1-\lambda)y)$.
\item If $f\colon X\to\R$ is log-concave on a convex set $s\subseteq X$ and $r\ge0$, then the set
  $\{x\in s : r<f(x)\}$ is convex.
\item If $f\colon\R\to\R$ is log-concave on an interval $s\subseteq\R$ and $r\ge0$, then the set
  $\{x\in s : r<f(x)\}$ is an interval.
\item If $f\colon\R\to\R$ is log-concave on $\R$, then $f$ is Borel measurable.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $0\le r<x$ and $0\le r<y$, the numbers $x$ and $y$ are positive. If $r=0$, then
$x^\lambda y^{1-\lambda}>0=r$. If $r>0$, then $r=r^\lambda r^{1-\lambda}$, because the exponents
add up to $1$. The map $u\mapsto u^\lambda$ is strictly increasing on $[0,\infty)$ since
$\lambda>0$, and $u\mapsto u^{1-\lambda}$ is nondecreasing there, so
\[
r=r^\lambda r^{1-\lambda}<x^\lambda r^{1-\lambda}\le x^\lambda y^{1-\lambda},
\]
using $r^{1-\lambda}>0$ for the first and $x^\lambda\ge0$ for the second inequality.

(b) By (a), $r<f(x)^\lambda f(y)^{1-\lambda}$, and the right side is at most
$f(\lambda x+(1-\lambda)y)$ by \cref{def:logconcave}.

(c) Let $x,y$ be points of the set and $a,b\ge0$ with $a+b=1$. If $a=0$, then $b=1$ and
$ax+by=y$; if $b=0$, then $ax+by=x$. Otherwise $0<a<1$ and $b=1-a$; the point $ax+by$ lies in $s$
because $s$ is convex, and $r<f(ax+(1-a)y)$ by (b).

(d) An interval is convex, so the set is convex by (c), and a convex subset of $\R$ is an
interval.

(e) It suffices that $f^{-1}((r,\infty))$ is a Borel set for every $r\in\R$. For $r<0$ this set is
$\R$, because $f\ge0$ on $\R$. For $r\ge0$ it is $\{x\in\R : r<f(x)\}$, which is an interval by
(d) applied with $s=\R$, and intervals are Borel sets.
\end{proof}

\subsection{The Pr\'ekopa--Leindler inequality on the line}\label{sec:logconcave-prekopa}

The following inequality is stated for Lebesgue integrals of nonnegative functions with values in
$[0,\infty]$, with the conventions $\infty^\alpha=\infty$ for $\alpha>0$ and $0\cdot\infty=0$.
For a log-concave $f$ on $\R$ the integral $\int_\R f(s)\,\dd s\in[0,\infty]$ is that of a
nonnegative Borel function (\cref{lem:lc-superlevel}(e)).

\begin{proposition}\label{prop:prekopa}
Let $0<\lambda<1$, let $f,g\colon\R\to\R$ be log-concave on $\R$ and bounded above, and let
$h\colon\R\to\R$ be measurable with $h(t)\ge0$ for every $t\in\R$. Assume that
\[
f(s)^\lambda g(t)^{1-\lambda}\le h(\lambda s+(1-\lambda)t)\qquad\text{for all }s,t\in\R .
\]
Then, in $[0,\infty]$,
\[
\Bigl(\int_\R f(s)\,\dd s\Bigr)^\lambda\Bigl(\int_\R g(t)\,\dd t\Bigr)^{1-\lambda}
\le\int_\R h(s)\,\dd s .
\]
\end{proposition}

\begin{proof}
The proof has five steps: the Brunn--Minkowski inequality for intervals of the line (Steps 1
and 2), the layer-cake representation (Step 3), the inequality for functions normalised to have
supremum $1$, in additive form (Step 4), and the reduction of the general case to it (Step 5).

\emph{Step 1.} Let $A,B\subseteq\R$ be intervals, $0\le\lambda'\le1$, and $C\subseteq\R$ with
$\lambda'a+(1-\lambda')b\in C$ for all $a\in A$ and $b\in B$. Let $a_1,a_2\in A$ and
$b_1,b_2\in B$ with $a_1\le a_2$ and $b_1\le b_2$. Then
\[
\lambda'\abs{a_1-a_2}+(1-\lambda')\abs{b_1-b_2}\le\mathcal L(C).
\]
Put $z_0=\lambda'a_1+(1-\lambda')b_1$ and $z_1=\lambda'a_2+(1-\lambda')b_2$; then $z_0\le z_1$. We
show $[z_0,z_1]\subseteq C$. Let $z\in[z_0,z_1]$. If $z_0=z_1$, then $z=z_0\in C$. If $z_0<z_1$,
put $\tau=(z-z_0)/(z_1-z_0)\in[0,1]$. The points $a_1+\tau(a_2-a_1)$ and $b_1+\tau(b_2-b_1)$ lie
between $a_1$ and $a_2$ and between $b_1$ and $b_2$, hence in $A$ and in $B$, and
\[
\lambda'\bigl(a_1+\tau(a_2-a_1)\bigr)+(1-\lambda')\bigl(b_1+\tau(b_2-b_1)\bigr)
=z_0+\tau(z_1-z_0)=z,
\]
so $z\in C$. Hence
$\mathcal L(C)\ge z_1-z_0=\lambda'(a_2-a_1)+(1-\lambda')(b_2-b_1)$.

\emph{Step 2.} If moreover $A$ and $B$ are nonempty, then
$\lambda'\mathcal L(A)+(1-\lambda')\mathcal L(B)\le\mathcal L(C)$ in $[0,\infty]$. Indeed, the
Lebesgue measure of a subset of $\R$ is at most its diameter in $[0,\infty]$, and the diameter of
$A$ is the supremum of $\abs{p-q}$ over the pairs $(p,q)\in A\times A$; likewise for $B$. Hence
\[
\lambda'\mathcal L(A)+(1-\lambda')\mathcal L(B)
\le\sup_{(p,q)\in A\times A}\lambda'\abs{p-q}+\sup_{(p',q')\in B\times B}(1-\lambda')\abs{p'-q'},
\]
and since the two index sets are nonempty it suffices to show
$\lambda'\abs{p-q}+(1-\lambda')\abs{p'-q'}\le\mathcal L(C)$ for every such pair of pairs. As
$\abs{p-q}=\abs{q-p}$, we may order each pair, and Step 1 applies.

\emph{Step 3.} If $u\colon\R\to\R$ is measurable with $0\le u\le1$, then
\[
\int_\R u(x)\,\dd x=\int_{(0,1)}\mathcal L(\{x : r<u(x)\})\,\dd r .
\]
By the layer-cake formula the left side equals
$\int_{(0,\infty)}\mathcal L(\{x : r<u(x)\})\,\dd r$. Split $(0,\infty)$ into the disjoint sets
$(0,1)$ and $[1,\infty)$; for $r\ge1$ the set $\{x : r<u(x)\}$ is empty because $u\le1$.

\emph{Step 4.} Assume in addition to the hypotheses of the proposition that $f\le1$, $g\le1$, and
that for every $r<1$ there are $x,y\in\R$ with $r<f(x)$ and $r<g(y)$. Then
\[
\lambda\int_\R f+(1-\lambda)\int_\R g\le\int_\R h .
\]
The functions $f$ and $g$ are measurable (\cref{lem:lc-superlevel}(e)) with values in $[0,1]$, so
Step 3 applies to them. By the layer-cake formula
$\int_\R h=\int_{(0,\infty)}\mathcal L(\{h>r\})\,\dd r\ge\int_{(0,1)}\mathcal L(\{h>r\})\,\dd r$.
The function $r\mapsto\mathcal L(\{f>r\})$ is nonincreasing, hence measurable, so
\[
\lambda\int_\R f+(1-\lambda)\int_\R g
=\int_{(0,1)}\bigl(\lambda\,\mathcal L(\{f>r\})+(1-\lambda)\,\mathcal L(\{g>r\})\bigr)\dd r,
\]
and it suffices to compare the integrands for each $r\in(0,1)$. The sets $\{f>r\}$ and
$\{g>r\}$ are intervals by \cref{lem:lc-superlevel}(d) (with $s=\R$ and $r\ge0$), and they are
nonempty by the additional assumption. If $f(s)>r$ and $g(t)>r$, then
$h(\lambda s+(1-\lambda)t)\ge f(s)^\lambda g(t)^{1-\lambda}>r$ by \cref{lem:lc-superlevel}(a).
Step 2 with $\lambda'=\lambda$, $A=\{f>r\}$, $B=\{g>r\}$ and $C=\{h>r\}$ gives
$\lambda\mathcal L(\{f>r\})+(1-\lambda)\mathcal L(\{g>r\})\le\mathcal L(\{h>r\})$.

\emph{Step 5.} We use two facts.
(i) If $u\colon\R\to\R$ is log-concave on $\R$, bounded above, and $u(x_0)\ne0$ for some $x_0$,
then $M=\sup_{x\in\R}u(x)$ satisfies $M>0$, the function $M^{-1}u$ is log-concave on $\R$
(\cref{lem:lc-closure}(f)), $M^{-1}u\le1$, and for every $r<1$ there is $x$ with $r<M^{-1}u(x)$.
Indeed $M\ge u(x_0)>0$ since $u\ge0$; for $r<0$ take $x=x_0$, and for $0\le r<1$ we have $rM<M$,
so some $x$ has $u(x)>rM$.
(ii) For every $u\colon\R\to\R$ with $u\ge0$ and every $M>0$,
$\int_\R u=M\int_\R M^{-1}u$ in $[0,\infty]$. Here the integral in $[0,\infty]$ of a nonnegative
function is the supremum of the integrals of the nonnegative measurable simple functions below
it, so (ii) needs no measurability of $u$; it is applied below to the measurable functions $f$,
$g$ and $h$.

If $f(x)=0$ for every $x$, the left side of the claim is $0^\lambda\cdot(\cdots)=0$, since
$\lambda>0$; if $g(x)=0$ for every $x$, it is $(\cdots)\cdot0^{1-\lambda}=0$. Otherwise (i) gives
$M_f,M_g>0$ for $f$ and $g$; put $K=M_f^\lambda M_g^{1-\lambda}>0$ and
$\tilde f=M_f^{-1}f$, $\tilde g=M_g^{-1}g$, $\tilde h=K^{-1}h$. Then $\tilde h\ge0$ is measurable,
and since $(ab)^\lambda=a^\lambda b^\lambda$ for $a,b\ge0$ and $(M^{-1})^\lambda=(M^\lambda)^{-1}$,
\[
\tilde f(s)^\lambda\tilde g(t)^{1-\lambda}=K^{-1}f(s)^\lambda g(t)^{1-\lambda}
\le K^{-1}h(\lambda s+(1-\lambda)t)=\tilde h(\lambda s+(1-\lambda)t).
\]
So Step 4 applies to $\tilde f,\tilde g,\tilde h$. With $F=\int_\R\tilde f$ and
$G=\int_\R\tilde g$, the weighted inequality of arithmetic and geometric means in $[0,\infty]$,
with weights $\lambda$ and $1-\lambda$ of sum $1$, gives
\[
F^\lambda G^{1-\lambda}\le\lambda F+(1-\lambda)G\le\int_\R\tilde h .
\]
By (ii), $\int_\R f=M_fF$, $\int_\R g=M_gG$ and $\int_\R h=K\int_\R\tilde h$. Hence
\[
\Bigl(\int_\R f\Bigr)^\lambda\Bigl(\int_\R g\Bigr)^{1-\lambda}
=M_f^\lambda F^\lambda\,M_g^{1-\lambda}G^{1-\lambda}=K\,F^\lambda G^{1-\lambda}
\le K\int_\R\tilde h=\int_\R h.\qedhere
\]
\end{proof}

\subsection{Gaussian marginals}\label{sec:logconcave-marginal}

For $k\in\N$ the space $\R^k$ carries the product $\sigma$-algebra (the Borel $\sigma$-algebra) and
the product measure $\gauss1^{\otimes k}$ of $k$ copies of $\gauss1$; for $k=0$ the space has the
single point $\varnothing$ (the empty family) and $\gauss1^{\otimes0}$ is the Dirac measure at it.
For $s\in\R$ and $y'=(y'_0,\dots,y'_{k-1})\in\R^k$ we write
$(s,y')=(s,y'_0,\dots,y'_{k-1})\in\R^{k+1}$. A product $X\times Y$ of real vector spaces is a real
vector space with the componentwise operations, and a product of measurable spaces carries the
product $\sigma$-algebra.

\begin{proposition}\label{prop:marginal}
Let $k\in\N$. Let $X$ be a real vector space with a $\sigma$-algebra, let
$F\colon X\times\R^k\to\R$ be measurable and log-concave on $X\times\R^k$, and let $C\in\R$ satisfy
$F(p)\le C$ for every $p\in X\times\R^k$. Put
\[
\Phi(x)=\int_{\R^k}F(x,y)\,\dd\gauss1^{\otimes k}(y)\qquad(x\in X).
\]
Then $\Phi$ is log-concave on $X$, $\Phi$ is measurable, and $\Phi(x)\le C$ for every $x\in X$.
\end{proposition}

\begin{proof}
We first record the splitting of the first coordinate: for $k\in\N$ and every
$\gauss1^{\otimes(k+1)}$-integrable $f\colon\R^{k+1}\to\R$,
\[
\int_{\R^{k+1}}f\,\dd\gauss1^{\otimes(k+1)}
=\int_\R\int_{\R^k}f(s,y')\,\dd\gauss1^{\otimes k}(y')\,\dd\gauss1(s).
\]
The bijection $y\mapsto(y_0,(y_1,\dots,y_k))$ of $\R^{k+1}$ onto $\R\times\R^k$ is a measurable
isomorphism that carries $\gauss1^{\otimes(k+1)}$ to $\gauss1\otimes\gauss1^{\otimes k}$; transport
the integral and the integrability of $f$ along it and apply Fubini's theorem.

We prove the proposition by induction on $k$, for all $X$, $F$ and $C$ at once.

\emph{The case $k=0$.} Here $\Phi(x)=F(x,\varnothing)$. The map $A(x)=(x,\varnothing)$ from $X$ to
$X\times\R^0$ satisfies $A(\lambda x+(1-\lambda)y)=\lambda A(x)+(1-\lambda)A(y)$, so $\Phi$ is
log-concave on $X$ by \cref{lem:lc-closure}(e). It is measurable as the composition of $F$ with the
measurable map $A$, and $\Phi(x)\le C$.

\emph{The step from $k$ to $k+1$.} Let $F\colon X\times\R^{k+1}\to\R$ be as in the statement; then
$0\le F\le C$. Define $\tilde F\colon(X\times\R)\times\R^k\to\R$ by $\tilde F((x,s),y')=F(x,(s,y'))$. It is
measurable, and it is log-concave on its whole domain by \cref{lem:lc-closure}(e), since the map
$((x,s),y')\mapsto(x,(s,y'))$ is linear. The induction hypothesis, applied to the real vector space
$X\times\R$, to $\tilde F$ and to $C$, shows that
\[
\Psi(x,s)=\int_{\R^k}\tilde F((x,s),y')\,\dd\gauss1^{\otimes k}(y')
\]
is log-concave on $X\times\R$, measurable, and at most $C$; and $\Psi\ge0$ by \cref{def:logconcave}.

For each $x\in X$ the function $F(x,\cdot)$ is measurable with $0\le F(x,\cdot)\le C$, hence
$\gauss1^{\otimes(k+1)}$-integrable. By the splitting of the first coordinate and the density of $\gauss1$
(\cref{lem:phi}(c)),
\[
\Phi(x)=\int_\R\Psi(x,s)\,\dd\gauss1(s)=\int_\R\varphi(s)\Psi(x,s)\,\dd s .
\]
The function $(x,s)\mapsto\varphi(s)\Psi(x,s)$ is log-concave on $X\times\R$: the function
$(x,s)\mapsto\varphi(s)$ is log-concave by \cref{lem:lc-closure}(g) and (e) (the projection
$(x,s)\mapsto s$ is linear), and \cref{lem:lc-closure}(a) applies. For each $x$, the function
$s\mapsto\varphi(s)\Psi(x,s)$ is measurable, nonnegative and bounded by $C\varphi(s)$, hence
integrable on $\R$, because $\varphi$ is integrable (\cref{lem:phi}(d)).

\emph{Log-concavity.} $\Phi\ge0$ as the integral of a nonnegative function. Let $x_1,x_2\in X$ and
$0<\lambda<1$, and put $x_\lambda=\lambda x_1+(1-\lambda)x_2$,
\[
f(s)=\varphi(s)\Psi(x_1,s),\qquad g(s)=\varphi(s)\Psi(x_2,s),\qquad h(s)=\varphi(s)\Psi(x_\lambda,s).
\]
For fixed $x$ the map $s\mapsto(x,s)$ satisfies
$(x,\lambda s+(1-\lambda)t)=\lambda(x,s)+(1-\lambda)(x,t)$, so $f$ and $g$ are log-concave on $\R$
by \cref{lem:lc-closure}(e). They are bounded above by $\varphi(0)C$, since $\varphi\le\varphi(0)$
(\cref{lem:phi}(b)) and $0\le\Psi\le C$. The function $h$ is measurable and nonnegative, and the
inequality $f(s)^\lambda g(t)^{1-\lambda}\le h(\lambda s+(1-\lambda)t)$ is the log-concavity of
$(x,s)\mapsto\varphi(s)\Psi(x,s)$ at the points $(x_1,s)$ and $(x_2,t)$. By \cref{prop:prekopa},
\[
\Bigl(\int_\R f\Bigr)^\lambda\Bigl(\int_\R g\Bigr)^{1-\lambda}\le\int_\R h
\]
in $[0,\infty]$. The three functions are integrable, so the three integrals in $[0,\infty]$ are
finite and equal to the real integrals $\Phi(x_1)$, $\Phi(x_2)$, $\Phi(x_\lambda)$. Passing from
finite elements of $[0,\infty]$ to real numbers is monotone, multiplicative and commutes with real
powers; hence $\Phi(x_1)^\lambda\Phi(x_2)^{1-\lambda}\le\Phi(x_\lambda)$.

\emph{Measurability.} The function $(x,s)\mapsto\varphi(s)\Psi(x,s)$ is measurable on $X\times\R$,
so its partial integral $x\mapsto\int_\R\varphi(s)\Psi(x,s)\,\dd s$ is measurable.

\emph{Bound.} Since $\Psi\le C$ and $\int_\R\varphi=1$ (\cref{lem:phi}(f)),
$\Phi(x)=\int_\R\varphi(s)\Psi(x,s)\,\dd s\le\int_\R C\varphi(s)\,\dd s=C$.
\end{proof}

\subsection{Comparison under a log-concave ratio}\label{sec:logconcave-comparison}

\begin{lemma}\label{lem:lc-comparison}
Let $I\subseteq\R$ be an interval and let $\rho,q,H\colon\R\to\R$ be functions such that
$\rho(t)>0$ for every $t\in I$, $q$ is log-concave on $I$, and $H$ is convex on $I$. Assume that
the functions $\rho$, $q\rho$, $t\mapsto t\rho(t)$, $t\mapsto tq(t)\rho(t)$, $H\rho$ and $Hq\rho$
are integrable on $I$, that
\[
\int_Iq(t)\rho(t)\,\dd t=\int_I\rho(t)\,\dd t,
\]
and that either $\int_Itq(t)\rho(t)\,\dd t=\int_It\rho(t)\,\dd t$, or
$\int_It\rho(t)\,\dd t\le\int_Itq(t)\rho(t)\,\dd t$ and $H$ is nonincreasing on $I$. Then
\[
\int_IH(t)q(t)\rho(t)\,\dd t\le\int_IH(t)\rho(t)\,\dd t .
\]
\end{lemma}

\begin{proof}
Put $D=q\rho-\rho$ and $J=\{t\in I : 1<q(t)\}$. By \cref{lem:lc-superlevel}(d) at the level
$r=1$, $J$ is an interval, and $J\subseteq I$. For $t\in J$, $D(t)=\rho(t)(q(t)-1)>0$; for
$t\in I\setminus J$ we have $q(t)\le1$ and $D(t)=\rho(t)(q(t)-1)\le0$. The functions $D$,
$t\mapsto tD(t)$ and $HD$ are differences of the given integrable functions, hence integrable on
$I$, and
\[
\int_ID=\int_Iq\rho-\int_I\rho=0,\qquad
\int_ItD(t)\,\dd t=\int_Itq(t)\rho(t)\,\dd t-\int_It\rho(t)\,\dd t .
\]
In the first alternative the last integral is $0$; in the second it is nonnegative and $H$ is
nonincreasing on $I$. \Cref{lem:crossing}(b), applied to $I$, $J$, $D$ and $H$, therefore gives
$\int_IHD\le0$, and
$\int_IHD=\int_IHq\rho-\int_IH\rho$.
\end{proof}

\subsection{Moment bounds}\label{sec:logconcave-moments}

For a function $g\colon\R\to\R$ we use the abbreviations
\[
M_0=\int_\R\varphi(t)g(t)\,\dd t,\qquad M_1=\int_\R t\varphi(t)g(t)\,\dd t,\qquad
M_2=\int_\R t^2\varphi(t)g(t)\,\dd t .
\]
If $g$ is log-concave on $\R$ with $g\le1$ and $M_0>0$, the following lemma bounds the variance of
the probability density $\varphi g/M_0$ by $1$ and, if moreover $g$ vanishes on $(-\infty,0)$, its
second moment by twice the square of its mean.

\begin{lemma}\label{lem:lc-moments}
Let $g\colon\R\to\R$.
\begin{enumerate}[label=(\alph*)]
\item If $g$ is measurable and $0\le g(t)\le1$ for every $t$, then $t\mapsto t^n\varphi(t)g(t)$ is
  integrable on $\R$ for every $n\in\N$.
\item If $g(t)=0$ for every $t<0$, then for every $f\colon\R\to\R$,
  \[
  \int_\R f(t)\varphi(t)g(t)\,\dd t=\int_{(0,\infty)}f(t)\varphi(t)g(t)\,\dd t .
  \]
\item If $g$ is log-concave on $\R$, $g(t)\le1$ for every $t$, and $M_0>0$, then
  \[
  \int_\R\Bigl(t-\frac{M_1}{M_0}\Bigr)^2\varphi(t)g(t)\,\dd t\le M_0
  \qquad\text{and}\qquad M_0M_2\le M_1^2+M_0^2 .
  \]
\item If $g$ is log-concave on $\R$, $g(t)\le1$ for every $t$, $g(t)=0$ for every $t<0$, and
  $M_0>0$, then
  \[
  M_1>0,\qquad M_2\le2\Bigl(\frac{M_1}{M_0}\Bigr)^2M_0\qquad\text{and}\qquad M_0M_2\le2M_1^2 .
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function is measurable and $\abs{t^n\varphi(t)g(t)}\le\abs{t^n\varphi(t)}$, which is
integrable by \cref{lem:phi}(d).

(b) The two integrands agree at every $t\ne0$: for $t>0$ trivially, and for $t<0$ both vanish
because $g(t)=0$. The set $\{0\}$ is Lebesgue-null.

(c) By \cref{lem:lc-superlevel}(e), $g$ is measurable, and $0\le g\le1$, so (a) applies. Put
$\bar t=M_1/M_0$ and
\[
\rho(t)=\varphi(t-\bar t),\qquad q(t)=M_0^{-1}e^{\bar t^2/2-\bar t t}g(t).
\]
Since $\bar t^2/2-\bar t t-(t-\bar t)^2/2=-t^2/2$, we have $e^{\bar t^2/2-\bar t t}\varphi(t-\bar t)=\varphi(t)$ and
hence $q(t)\rho(t)=M_0^{-1}\varphi(t)g(t)$ for every $t$, and $\rho>0$ by \cref{lem:phi}(b). The function $t\mapsto e^{\bar t^2/2-\bar t t}$ is
log-concave on $\R$ by \cref{lem:lc-closure}(d), the exponent being affine, so $q$ is log-concave on
$\R$ by \cref{lem:lc-closure}(a) and (f). By translation invariance of Lebesgue measure and
\cref{lem:phi}(f),(d) ($\int\varphi=1$, $\int t\varphi(t)\,\dd t=0$, $\int t^2\varphi(t)\,\dd t=1$, and
the integrability of $t^n\varphi(t)$),
\[
\int_\R\rho=1,\qquad\int_\R t\rho(t)\,\dd t=\int_\R(t-\bar t)\varphi(t-\bar t)\,\dd t+\bar t\int_\R\varphi(t-\bar t)\,\dd t=\bar t,
\qquad\int_\R(t-\bar t)^2\rho(t)\,\dd t=1,
\]
and $\rho$, $t\rho(t)$ and $(t-\bar t)^2\rho(t)$ are integrable. The functions $q\rho$, $tq\rho$ and
$(t-\bar t)^2q\rho=M_0^{-1}\bigl(t^2\varphi g-2\bar t t\varphi g+\bar t^2\varphi g\bigr)$ are integrable by
(a). The masses agree, $\int q\rho=M_0^{-1}M_0=1=\int\rho$, and so do the means,
$\int tq(t)\rho(t)\,\dd t=M_0^{-1}M_1=\bar t=\int t\rho(t)\,\dd t$. The function $H(t)=(t-\bar t)^2$ is
convex on $\R$: for $a,b\ge0$ with $a+b=1$,
$a(x-\bar t)^2+b(y-\bar t)^2-(ax+by-\bar t)^2=ab(x-y)^2\ge0$. \Cref{lem:lc-comparison} on $I=\R$, in its
first alternative, gives
\[
M_0^{-1}\int_\R(t-\bar t)^2\varphi(t)g(t)\,\dd t\le\int_\R(t-\bar t)^2\rho(t)\,\dd t=1,
\]
which is the first inequality. For the second, expand
$\int(t-\bar t)^2\varphi g=M_2-2\bar t M_1+\bar t^2M_0$ (all three integrals exist by (a)). Since $\bar t M_0=M_1$,
\[
M_0\bigl(M_2-2\bar t M_1+\bar t^2M_0\bigr)=M_0M_2-M_1^2,
\]
and multiplying the first inequality by $M_0>0$ gives $M_0M_2-M_1^2\le M_0^2$.

(d) As in (c), $g$ is measurable with $0\le g\le1$, so (a) applies. By (b),
$M_1=\int_{(0,\infty)}t\varphi(t)g(t)\,\dd t\ge0$. If $M_1=0$, the nonnegative integrable function
$t\varphi(t)g(t)$ vanishes almost everywhere on $(0,\infty)$, hence so does $\varphi g$, so
$\int_{(0,\infty)}\varphi g=0$; by (b) this integral is $M_0>0$, a contradiction. Hence $M_1>0$, and
$\bar t=M_1/M_0>0$.

We use the Gamma integrals: for $n\in\N$, the function $t\mapsto t^ne^{-t/\bar t}$ is integrable on
$(0,\infty)$ and
\[
\int_{(0,\infty)}t^ne^{-t/\bar t}\,\dd t=n!\,\bar t^{n+1}.
\]
The substitution $t=\bar t x$ turns the integral into $\bar t^{n+1}\int_{(0,\infty)}x^ne^{-x}\,\dd x
=\bar t^{n+1}\,\Gamma(n+1)=n!\,\bar t^{n+1}$; since this value is not $0$, the function is integrable.

On $I=(0,\infty)$ put
\[
\rho(t)=\bar t^{-1}e^{-t/\bar t},\qquad q(t)=\bar t M_0^{-1}e^{t/\bar t}\varphi(t)g(t),
\]
so that $q\rho=M_0^{-1}\varphi g$ and $\rho>0$. The function $t\mapsto e^{t/\bar t}$ is log-concave on $\R$
by \cref{lem:lc-closure}(d), the exponent being linear; with \cref{lem:lc-closure}(g), (a), (f)
and (b), $q$ is log-concave on $(0,\infty)$. By the Gamma integrals, $t^n\rho(t)$ is integrable on
$I$ and $\int_It^n\rho(t)\,\dd t=n!\,\bar t^n$; so $\rho$ has mass $1$, mean $\bar t$ and second moment
$2\bar t^2$ on $I$. By (a) and (b), $q\rho$, $tq\rho$ and $t^2q\rho$ are integrable on $I$, with
$\int_Iq\rho=M_0^{-1}M_0=1$ and $\int_Itq(t)\rho(t)\,\dd t=M_0^{-1}M_1=\bar t$. The function $t\mapsto t^2$ is
convex on $I$. \Cref{lem:lc-comparison}, in its first alternative, gives
\[
M_0^{-1}\int_{(0,\infty)}t^2\varphi(t)g(t)\,\dd t\le2\bar t^2,
\]
and the left side is $M_0^{-1}M_2$ by (b). Hence $M_2\le2\bar t^2M_0=2(M_1/M_0)^2M_0$. Multiplying by $M_0>0$ and
using $(M_1/M_0)M_0=M_1$ gives $M_0M_2\le M_0\cdot2(M_1/M_0)^2M_0=2M_1^2$.
\end{proof}

The last bound of this section compares the second moment with that of a rescaled truncated normal
density. It uses the function $\tmean$ of \cref{def:mills} through the identities
$\int_{(0,\infty)}\varphi(s-l)\,\dd s=\tail(-l)$,
$\int_{(0,\infty)}s\varphi(s-l)\,\dd s=\tail(-l)\tmean(l)$ and
$\int_{(0,\infty)}s^2\varphi(s-l)\,\dd s=\tail(-l)\bigl(1+l\,\tmean(l)\bigr)$ of
\cref{lem:truncated}(b), (c) and (d).

\begin{lemma}\label{lem:lc-truncated}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every $k\in\N$, every $\beta\ne0$ and every $l\in\R$, the function
  $t\mapsto t^k\varphi(\beta^{-1}t-l)$ is integrable on $\R$.
\item For every $k\in\N$, every $\beta>0$ and every $l\in\R$,
  \[
  \int_{(0,\infty)}t^k\varphi(\beta^{-1}t-l)\,\dd t=\beta^{k+1}\int_{(0,\infty)}s^k\varphi(s-l)\,\dd s .
  \]
\item Let $g\colon\R\to\R$ be log-concave on $\R$ with $g(t)\le1$ for every $t$ and $g(t)=0$ for
  every $t<0$. Let $M_0,\beta,l\in\R$ satisfy $0<M_0$, $\int_\R\varphi(t)g(t)\,\dd t=M_0$, $1\le\beta$,
  $\int_\R t\varphi(t)g(t)\,\dd t=\beta M_0$ and $\tmean(l)=1$. Then
  \[
  \int_\R t^2\varphi(t)g(t)\,\dd t\le\beta^2(1+l)M_0 .
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By the binomial formula,
$(\beta(u+l))^k\varphi(u)=\sum_{m=0}^k\beta^k\binom km l^{k-m}u^m\varphi(u)$, a finite sum of
integrable functions (\cref{lem:phi}(d)); so $u\mapsto(\beta(u+l))^k\varphi(u)$ is integrable. A
translation $u\mapsto u-l$ and a dilation $t\mapsto\beta^{-1}t$ with $\beta^{-1}\ne0$ preserve
integrability on $\R$, and the composite is
$t\mapsto(\beta((\beta^{-1}t-l)+l))^k\varphi(\beta^{-1}t-l)=t^k\varphi(\beta^{-1}t-l)$.

(b) For a function $u$ on $\R$ and $c>0$, the substitution $t=s/c$ gives
$\int_{(0,\infty)}u(ct)\,\dd t=c^{-1}\int_{(0,\infty)}u(s)\,\dd s$. Apply it with $c=\beta^{-1}$ and
$u(s)=(\beta s)^k\varphi(s-l)$: since $u(\beta^{-1}t)=t^k\varphi(\beta^{-1}t-l)$, the left side
equals $\beta\int_{(0,\infty)}\beta^ks^k\varphi(s-l)\,\dd s$.

(c) By \cref{lem:lc-superlevel}(e), $g$ is measurable with $0\le g\le1$, so
\cref{lem:lc-moments}(a) applies, and by \cref{lem:lc-moments}(b),
\[
\int_{(0,\infty)}\varphi g=M_0,\qquad\int_{(0,\infty)}t\varphi(t)g(t)\,\dd t=\beta M_0,\qquad
\int_\R t^2\varphi(t)g(t)\,\dd t=\int_{(0,\infty)}t^2\varphi(t)g(t)\,\dd t .
\]
We have $\beta>0$ and $\tail(-l)>0$ (\cref{lem:phi}(g)). On $I=(0,\infty)$ put
\[
\rho(t)=\frac{\varphi(\beta^{-1}t-l)}{\beta\,\tail(-l)},\qquad
\psi(t)=-\frac{(1-\beta^{-2})t^2}{2}-l\beta^{-1}t+\frac{l^2}2,\qquad
q(t)=\frac{\beta\,\tail(-l)}{M_0}\,e^{\psi(t)}g(t).
\]
The identity
\[
\psi(t)-\tfrac12(\beta^{-1}t-l)^2=-\tfrac12(1-\beta^{-2})t^2-l\beta^{-1}t+\tfrac12l^2
-\tfrac12\beta^{-2}t^2+l\beta^{-1}t-\tfrac12l^2=-\tfrac12t^2
\]
gives $e^{\psi(t)}\varphi(\beta^{-1}t-l)=\varphi(t)$, hence $q(t)\rho(t)=\varphi(t)g(t)/M_0$ for
every $t$; and $\rho>0$ on $I$. Since $\beta\ge1$, $0\le\beta^{-1}\le1$ and $1-\beta^{-2}\ge0$. For
$x,y\in\R$ and $0<a<1$,
\[
\psi(ax+(1-a)y)-a\psi(x)-(1-a)\psi(y)=\tfrac12(1-\beta^{-2})\,a(1-a)(x-y)^2\ge0,
\]
the linear and constant terms of $\psi$ cancelling; so $e^\psi$ is log-concave on $\R$
(\cref{lem:lc-closure}(d)), and $q$ is log-concave on $I$ by \cref{lem:lc-closure}(a), (f) and (b).

By (a), $t^k\rho(t)$ is integrable on $\R$, hence on $I$, for every $k$. By (b),
\[
\int_It^k\rho(t)\,\dd t=\frac{\beta^{k+1}}{\beta\,\tail(-l)}\int_{(0,\infty)}s^k\varphi(s-l)\,\dd s,
\]
and \cref{lem:truncated}(b), (c) and (d) evaluates the last integral for $k=0,1,2$ as $\tail(-l)$,
$\tail(-l)\tmean(l)=\tail(-l)$ and $\tail(-l)(1+l\tmean(l))=\tail(-l)(1+l)$. Hence
\[
\int_I\rho=1,\qquad\int_It\rho(t)\,\dd t=\beta,\qquad\int_It^2\rho(t)\,\dd t=\beta^2(1+l).
\]
The functions $t^kq\rho=t^k\varphi g/M_0$ ($k=0,1,2$) are integrable on $I$ by
\cref{lem:lc-moments}(a), with $\int_Iq\rho=M_0/M_0=1=\int_I\rho$ and
$\int_Itq(t)\rho(t)\,\dd t=\beta M_0/M_0=\beta=\int_It\rho(t)\,\dd t$. The function $t\mapsto t^2$ is
convex on $I$. \Cref{lem:lc-comparison}, in its first alternative, gives
\[
\frac1{M_0}\int_\R t^2\varphi(t)g(t)\,\dd t=\int_It^2q(t)\rho(t)\,\dd t\le\int_It^2\rho(t)\,\dd t
=\beta^2(1+l),
\]
and multiplying by $M_0>0$ gives the claim.
\end{proof}

\section{Gaussian measure on a Euclidean space}\label{sec:gaussian}


This section collects the properties of the standard Gaussian measure $\gauss E$ of a
finite-dimensional real inner product space $E$ (\cref{def:gaussian}) that the later sections use.
Splitting $\gauss E$ along a unit vector (\cref{lem:split}) reduces integrals over $E$ to iterated
integrals; the law of a linear functional (\cref{lem:linear}) gives the one-dimensional marginals.
The stretch map of \cref{def:stretch} absorbs a Gaussian factor $e^{-\ip ax^2/2}$ into a linear
change of variables (\cref{lem:stretch}); this is used in \cref{prop:vertex} to read integrals over
normal cones as Gaussian masses of new closed convex cones. \Cref{lem:radial} computes the second
moment of $\gauss E$ on a cone, \cref{lem:sections} expresses integrals over a closed convex set of
functions of one coordinate through its section masses, which are log-concave by
\cref{prop:marginal}, and \cref{lem:dual-moment} shows that the first moment $\mom F$ of a closed
convex cone $F$ lies in its dual cone, the set of $z\in E$ with $\ip yz\ge0$ for every $y\in F$. \Cref{lem:sections,lem:dual-moment,lem:radial} are the interface
through which \cref{sec:comparison} sees a convex cone.

Integrals of functions with values in a real normed space $F$ are Bochner integrals; when $F$ is
not complete, every such integral is $0$ by convention. For a unit vector $e\in E$, the space
$\orth e$ is a finite-dimensional real inner product space with its own standard Gaussian measure
$\gauss{\orth e}$, and for $w\in\orth e$ we have $\ip ew=0$.

\subsection{Splitting and linear functionals}\label{sec:gaussian-split}

\begin{lemma}\label{lem:split}
Let $e\in E$ with $\nrm e=1$.
\begin{enumerate}[label=(\alph*)]
\item The measure $\gauss E$ is the image of the product measure $\gauss1\otimes\gauss{\orth e}$
  on $\R\times\orth e$ under the map $(t,w)\mapsto te+w$.
\item For every real Banach space $F$ and every $\gauss E$-integrable function $f\colon E\to F$,
  \[
  \int_Ef\,\dd\gauss E=\int_{\orth e}\int_\R f(te+w)\,\dd\gauss1(t)\,\dd\gauss{\orth e}(w)
  =\int_\R\int_{\orth e}f(te+w)\,\dd\gauss{\orth e}(w)\,\dd\gauss1(t).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $W=\orth e$, let $P$ be the orthogonal projection of $E$ onto $W$, and let $\nu$ be the
image of $\gauss1\otimes\gauss W$ under the continuous map $(t,w)\mapsto te+w$; it is a
probability measure on $E$. Two finite measures on $E$ with the same characteristic function are
equal, and the characteristic function of $\gauss E$ is $\xi\mapsto e^{-\nrm\xi^2/2}$, that of
$\gauss1$ is $u\mapsto e^{-u^2/2}$ and that of $\gauss W$ is $\eta\mapsto e^{-\nrm\eta^2/2}$. Let
$\xi\in E$. For $w\in W$ we have $\ip w\xi=\ip w{P\xi}$, so
$\exp(i\ip{te+w}\xi)=\exp(it\ip e\xi)\exp(i\ip w{P\xi})$, and the integral of a product of a
function of $t$ and a function of $w$ against the product measure factorises:
\[
\int_E e^{i\ip x\xi}\,\dd\nu(x)=\int_\R e^{it\ip e\xi}\,\dd\gauss1(t)\int_We^{i\ip w{P\xi}}\,\dd\gauss W(w)
=e^{-\ip e\xi^2/2}\,e^{-\nrm{P\xi}^2/2}.
\]
The orthogonal projection of $\xi$ onto $\R e$ is $\ip e\xi e$, of norm $\abs{\ip e\xi}$, so
$\nrm\xi^2=\ip e\xi^2+\nrm{P\xi}^2$ by Pythagoras, and the right side is $e^{-\nrm\xi^2/2}$. Hence
$\nu=\gauss E$.

(b) By (a), $\int_Ef\,\dd\gauss E=\int_{\R\times W}f(te+w)\,\dd(\gauss1\otimes\gauss W)(t,w)$, and
the integrability of $f$ for $\gauss E$ is that of $(t,w)\mapsto f(te+w)$ for
$\gauss1\otimes\gauss W$. Fubini's theorem in the two orders gives the two iterated integrals.
\end{proof}

\begin{lemma}\label{lem:linear}
Let $v\in E$.
\begin{enumerate}[label=(\alph*)]
\item The image of $\gauss E$ under $x\mapsto\ip vx$ is the image of $\gauss1$ under
  $t\mapsto\nrm vt$.
\item For every real normed space $F$ and every strongly measurable $\psi\colon\R\to F$,
  \[
  \int_E\psi(\ip vx)\,\dd\gauss E(x)=\int_\R\psi(\nrm vt)\,\dd\gauss1(t),
  \]
  and $x\mapsto\psi(\ip vx)$ is $\gauss E$-integrable if and only if $t\mapsto\psi(\nrm vt)$ is
  $\gauss1$-integrable.
\item For every measurable $s\subseteq\R$,
  $\gauss E(\{x\in E : \ip vx\in s\})=\gauss1(\{t\in\R : \nrm vt\in s\})$.
\item If $v\ne0$, then $\gauss E(\{x\in E : \ip vx=0\})=0$ and
  $\gauss E(\{x\in E : 0\le\ip vx\})=1/2$.
\item Let $\iota$ be a countable set and $(v_j)_{j\in\iota}$ a family of nonzero vectors of $E$.
  Then for $\gauss E$-almost every $x$, $\ip{v_j}x\ne0$ for every $j\in\iota$.
\item The image of $\gauss E$ under $x\mapsto-x$ is $\gauss E$.
\item For all $a,b,e\in E$ and $k\in\N$, the functions $x\mapsto\ip ex^k$, $x\mapsto\ip ax$,
  $x\mapsto\ip ax\ip bx$ and $x\mapsto\nrm x^2$ are $\gauss E$-integrable.
\item If $\nrm e=1$, then $\int_E\max(\ip ex,0)\,\dd\gauss E(x)=\varphi(0)$. For every $v\in E$,
  $\int_E\abs{\ip vx}\,\dd\gauss E(x)=\nrm v/\kap$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The map $x\mapsto\ip vx$ is a continuous linear functional on $E$, of norm $\nrm v$. The image
of the Gaussian measure $\gauss E$ under a continuous linear functional $L$ is the Gaussian
measure on $\R$ with mean $\int L\,\dd\gauss E$ and variance $\int L^2\,\dd\gauss E-(\int
L\,\dd\gauss E)^2$; for the standard Gaussian measure the mean is $0$ and the variance is the
squared norm of $L$, here $\nrm v^2$. The centred Gaussian measure on $\R$ of variance $\nrm v^2$ is
the image of $\gauss1$ under $t\mapsto\nrm vt$.

(b) Both sides of the identity are integrals of $\psi$ against image measures: the left side
against the image of $\gauss E$ under $x\mapsto\ip vx$, the right side against the image of
$\gauss1$ under $t\mapsto\nrm vt$. These measures are equal by (a). The same transfer through the
two image measures gives the equivalence of integrability.

(c) Evaluate the equality of measures of (a) at $s$.

(d) By (c) with $s=\{0\}$, the first set has the measure $\gauss1(\{t : \nrm vt=0\})=\gauss1(\{0\})
=0$, since $\nrm v\ne0$ and $\gauss1$ has no atoms. By (c) with $s=[0,\infty)$, the second set has
the measure $\gauss1(\{t : \nrm vt\ge0\})=\gauss1([0,\infty))=\tail(0)=1/2$ (\cref{lem:phi}(h),(g)).

(e) By (d) each set $\{x : \ip{v_j}x=0\}$ is $\gauss E$-null, and a countable union of null sets is
null.

(f) The standard Gaussian measure is invariant under every linear isometry of $E$ onto itself, in
particular under $x\mapsto-x$.

(g) Under $\gauss1$ the identity of $\R$ has finite moments of every order, so $t\mapsto t^k$ is
$\gauss1$-integrable, and so is $t\mapsto(\nrm et)^k=\nrm e^kt^k$; by (b) with
$\psi(t)=t^k$, $x\mapsto\ip ex^k$ is $\gauss E$-integrable. The case $k=1$ is the integrability of
$\ip a\cdot$. For $u,w\in\R$, $0\le(\abs u-\abs w)^2$ gives $\abs{uw}\le u^2+w^2$, so
$\abs{\ip ax\ip bx}\le\ip ax^2+\ip bx^2$, an integrable bound, and $\ip ax\ip bx$ is continuous in
$x$. Finally, the identity map of $E$ has a finite second moment under $\gauss E$, which is the
integrability of $\nrm x^2$.

(h) By (b) with $\psi(t)=\max(t,0)$ and $\nrm e=1$, the first integral is
$\int_\R\max(t,0)\,\dd\gauss1(t)=\varphi(0)$ (\cref{lem:averages}(a)). By (b) with $\psi(t)=\abs t$, the
second integral is $\int_\R\nrm v\abs t\,\dd\gauss1(t)=\nrm v\int_\R\abs t\,\dd\gauss1(t)=\nrm v/\kap$
(\cref{lem:averages}(c)).
\end{proof}

\subsection{The stretch map}\label{sec:gaussian-stretch}

The stretch $\stm a$ of \cref{def:stretch} is the linear map that multiplies the direction of $a$
by $\sqrt{1+\nrm a^2}$ and fixes the orthogonal complement of $a$. Throughout, $V$ is a
finite-dimensional real inner product space.

\begin{lemma}\label{lem:stretch}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $a\in V$. If $a\ne0$, then $1+\stsc a\nrm a^2=\sqrt{1+\nrm a^2}$. For all $x,y\in V$,
  \[
  \stm ax=x+\stsc a\ip ax\,a,\qquad\ip{\stm ax}y=\ip x{\stm ay},\qquad
  \stm aa=\sqrt{1+\nrm a^2}\,a,\qquad\ip a{\stm ax}=\sqrt{1+\nrm a^2}\,\ip ax .
  \]
  If $a\ne0$, $t\in\R$ and $w\in V$ with $\ip aw=0$, then, with $e=\nrm a^{-1}a$,
  $\stm a(te+w)=(\sqrt{1+\nrm a^2}\,t)e+w$. The map $\stm a$ is injective.
\item For every real normed space $F$, every $f\colon\R\to F$ and every $s>0$,
  \[
  \int_\R e^{-(s^2-1)t^2/2}f(st)\,\dd\gauss1(t)=s^{-1}\int_\R f\,\dd\gauss1 .
  \]
\item If $\rho,u\colon V\to\R$ are measurable with $0\le\rho(x)\le1$ and $\abs{u(x)}\le1$ for every
  $x$, then $\rho u$ is $\gauss V$-integrable. Let $T\colon V\to V$ be measurable, let
  $\rho\colon V\to\R$ be measurable with $0\le\rho(x)\le1$ for every $x$, and let $c\ge0$. Assume that
  $\int_V\rho(x)\ind A(Tx)\,\dd\gauss V(x)=c\,\gauss V(A)$ for every measurable $A\subseteq V$.
  Then for every real normed space $F$ and every strongly measurable $g\colon V\to F$,
  \[
  \int_V\rho(x)g(Tx)\,\dd\gauss V(x)=c\int_Vg\,\dd\gauss V .
  \]
\item Let $a\in V$. For every measurable $A\subseteq V$,
  \[
  \int_Ve^{-\ip ax^2/2}\ind A(\stm ax)\,\dd\gauss V(x)=\bigl(\sqrt{1+\nrm a^2}\bigr)^{-1}\gauss V(A),
  \]
  and for every real normed space $F$ and every strongly measurable $g\colon V\to F$,
  \[
  \int_Ve^{-\ip ax^2/2}g(\stm ax)\,\dd\gauss V(x)=\bigl(\sqrt{1+\nrm a^2}\bigr)^{-1}\int_Vg\,\dd\gauss V .
  \]
\item Let $a\in V$, let $A\subseteq V$ be closed, and let $f\colon V\to\R$ be measurable. Then
  \[
  \int_{\stm a(A)}f\,\dd\gauss V=\sqrt{1+\nrm a^2}\int_Ae^{-\ip ax^2/2}f(\stm ax)\,\dd\gauss V(x).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $a\ne0$, then $\stsc a\nrm a^2=\sqrt{1+\nrm a^2}-1$ by \cref{def:stretch}. The formula for
$\stm ax$ is the definition. Self-adjointness:
$\ip{\stm ax}y=\ip xy+\stsc a\ip ax\ip ay$, which is symmetric in $x$ and $y$. For $a=0$ both sides
of $\stm aa=\sqrt{1+\nrm a^2}\,a$ are $0$; for $a\ne0$,
$\stm aa=a+\stsc a\nrm a^2a=(1+\stsc a\nrm a^2)a$. Then
$\ip a{\stm ax}=\ip{\stm aa}x=\sqrt{1+\nrm a^2}\,\ip ax$. For the splitting, $\ip a{te+w}=t\nrm a$,
so
\[
\stm a(te+w)=te+w+\stsc a\,t\nrm a\,a=te+w+\stsc a\nrm a^2\,te=(1+\stsc a\nrm a^2)te+w .
\]
If $\stm ax=\stm ay$, the inner product with $a$ gives
$\sqrt{1+\nrm a^2}\ip ax=\sqrt{1+\nrm a^2}\ip ay$, hence $\ip ax=\ip ay$ because the square root is
positive, and then the formula for $\stm a$ gives $x=y$. Since $V$ is finite-dimensional, the
injective linear map $\stm a$ is bijective and its inverse is continuous; this is the linear
homeomorphism of \cref{def:stretch}.

(b) By the density of $\gauss1$ (\cref{lem:phi}(c)) the two sides are
$\int_\R\varphi(t)e^{-(s^2-1)t^2/2}f(st)\,\dd t$ and $s^{-1}\int_\R\varphi(r)f(r)\,\dd r$. Since
$-t^2/2-(s^2-1)t^2/2=-(st)^2/2$, we have $\varphi(t)e^{-(s^2-1)t^2/2}=\varphi(st)$, and the linear
change of variables $r=st$ on $\R$ gives
$\int_\R\varphi(st)f(st)\,\dd t=\abs{s^{-1}}\int_\R\varphi(r)f(r)\,\dd r$, with $\abs{s^{-1}}=s^{-1}$.

(c) The function $\rho u$ is measurable and bounded by $1$, hence integrable for the probability
measure $\gauss V$. For $u=\ind A\circ T$ we have $\abs u\le1$, so $\rho\,(\ind A\circ T)$ is
integrable.
Let $\nu$ be the measure with density $\rho$ with respect to $\gauss V$, and $T_*\nu$ its image
under $T$. For measurable $A$,
\[
T_*\nu(A)=\int_{T^{-1}(A)}\rho\,\dd\gauss V=\int_V\rho(x)\ind A(Tx)\,\dd\gauss V(x)=c\,\gauss V(A),
\]
so $T_*\nu=c\,\gauss V$. Integrating $g$ against both sides, and using
$\int g\,\dd T_*\nu=\int g\circ T\,\dd\nu=\int\rho\,(g\circ T)\,\dd\gauss V$ and
$\int g\,\dd(c\gauss V)=c\int g\,\dd\gauss V$, gives the claim; no integrability of $g$ is needed,
since the two measures are equal.

(d) If $a=0$, then $\stsc0=0$, $\stm0x=x$ and $e^{-\ip0x^2/2}=1$, and both sides of the first
identity equal $\gauss V(A)$. Let $a\ne0$, put $s=\sqrt{1+\nrm a^2}>0$, so that $s^2-1=\nrm a^2$,
and $e=\nrm a^{-1}a$, a unit vector; let $W=\orth e$. The integrand $e^{-\ip ax^2/2}\ind A(\stm ax)$
is measurable with values in $[0,1]$, hence integrable, and $\ind A$ is integrable. Split both
$\int_Ve^{-\ip ax^2/2}\ind A(\stm ax)\,\dd\gauss V(x)$ and $\gauss V(A)=\int_V\ind A\,\dd\gauss V$
along $e$ by \cref{lem:split}(b), with the integral over $t$ inside. For $w\in W$ we have
$\ip ew=0$, hence $\ip aw=0$, $\ip a{te+w}=t\nrm a$, and $\stm a(te+w)=(st)e+w$ by (a). So the inner
integral of the left side is
\[
\int_\R e^{-(s^2-1)t^2/2}\ind A((st)e+w)\,\dd\gauss1(t)=s^{-1}\int_\R\ind A(re+w)\,\dd\gauss1(r)
\]
by (b) with $f(r)=\ind A(re+w)$. Integrating over $w$ gives $s^{-1}\gauss V(A)$ by the splitting
of $\gauss V(A)$. The second identity follows from (c) with $T=\stm a$, which is continuous,
$\rho(x)=e^{-\ip ax^2/2}\in(0,1]$ and $c=(\sqrt{1+\nrm a^2})^{-1}\ge0$, the hypothesis of (c) being
the first identity.

(e) The set $\stm a(A)$ is the image of a closed set under the linear homeomorphism $\stm a$, hence
closed and measurable. Apply (d) to $g=\ind{\stm a(A)}f$, which is measurable. Since $\stm a$ is
injective by (a), $\ind{\stm a(A)}(\stm ax)=\ind A(x)$ for every $x$, so
\[
\int_Ae^{-\ip ax^2/2}f(\stm ax)\,\dd\gauss V(x)
=\bigl(\sqrt{1+\nrm a^2}\bigr)^{-1}\int_{\stm a(A)}f\,\dd\gauss V,
\]
and multiplication by $\sqrt{1+\nrm a^2}$ gives the claim.
\end{proof}

\subsection{The second moment on a cone}\label{sec:gaussian-radial}

\begin{lemma}\label{lem:radial}
Let $V$ be a finite-dimensional real inner product space and let $F\subseteq V$ be a measurable set
with $tx\in F$ for every $x\in F$ and every $t>0$. Then
\[
\int_F\nrm x^2\,\dd\gauss V(x)=\dim(V)\,\gauss V(F).
\]
\end{lemma}

\begin{proof}
For $s\in\R$ and $x$ in a real inner product space put
\[
\chi_s(x)=e^{-(s^2-1)\nrm x^2/2}.
\]
Then $\chi_s(x)>0$, $x\mapsto\chi_s(x)$ is measurable, and $\chi_s\le1$ if $s\ge1$, since then
$s^2-1\ge0$. Hence, for $s\ge1$ and every measurable $u\colon V\to\R$ with $\abs u\le1$, the function
$\chi_su$ is $\gauss V$-integrable by \cref{lem:stretch}(c).

\emph{Step 1.} For every $n\in\N$, every finite-dimensional real inner product space $V$ with
$\dim V=n$, every $s\ge1$ and every measurable $A\subseteq V$,
\[
\int_V\chi_s(x)\ind A(sx)\,\dd\gauss V(x)=s^{-n}\,\gauss V(A).
\]
We argue by induction on $n$, for all $V$ at once. If $n=0$, then $V=\{0\}$, $\chi_s(0)=1$ and
$s\cdot0=0$, so the integrand is $\ind A(0)=\ind A(x)$ for every $x\in V$ and both sides equal
$\gauss V(A)$. Let $\dim V=n+1$. Then $V\ne\{0\}$; choose a unit vector $e\in V$ and put
$W=\orth e$, so that $\dim W=n$. For $w\in W$ put
$J(w)=\int_\R\ind A(re+w)\,\dd\gauss1(r)$; as a partial integral of the measurable function
$(r,w)\mapsto\ind A(re+w)$ on $\R\times W$, $J$ is strongly measurable. Split the left side along $e$ by \cref{lem:split}(b), with the integral over $t$ inside; the
integrand is integrable by the remark above. For $w\in W$ we have $\ip ew=0$, so
$\nrm{te+w}^2=t^2+\nrm w^2$, $\chi_s(te+w)=\chi_s(w)e^{-(s^2-1)t^2/2}$ and $s(te+w)=(st)e+sw$
with $sw\in W$. By \cref{lem:stretch}(b) with $f(r)=\ind A(re+sw)$, the inner integral is
\[
\int_\R\chi_s(te+w)\ind A(s(te+w))\,\dd\gauss1(t)
=\chi_s(w)\int_\R e^{-(s^2-1)t^2/2}\ind A((st)e+sw)\,\dd\gauss1(t)=\chi_s(w)\,s^{-1}J(sw).
\]
The induction hypothesis, applied to $W$, states that
$\int_W\chi_s(w)\ind B(sw)\,\dd\gauss W(w)=s^{-n}\gauss W(B)$ for every measurable $B\subseteq W$.
This is the hypothesis of \cref{lem:stretch}(c) on $W$ with $T(w)=sw$, $\rho=\chi_s$ (with values
in $[0,1]$) and $c=s^{-n}$, so
\[
\int_W\chi_s(w)J(sw)\,\dd\gauss W(w)=s^{-n}\int_WJ\,\dd\gauss W .
\]
Finally $\int_WJ\,\dd\gauss W=\int_V\ind A\,\dd\gauss V=\gauss V(A)$ by \cref{lem:split}(b), and
$s^{-1}s^{-n}=s^{-(n+1)}$.

\emph{Step 2.} Three facts on limits. The function $x\mapsto\nrm x^2$ is $\gauss V$-integrable
(\cref{lem:linear}(g)). For every $x$, the function $s\mapsto\chi_s(x)$ has derivative
$-\nrm x^2$ at $s=1$, by the chain rule and $\chi_1(x)=1$. If $u\colon\R\to\R$ has derivative $d$
at $1$ and $u(1)=1$, then $(1-u(s))/(s-1)\to-d$ as $s\to1$ with $s>1$; this is the
difference-quotient characterisation of the derivative, restricted to the right of $1$.

\emph{Step 3.} Let $n=\dim V$. For $s>0$ and $x\in V$ we have $sx\in F$ if and only if $x\in F$, by
the hypothesis on $F$ applied with $t=s$ and with $t=s^{-1}$. Hence for $s\ge1$,
the identity of Step 1 with $A=F$ reads $\int_V\chi_s\ind F\,\dd\gauss V=s^{-n}\gauss V(F)$, and
for $s>1$,
\[
\int_F\frac{1-\chi_s(x)}{s-1}\,\dd\gauss V(x)
=(s-1)^{-1}\Bigl(\gauss V(F)-\int_V\chi_s\ind F\,\dd\gauss V\Bigr)
=\frac{1-s^{-n}}{s-1}\,\gauss V(F).
\]
Let $s\to1$ with $s>1$. On the left, the integrand tends to $\nrm x^2$ for every $x$ by Step 2. For
$1<s<2$ and $x\in F$ put $z=(s^2-1)\nrm x^2/2\ge0$; then $1-z\le e^{-z}\le1$, so
\[
0\le\frac{1-e^{-z}}{s-1}\le\frac z{s-1}=\frac{(s+1)\nrm x^2}2\le\frac32\nrm x^2,
\]
an integrable bound by Step 2. By dominated convergence the left side tends to
$\int_F\nrm x^2\,\dd\gauss V$. On the right, $s\mapsto(s^{-1})^n$ has derivative $-n$ at $1$ and
value $1$ there, so by Step 2 the right side tends to $n\,\gauss V(F)$. The two limits are equal.
\end{proof}

\subsection{Section masses}\label{sec:gaussian-sections}

\begin{lemma}\label{lem:sections}
Let $C\subseteq E$.
\begin{enumerate}[label=(\alph*)]
\item For all $e\in E$ and $t\in\R$, $0\le\smass Ce(t)\le1$.
\item If $C$ is convex and closed, then for every $e\in E$ the function $\smass Ce$ is log-concave
  on $\R$.
\item Let $C$ be closed, let $e\in E$ with $\nrm e=1$, and let $\psi\colon\R\to\R$ be such that
  $x\mapsto\psi(\ip ex)$ is $\gauss E$-integrable. Then
  \[
  \int_C\psi(\ip ex)\,\dd\gauss E(x)=\int_\R\varphi(t)\psi(t)\smass Ce(t)\,\dd t .
  \]
  In particular, for every $k\in\N$,
  \[
  \int_C\ip ey^k\,\dd\gauss E(y)=\int_\R t^k\varphi(t)\smass Ce(t)\,\dd t
  \qquad\text{and}\qquad\gauss E(C)=\int_\R\varphi(t)\smass Ce(t)\,\dd t .
  \]
\item Let $Y$ be a real inner product space and let $K\subseteq Y$ be convex with $ty\in K$ for all
  $y\in K$ and $t\ge0$. Then $x+y\in K$ for all $x,y\in K$. If $C$ is convex with $ty\in C$ for all
  $y\in C$ and $t\ge0$, and $e\in C$, then $\smass Ce$ is nondecreasing.
\item If $\nrm e=1$ and $\ip ey\ge0$ for every $y\in C$, then $\smass Ce(t)=0$ for every $t<0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\smass Ce(t)$ is the value of the probability measure $\gauss{\orth e}$ on a set.

(b) Put $W=\orth e$, $n=\dim W$, let $b_0,\dots,b_{n-1}$ be the orthonormal basis of $W$ fixed in
\cref{def:gaussian}, and define the continuous linear map $A\colon\R\times\R^n\to E$ by
$A(t,y)=te+\sum_{i\in\nset n}y_ib_i$. The function $F=\ind C\circ A$ is measurable, because $C$ is
closed; it is log-concave on $\R\times\R^n$ by \cref{lem:lc-closure}(c) and (e), because $C$ is
convex and $A$ is linear; and $F\le1$. By \cref{prop:marginal} with $X=\R$, $k=n$ and the bound
$1$, the function $t\mapsto\int_{\R^n}F(t,y)\,\dd\gauss1^{\otimes n}(y)$ is log-concave on $\R$. Its
value at $t$ is $\gauss1^{\otimes n}(\{y : A(t,y)\in C\})$, the set being closed. By
\cref{def:gaussian}, $\gauss W$ is the image of $\gauss1^{\otimes n}$ under
$y\mapsto\sum_iy_ib_i$, so this value is $\gauss W(\{w\in W : te+w\in C\})=\smass Ce(t)$.

(c) The function $\ind C\cdot\psi(\ip e\cdot)$ is $\gauss E$-integrable, since $C$ is closed, hence
measurable. Split $\int_C\psi(\ip ex)\,\dd\gauss E(x)=\int_E\ind C(x)\psi(\ip ex)\,\dd\gauss E(x)$
along $e$ by \cref{lem:split}(b), with the integral over $\orth e$ inside, and write the outer
integral against $\gauss1$ with the density $\varphi$ (\cref{lem:phi}(c)). For $w\in\orth e$,
$\ip e{te+w}=t\nrm e^2+\ip ew=t$, so the inner integrand is $\psi(t)\ind C(te+w)$ and the inner
integral is $\psi(t)\gauss{\orth e}(\{w : te+w\in C\})=\psi(t)\smass Ce(t)$. For the moments, the
function $x\mapsto\ip ex^k$ is $\gauss E$-integrable (\cref{lem:linear}(g)), and $\psi(t)=t^k$
gives the first identity; $k=0$ gives the second.

(d) For $x,y\in K$, $\frac12x+\frac12y\in K$ by convexity, and $x+y=2(\frac12x+\frac12y)\in K$.
For the monotonicity let $t\le t'$ and $w\in\orth e$ with $te+w\in C$. Then $(t'-t)e\in C$, and
$t'e+w=(te+w)+(t'-t)e\in C$ by the first statement. Hence
$\{w : te+w\in C\}\subseteq\{w : t'e+w\in C\}$, and $\smass Ce(t)\le\smass Ce(t')$.

(e) If $t<0$ and $te+w\in C$ for some $w\in\orth e$, then
$0\le\ip e{te+w}=t\nrm e^2+\ip ew=t<0$, which is impossible. So the set
$\{w\in\orth e : te+w\in C\}$ is empty and $\smass Ce(t)=0$.
\end{proof}

\subsection{The first moment lies in the dual cone}\label{sec:gaussian-dual}

\begin{lemma}\label{lem:dual-moment}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $g\colon\R\to\R$ be such that $t\mapsto t\varphi(t)g(t)$ is integrable on $\R$. Then
  $t\mapsto-t\varphi(t)g(-t)$ is integrable on $(0,\infty)$ and
  \[
  \int_\R t\varphi(t)g(t)\,\dd t=\int_{(0,\infty)}\bigl(-t\varphi(t)g(-t)+t\varphi(t)g(t)\bigr)\dd t .
  \]
\item If $g\colon\R\to\R$ is nondecreasing with $0\le g(t)\le1$ for every $t$, then
  $\int_\R t\varphi(t)g(t)\,\dd t\ge0$.
\item Let $F\subseteq E$ be a closed convex cone and $y_0\in F$. Then $\ip{y_0}{\mom F}\ge0$, where
  $\mom F=\int_Fy\,\dd\gauss E(y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The reflection $t\mapsto-t$ preserves Lebesgue measure and $\varphi(-t)=\varphi(t)$
(\cref{lem:phi}(b)); it carries the integrable function $t\varphi(t)g(t)$ on $(-\infty,0]$ to
$-t\varphi(t)g(-t)$ on $[0,\infty)$, so the latter is integrable on $(0,\infty)$ and
\[
\int_{(-\infty,0]}t\varphi(t)g(t)\,\dd t=\int_{(0,\infty)}-t\varphi(t)g(-t)\,\dd t .
\]
Add $\int_{(0,\infty)}t\varphi(t)g(t)\,\dd t$ to both sides; the left side becomes
$\int_\R t\varphi(t)g(t)\,\dd t$.

(b) A nondecreasing function is measurable, so $t\mapsto t\varphi(t)g(t)$ is integrable by
\cref{lem:lc-moments}(a). By (a) the integral is
$\int_{(0,\infty)}t\varphi(t)\bigl(g(t)-g(-t)\bigr)\dd t$, and for $t>0$ the integrand is
nonnegative, since $t\varphi(t)\ge0$ and $g(-t)\le g(t)$.

(c) If $y_0=0$ there is nothing to prove. Otherwise put $e=\nrm{y_0}^{-1}y_0$, a unit vector, which
lies in $F$ because $F$ is a cone; then $y_0=\nrm{y_0}e$. The identity of $E$ is
$\gauss E$-integrable, since it is continuous and $\nrm y\le1+\nrm y^2$ with $y\mapsto\nrm y^2$
integrable (\cref{lem:linear}(g)); so the inner product with $e$ commutes with the integral over
$F$, and
\[
\ip{y_0}{\mom F}=\nrm{y_0}\int_F\ip ey\,\dd\gauss E(y)=\nrm{y_0}\int_\R t\varphi(t)\smass Fe(t)\,\dd t
\]
by \cref{lem:sections}(c) with $\psi(t)=t$, the function $\ip e\cdot$ being integrable
(\cref{lem:linear}(g)). The function $\smass Fe$ is nondecreasing by \cref{lem:sections}(d), since
$e\in F$, and takes values in $[0,1]$ by \cref{lem:sections}(a). By (b) the last integral is
nonnegative.
\end{proof}

\section{A one-dimensional ratio}\label{sec:ratio}


This section studies the function $\mdr$ of \cref{def:ratio}. For $0<c\le\kap$ the number
$\mdr(c)$ compares two deficits of the Mills ratio: the average deficit
$\kap-\Exp\,\mills((c/\kap)\abs Z)$ and the deficit $\kap-\mills(c)$ at the point $c$. We show
that $\mdr$ is largest at $c=\kap$ on the interval $(0,\kap]$ (\cref{prop:ratio-monotone}) and
that $\mdr(\kap)<1/1.482$ (\cref{prop:ratio-value}). Both statements enter the proof of
\cref{prop:comparison-notmem} in the last step, where they turn a moment inequality of the
cone into the comparison inequality of \cref{thm:mills-comparison}.

Throughout the section we write $U(z)=\abs z/\kap$ for $z\in\R$, so that
$\mse(s)=\Exp[1-e^{-sU(Z)}]$ and $\mae(r)=\Exp[U(Z)e^{r(1-U(Z))}]$.

\begin{proposition}\label{prop:ratio-monotone}
For every $c\in\R$ with $0<c\le\kap$,
\[
\mdr(c)\le\mdr(\kap).
\]
\end{proposition}

\begin{proof}
The proof has six steps. Steps 1 to 3 concern the functions $\mae$ and $\mse$, Step 4 writes
$\mdr(c)$ as a quotient of two integrals over $(0,\infty)$, Step 5 records an integrability
criterion, and Step 6 compares the quotients at $c$ and at $\kap$ with \cref{lem:mlr}.

Step 1: $\mae$ is nondecreasing on $[0,\infty)$. Let $0\le r\le r'$ and write $U=U(z)$
for a fixed $z\in\R$, so $U\ge0$. For $s\ge0$ we have $s(1-U)\le s$, hence
$0\le Ue^{s(1-U)}\le Ue^s$; since $z\mapsto\abs z$ is $\gauss1$-integrable
(\cref{lem:averages}(c)) and $z\mapsto Ue^{s(1-U)}$ is continuous, the function
$z\mapsto U(z)e^{s(1-U(z))}$ is $\gauss1$-integrable for every $s\ge0$. We claim the pointwise
inequality
\[
U(1-U)(r'-r)\le Ue^{r'(1-U)}-Ue^{r(1-U)}.
\]
From $1+x\le e^x$ with $x=(r'-r)(1-U)$ we get
$e^{r(1-U)}\bigl((r'-r)(1-U)+1\bigr)\le e^{r(1-U)}e^{(r'-r)(1-U)}=e^{r'(1-U)}$. Next,
$(1-U)(r'-r)\le e^{r(1-U)}(1-U)(r'-r)$: if $U\le1$, then $r(1-U)\ge0$, so $e^{r(1-U)}\ge1$, and
$(1-U)(r'-r)\ge0$; if $U\ge1$, then $r(1-U)\le0$, so $e^{r(1-U)}\le1$, and
$(1-U)(r'-r)\le0$. Multiplying both inequalities by $U\ge0$ and adding them gives the claimed
inequality. Further, $U(1-U)=\kap^{-1}\abs z-\kap^{-2}z^2$ because
$\abs z^2=z^2$, so by \cref{lem:averages}(c) ($\Exp\abs Z=1/\kap$, and $z\mapsto\abs z$ and
$z\mapsto z^2$ are $\gauss1$-integrable) and \cref{lem:phi}(c),(f) ($\int t^2\varphi(t)\,\dd t=1$),
\[
\Exp\bigl[U(Z)(1-U(Z))\bigr]=\kap^{-1}\cdot\kap^{-1}-\kap^{-2}\cdot1=0 .
\]
Integrating the pointwise inequality against $\gauss1$ (both sides are integrable) gives
$(r'-r)\cdot0\le\mae(r')-\mae(r)$, that is $\mae(r)\le\mae(r')$.

Step 2: for every $s\ge0$,
$\mse(s)=\int_0^se^{-r}\mae(r)\,\dd r$; moreover $0\le\mse(s)\le1$ for $s\ge0$, and $\mse$ is
measurable. Fix $z$ and $U=U(z)$. The function $r\mapsto-e^{-rU}$ has derivative
$Ue^{-rU}=e^{-r}\cdot Ue^{r(1-U)}$, since $e^{-r}e^{r(1-U)}=e^{-rU}$; the derivative is
continuous, and the fundamental theorem of calculus gives
\[
1-e^{-sU}=\int_0^se^{-r}\,Ue^{r(1-U)}\,\dd r .
\]
Integrating over $z$ against $\gauss1$ and exchanging the two integrals gives the formula, by
the definitions of $\mse$ and $\mae$. The exchange is Fubini's theorem on
$\gauss1\otimes\mathrm{Leb}|_{(0,s]}$: for $r\in(0,s]$ the integrand equals $Ue^{-rU}$ and lies
in $[0,U]$, and $(z,r)\mapsto U(z)$ is integrable for this finite product measure. For $s\ge0$
and every $z$ we have $sU(z)\ge0$, so $0\le1-e^{-sU(z)}\le1$; integrating against the
probability measure $\gauss1$ gives $0\le\mse(s)\le1$. Finally
$(s,z)\mapsto1-e^{-sU(z)}$ is jointly continuous, and an integral in one variable of a jointly
strongly measurable function is measurable in the other, so $\mse$ is measurable.

Step 3: the function $D(s)=\mse(s)/(1-e^{-s})$ is nondecreasing on $(0,\infty)$. Put
$\tau(t)=1-e^{-t}$. By the fundamental theorem of calculus, $\tau(t)=\int_0^te^{-r}\,\dd r$ for
$t\ge0$, and $\tau(t)>0$ for $t>0$. For $0\le a,b$ the function $r\mapsto e^{-r}\mae(r)$ is
integrable on the interval between $a$ and $b$, as the product of a monotone function there
(Step 1) and a continuous function. Let $0<s\le s'$. Since $\mae(r)\le\mae(s)$ for
$r\in[0,s]$ (Step 1), Step 2 gives
\[
\mse(s)=\int_0^se^{-r}\mae(r)\,\dd r\le\mae(s)\int_0^se^{-r}\,\dd r=\mae(s)\tau(s).
\]
Splitting $\int_0^{s'}=\int_0^s+\int_s^{s'}$ and using $\mae(r)\ge\mae(s)$ for $r\in[s,s']$,
\[
\mse(s')=\mse(s)+\int_s^{s'}e^{-r}\mae(r)\,\dd r\ge\mse(s)+\mae(s)\bigl(\tau(s')-\tau(s)\bigr).
\]
Since $\tau(s)\le\tau(s')$, $\tau(s)>0$ and $\mae(s)\tau(s)\ge\mse(s)$, these two inequalities give
\[
\mse(s')\tau(s)\ge\mse(s)\tau(s)+\mae(s)\tau(s)\bigl(\tau(s')-\tau(s)\bigr)
\ge\mse(s)\tau(s)+\mse(s)\bigl(\tau(s')-\tau(s)\bigr)=\mse(s)\tau(s'),
\]
which is $D(s)\le D(s')$ because $\tau(s),\tau(s')>0$.

Step 4: for every $c>0$,
\[
\mdr(c)=\frac{\int_{(0,\infty)}e^{-(s/c)^2/2}\,\mse(s)\,\dd s}
{\int_{(0,\infty)}e^{-(s/c)^2/2}\,(1-e^{-s})\,\dd s}.
\]
First, for every function $F\colon\R\to\R$ and $c>0$, the substitution $s=cu$ on $(0,\infty)$
gives
\[
\int_{(0,\infty)}e^{-u^2/2}F(cu)\,\dd u=c^{-1}\int_{(0,\infty)}e^{-(s/c)^2/2}F(s)\,\dd s,
\]
with no integrability hypothesis, since a linear change of variables maps non-integrable
functions to non-integrable functions. Next we show
\[
\kap-\Exp\,\mills\bigl((c/\kap)\abs Z\bigr)=\int_{(0,\infty)}e^{-u^2/2}\,\mse(cu)\,\dd u .
\]
The function $z\mapsto\mills((c/\kap)\abs z)$ is measurable, since $\mills$ is nonincreasing,
and takes values in $(0,\kap]$ by \cref{lem:mills}(b) ($\mills>0$, and $\mills\le\kap$ on
$[0,\infty)$); hence it is $\gauss1$-integrable and
$\kap-\Exp\,\mills((c/\kap)\abs Z)=\Exp[\kap-\mills((c/\kap)\abs Z)]$. By \cref{lem:mills}(e),
$\kap-\mills(t)=\int_{(0,\infty)}e^{-u^2/2}(1-e^{-tu})\,\dd u$ for every $t\in\R$; insert this
with $t=(c/\kap)\abs z$. The function
$(z,u)\mapsto e^{-u^2/2}(1-e^{-(c/\kap)\abs zu})$ is continuous, and on
$\R\times(0,\infty)$ it lies in $[0,e^{-u^2/2}]$, which is integrable for
$\gauss1\otimes\mathrm{Leb}|_{(0,\infty)}$ (\cref{lem:phi}(d)). Fubini's theorem exchanges the
integrals, and since $(c/\kap)\abs zu=(cu)\abs z/\kap$, the inner integral over $z$ equals
$\mse(cu)$. This proves the displayed identity. The denominator of $\mdr(c)$ is
$\kap-\mills(c)=\int_{(0,\infty)}e^{-u^2/2}(1-e^{-cu})\,\dd u$ by \cref{lem:mills}(e). Applying
the substitution formula with $F=\mse$ to the numerator and with $F(s)=1-e^{-s}$ to the
denominator, both acquire the factor $c^{-1}\ne0$, which cancels; this is
the formula of Step 4.

Step 5: if $c>0$ and $F\colon\R\to\R$ is measurable with $0\le F(s)\le1$ for all $s>0$,
then $s\mapsto e^{-(s/c)^2/2}F(s)$ is integrable on $(0,\infty)$. On $(0,\infty)$ the function
is measurable and bounded in absolute value by $e^{-(s/c)^2/2}=\exp(-s^2/(2c^2))$, which is
integrable on $\R$.

Step 6: conclusion. Let $0<c\le\kap$ and put, for $s\in\R$,
\[
f(s)=e^{-(s/c)^2/2}(1-e^{-s}),\qquad
r(s)=\exp\Bigl(\frac{s^2}{2}\Bigl(\frac1{c^2}-\frac1{\kap^2}\Bigr)\Bigr),
\]
and let $D$ be the function of Step 3. Then, for every $s$,
$r(s)f(s)=e^{-(s/\kap)^2/2}(1-e^{-s})$, and for $s>0$, where $1-e^{-s}>0$,
\[
D(s)f(s)=e^{-(s/c)^2/2}\mse(s),\qquad D(s)r(s)f(s)=e^{-(s/\kap)^2/2}\mse(s).
\]
We apply \cref{lem:mlr} on the measurable set $I=(0,\infty)$ to the functions $f$, $r$, $D$.
Its hypotheses hold: $f\ge0$ on $I$; $r$ is nondecreasing on $I$, because $c\le\kap$ gives
$1/\kap^2\le1/c^2$, and $0<s\le s'$ gives $s^2\le s'^2$; $D$ is nondecreasing on $I$ by Step 3;
the four functions $f$, $rf$, $Df$, $Drf$ coincide on $I$ with functions of the form of Step 5
(with the parameter $c$ or $\kap$, and $F=\mse$ or $F(s)=1-e^{-s}$, using Step 2 for $\mse$),
hence are integrable on $I$; and $\int_If>0$, $\int_Irf>0$, because the integrands are
integrable and strictly positive on $I$, and $I$ has positive Lebesgue measure. \Cref{lem:mlr} gives
\[
\frac{\int_ID f}{\int_If}\le\frac{\int_IDrf}{\int_Irf}.
\]
By the identities above and the formula of Step 4 at $c$ and at $\kap$, the left side is
$\mdr(c)$ and the right side is $\mdr(\kap)$.
\end{proof}

The value at $\kap$ is bounded with the numerical bounds of \cref{lem:constants}(d) and (f) and the bound $\pi<3.141593$.

\begin{proposition}\label{prop:ratio-value}
$\mdr(\kap)<1/1.482$.
\end{proposition}

\begin{proof}
At $c=\kap$ we have $(c/\kap)\abs z=\abs z$, and $\Exp\,\mills(\abs Z)=1/\kap$ by
\cref{lem:averages}(d), so
\[
\mdr(\kap)=\frac{\kap-1/\kap}{\kap-\mills(\kap)} .
\]
By \cref{lem:constants}(d) and (f), $1.253314<\kap<1.253315$ and $\mills(\kap)<0.578$; in particular
$\kap-\mills(\kap)>0$. Hence the claim is equivalent to
$1.482(\kap-1/\kap)<\kap-\mills(\kap)$. Since $\kap-\mills(\kap)>\kap-0.578$, it suffices that
$1.482\kap-1.482/\kap\le\kap-0.578$, and after multiplication by $\kap>0$ this reads
\[
0.482\,\kap^2+0.578\,\kap-1.482\le0 .
\]
Now $\kap^2=\pi/2$ and $\pi<3.141593$, so $\kap^2<1.5707965$, and $\kap<1.253315$; therefore
\[
0.482\,\kap^2+0.578\,\kap<0.482\cdot1.5707965+0.578\cdot1.253315=1.481539983<1.482 .
\]
This proves the strict inequality.
\end{proof}

\section{The Mills comparison}\label{sec:comparison}


This section proves the comparison inequality for the Mills ratio on a closed convex cone,
\cref{thm:mills-comparison}. Let $F$ be a closed convex cone in $H$ of positive Gaussian mass
and $v\in H$ a vector with $\ip vy\ge0$ on $F$ that satisfies the first-order condition
$\int_F(\ip vy-c)\ip zy\,\dd\gauss H(y)=0$ for every $z\in H$. The theorem compares the
average of $\mills(\ip vy)$ over $F$ with the average of $\mills((c/\kap)\abs Z)$. The proof
splits into the case $v\in F$ (\cref{sec:comparison-mem}), which is reduced to a
one-dimensional comparison for the section mass in the direction of $v$, and the case
$v\notin F$ (\cref{sec:comparison-notmem}), which combines a lower bound for the norm of the
first moment, a second-moment bound in the direction of the first moment, Jensen's inequality
for a size-biased law and the numerical bounds of \cref{sec:ratio}. The theorem is applied in
\cref{sec:proofA}, to the normal cones of a polyhedral cone, in the proof of
\cref{prop:vertex}.

The first-order condition says that on $F$ the function $y\mapsto\ip vy-c$ is orthogonal, in
$L^2$ of $\gauss H$ restricted to $F$, to every linear function $y\mapsto\ip zy$. The two cases
differ in what is known about the section masses in the direction $e=\nrm v^{-1}v$. If $v\in F$,
then $e\in F$, the section mass $\smass Fe$ is nondecreasing (\cref{lem:sections}(d)), and the
problem reduces to the line: the condition for $z=v$ alone is the moment identity of
\cref{prop:comparison-1d}, which compares the law with density proportional to
$\varphi\,\smass Fe$ with a scaled half-normal law. If $v\notin F$, \cref{lem:sections}(d) is not
available for $e$, and the argument uses the condition for all $z$: separation gives a second
direction orthogonal to $v$ that is nonnegative on $F$, and the section mass in the direction of
the first moment of $F$ enters through its log-concavity, the bound by $1$ and its vanishing on $(-\infty,0)$, but not through monotonicity.

Throughout the section $H$ is a finite-dimensional real inner product space with its Borel
$\sigma$-algebra (\cref{sec:conventions}), $\gauss H$ is its standard Gaussian measure, and
section masses $\smass Fe$ are those of \cref{def:gaussian}. For a closed set $F\subseteq H$ we
have $\gauss H(F)\in[0,1]$, and we use $\gauss H(F)$ as a real number.

\subsection{The one-dimensional comparison and the case \texorpdfstring{$v\in F$}{v in F}}\label{sec:comparison-mem}

\begin{proposition}\label{prop:comparison-1d}
Let $g\colon\R\to\R$ be log-concave on $\R$ and nondecreasing, with $g(t)\le1$ for every
$t\in\R$ and $g(t)=0$ for every $t<0$. Let $L,c\in\R$ with $L>0$ and $c>0$, and suppose that
$\int\varphi(t)g(t)\,\dd t>0$ and
\[
L\int t^2\varphi(t)g(t)\,\dd t=c\int t\,\varphi(t)g(t)\,\dd t .
\]
Then
\[
\int\varphi(t)\,\mills(Lt)\,g(t)\,\dd t\le\Bigl(\int\varphi(t)g(t)\,\dd t\Bigr)\cdot
\Exp\,\mills\bigl((c/\kap)\abs Z\bigr).
\]
\end{proposition}

\begin{proof}
All integrals without a domain are over $\R$ with respect to Lebesgue measure. Since $g$ is
log-concave on $\R$, $g\ge0$; since $g$ is monotone, it is measurable. Put
\[
M_0=\int\varphi g,\qquad M_1=\int t\varphi(t)g(t)\,\dd t,\qquad
M_2=\int t^2\varphi(t)g(t)\,\dd t .
\]
By \cref{lem:lc-moments}(a) and (d), the functions $t\mapsto t^n\varphi(t)g(t)$, $n\in\N$, are
integrable and $M_1>0$, and by \cref{lem:lc-moments}(b), because $g=0$ on $(-\infty,0)$, $\int f(t)\varphi(t)g(t)\,\dd t=
\int_{(0,\infty)}f(t)\varphi(t)g(t)\,\dd t$ for every $f\colon\R\to\R$. We use this to write
$M_0$, $M_1$, $M_2$ and the left side of the claim as integrals over $(0,\infty)$. By
\cref{lem:phi}(b), $\varphi(0)>0$ and $\sqrt{2\pi}\,\varphi(0)=1$; as $\sqrt{2\pi}=2\kap$
(\cref{lem:phi}(a)), this is
$2\kap\varphi(0)=1$.

Step 1: $\kap\le M_2/M_1$. Apply \cref{lem:mlr} on $I=(0,\infty)$ to the weight
$t\mapsto t\varphi(t)$, which is nonnegative on $I$, the ratio $g$, nondecreasing, and the
function $t\mapsto t$, nondecreasing. The four functions $t\varphi(t)$, $g(t)t\varphi(t)$,
$t\cdot t\varphi(t)$ and $t\,g(t)\,t\varphi(t)$ are integrable on $I$ (\cref{lem:phi}(d) and the
integrability above), $\int_It\varphi(t)\,\dd t=\varphi(0)>0$ (\cref{lem:phi}(f),(b)), and
$\int_Ig(t)t\varphi(t)\,\dd t=M_1>0$. \Cref{lem:mlr} gives
\[
\frac{\int_It^2\varphi(t)\,\dd t}{\int_It\varphi(t)\,\dd t}\le\frac{M_2}{M_1}.
\]
By \cref{lem:phi}(f),(g), $\int_It^2\varphi(t)\,\dd t=0\cdot\varphi(0)+\tail(0)=1/2$, so the left side
is $(1/2)/\varphi(0)=\kap$, by $2\kap\varphi(0)=1$.

Step 2: the reference law. The hypothesis $LM_2=cM_1$ with $M_1>0$ and $L>0$ gives
$M_2/M_1=c/L$. Put $a=\kap L/c$. Then $a>0$, and $a\le1$ because Step 1 gives $\kap\le c/L$,
that is $\kap L\le c$; hence $1-a^2\ge0$. Put $\rho_0(t)=2a\varphi(at)$ for $t\in\R$, so
$\rho_0>0$. For every $\chi\colon\R\to\R$ the substitution $u=at$ gives
\[
\int_{(0,\infty)}\chi(at)\,2a\varphi(at)\,\dd t=2\int_{(0,\infty)}\chi(u)\varphi(u)\,\dd u .
\]
With $\chi=1$, $\chi(u)=a^{-1}u$ and $\chi(u)=a^{-2}u^2$, and \cref{lem:phi}(f),(g)
($\int_{(0,\infty)}\varphi=1/2$, $\int_{(0,\infty)}u\varphi(u)\,\dd u=\varphi(0)$,
$\int_{(0,\infty)}u^2\varphi(u)\,\dd u=1/2$), this gives
\[
\int_{(0,\infty)}\rho_0=1,\qquad\int_{(0,\infty)}t\rho_0(t)\,\dd t=\frac{2\varphi(0)}a,\qquad
\int_{(0,\infty)}t^2\rho_0(t)\,\dd t=\frac1{a^2}.
\]
The functions $t\mapsto t^k\varphi(at)$, $k\in\N$, are integrable on $\R$, being
$a^{-k}$ times $(at)^k\varphi(at)$ and $u\mapsto u^k\varphi(u)$ being integrable
(\cref{lem:phi}(d)); so $t^k\rho_0(t)$ is integrable on $(0,\infty)$ for every $k$. Put
$\mu_0=2\varphi(0)/a>0$. Finally, for all $t\in\R$,
\[
e^{-(1-a^2)t^2/2}\,\varphi(at)=\varphi(t),
\]
because $-(1-a^2)t^2/2-a^2t^2/2=-t^2/2$, and the function $t\mapsto e^{-(1-a^2)t^2/2}$ is
log-concave on $\R$ by \cref{lem:lc-closure}(h), since $1-a^2\ge0$.

Step 3: $\mu_0\le M_1/M_0$. On $I=(0,\infty)$ put
\[
\rho(t)=\frac{t\rho_0(t)}{\mu_0},\qquad
q(t)=\frac{\mu_0}{2aM_1}\,e^{-(1-a^2)t^2/2}g(t).
\]
By the identity of Step 2, $q(t)\rho(t)=t\varphi(t)g(t)/M_1$ for every $t$. The function $q$
is log-concave on $I$: it is a nonnegative constant times the product of two functions that
are log-concave on $\R$, restricted to $I$ (\cref{lem:lc-closure}(a), (f) and (b)). Further $\rho>0$ on $I$,
and $\eta(t)=t^{-1}$ is convex on $I$. We apply \cref{lem:lc-comparison} on the interval $I$
with these $\rho$, $q$ and the convex function $\eta$. Integrability: $\rho$, $t\rho$ and
$\eta\rho=\rho_0/\mu_0$ are integrable on $I$ by Step 2, and $q\rho$, $tq\rho$ and $\eta q\rho$ coincide on $I$ with
$t\varphi g/M_1$, $t^2\varphi g/M_1$ and $\varphi g/M_1$, which are integrable. Masses:
$\int_Iq\rho=M_1/M_1=1$ and $\int_I\rho=\mu_0/\mu_0=1$. Means, the first alternative of
\cref{lem:lc-comparison}: $\int_Itq\rho=M_2/M_1=c/L$, and
\[
\int_It\rho(t)\,\dd t=\frac{1/a^2}{\mu_0}=\frac1{2a\varphi(0)}=\frac{c}{2\kap L\varphi(0)}
=\frac cL ,
\]
using $2\kap\varphi(0)=1$. \Cref{lem:lc-comparison} gives $\int_I\eta q\rho\le\int_I\eta\rho$, that is
$M_0/M_1\le1/\mu_0$, since $\int_I\rho_0=1$. As $M_0$, $M_1$, $\mu_0$ are positive, this is
$\mu_0\le M_1/M_0$.

Step 4: comparison of the Mills averages. On $I=(0,\infty)$ put
$q_2(t)=(2aM_0)^{-1}e^{-(1-a^2)t^2/2}g(t)$, so that $q_2(t)\rho_0(t)=\varphi(t)g(t)/M_0$ by
Step 2, and $q_2$ is log-concave on $I$ as in Step 3. Let $\zeta(t)=\mills(Lt)$. By
\cref{lem:mills}(d) and (b), $\mills$ is convex and nonincreasing on $\R$; since $L>0$, $\zeta$ is convex and
nonincreasing on $I$. It is measurable, and $\abs{\zeta(t)}\le\kap$ for $t>0$, because
$0<\mills\le\kap$ on $[0,\infty)$ (\cref{lem:mills}(b)). Hence $\zeta f$ is integrable on $I$ for every
measurable $f$ integrable on $I$; this gives the integrability of $\zeta\rho_0$ and of
$\zeta q_2\rho_0=\zeta\varphi g/M_0$, and $\rho_0$, $t\rho_0$, $q_2\rho_0=\varphi g/M_0$ and
$tq_2\rho_0=t\varphi g/M_0$ are integrable on $I$ by Step 2 and the integrability above. The
masses are $\int_Iq_2\rho_0=M_0/M_0=1=\int_I\rho_0$. For the second alternative of
\cref{lem:lc-comparison}: $\int_It\rho_0=\mu_0\le M_1/M_0=\int_Itq_2\rho_0$ by Step 3, and $\zeta$
is nonincreasing on $I$. \Cref{lem:lc-comparison} gives
\[
\int_{(0,\infty)}\mills(Lt)\,\frac{\varphi(t)g(t)}{M_0}\,\dd t\le
\int_{(0,\infty)}\mills(Lt)\,\rho_0(t)\,\dd t .
\]
The right side equals $\Exp\,\mills((c/\kap)\abs Z)$. Indeed, by \cref{lem:phi}(c),
$\Exp\,\mills((c/\kap)\abs Z)=\int\varphi(z)\mills((c/\kap)\abs z)\,\dd z$, and the integrand is
even (\cref{lem:phi}(b)), so by \cref{lem:phi}(i) this is $2\int_{(0,\infty)}\varphi(z)\mills((c/\kap)z)\,\dd z$; the substitution of
Step 2 with $\chi(u)=\mills((c/\kap)u)$ turns it into
$\int_{(0,\infty)}\mills((c/\kap)at)\,2a\varphi(at)\,\dd t$, and $(c/\kap)a=L$.

Conclusion. Since $g=0$ on $(-\infty,0)$,
\[
\int\varphi(t)\mills(Lt)g(t)\,\dd t=\int_{(0,\infty)}\mills(Lt)\varphi(t)g(t)\,\dd t
=M_0\int_{(0,\infty)}\mills(Lt)\,\frac{\varphi(t)g(t)}{M_0}\,\dd t,
\]
and multiplying the inequality of Step 4 by $M_0>0$ gives the claim.
\end{proof}

\begin{proposition}\label{prop:comparison-mem}
Let $F$ be a closed convex cone in $H$, let $v\in H$ and $c\in\R$ with $c>0$, and suppose that
$\gauss H(F)>0$, that $\ip vy\ge0$ for every $y\in F$, that $v\ne0$, that $v\in F$, and that
\[
\int_F(\ip vy-c)\ip vy\,\dd\gauss H(y)=0 .
\]
Then
\[
\int_F\mills(\ip vy)\,\dd\gauss H(y)\le\gauss H(F)\cdot\Exp\,\mills\bigl((c/\kap)\abs Z\bigr).
\]
\end{proposition}

\begin{proof}
Put $L=\nrm v>0$ and $e=L^{-1}v$. Then $\nrm e=1$, $v=Le$ and $\ip vy=L\ip ey$ for every
$y\in H$. Since $F$ is a cone and $L^{-1}\ge0$, $e\in F$; since $\ip vy\ge0$ on $F$ and $L>0$,
also $\ip ey\ge0$ on $F$. Let $g=\smass Fe$. By \cref{lem:sections}(c), applied to the closed set
$F$ and the unit vector $e$,
\[
\gauss H(F)=\int\varphi g,\qquad
\int_F\ip ey^k\,\dd\gauss H(y)=\int t^k\varphi(t)g(t)\,\dd t\quad(k\in\N),
\]
so $\int\varphi g>0$. The functions $y\mapsto\ip ey$ and $y\mapsto\ip ey^2$ are
$\gauss H$-integrable (\cref{lem:linear}(g)), so expanding $(\ip vy-c)\ip vy=L^2\ip ey^2-cL\ip ey$
the hypothesis becomes
\[
0=L^2\int t^2\varphi g-cL\int t\varphi g=L\Bigl(L\int t^2\varphi g-c\int t\varphi g\Bigr),
\]
and since $L\ne0$, $L\int t^2\varphi g=c\int t\varphi g$.

Next we express the left side of the claim through $g$. The function
$\psi(t)=\mills(L\max(t,0))$ is measurable ($\mills$ is monotone) and takes values in
$(0,\kap]$ (\cref{lem:mills}(b)), so $x\mapsto\psi(\ip ex)$ is $\gauss H$-integrable. Since
$\ip ey\ge0$ on $F$, $\mills(\ip vy)=\psi(\ip ey)$ for $y\in F$. By \cref{lem:sections}(c), applied
to $\psi$,
\[
\int_F\mills(\ip vy)\,\dd\gauss H(y)=\int_F\psi(\ip ey)\,\dd\gauss H(y)
=\int\varphi(t)\,\psi(t)\,g(t)\,\dd t=\int\varphi(t)\,\mills(Lt)\,g(t)\,\dd t,
\]
where the last equality holds pointwise: for $t<0$ both integrands vanish because $g(t)=0$, and
for $t\ge0$, $\max(t,0)=t$.

Finally, $g$ satisfies the hypotheses of \cref{prop:comparison-1d}: it is log-concave on $\R$
because $F$ is closed and convex (\cref{lem:sections}(b)), nondecreasing because $F$ is a convex
cone and $e\in F$ (\cref{lem:sections}(d)), bounded by $1$ (\cref{lem:sections}(a)), and zero on
$(-\infty,0)$ because $\nrm e=1$ and $\ip ey\ge0$ on $F$ (\cref{lem:sections}(e)). With $L>0$, $c>0$, $\int\varphi g>0$ and the moment identity above,
\cref{prop:comparison-1d} gives
\[
\int\varphi(t)\mills(Lt)g(t)\,\dd t\le\Bigl(\int\varphi g\Bigr)\cdot
\Exp\,\mills\bigl((c/\kap)\abs Z\bigr),
\]
and $\int\varphi g=\gauss H(F)$.
\end{proof}

\subsection{The case \texorpdfstring{$v\notin F$}{v not in F}}\label{sec:comparison-notmem}

When $v\notin F$, the separation of $v$ from $F$ produces a second direction that is
nonnegative on $F$, and the next lemma converts two such orthogonal directions into a lower
bound for the norm of the first moment.

The numbers $0.482$ and $1.482$ in the proof of \cref{prop:comparison-notmem} arise as follows.
\Cref{lem:lc-truncated}(c) bounds the second moment of the section mass in the direction of the
first moment by $\beta^2(1+l)M_0$, for every $l$ with $\tmean(l)=1$. Since $\tmean(0)=1/\kap<1$
and $\tmean(0.482)>1$ (\cref{lem:truncated}(e), \cref{lem:constants}(d) and (g)), and $\tmean$ is
continuous (\cref{lem:truncated}(a)), the intermediate value theorem gives such an $l$ in $[0,0.482]$, so that $1+l\le1.482$. Together with the first-order condition, the
Cauchy--Schwarz inequality and a size-biased Jensen inequality, this proves the comparison as soon
as $1.482\,\mdr(c)\le1$, and \cref{prop:ratio-monotone,prop:ratio-value} give
$\mdr(c)\le\mdr(\kap)<1/1.482$ for $0<c<\kap$. The two numerical inputs, $\tmean(0.482)>1$ and
$\mdr(\kap)<1/1.482$, are the bounds of \cref{lem:constants}(g) and
\cref{prop:ratio-value}.

\begin{lemma}\label{lem:two-directions}
Let $F$ be a closed convex cone in $H$ with $\gauss H(F)>0$, and let $e_1,e_2\in H$ satisfy
$\nrm{e_1}=1$, $\nrm{e_2}=1$, $\ip{e_1}{e_2}=0$, and $\ip{e_1}y\ge0$ and $\ip{e_2}y\ge0$ for
every $y\in F$. Then
\[
\gauss H(F)\le\Bigl\lVert\int_Fy\,\dd\gauss H(y)\Bigr\rVert .
\]
\end{lemma}

\begin{proof}
Put $M_0=\gauss H(F)>0$ and $b=\int_Fy\,\dd\gauss H(y)$. The set $F$ is closed, hence
measurable, and $tx\in F$ for $x\in F$ and $t>0$, so \cref{lem:radial} gives
$\int_F\nrm y^2\,\dd\gauss H(y)=\dim(H)\,M_0$. The identity map is $\gauss H$-integrable, since it is continuous and $\nrm y\le1+\nrm y^2$ with
$y\mapsto\nrm y^2$ integrable (\cref{lem:linear}(g)), so
$\int_F\ip xy\,\dd\gauss H(y)=\ip xb$ for every $x\in H$. For every unit vector $x$,
\cref{lem:sections}(c) gives
\[
M_0=\int\varphi\,\smass Fx,\qquad \ip xb=\int t\varphi(t)\smass Fx(t)\,\dd t,\qquad
\int_F\ip xy^2\,\dd\gauss H(y)=\int t^2\varphi(t)\smass Fx(t)\,\dd t,
\]
and $\smass Fx$ is log-concave on $\R$ and bounded by $1$ (\cref{lem:sections}(b),(a)). Since $\int\varphi\,\smass Fx=M_0>0$,
\cref{lem:lc-moments}(c) gives, for every unit vector $x$,
\[
M_0\int_F\ip xy^2\,\dd\gauss H(y)\le\ip xb^2+M_0^2,
\]
and, if moreover $\ip xy\ge0$ for every $y\in F$, so that $\smass Fx=0$ on $(-\infty,0)$ by
\cref{lem:sections}(e), \cref{lem:lc-moments}(d) gives
\[
M_0\int_F\ip xy^2\,\dd\gauss H(y)\le2\ip xb^2 .
\]
The vectors $e_1$ and $e_2$ are distinct, since $\ip{e_1}{e_1}=1\ne0=\ip{e_1}{e_2}$, so
$\{e_1,e_2\}$ is an orthonormal set. Extend it to an orthonormal basis $u$ of $H$, a finite set
with $\#u=\dim H$ elements, containing $e_1$ and $e_2$. By Parseval's identity,
$\sum_{x\in u}\ip xy^2=\nrm y^2$ for every $y\in H$. Each $y\mapsto\ip xy^2$ is
$\gauss H$-integrable (\cref{lem:linear}(g)), so
\[
\sum_{x\in u}\int_F\ip xy^2\,\dd\gauss H(y)=\int_F\nrm y^2\,\dd\gauss H(y)=\#u\,M_0 .
\]
Let $u'=u\setminus\{e_1,e_2\}$, so that $\#u'+2=\#u$. Multiplying by $M_0$ and using the
first bound for $x\in u'$ and the second for $x\in\{e_1,e_2\}$,
\[
\#u\,M_0^2\le\sum_{x\in u'}\ip xb^2+\#u'\,M_0^2+2\ip{e_1}b^2+2\ip{e_2}b^2 .
\]
Since $\#u-\#u'=2$, this is
$2M_0^2\le\sum_{x\in u'}\ip xb^2+2(\ip{e_1}b^2+\ip{e_2}b^2)$. By Parseval's identity,
$\nrm b^2=\sum_{x\in u'}\ip xb^2+\ip{e_1}b^2+\ip{e_2}b^2$, and
$\sum_{x\in u'}\ip xb^2\ge0$; hence $2M_0^2\le2\nrm b^2$, that is $M_0^2\le\nrm b^2$. As
$M_0\ge0$ and $\nrm b\ge0$, $M_0\le\nrm b$.
\end{proof}

\begin{proposition}\label{prop:comparison-notmem}
Let $F$ be a closed convex cone in $H$, let $v\in H$ and $c\in\R$ with $0<c<\kap$, and suppose
that $\gauss H(F)>0$, that $\ip vy\ge0$ for every $y\in F$, that
$\gauss H(\{y\in F:\ip vy=0\})=0$, that $v\notin F$, and that
\[
\int_F(\ip vy-c)\ip zy\,\dd\gauss H(y)=0\qquad\text{for every }z\in H .
\]
Then
\[
\int_F\mills(\ip vy)\,\dd\gauss H(y)\le\gauss H(F)\cdot\Exp\,\mills\bigl((c/\kap)\abs Z\bigr).
\]
\end{proposition}

\begin{proof}
The set $F$ is closed, hence measurable. Put $M_0=\gauss H(F)>0$ and
$b=\int_Fy\,\dd\gauss H(y)$; as in the proof of \cref{lem:two-directions},
$\int_F\ip zy\,\dd\gauss H(y)=\ip zb$ for every $z\in H$.

Step 1: $v\ne0$, and $0\in F$. It is not the case that $\ip vy=0$ for every $y\in F$:
otherwise $\{y\in F:\ip vy=0\}=F$, whose measure is $M_0>0$, against the hypothesis. In
particular $v\ne0$. Put $e=\nrm v^{-1}v$; then $\nrm e=1$ and $\ip ey\ge0$ for $y\in F$. Since
$\gauss H(F)\ne0$, $F$ has a point $y_0$, and $0=0\cdot y_0\in F$.

Step 2: $M_0\le\nrm b$. By \cref{lem:polyhedral}(a), applied to the closed convex cone $F$,
which contains $0$, and to $v\notin F$, there is $w\in H$ with $\nrm w=1$, $\ip wv<0$ and
$\ip wy\ge0$ for every $y\in F$. Put $r=\ip wv/\nrm v^2<0$ and $w'=w-rv$. Then
$\ip v{w'}=\ip wv-r\nrm v^2=0$, and for $y\in F$,
$\ip{w'}y=\ip wy+(-r)\ip vy\ge0$. Moreover $w'\ne0$: if $w=rv$, then for every $y\in F$,
$0\le\ip wy=r\ip vy$ with $r<0$ and $\ip vy\ge0$, so $\ip vy=0$ for every $y\in F$, which Step 1
excludes. Put $e_2=\nrm{w'}^{-1}w'$. Then $\nrm{e_2}=1$, $\ip{e_2}y\ge0$ for $y\in F$, and
$\ip e{e_2}=0$. \Cref{lem:two-directions}, applied to $e$ and $e_2$, gives $M_0\le\nrm b$.

Step 3: the direction of the first moment. By Step 2, $\nrm b\ge M_0>0$. Put
$\beta=\nrm b/M_0$, so $\beta\ge1$ and $\nrm b=\beta M_0$, and $\hat e=\nrm b^{-1}b$, so
$\nrm{\hat e}=1$ and $\ip{\hat e}b=\nrm b$. For every $y\in F$, $\ip yb\ge0$ by
\cref{lem:dual-moment}(c), hence $\ip{\hat e}y\ge0$. Let $g=\smass F{\hat e}$. By
\cref{lem:sections}(c),
\[
\int\varphi g=M_0,\qquad
\int t\varphi(t)g(t)\,\dd t=\int_F\ip{\hat e}y\,\dd\gauss H(y)=\ip{\hat e}b=\nrm b=\beta M_0 .
\]

Step 4: the second moment in the direction $\hat e$. By \cref{lem:truncated}(e) and (a),
$\tmean(0)=1/\kap$ and $\tmean$ is continuous; by \cref{lem:constants}(d), $\kap>1.253314>1$, so
$\tmean(0)\le1$, and $\tmean(0.482)>1$ by \cref{lem:constants}(g). By the intermediate value theorem there is
$l\in[0,0.482]$ with $\tmean(l)=1$. The function $g$ is log-concave on $\R$, bounded by $1$, and
zero on $(-\infty,0)$ because $\ip{\hat e}y\ge0$ on $F$ (\cref{lem:sections}(b), (a) and (e)). By
\cref{lem:lc-truncated}(c), with the mass $M_0>0$, the given $\beta\ge1$ and $l$, and
\cref{lem:sections}(c),
\[
\int_F\ip{\hat e}y^2\,\dd\gauss H(y)=\int t^2\varphi(t)g(t)\,\dd t\le\beta^2(1+l)M_0 .
\]

Step 5: consequences of the first-order condition. For $z\in H$ the functions
$y\mapsto\ip vy\ip zy$ and $y\mapsto\ip zy$ are $\gauss H$-integrable (\cref{lem:linear}(g)), so the
hypothesis gives
\[
\int_F\ip vy\ip zy\,\dd\gauss H(y)=c\int_F\ip zy\,\dd\gauss H(y)=c\ip zb\qquad(z\in H).
\]
With $z=v$ and $z=\hat e$:
\[
\int_F\ip vy^2\,\dd\gauss H(y)=c\ip vb,\qquad
\int_F\ip vy\ip{\hat e}y\,\dd\gauss H(y)=c\nrm b .
\]
Also $\ip vb=\int_F\ip vy\,\dd\gauss H(y)\ge0$, since the integrand is nonnegative on $F$.

Step 6: $cM_0\le(1+l)\ip vb$. We use the Cauchy--Schwarz inequality in the following
form: for a measure $\nu$ and real functions $f_1,f_2$ such that $f_1^2$, $f_2^2$ and $f_1f_2$
are $\nu$-integrable,
$(\int f_1f_2\,\dd\nu)^2\le\int f_1^2\,\dd\nu\int f_2^2\,\dd\nu$. To prove it, put
$A=\int f_1^2$, $B=\int f_1f_2$, $C=\int f_2^2$, so $A\ge0$. If $A=0$, then $f_1^2=0$
$\nu$-almost everywhere, so $f_1f_2=0$ almost everywhere and $B=0$. If $A>0$, expanding gives
\[
0\le\int(Af_2-Bf_1)^2\,\dd\nu=A^2C-2AB^2+AB^2=A(AC-B^2),
\]
so $B^2\le AC$. Apply this to
$\nu=\gauss H|_F$, $f_1(y)=\ip vy$ and $f_2(y)=\ip{\hat e}y$; the three functions are
integrable by \cref{lem:linear}(g). With Steps 4 and 5 and $c\ip vb\ge0$,
\[
(c\nrm b)^2\le c\ip vb\int_F\ip{\hat e}y^2\,\dd\gauss H(y)\le c\ip vb\,\beta^2(1+l)M_0 .
\]
Substituting $\nrm b=\beta M_0$ gives $c^2\beta^2M_0^2\le c\beta^2M_0\,(1+l)\ip vb$, and dividing
by $c\beta^2M_0>0$ gives $cM_0\le(1+l)\ip vb$.

Step 7: a size-biased Jensen inequality. Put $T(y)=\ip vy$ and $\nu=\gauss H|_F$. For
$\gauss H$-almost every $y$, if $y\in F$ then $\ip vy\ne0$, because
$\gauss H(\{y\in F:\ip vy=0\})=0$; together with $\ip vy\ge0$ on $F$ this gives $T>0$
$\nu$-almost everywhere. The functions $T$ and $T^2$ are $\nu$-integrable (\cref{lem:linear}(g)).
Let $\psi(t)=(\kap-\mills(t))/t$; it is convex on $(0,\infty)$ by \cref{lem:mills-deficit}(c). The
function $y\mapsto\mills(\max(\ip vy,0))$ is measurable and takes values in $(0,\kap]$
(\cref{lem:mills}(b)), hence is $\gauss H$-integrable; $\nu$-almost everywhere $T>0$, and there
$T\psi(T)=\kap-\mills(T)=\kap-\mills(\max(T,0))$, so $T\psi(T)$ is $\nu$-integrable. By Step 5,
$\int T^2\,\dd\nu=c\ip vb=c\int T\,\dd\nu$. \Cref{lem:jensen}(b), applied to $\nu$, $T$, $\psi$
and $c>0$, gives $\psi(c)\int T\,\dd\nu\le\int T\psi(T)\,\dd\nu$. Here $\int T\,\dd\nu=\ip vb$,
and, using $\max(\ip vy,0)=\ip vy$ for $y\in F$,
\[
\int T\psi(T)\,\dd\nu=\int_F\bigl(\kap-\mills(\ip vy)\bigr)\,\dd\gauss H(y)
=\kap M_0-\int_F\mills(\ip vy)\,\dd\gauss H(y).
\]
Hence
\[
\frac{\kap-\mills(c)}c\,\ip vb\le\kap M_0-\int_F\mills(\ip vy)\,\dd\gauss H(y).
\]

Step 8: conclusion. Since $0<c<\kap$, \cref{prop:ratio-monotone,prop:ratio-value} give
$\mdr(c)\le\mdr(\kap)<1/1.482$. Put $D=\kap-\mills(c)$; $D>0$ because $\mills(c)<\kap$ for
$c>0$ (\cref{lem:mills}(e)). By the definition of $\mdr$,
$\mdr(c)\,D=\kap-\Exp\,\mills((c/\kap)\abs Z)$, and therefore, as $D>0$ and $M_0>0$,
\[
\bigl(\kap-\Exp\,\mills((c/\kap)\abs Z)\bigr)M_0=\mdr(c)\,D\,M_0\le\frac1{1.482}\,D\,M_0 .
\]
By Step 6, and since $1+l\le1.482$ (Step 4) and $\ip vb\ge0$ (Step 5),
\[
D\,M_0=\frac Dc\,(cM_0)\le\frac Dc\,(1+l)\ip vb\le\frac Dc\cdot1.482\,\ip vb ,
\]
using $D/c\ge0$. Combining the last two displays with Step 7,
\[
\bigl(\kap-\Exp\,\mills((c/\kap)\abs Z)\bigr)M_0\le\frac Dc\,\ip vb
\le\kap M_0-\int_F\mills(\ip vy)\,\dd\gauss H(y),
\]
which rearranges to
$\int_F\mills(\ip vy)\,\dd\gauss H(y)\le M_0\,\Exp\,\mills((c/\kap)\abs Z)$.
\end{proof}

\subsection{The comparison theorem}\label{sec:comparison-theorem}

\begin{theorem}\label{thm:mills-comparison}
Let $F$ be a closed convex cone in $H$, let $v\in H$ and $c\in\R$ with $0<c<\kap$, and suppose
that $\gauss H(F)>0$, that $\ip vy\ge0$ for every $y\in F$, that
$\gauss H(\{y\in F:\ip vy=0\})=0$, and that
\[
\int_F(\ip vy-c)\ip zy\,\dd\gauss H(y)=0\qquad\text{for every }z\in H .
\]
Then
\[
\int_F\mills(\ip vy)\,\dd\gauss H(y)\le\gauss H(F)\cdot\Exp\,\mills\bigl((c/\kap)\abs Z\bigr).
\]
\end{theorem}

\begin{proof}
First $v\ne0$: for $v=0$ the set $\{y\in F:\ip vy=0\}$ is $F$, whose measure is
$\gauss H(F)>0$, against the hypothesis. If $v\in F$, \cref{prop:comparison-mem} applies, with
the first-order condition for $z=v$ and with $c>0$. If $v\notin F$,
\cref{prop:comparison-notmem} applies.
\end{proof}

\begin{corollary}\label{cor:mills-nonzero}
Let $F$ be a closed convex cone in $H$ with $\gauss H(F)>0$, let $v\in H$ and let $c\in\R$ with
$0<c<\kap$.
\begin{enumerate}[label=(\alph*)]
\item $\gauss H(\{y\in F:\ip vy=0\})=0$ if and only if $v\ne0$.
\item If $\ip vy\ge0$ for every $y\in F$, $v\ne0$, and
$\int_F(\ip vy-c)\ip zy\,\dd\gauss H(y)=0$ for every $z\in H$, then
\[
\int_F\mills(\ip vy)\,\dd\gauss H(y)\le\gauss H(F)\cdot\Exp\,\mills\bigl((c/\kap)\abs Z\bigr).
\]
\end{enumerate}
\end{corollary}

\begin{proof}
(a) If $v=0$, the set is $F$, of measure $\gauss H(F)>0$. If $v\ne0$, the set is contained in
$\{y\in H:\ip vy=0\}$, which is $\gauss H$-null by \cref{lem:linear}(d).
(b) By (a) the hypotheses of \cref{thm:mills-comparison} hold.
\end{proof}

\section{Polyhedral cones and the first variation}\label{sec:variation}


This section collects the tools of the variational proof of Theorem~A that is carried out in
\cref{sec:proofA}. \Cref{sec:variation-apriori} gives the a priori bounds $\mass K\le1/2$ for sets $K$
contained in a half-space $\{x:\ip vx\ge0\}$ with $v\ne0$, whose boundary hyperplane passes
through the origin, and $\nrm{\smom K}\le1$ for measurable $K$, and the equivalence of the sine form $\sin(\pi\mass K)\le\nrm{\smom K}$ with
the arcsine form $\pi\mass K\le\arcsin\nrm{\smom K}$; it then computes the mass and the first
moment of the planar sector, which is clause~(ii) of Theorem~A. \Cref{sec:variation-polyhedral}
reduces the inequality for closed convex cones to the statement $\PB E$ about polyhedral cones
with unit normals. \Cref{sec:variation-support} develops the calculus of the support function of
a finite family of points under the motion of one of its points, and the decomposition of a
Gaussian integral over the normal cones of the family. \Cref{sec:variation-epigraph} treats the
polyhedral cones $\epi na$ whose normals $n-a_j$ share the component $n$, that is, epigraph cones
of support functions over the orthogonal complement of a unit vector $n$, expresses their mass and first moment as integrals over that complement, and
differentiates both when one generating point moves. These derivatives give the first-order
condition of \cref{lem:first-order}; the decomposition over normal cones is used in
\cref{prop:no-minimiser} and in \cref{prop:upper}.

Throughout, $E$ is a finite-dimensional real inner product space with its Borel
$\sigma$-algebra (\cref{sec:conventions}). The identity map of $E$ is $\gauss E$-integrable,
since a Gaussian measure has a finite first moment; hence so are $x\mapsto\ip ex$ for every
$e\in E$ and $x\mapsto\ind K(x)\,x$ for every measurable $K\subseteq E$, and the same holds for the
standard Gaussian measure of every subspace of $E$.

\subsection{A priori bounds and the planar sector}\label{sec:variation-apriori}

\begin{lemma}[A priori bounds and the arcsine form]\label{lem:apriori}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $K\subseteq E$ and $v\in E$ with $v\ne0$ and $K\subseteq\{x\in E:\ip vx\ge0\}$. Then
$\mass K\le1/2$.
\item Let $K\subseteq E$ be measurable. Then $\ip e{\smom K}\le1$ for every $e\in E$ with
$\nrm e=1$, and $\nrm{\smom K}\le1$.
\item Let $p,m\in\R$ with $0\le p\le1/2$ and $0\le m\le1$. Then $\sin(\pi p)\le m$ if and only if
$\pi p\le\arcsin m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By monotonicity of the (outer) measure $\gauss E$ and \cref{lem:linear}(d),
$\gauss E(K)\le\gauss E(\{x:\ip vx\ge0\})=1/2$, since $v\ne0$. Passing to real numbers gives
$\mass K\le1/2$.

(b) Let $\nrm e=1$. The functions $x\mapsto\ip ex$ and $x\mapsto\max(\ip ex,0)$ are
$\gauss E$-integrable, and so is $\ind K(x)\ip ex$ because $K$ is measurable. Since the inner
product with $e$ commutes with the integral of the integrable map $x\mapsto\ind K(x)x$,
\[
\ip e{\smom K}=\sqrt{2\pi}\int_K\ip ex\,\dd\gauss E(x)
=\sqrt{2\pi}\int\ind K(x)\ip ex\,\dd\gauss E(x).
\]
Pointwise $\ind K(x)\ip ex\le\max(\ip ex,0)$: for $x\in K$ the left side is $\ip ex$, and for
$x\notin K$ it is $0$. By monotonicity of the integral and \cref{lem:linear}(h),
\[
\int\ind K(x)\ip ex\,\dd\gauss E(x)\le\int\max(\ip ex,0)\,\dd\gauss E(x)=\varphi(0)
=\frac1{\sqrt{2\pi}} .
\]
Multiplying by $\sqrt{2\pi}>0$ gives $\ip e{\smom K}\le\sqrt{2\pi}\,(\sqrt{2\pi})^{-1}=1$. For the
norm, if $\smom K=0$ there is nothing to prove. Otherwise $e=\nrm{\smom K}^{-1}\smom K$ has
$\nrm e=1$, and the first part gives
$1\ge\ip e{\smom K}=\nrm{\smom K}^{-1}\nrm{\smom K}^2=\nrm{\smom K}$.

(c) From $0\le p\le1/2$ we get $-\pi/2\le\pi p\le\pi/2$. Suppose $\sin(\pi p)\le m$. On
$[-\pi/2,\pi/2]$ the arcsine inverts the sine, so $\pi p=\arcsin(\sin(\pi p))$, and the arcsine
is nondecreasing on $\R$, so $\pi p\le\arcsin m$. Conversely suppose $\pi p\le\arcsin m$. Since
$-\pi/2\le\pi p$ and $\arcsin m\le\pi/2$, both points lie in $[-\pi/2,\pi/2]$, where the sine is
nondecreasing; hence $\sin(\pi p)\le\sin(\arcsin m)=m$, the last equality because
$-1\le m\le1$.
\end{proof}

Clause~(c) is applied with $p=\mass K$ and $m=\nrm{\smom K}$ for measurable cones $K$ lying in a
half-space, for which (a) and (b) give the required ranges; this is how the polyhedral bound
$\PB E$ is obtained in \cref{prop:polyhedral-bound} from the arcsine form proved there.

The next lemma computes the mass and the first moment of a planar sector. Its
last clause is clause~(ii) of Theorem~A.

\begin{lemma}[The planar sector]\label{lem:sector}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every $c\in\R$,
$\int\ind{[c,\infty)}(t)\,t\,\dd\gauss1(t)=\varphi(c)$.
\item For every $k\in\R$,
$\int\varphi(k\abs t)\,\dd\gauss1(t)=(\sqrt{2\pi})^{-1}(1+k^2)^{-1/2}$.
\item Let $e_0,e_1\in E$ with $\nrm{e_0}=\nrm{e_1}=1$ and $\ip{e_0}{e_1}=0$, let $\theta\in\R$
with $0<\theta\le\pi/2$, and put
$K=\{x\in E:\abs{\ip{e_1}x}\cos\theta\le\ip{e_0}x\sin\theta\}$. Then $\mass K=\theta/\pi$ and
$\smom K=(\sin\theta)\,e_0$.
\item Let $d\in\N$ with $d\ge2$, let $e_0,e_1$ be the first two standard basis vectors of $\R^d$
(the points with coordinates $(e_i)_l=1$ for $l=i$ and $0$ otherwise), and let $\theta\in\R$.
Then $\psec d\theta=\{x\in\R^d:\abs{\ip{e_1}x}\cos\theta\le\ip{e_0}x\sin\theta\}$.
\item Let $d\in\N$ with $d\ge2$ and $p\in\R$ with $0<p\le1/2$. Then $\mass{\psec d{\pi p}}=p$ and
$\nrm{\mom{\psec d{\pi p}}}=\sin(\pi p)/\sqrt{2\pi}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The law $\gauss1$ has density $\varphi$ (\cref{lem:phi}(c)), so the integral equals
$\int\varphi(t)\ind{[c,\infty)}(t)\,t\,\dd t=\int_{[c,\infty)}t\varphi(t)\,\dd t$, which is
$\varphi(c)$ by \cref{lem:phi}(f).

(b) Again by the density, the integral is $\int\varphi(t)\varphi(k\abs t)\,\dd t$. Since
$(\sqrt{2\pi})^{-1}(\sqrt{2\pi})^{-1}=(2\pi)^{-1}$ and $(k\abs t)^2=k^2t^2$,
\[
\varphi(t)\varphi(k\abs t)=(2\pi)^{-1}\exp\Bigl(-\frac{t^2}2-\frac{k^2t^2}2\Bigr)
=(2\pi)^{-1}\exp\Bigl(-\frac{1+k^2}2\,t^2\Bigr).
\]
With $b=(1+k^2)/2>0$ the Gaussian integral $\int e^{-bt^2}\,\dd t=\sqrt{\pi/b}$ gives
\[
\int\varphi(t)\varphi(k\abs t)\,\dd t=(2\pi)^{-1}\sqrt{\frac{2\pi}{1+k^2}}
=(2\pi)^{-1}\frac{\sqrt{2\pi}}{\sqrt{1+k^2}}=(\sqrt{2\pi})^{-1}(1+k^2)^{-1/2},
\]
using $(1+k^2)^{-1/2}=(\sqrt{1+k^2})^{-1}$ and $(2\pi)^{-1}\sqrt{2\pi}=(\sqrt{2\pi})^{-1}$.

(c) Since $0<\theta\le\pi/2$, we have $\sin\theta>0$ and $\cos\theta\ge0$. The set $K$ is closed,
as the set where one continuous function is at most another, hence measurable. Let
$\orth{e_0}$ be the orthogonal complement of $\R e_0$; since $\ip{e_0}{e_1}=0$, $e_1\in\orth{e_0}$,
and we write $f$ for $e_1$ regarded as a unit vector of $\orth{e_0}$. Put
$k=\cos\theta/\sin\theta\ge0$. For $w\in\orth{e_0}$ and $t\in\R$ we have
$\ip{e_1}{te_0+w}=\ip fw$ and $\ip{e_0}{te_0+w}=t\nrm{e_0}^2+\ip{e_0}w=t$, so
\[
te_0+w\in K\iff\abs{\ip fw}\cos\theta\le t\sin\theta\iff k\abs{\ip fw}\le t,
\]
the second step by division by $\sin\theta>0$.

Mass. The indicator $\ind K$ is $\gauss E$-integrable, and $\gauss E(K)=\int\ind K\,\dd\gauss E$.
Splitting along $e_0$ (\cref{lem:split}(b)),
\[
\gauss E(K)=\int_{\orth{e_0}}\int_\R\ind K(te_0+w)\,\dd\gauss1(t)\,\dd\gauss{\orth{e_0}}(w).
\]
By the equivalence displayed above, the inner integrand is $\ind{[c_w,\infty)}(t)$ with
$c_w=k\abs{\ip fw}$, and $\gauss1([c_w,\infty))=\tail(c_w)$ (\cref{lem:phi}(h)). The function
$t\mapsto\tail(k\abs t)$ is continuous, so the image of $\gauss{\orth{e_0}}$ under $\ip f\cdot$
(\cref{lem:linear}(b), with $\nrm f=1$) gives
\[
\gauss E(K)=\int_{\orth{e_0}}\tail(k\abs{\ip fw})\,\dd\gauss{\orth{e_0}}(w)
=\int\tail(k\abs t)\,\dd\gauss1(t)=\int\varphi(t)\tail(k\abs t)\,\dd t .
\]
The integrand is even because $\varphi$ is even, so by \cref{lem:phi}(b) and (i) the last integral is
$2\int_{(0,\infty)}\varphi(t)\tail(kt)\,\dd t$, and this equals $\theta/\pi$ by
\cref{lem:sector-mass}(c), because $k=\cos\theta/\sin\theta$ and $0<\theta\le\pi/2$. Hence
$\mass K=\theta/\pi$.

Moment. The map $x\mapsto\ind K(x)x$ is $\gauss E$-integrable, and $\int_Kx\,\dd\gauss E(x)$ is its
integral. Splitting along $e_0$ (\cref{lem:split}(b)),
\[
\int_Kx\,\dd\gauss E(x)=\int_{\orth{e_0}}\int_\R\ind K(te_0+w)(te_0+w)\,\dd\gauss1(t)\,
\dd\gauss{\orth{e_0}}(w).
\]
Fix $w$ and put $c=k\abs{\ip fw}$. By the same equivalence,
$\ind K(te_0+w)(te_0+w)=\ind{[c,\infty)}(t)\,t\,e_0+\ind{[c,\infty)}(t)\,w$; both terms are
$\gauss1$-integrable in $t$, since $t\mapsto t$ is and $\ind{[c,\infty)}$ is bounded, and by (a) and $\gauss1([c,\infty))=\tail(c)$
the inner integral is $\varphi(c)e_0+\tail(c)w$. The two functions
$w\mapsto\varphi(k\abs{\ip fw})e_0$ and $w\mapsto\tail(k\abs{\ip fw})w$ on $\orth{e_0}$ are
continuous; the first has norm at most $\varphi(0)$ (\cref{lem:phi}(b), $\nrm{e_0}=1$), the second has
norm at most $\nrm w$ because $0\le\tail\le1$ (\cref{lem:phi}(g)), and $w\mapsto w$ is
$\gauss{\orth{e_0}}$-integrable. Hence both are integrable and
\[
\int_Kx\,\dd\gauss E(x)=\Bigl(\int_{\orth{e_0}}\varphi(k\abs{\ip fw})\,
\dd\gauss{\orth{e_0}}(w)\Bigr)e_0+I,\qquad
I=\int_{\orth{e_0}}\tail(k\abs{\ip fw})\,w\,\dd\gauss{\orth{e_0}}(w).
\]
The image of $\gauss{\orth{e_0}}$ under $w\mapsto-w$ is $\gauss{\orth{e_0}}$ (\cref{lem:linear}(f)).
Changing variables by this map, and using $\abs{\ip f{-w}}=\abs{\ip fw}$, gives $I=-I$, so
$2I=0$ and $I=0$. For the first term, the image of $\gauss{\orth{e_0}}$ under $\ip f\cdot$
(\cref{lem:linear}(b)) and (b) give
\[
\int_{\orth{e_0}}\varphi(k\abs{\ip fw})\,\dd\gauss{\orth{e_0}}(w)=\int\varphi(k\abs t)\,
\dd\gauss1(t)=(\sqrt{2\pi})^{-1}(1+k^2)^{-1/2}.
\]
From $\sin^2\theta+\cos^2\theta=1$ we get $1+k^2=(\sin\theta)^{-2}$; since $\sin\theta>0$,
$(1+k^2)^{-1/2}=\bigl(\sqrt{(\sin\theta)^{-2}}\bigr)^{-1}=\bigl((\sin\theta)^{-1}\bigr)^{-1}
=\sin\theta$. Therefore
$\smom K=\sqrt{2\pi}\,(\sqrt{2\pi})^{-1}(\sin\theta)\,e_0=(\sin\theta)\,e_0$.

(d) For $x\in\R^d$ and $i\in\{0,1\}$, $\ip{e_i}x=x_i$; the two sets are therefore defined by the
same inequality $\abs{x_1}\cos\theta\le x_0\sin\theta$ (\cref{def:sector}).

(e) Put $\theta=\pi p$. Then $0<\theta$ and, since $p\le1/2$, $\theta\le\pi/2$. The standard basis
vectors $e_0,e_1$ of $\R^d$ are orthonormal. By (d), $\psec d\theta$ is the set $K$ of (c) for
this pair, so (c) gives $\mass{\psec d{\pi p}}=\pi p/\pi=p$ and
$\sqrt{2\pi}\,\mom{\psec d{\pi p}}=\sin(\pi p)\,e_0$. Taking norms, with $\nrm{e_0}=1$,
$\sqrt{2\pi}>0$ and $\sin(\pi p)\ge0$ (because $0\le\pi p\le\pi$), we get
$\sqrt{2\pi}\,\nrm{\mom{\psec d{\pi p}}}=\sin(\pi p)$, which is the claim.
\end{proof}

\subsection{Separation and polyhedral approximation}\label{sec:variation-polyhedral}

The inequality of Theorem~A(i) is reduced to polyhedral cones by approximating a closed convex
cone $K$ from outside by finite intersections of half-spaces whose unit normals are taken from a
dense sequence of the set of unit vectors $y$ with $\ip yk\ge0$ for every $k\in K$.

\begin{lemma}[Separation and polyhedral approximation]\label{lem:polyhedral}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $K\subseteq E$ be closed and convex, with $0\in K$ and $tx\in K$ for all $x\in K$ and
$t\ge0$, and let $x\in E\setminus K$. Then there is $y\in E$ with $\nrm y=1$, $\ip yx<0$ and
$\ip yk\ge0$ for every $k\in K$.
\item Assume $\PB E$. Let $K\subseteq E$ be closed and convex, with $tx\in K$ for all $x\in K$ and
$t\ge0$. Then $\sin(\pi\mass K)\le\nrm{\smom K}$.
\item Let $X$ be a real inner product space, $N\in\N$ and $u\colon\nset N\to X$. Then the set
$\{x\in X:\ip{u_j}x\ge0\text{ for every }j\in\nset N\}$ is closed; in particular $\pcone u$ is
closed for every $u\colon\nset N\to E$.
\end{enumerate}
\end{lemma}

\begin{proof}
(c) The set is the intersection over $j\in\nset N$ of the sets $\{x:0\le\ip{u_j}x\}$, each of which
is closed because $x\mapsto\ip{u_j}x$ is continuous. An intersection of closed sets is closed (for
$N=0$ it is $X$).

(a) The set $K$ is closed and convex and $x\notin K$, so the Hahn--Banach separation theorem for a
point and a closed convex set gives a continuous linear functional $f$ on $E$ and $c\in\R$ with
$f(k)<c$ for every $k\in K$ and $c<f(x)$. Since $0\in K$, $c>f(0)=0$. We claim $f(k)\le0$ for every
$k\in K$. If $f(k)>0$ for some $k\in K$, then $(c/f(k)+1)k\in K$ by the cone property, and
$f\bigl((c/f(k)+1)k\bigr)=(c/f(k)+1)f(k)=c+f(k)>c$, a contradiction. By the Riesz representation
theorem on the finite-dimensional space $E$ there is $z\in E$ with $f=\ip z\cdot$. Then
$\ip zx=f(x)>c>0$, so $z\ne0$. Put $y=-\nrm z^{-1}z$. Then $\nrm y=1$,
$\ip yx=-\nrm z^{-1}\ip zx<0$, and for $k\in K$, $\ip yk=-\nrm z^{-1}f(k)\ge0$.

(b) If $K=\emptyset$, then $\mass K=0$ and $\sin0=0\le\nrm{\smom K}$. Let $K\ne\emptyset$ and
$k_0\in K$; then $0=0\cdot k_0\in K$. If $K=E$, then $\mass K=1$ and $\sin\pi=0\le\nrm{\smom K}$.
Otherwise there is $x_0\in E\setminus K$. Let
\[
D=\{y\in E:\nrm y=1\text{ and }\ip yk\ge0\text{ for every }k\in K\}.
\]
By (a) applied to $x_0$, $D$ is nonempty. As a subset of the finite-dimensional normed space $E$,
$D$ is separable, so there is a sequence $d_0,d_1,d_2,\dots$ of points of $D$ that is dense in
$D$. For $N\in\N$ let $K_N=\pcone{(d_j)_{j\in\nset N}}$. Then:
\begin{enumerate}[label=(\arabic*)]
\item $K_M\subseteq K_N$ for $N\le M$, since the conditions defining $K_N$ are among those
defining $K_M$;
\item each $K_N$ is closed by (c), hence measurable;
\item $K\subseteq K_N$ for every $N$, since each $d_j$ lies in $D$;
\item $\bigcap_NK_N=K$. By (3) it suffices to show that every $x\in\bigcap_NK_N$ lies in $K$.
Suppose $x\notin K$, and let $y$ be given by (a); then $y\in D$ and $-\ip yx>0$, so
$\delta=-\ip yx/(\nrm x+1)>0$. By density there is $j$ with $\nrm{d_j-y}<\delta$. Then
\[
\ip{d_j}x=\ip yx+\ip{d_j-y}x\le\ip yx+\nrm{d_j-y}\nrm x\le\ip yx+\nrm{d_j-y}(\nrm x+1)
<\ip yx-\ip yx=0,
\]
which contradicts $x\in K_{j+1}$.
\end{enumerate}
By (1), (2), (4) and continuity of the finite measure $\gauss E$ along decreasing sequences of
measurable sets, $\gauss E(K_N)\to\gauss E(K)$, that is, $\mass{K_N}\to\mass K$. For the moments,
$\mom{K_N}=\int\ind{K_N}(x)x\,\dd\gauss E(x)$ and $\mom K=\int\ind K(x)x\,\dd\gauss E(x)$ ($K$ is
closed, hence measurable). We apply dominated convergence with the integrable bound
$\nrm{\ind{K_N}(x)x}\le\nrm x$. Pointwise convergence holds for every $x$: if $x\in K$, then
$x\in K_N$ for all $N$ by (3) and the sequence is constant equal to $x=\ind K(x)x$; if $x\notin K$,
then by (4) there is $N_0$ with $x\notin K_{N_0}$, so $x\notin K_N$ for $N\ge N_0$ by (1), and the
sequence is eventually $0=\ind K(x)x$. Hence $\mom{K_N}\to\mom K$ and
$\smom{K_N}\to\smom K$. Finally, since every $d_j$ is a unit vector, $\PB E$ gives
$\sin(\pi\mass{K_N})\le\nrm{\smom{K_N}}$ for every $N$, and by continuity of the sine and of the
norm the inequality passes to the limit: $\sin(\pi\mass K)\le\nrm{\smom K}$.
\end{proof}

By (b), Theorem~A(i) follows once $\PB{\R^d}$ is known; this is done in \cref{prop:polyhedral-bound}
and \cref{thm:cone-bound}.

\subsection{Support functions and normal cones}\label{sec:variation-support}

The minimisation argument of \cref{sec:proofA} moves one generating point of a polyhedral cone,
written in epigraph coordinates, and the median argument of \cref{sec:median} moves one point of a
configuration. Both rest on the following calculus. The first three clauses hold in an arbitrary
real inner product space $X$; for a family $x\colon\nset k\to X$ the functions $\hsup x$, the sets
$\ncone xp$ and the families $\pert xpus$ are defined by the formulas of \cref{def:support}.

\begin{lemma}[Support function calculus]\label{lem:support}
Let $k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $X$ be a real inner product space, $x\colon\nset k\to X$ and $p\in X$. For all $g\in X$
and $i\in\nset k$, $\ip{x_i}g\le\hsup x(g)$. The set $\ncone xp$ is closed and convex, and
$tg\in\ncone xp$ for all $g\in\ncone xp$ and $t\ge0$. If $k\ge1$, then for all $g\in X$ and
$t\in\R$, $\hsup x(g)\le t$ if and only if $\ip{x_i}g\le t$ for every $i\in\nset k$; the function
$\hsup x$ is continuous; and if $p=x_i$ for some $i\in\nset k$, then $\hsup x(g)=\ip pg$ for every
$g\in\ncone xp$.
\item Let $X$ be a real inner product space, $x\colon\nset k\to X$ and $p,u\in X$. For all
$s\in\R$, $i\in\nset k$ and $g\in X$, $\ip{\pert xpus_i}g=\ip{x_i}g+s\ip ug$ if $x_i=p$ and
$\ip{\pert xpus_i}g=\ip{x_i}g$ otherwise; and $\pert xpu0=x$. If $k\ge1$, then for all
$s,s'\in\R$ and $g\in X$,
\[
\bigl|\hsup{\pert xpus}(g)-\hsup{\pert xpu{s'}}(g)\bigr|\le\abs{s-s'}\,\abs{\ip ug}.
\]
\item Let $X$ be a real inner product space, $k\ge1$, $x\colon\nset k\to X$, $p\in X$ with
$p=x_{i_0}$ for some $i_0\in\nset k$, and $u,g\in X$ such that $\ip{x_i}g\ne\ip{x_l}g$ for all $i,l\in\nset k$
with $x_i\ne x_l$. Then there is a neighbourhood of $0$ in $\R$ on which
\[
\hsup{\pert xpus}(g)=\hsup x(g)+s\,\ind{\ncone xp}(g)\ip ug .
\]
Consequently, if $\psi,\psi'\colon\R\to\R$ are such that $\psi$ has derivative $\psi'(y)$ at every
$y\in\R$, then $s\mapsto\psi(\hsup{\pert xpus}(g))$ has derivative
$\psi'(\hsup x(g))\,\ind{\ncone xp}(g)\ip ug$ at $s=0$.
\item Let $x\colon\nset k\to E$. For $\gauss E$-almost every $g\in E$, $\ip{x_i}g\ne\ip{x_l}g$ for
all $i,l\in\nset k$ with $x_i\ne x_l$.
\item Let $k\ge1$, $x\colon\nset k\to E$, and let $f\colon E\to\R$ be $\gauss E$-integrable. Then
\[
\int f\,\dd\gauss E=\sum_{y\in\{x_i:i\in\nset k\}}\int_{\ncone xy}f\,\dd\gauss E,
\]
the sum running over the set of distinct points of the family.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The family $(\ip{x_i}g)_{i\in\nset k}$ is finite, hence bounded above, so each member is at most
its supremum $\hsup x(g)$. The set $\ncone xp$ is the intersection over $i$ of the sets
$\{g:\ip{x_i}g\le\ip pg\}$, which are closed since both sides are continuous in $g$; so it is
closed. If $g,g'\in\ncone xp$ and $a,b\ge0$ with $a+b=1$, then for every $i$, by linearity,
$\ip{x_i}{ag+bg'}=a\ip{x_i}g+b\ip{x_i}{g'}\le a\ip pg+b\ip p{g'}=\ip p{ag+bg'}$; so $\ncone xp$ is
convex. For $t\ge0$, multiplying $\ip{x_i}g\le\ip pg$ by $t$ gives $\ip{x_i}{tg}\le\ip p{tg}$.
Let now $k\ge1$. Then $\hsup x(g)$ is the maximum of the finitely many numbers $\ip{x_i}g$, which
gives the characterisation of $\hsup x(g)\le t$, and $\hsup x$ is continuous as a maximum of
finitely many continuous functions. If $p=x_i$ and $g\in\ncone xp$, the characterisation with
$t=\ip pg$ gives $\hsup x(g)\le\ip pg$, and the first statement gives
$\ip pg=\ip{x_i}g\le\hsup x(g)$.

(b) The formula for $\ip{\pert xpus_i}g$ is linearity of the inner product, and $\pert xpu0=x$ since
$x_i+0\cdot u=x_i$. Let $k\ge1$. We show first that for all $s,s'$,
\[
\hsup{\pert xpus}(g)\le\hsup{\pert xpu{s'}}(g)+\abs{s-s'}\abs{\ip ug}.
\]
By the characterisation in (a) it suffices to bound $\ip{\pert xpus_i}g$ for each $i$. If $x_i=p$,
then $\ip{\pert xpus_i}g=\ip{\pert xpu{s'}_i}g+(s-s')\ip ug$, and
$(s-s')\ip ug\le\abs{s-s'}\abs{\ip ug}$; if $x_i\ne p$, then
$\ip{\pert xpus_i}g=\ip{\pert xpu{s'}_i}g$ and $\abs{s-s'}\abs{\ip ug}\ge0$. In both cases (a)
bounds $\ip{\pert xpu{s'}_i}g$ by $\hsup{\pert xpu{s'}}(g)$. Exchanging $s$ and $s'$ in the displayed
inequality gives the bound for the absolute value.

(c) Let $i_0$ be as in the hypothesis. For every $l$ with $x_l\ne p$ the separation hypothesis
gives $\ip{x_l}g\ne\ip pg$, so $\abs{\ip pg-\ip{x_l}g}>0$; since $s\mapsto\abs{s\ip ug}$ is
continuous and vanishes at $0$, the inequality
$\abs{s\ip ug}<\abs{\ip pg-\ip{x_l}g}$ holds for all $s$ in a neighbourhood of $0$. Intersecting
these finitely many neighbourhoods, we obtain a neighbourhood $U$ of $0$ such that for $s\in U$ the
inequality holds for every $l$ with $x_l\ne p$. Fix $s\in U$.

Case $g\in\ncone xp$. Then $\hsup x(g)=\ip pg$ by (a), and we must show
$\hsup{\pert xpus}(g)=\ip pg+s\ip ug$. For every $l$ with $x_l=p$, (b) gives
$\ip{\pert xpus_l}g=\ip pg+s\ip ug$. For every $l$ with $x_l\ne p$ we have $\ip{x_l}g\le\ip pg$
and $\ip{x_l}g\ne\ip pg$, hence $\ip{x_l}g<\ip pg$ and
$\ip{\pert xpus_l}g=\ip{x_l}g=\ip pg-\abs{\ip pg-\ip{x_l}g}<\ip pg-\abs{s\ip ug}
\le\ip pg+s\ip ug$. By (a) this gives $\hsup{\pert xpus}(g)\le\ip pg+s\ip ug$, and the reverse
inequality is (a) applied to the index $i_0$.

Case $g\notin\ncone xp$. Then the indicator vanishes, and we must show
$\hsup{\pert xpus}(g)=\hsup x(g)$. There is $l$ with $\ip pg<\ip{x_l}g$; then $x_l\ne p$, and
$\ip pg+s\ip ug\le\ip pg+\abs{s\ip ug}<\ip pg+(\ip{x_l}g-\ip pg)=\ip{x_l}g$. For every $m$ with
$x_m=p$, $\ip{\pert xpus_m}g=\ip pg+s\ip ug<\ip{x_l}g\le\hsup x(g)$, and for every $m$ with
$x_m\ne p$, $\ip{\pert xpus_m}g=\ip{x_m}g\le\hsup x(g)$; so $\hsup{\pert xpus}(g)\le\hsup x(g)$ by
(a). Conversely, $\pert xpus_l=x_l$, so $\ip{x_l}g\le\hsup{\pert xpus}(g)$; for every $m$ with
$x_m=p$, $\ip{x_m}g=\ip pg<\ip{x_l}g$, and for every $m$ with $x_m\ne p$,
$\ip{x_m}g=\ip{\pert xpus_m}g\le\hsup{\pert xpus}(g)$. Hence $\hsup x(g)\le\hsup{\pert xpus}(g)$.

For the derivative, let $\iota=\ind{\ncone xp}(g)\ip ug$. The affine function
$s\mapsto\hsup x(g)+s\iota$ has derivative $\iota$ and value $\hsup x(g)$ at $0$, so by the chain
rule $s\mapsto\psi(\hsup x(g)+s\iota)$ has derivative $\psi'(\hsup x(g))\iota$ at $0$. By the first
part this function coincides with $s\mapsto\psi(\hsup{\pert xpus}(g))$ on a neighbourhood of $0$,
so the latter has the same derivative at $0$.

(d) The pairs $(i,l)\in\nset k\times\nset k$ with $x_i\ne x_l$ form a finite set, and for each of
them $x_i-x_l\ne0$. By \cref{lem:linear}(e), for $\gauss E$-almost every $g$ we have
$\ip{x_i-x_l}g\ne0$ for all such pairs simultaneously. For such $g$, if $x_i\ne x_l$ and
$\ip{x_i}g=\ip{x_l}g$, then $\ip{x_i-x_l}g=0$, which is impossible.

(e) Let $P=\{x_i:i\in\nset k\}$. The sets $\ncone xy$, $y\in P$, cover $E$: for $g\in E$ choose,
since $k\ge1$, an index $i$ at which $l\mapsto\ip{x_l}g$ is maximal; then $g\in\ncone x{x_i}$. They
are closed by (a), hence measurable. For distinct $y,y'\in P$, write $y=x_i$ and $y'=x_l$; if
$g\in\ncone xy\cap\ncone x{y'}$, then $\ip{y'}g=\ip{x_l}g\le\ip yg$ and $\ip yg=\ip{x_i}g\le\ip{y'}g$,
so $\ip{y-y'}g=0$. Hence $\ncone xy\cap\ncone x{y'}$ lies in the hyperplane
$\{g:\ip{y-y'}g=0\}$, which is $\gauss E$-null by \cref{lem:linear}(d) because $y-y'\ne0$. The integral
of the integrable function $f$ over the union $E$ of these finitely many pairwise almost disjoint
measurable sets is the sum of the integrals over the sets, which is the claim.
\end{proof}

\subsection{Epigraph coordinates and the first variation}\label{sec:variation-epigraph}

Let $n\in E$ with $\nrm n=1$. For $N\ge1$ and $a\colon\nset N\to\orth n$, the support function
$\hsup a$ of the family $a$ in the inner product space $\orth n$ is a function on $\orth n$, and
a point $tn+x$ with $t\in\R$ and $x\in\orth n$ lies in the epigraph cone $\epi na$ of
\cref{def:epigraph} if and only if $t\ge\hsup a(x)$ (\cref{lem:epigraph}(a)). The following lemma expresses the mass and the first moment of
$\epi na$ through integrals against $\gauss{\orth n}$. Its clause~(a) holds in an
arbitrary real inner product space $X$, for which $\orth n$ and $\epi na$ are defined by the same
formulas.

\begin{lemma}[Epigraph coordinates]\label{lem:epigraph}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $X$ be a real inner product space and $n\in X$ with $\nrm n=1$. For all
$b,x\in\orth n$ and $t\in\R$, $\ip{n-b}{tn+x}=t-\ip bx$. If $N\ge1$ and
$a\colon\nset N\to\orth n$, then for all $t\in\R$ and $x\in\orth n$, $tn+x\in\epi na$ if and only
if $\hsup a(x)\le t$.
\item Let $n\in E$, $N\ge1$ and $a\colon\nset N\to\orth n$. The map $\orth n\to E$,
$x\mapsto\varphi(\hsup a(x))\,n+\tail(\hsup a(x))\,x$, is $\gauss{\orth n}$-integrable.
\item Let $n\in E$ with $\nrm n=1$, $N\ge1$ and $a\colon\nset N\to\orth n$. Then
\begin{align*}
\mass{\epi na}&=\int_{\orth n}\tail(\hsup a(x))\,\dd\gauss{\orth n}(x),\\
\smom{\epi na}&=\sqrt{2\pi}\int_{\orth n}\bigl(\varphi(\hsup a(x))\,n+\tail(\hsup a(x))\,x\bigr)\,
\dd\gauss{\orth n}(x),\\
\ip n{\smom{\epi na}}&=\sqrt{2\pi}\int_{\orth n}\varphi(\hsup a(x))\,\dd\gauss{\orth n}(x).
\end{align*}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $x,b\in\orth n$ we have $\ip nx=0$ and $\ip bn=0$, and $\ip nn=\nrm n^2=1$. Hence
$\ip{n-b}{tn+x}=t\ip nn+\ip nx-t\ip bn-\ip bx=t-\ip bx$, where $\ip bx$ is the same in $X$ and in
$\orth n$. Consequently $tn+x\in\epi na$ if and only if $0\le t-\ip{a_j}x$ for every $j\in\nset N$,
that is, $\ip{a_j}x\le t$ for every $j$, and since $N\ge1$ this is equivalent to $\hsup a(x)\le t$
by \cref{lem:support}(a) applied in $\orth n$.

(b) By \cref{lem:support}(a), $\hsup a$ is continuous on $\orth n$, so both terms are continuous.
The first is $\varphi(\hsup a(x))$ times the fixed vector $n$, and
$0\le\varphi(\hsup a(x))\le\varphi(0)$ (\cref{lem:phi}(b)); a bounded measurable function is
integrable for the probability measure $\gauss{\orth n}$. The second has norm
$\tail(\hsup a(x))\nrm x\le\nrm x$ because $0\le\tail\le1$ (\cref{lem:phi}(g)), and $x\mapsto\nrm x$
is $\gauss{\orth n}$-integrable. The sum of two integrable maps is integrable.

(c) The set $\epi na=\pcone{(n-a_j)_j}$ is closed by \cref{lem:polyhedral}(c), hence measurable.
For fixed $x\in\orth n$, by (a), $\ind{\epi na}(tn+x)=\ind{[c,\infty)}(t)$ with $c=\hsup a(x)$.

Mass. The indicator of $\epi na$ is $\gauss E$-integrable and its integral is $\gauss E(\epi na)$.
Splitting along $n$ (\cref{lem:split}(b)),
\[
\gauss E(\epi na)=\int_{\orth n}\int_\R\ind{\epi na}(tn+x)\,\dd\gauss1(t)\,\dd\gauss{\orth n}(x)
=\int_{\orth n}\gauss1([\hsup a(x),\infty))\,\dd\gauss{\orth n}(x),
\]
and $\gauss1([c,\infty))=\tail(c)$ (\cref{lem:phi}(h)).

Moment. The map $y\mapsto\ind{\epi na}(y)y$ is $\gauss E$-integrable, and splitting along $n$
(\cref{lem:split}(b)),
\[
\int_{\epi na}y\,\dd\gauss E(y)=\int_{\orth n}\int_\R\ind{\epi na}(tn+x)(tn+x)\,\dd\gauss1(t)\,
\dd\gauss{\orth n}(x).
\]
For fixed $x$ and $c=\hsup a(x)$ the inner integrand is
$\ind{[c,\infty)}(t)\,t\,n+\ind{[c,\infty)}(t)\,x$; both terms are $\gauss1$-integrable, and by
\cref{lem:sector}(a) and $\gauss1([c,\infty))=\tail(c)$ the inner integral is
$\varphi(c)n+\tail(c)x$. Multiplying by $\sqrt{2\pi}$ gives the formula for $\smom{\epi na}$.

Inner product with $n$. By (b) the integrand of the moment formula is integrable, so the inner
product with $n$ commutes with the integral, and
$\ip n{\varphi(c)n+\tail(c)x}=\varphi(c)\nrm n^2+\tail(c)\ip nx=\varphi(c)$ for $x\in\orth n$.
\end{proof}

When one generating point $a_j$, together with all indices carrying the same point, moves inside
$\orth n$ in a direction $w$, then by \cref{lem:support}(c) and (d) there is for almost every
$x\in\orth n$ a neighbourhood of $0$, depending on $x$, on which
$s\mapsto\hsup{\pert a{a_j}ws}(x)$ equals $\hsup a(x)+s\,\ind{\ncone a{a_j}}(x)\ip wx$. Differentiating under the integral sign in
\cref{lem:epigraph}(c) gives the first variation of mass and first moment.

\begin{lemma}[First variation of one generator]\label{lem:variation}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $f,f'\colon\R\to\R$ and $C\in\R$ be such that $f$ has derivative $f'(y)$ at every
$y\in\R$ and $\abs{f'(y)}\le C$ for every $y\in\R$. Then $\abs{f(a)-f(b)}\le C\abs{a-b}$ for all
$a,b\in\R$.
\item For all $y,a,b\in\R$: $\abs{y\varphi(y)}\le\varphi(0)$,
$\abs{\varphi(a)-\varphi(b)}\le\varphi(0)\abs{a-b}$ and
$\abs{\tail(a)-\tail(b)}\le\varphi(0)\abs{a-b}$.
\item Let $n\in E$ and $w\in\orth n$. The function
$x\mapsto\varphi(0)(1+\nrm x)\abs{\ip wx}$ on $\orth n$ is $\gauss{\orth n}$-integrable.
\item Let $n\in E$ with $\nrm n=1$, $N\ge1$, $a\colon\nset N\to\orth n$, $j\in\nset N$ and
$w\in\orth n$. For $s\in\R$ let $a^{(s)}=\pert a{a_j}ws$, and for $x\in\orth n$ put
$h(x)=\hsup a(x)$ and $\iota(x)=\ind{\ncone a{a_j}}(x)\ip wx$, where $\hsup a$ and
$\ncone a{a_j}\subseteq\orth n$ are taken in $\orth n$. Then the map
\[
x\mapsto-h(x)\varphi(h(x))\iota(x)\,n-\varphi(h(x))\iota(x)\,x
\]
from $\orth n$ to $E$ is $\gauss{\orth n}$-integrable, and $s\mapsto\smom{\epi n{a^{(s)}}}$ has
derivative
\[
\sqrt{2\pi}\int_{\orth n}\bigl(-h(x)\varphi(h(x))\iota(x)\,n-\varphi(h(x))\iota(x)\,x\bigr)\,
\dd\gauss{\orth n}(x)
\]
at $s=0$. Moreover the function $x\mapsto-\varphi(h(x))\iota(x)$ is $\gauss{\orth n}$-integrable,
and $s\mapsto\mass{\epi n{a^{(s)}}}$ has derivative
$\int_{\orth n}-\varphi(h(x))\iota(x)\,\dd\gauss{\orth n}(x)$ at $s=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) This is the mean value inequality on the convex set $\R$.

(b) Since $e^{z}\ge1+z$ for every real $z$, $e^{y^2/2}\ge1+y^2/2$, and
$1+y^2/2-\abs y=(\abs y-1)^2/2+1/2\ge0$ because $\abs y^2=y^2$; hence $\abs y\le e^{y^2/2}$ and
$\abs ye^{-y^2/2}\le e^{y^2/2}e^{-y^2/2}=1$. As $\varphi\ge0$,
$\abs{y\varphi(y)}=(\sqrt{2\pi})^{-1}\abs ye^{-y^2/2}\le(\sqrt{2\pi})^{-1}=\varphi(0)$. The function
$\varphi$ has derivative $-y\varphi(y)$ at every $y$ (\cref{lem:phi}(b)), whose absolute value is at
most $\varphi(0)$ by what was just shown, so (a) gives the second inequality. The function $\tail$
has derivative $-\varphi(y)$ at every $y$ (\cref{lem:phi}(g)), and $\abs{-\varphi(y)}=\varphi(y)\le
\varphi(0)$ (\cref{lem:phi}(b)); (a) gives the third.

(c) The function is continuous. By the Cauchy--Schwarz inequality $\abs{\ip wx}\le\nrm w\nrm x$,
so $0\le\varphi(0)(1+\nrm x)\abs{\ip wx}\le\varphi(0)\bigl(\nrm w\nrm x+\nrm w\nrm x^2\bigr)$. The
function $x\mapsto\nrm x$ is $\gauss{\orth n}$-integrable because the identity map is (start of
this section), and $x\mapsto\nrm x^2$ is $\gauss{\orth n}$-integrable by \cref{lem:linear}(g);
hence so is the bound, and the function is integrable.

(d) Write $h_s=\hsup{a^{(s)}}$, so $h_0=h$ because $a^{(0)}=a$ (\cref{lem:support}(b)), and let
$L(x)=\varphi(0)(1+\nrm x)\abs{\ip wx}$, which is integrable by (c). We use the theorem on
differentiation under the integral sign in the following form, for maps $F\colon\R\times
\orth n\to Y$ into a finite-dimensional real normed space $Y$ and $D\colon\orth n\to Y$: if
$F(s,\cdot)$ is measurable for every $s$, $F(0,\cdot)$ is integrable, $D$ is measurable, there is an
integrable function $L$ such that for every $x$ the map $s\mapsto F(s,x)$ is Lipschitz on $\R$ with
constant $L(x)$, and for almost every $x$ the map $s\mapsto F(s,x)$ has derivative $D(x)$ at $0$,
then $D$ is integrable and $s\mapsto\int F(s,x)\,\dd\gauss{\orth n}(x)$ has derivative
$\int D\,\dd\gauss{\orth n}$ at $0$.

Moment. Let $F(s,x)=\varphi(h_s(x))n+\tail(h_s(x))x$ and
$D(x)=-h(x)\varphi(h(x))\iota(x)\,n-\varphi(h(x))\iota(x)\,x$. Since $a^{(s)}$ is a family of
$N\ge1$ points of $\orth n$, \cref{lem:epigraph}(c) gives
$\smom{\epi n{a^{(s)}}}=\sqrt{2\pi}\int F(s,x)\,\dd\gauss{\orth n}(x)$ for every $s$. We check the
hypotheses. Each $F(s,\cdot)$ is continuous, since $h_s$ is (\cref{lem:support}(a)), and
$F(0,\cdot)$ is integrable by \cref{lem:epigraph}(b). The map $D$ is measurable: $h$ and $\varphi$
are continuous, and $\iota$ is the product of the continuous function $\ip w\cdot$ with the
indicator of the closed set $\ncone a{a_j}$ (\cref{lem:support}(a)). For $x\in\orth n$ and
$s,s'\in\R$, with $h_1=h_s(x)$ and $h_2=h_{s'}(x)$, using $\nrm n=1$, (b) and
\cref{lem:support}(b),
\begin{align*}
\nrm{F(s,x)-F(s',x)}&=\nrm{(\varphi(h_1)-\varphi(h_2))n+(\tail(h_1)-\tail(h_2))x}\\
&\le\abs{\varphi(h_1)-\varphi(h_2)}+\abs{\tail(h_1)-\tail(h_2)}\nrm x
\le\varphi(0)\abs{h_1-h_2}(1+\nrm x)\\
&\le\varphi(0)(1+\nrm x)\abs{\ip wx}\abs{s-s'}=L(x)\abs{s-s'}.
\end{align*}
By \cref{lem:support}(d) in $\orth n$, almost every $x\in\orth n$ satisfies $\ip{a_i}x\ne\ip{a_l}x$
whenever $a_i\ne a_l$. For such $x$, \cref{lem:support}(c) with $p=a_j$, applied to $\psi=\varphi$,
$\psi'(y)=-y\varphi(y)$, and to $\psi=\tail$, $\psi'(y)=-\varphi(y)$ (\cref{lem:phi}(b) and (g)), shows that
$s\mapsto\varphi(h_s(x))$ has derivative $-h(x)\varphi(h(x))\iota(x)$ and $s\mapsto\tail(h_s(x))$
has derivative $-\varphi(h(x))\iota(x)$ at $0$; multiplying by the fixed vectors $n$ and $x$ and
adding, $s\mapsto F(s,x)$ has derivative $D(x)$ at $0$. The theorem gives the integrability of $D$
and the derivative $\int D\,\dd\gauss{\orth n}$ of $s\mapsto\int F(s,x)\,\dd\gauss{\orth n}(x)$ at
$0$; multiplying by $\sqrt{2\pi}$ gives the claim.

Mass. Let $F(s,x)=\tail(h_s(x))$ and $D(x)=-\varphi(h(x))\iota(x)$. By \cref{lem:epigraph}(c),
$\mass{\epi n{a^{(s)}}}=\int F(s,x)\,\dd\gauss{\orth n}(x)$ for every $s$. Each $F(s,\cdot)$ is
continuous, and $F(0,\cdot)$ is integrable since $0\le\tail\le1$ (\cref{lem:phi}(g)); $D$ is measurable
as before. By (b) and \cref{lem:support}(b),
$\abs{F(s,x)-F(s',x)}\le\varphi(0)\abs{\ip wx}\abs{s-s'}\le L(x)\abs{s-s'}$, since
$\varphi(0)\nrm x\abs{\ip wx}\abs{s-s'}\ge0$. For almost every $x$, as above,
\cref{lem:support}(c) with $\psi=\tail$ shows that $s\mapsto F(s,x)$ has derivative $D(x)$ at $0$.
The theorem gives the integrability of $D$ and the derivative $\int D\,\dd\gauss{\orth n}$.
\end{proof}

In \cref{lem:first-order} the two derivatives of (d) are combined into the derivative of
$s\mapsto\defic{\epi n{a^{(s)}}}$ at $0$, which gives the first-order condition at a minimiser of
the deficit.

\section{Proof of Theorem~A}\label{sec:proofA}


This section proves the inequality $\sin(\pi\mass K)\le\nrm{\smom K}$ first for polyhedral cones
with unit normals and then, through \cref{lem:polyhedral}(b), for all closed convex cones. The
argument is variational. Among the families of unit normals whose polyhedral cone has negative
deficit $\defic{\cdot}$ we take the least length $N$ and, among the families of unit normals of
that length, one that minimises the deficit (\cref{prop:polyhedral-bound}). Such a minimiser is written as an epigraph
cone $\epi na$ over the orthogonal complement of the direction $n$ of its first moment
(\cref{lem:epigraph}); moving one point $a_j$ of the family $a$ gives the first-order condition of
\cref{lem:first-order} on the normal cone $\ncone a{a_j}$. On that normal cone the support function
is linear, and a stretch of the space turns the first-order condition into the hypothesis of the
Mills comparison \cref{thm:mills-comparison}, which yields the bound of \cref{prop:vertex}. Summing
these bounds over the normal cones contradicts the negative deficit
(\cref{prop:no-minimiser}). \Cref{lem:regularity} collects the non-degeneracy and continuity facts
that the argument needs. The polyhedral bound $\PB E$ of \cref{prop:polyhedral-bound}(b) is used
again in \cref{prop:upper}.

Two features explain the form of the argument. The first is the arcsine form of the deficit. Under
a motion of the normals the derivative of $\arcsin\nrm{\smom K}$ contains the factor
$1/\sqrt{1-m^2}$, the derivative of $\arcsin$ at $m=\nrm{\smom K}$, and with $\sqrt{2\pi}=2\kap$
and $\pi=2\kap^2$ this produces the constant $\kap\sqrt{1-m^2}$ of \cref{lem:first-order}. At the
end of the proof of \cref{prop:no-minimiser} the bound given by the Mills comparison,
$\frac m{\sqrt{2\pi}}\Exp\,\mills(\sqrt{1-m^2}\abs Z)$, equals $\arcsin(m)/\pi$ by the sector
integral of \cref{lem:sector-moment}, so that the estimate closes exactly in the arcsine form. The
second feature is that the first variation lives on a space of one dimension less. In epigraph
coordinates the mass and the first moment of $\epi na$ are integrals over $\orth n$ of functions
of the support function $h=\hsup a$ (\cref{lem:epigraph}). When the point $a_j$ moves with
velocity $w$, the derivative of $h(x)$ is $\ind{\ncone a{a_j}}(x)\ip wx$ for almost every $x$
(\cref{lem:support}(c),(d)), and on $\ncone a{a_j}$ the function $h$ is the linear function
$\ip{a_j}\cdot$. Stationarity of the deficit is therefore a condition on the cone
$\ncone a{a_j}$ of $\orth n$, weighted by $\varphi(h)$. After the stretch of \cref{prop:vertex}
absorbs the weight, it says that on a closed convex cone $F$ of $\orth n$ the function
$y\mapsto\ip vy-c$ is orthogonal, in $L^2$ of $\gauss{\orth n}$ restricted to $F$, to every
linear function, which is the hypothesis of \cref{thm:mills-comparison}.

Throughout, $E$ is a finite-dimensional real inner product space. For $n\in E$, the orthogonal
complement $\orth n$ is itself a finite-dimensional real inner product space; for a family in
$\orth n$, its support function, normal cones and moved families are taken in $\orth n$
(\cref{def:support}), and $\gauss{\orth n}$ is its standard Gaussian measure.

\subsection{The first-order condition}\label{sec:proofA-first}

\begin{lemma}[The first-order condition]\label{lem:first-order}
Let $n\in E$ with $\nrm n=1$, let $N\in\N$ with $N\ge1$, let $a\colon\nset N\to\orth n$, let
$j\in\nset N$ and let $m\in\R$ with $0<m<1$. Write $h=\hsup a$. Assume that
$\smom{\epi na}=mn$ and that
\[
\defic{\epi na}\le\defic{\epi n{\pert a{a_j}ws}}
\qquad\text{for every }w\in\orth n\text{ and every }s\in\R .
\]
Then for every $w\in\orth n$
\[
\int_{\ncone a{a_j}}\varphi(h(x))\bigl(h(x)-\kap\sqrt{1-m^2}\bigr)\ip wx\,\dd\gauss{\orth n}(x)=0 .
\]
\end{lemma}

\begin{proof}
Fix $w\in\orth n$ and write $A=\ncone a{a_j}$, $\gamma_\perp=\gauss{\orth n}$ and
$\iota(x)=\ind A(x)\ip wx$ for $x\in\orth n$. For $s\in\R$ put
\[
f(s)=\smom{\epi n{\pert a{a_j}ws}}\in E,\qquad q(s)=\mass{\epi n{\pert a{a_j}ws}} .
\]
By \cref{lem:variation}(d), the map
\[
D(x)=-h(x)\varphi(h(x))\iota(x)\,n-\varphi(h(x))\iota(x)\,x\qquad(x\in\orth n)
\]
is $\gamma_\perp$-integrable and $f$ has derivative $f'(0)=\sqrt{2\pi}\int D\,\dd\gamma_\perp$ at
$s=0$; moreover $x\mapsto-\varphi(h(x))\iota(x)$ is $\gamma_\perp$-integrable and $q$ has
derivative $\int-\varphi(h(x))\iota(x)\,\dd\gamma_\perp(x)$ at $s=0$.

Since $\nrm n=1$ and $\ip nx=0$ for $x\in\orth n$, we have
$\ip n{D(x)}=-h(x)\varphi(h(x))\iota(x)$. Hence the functions $x\mapsto h(x)\varphi(h(x))\iota(x)$
(which is $-\ip nD$) and $x\mapsto\varphi(h(x))\iota(x)$ are $\gamma_\perp$-integrable. Put
\[
I_1=\int h(x)\varphi(h(x))\iota(x)\,\dd\gamma_\perp(x),\qquad
I_0=\int\varphi(h(x))\iota(x)\,\dd\gamma_\perp(x).
\]
Since the inner product with $n$ commutes with the integral of the integrable map $D$,
$\ip n{f'(0)}=\sqrt{2\pi}\,(-I_1)$, and the derivative of $q$ at $0$ is $-I_0$.

The family $\pert a{a_j}w0$ is $a$ (\cref{lem:support}(b)), so $f(0)=\smom{\epi na}=mn$ and
$\nrm{f(0)}=m$. The function $s\mapsto\nrm{f(s)}^2$ has derivative $2\ip{f(0)}{f'(0)}$ at $0$, and
since $\nrm{f(0)}^2=m^2\ne0$, the function $s\mapsto\nrm{f(s)}=\sqrt{\nrm{f(s)}^2}$ has derivative
\[
\frac{2\ip{f(0)}{f'(0)}}{2\sqrt{\nrm{f(0)}^2}}
=\frac{2m\ip n{f'(0)}}{2m}
=\frac{2m\sqrt{2\pi}\,(-I_1)}{2m}=-\sqrt{2\pi}\,I_1
\]
at $0$. As $m\ne-1$ and $m\ne1$, $\arcsin$ is differentiable at $m$ with derivative
$1/\sqrt{1-m^2}$. By the chain rule, $s\mapsto\defic{\epi n{\pert a{a_j}ws}}
=\arcsin\nrm{f(s)}-\pi q(s)$ has derivative
\[
\frac{1}{\sqrt{1-m^2}}\bigl(-\sqrt{2\pi}\,I_1\bigr)-\pi\,(-I_0)
\]
at $0$. By hypothesis and $\pert a{a_j}w0=a$, this function attains its minimum at $s=0$, so its
derivative there vanishes (Fermat's rule). Since $\sqrt{1-m^2}>0$, this gives
$-\sqrt{2\pi}\,I_1=-\pi\sqrt{1-m^2}\,I_0$. Insert $\sqrt{2\pi}=2\kap$ (\cref{lem:phi}(a)) and
$\pi=2\kap^2$: then $2\kap I_1=2\kap^2\sqrt{1-m^2}\,I_0$, that is,
\[
\kap\bigl(I_1-\kap\sqrt{1-m^2}\,I_0\bigr)=0,
\]
and since $\kap>0$, $I_1=\kap\sqrt{1-m^2}\,I_0$.

Finally, $A$ is closed (\cref{lem:support}(a)), hence measurable, so the integral of the statement
equals the integral over $\orth n$ of
$\ind A(x)\varphi(h(x))(h(x)-\kap\sqrt{1-m^2})\ip wx
=h(x)\varphi(h(x))\iota(x)-\kap\sqrt{1-m^2}\,\varphi(h(x))\iota(x)$; both terms are integrable,
so the integral is $I_1-\kap\sqrt{1-m^2}\,I_0=0$.
\end{proof}

\subsection{Non-degeneracy and regularity}\label{sec:proofA-regularity}

Clause (b) of the next lemma is the non-degeneracy that makes the set where the support function
vanishes a null set in \cref{prop:no-minimiser}; clauses (d) to (f) serve the compactness argument
of \cref{prop:polyhedral-bound}. For a real inner product space $X$, $N\in\N$ and
$u\colon\nset N\to X$, the set $\pcone u\subseteq X$ is defined as in \cref{def:polycone}, and the
set of maps $\nset N\to X$ carries the product topology.

\begin{lemma}[Non-degeneracy and regularity]\label{lem:regularity}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $g\colon\R\to\R$ be nondecreasing with $0\le g(t)\le1$ for every $t\in\R$, and assume
  $\int_\R t\,\varphi(t)g(t)\,\dd t=0$. Then $g(t)=g(0)$ for every $t\in\R$.
\item Let $K\subseteq E$ be a closed convex cone with $\gauss E(K)>0$, and let $x\in K$ with
  $\ip x{\mom K}=0$. Then $-x\in K$.
\item Let $N\in\N$ and $u\colon\nset N\to E$ with $u_j\ne0$ for every $j\in\nset N$, and assume
  $\gauss E(\pcone u)>0$. Then $\ip{u_j}{\mom{\pcone u}}>0$ for every $j\in\nset N$.
\item Let $X$ be a real inner product space, $N\in\N$, $u^0\colon\nset N\to X$ and $x\in X$ with
  $\ip{u^0_j}x\ne0$ for every $j\in\nset N$. Then there is a neighbourhood $U$ of $u^0$ in the
  space of maps $\nset N\to X$ such that, for every $u\in U$, $x\in\pcone u$ if and only if
  $x\in\pcone{u^0}$.
\item Let $N\in\N$ and $u^0\colon\nset N\to E$ with $u^0_j\ne0$ for every $j\in\nset N$. Then the
  maps $u\mapsto\mass{\pcone u}$ and $u\mapsto\smom{\pcone u}$, from the space of maps
  $\nset N\to E$ to $\R$ and to $E$, are continuous at $u^0$.
\item Let $X$ be a real inner product space, $N\in\N$, $u\colon\nset N\to X$, and $i,j\in\nset N$
  with $i\ne j$ and $u_i=u_j$. Then there is $u'\colon\nset{N-1}\to X$ such that for every
  $k\in\nset{N-1}$ there is $l\in\nset N$ with $u'_k=u_l$, and $\pcone{u'}=\pcone u$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $g$ is monotone, it is measurable, and with $0\le g\le1$ the function
$t\mapsto t\varphi(t)g(t)$ is integrable (\cref{lem:lc-moments}(a)). By \cref{lem:dual-moment}(a), the
function $t\mapsto-t\varphi(t)g(-t)$ is integrable on $(0,\infty)$ and
\[
0=\int_\R t\varphi(t)g(t)\,\dd t=\int_{(0,\infty)}\bigl(-t\varphi(t)g(-t)+t\varphi(t)g(t)\bigr)\,\dd t .
\]
For $t>0$ the integrand on the right is $t\varphi(t)(g(t)-g(-t))\ge0$, since $g(-t)\le g(t)$ and
$\varphi>0$. A nonnegative integrable function with integral $0$ vanishes almost everywhere, so
the integrand vanishes for almost every $t>0$. Let $M\in\R$. The interval $(\max(M,0),\infty)$
has infinite, hence positive, Lebesgue measure, so it contains a point $s$ at which the integrand
vanishes; then $s>M$, $s>0$ and $s\varphi(s)(g(s)-g(-s))=0$, and since $s\varphi(s)>0$ we get
$g(s)=g(-s)$. Now let $t\in\R$ and choose such an $s$ with $s>\abs t$. Monotonicity gives
$g(-s)\le g(t)\le g(s)$ and $g(-s)\le g(0)\le g(s)$, and $g(s)=g(-s)$ forces $g(t)=g(0)$.

(b) If $x=0$, then $-x=0=x\in K$. Let $x\ne0$ and put $e=\nrm x^{-1}x$; then $\nrm e=1$,
$e\in K$ and $x=\nrm x\,e$. Let $g=\smass Ke$. By \cref{lem:sections}(a) and (d), $g$ takes values
in $[0,1]$ and is nondecreasing, because $e\in K$. The identity map of $E$ is
$\gauss E$-integrable, so the inner product with $e$ commutes with the integral defining $\mom K$,
and \cref{lem:sections}(c) with exponent $1$ gives
\[
\int_\R t\varphi(t)g(t)\,\dd t=\int_K\ip ey\,\dd\gauss E(y)=\ip e{\mom K}
=\nrm x^{-1}\ip x{\mom K}=0 .
\]
By (a), $g(t)=g(0)$ for every $t$. By \cref{lem:sections}(c) and $\int\varphi=1$
(\cref{lem:phi}(f)), $\gauss E(K)=\int\varphi(t)g(t)\,\dd t=g(0)$, so $g(0)>0$.

For $k\in\N$ let $S_k=\{w\in\orth e : -ke+w\in K\}$, a closed, hence measurable, subset of
$\orth e$. If $w\in S_k$, then $ke\in K$, and $K$ is closed under addition
(\cref{lem:sections}(d)), so $w=0\cdot e+w=(-ke+w)+ke\in K$; thus $S_k\subseteq S_0$. By
definition, $\gauss{\orth e}(S_k)=\smass Ke(-k)=g(0)=\gauss{\orth e}(S_0)$, and therefore
$\gauss{\orth e}(S_0\setminus S_k)=0$ for every $k$. If $\bigcap_kS_k$ were empty, then
$S_0\subseteq\bigcup_k(S_0\setminus S_k)$ would be a null set, so $g(0)=\gauss{\orth e}(S_0)=0$, a
contradiction. Take $w\in\bigcap_kS_k$. For every $k\in\N$ we have $-(k+1)e+w\in K$, and
multiplying by $(k+1)^{-1}\ge0$ gives $-e+(k+1)^{-1}w\in K$. As $k\to\infty$ these points
converge to $-e$, and $K$ is closed, so $-e\in K$. Hence $-x=\nrm x(-e)\in K$.

(c) Put $K=\pcone u$; it is closed (\cref{lem:polyhedral}(c)), hence measurable. Fix $j$. The identity
map is $\gauss E$-integrable, so $\ip{u_j}{\mom K}=\int_K\ip{u_j}y\,\dd\gauss E(y)$, and the
integrand is integrable and nonnegative on $K$ by the definition of $\pcone u$. The integral of a
nonnegative integrable function over $K$ is positive if and only if the set of points of $K$ where
it does not vanish has positive measure. That set contains
$K\setminus\{y : \ip{u_j}y=0\}$. Since $u_j\ne0$, the hyperplane $\{y:\ip{u_j}y=0\}$ is a
$\gauss E$-null set (\cref{lem:linear}(d)), so
$\gauss E(K\setminus\{y:\ip{u_j}y=0\})=\gauss E(K)>0$.

(d) For each $j$, the map $u\mapsto\ip{u_j}x$ is continuous. If $\ip{u^0_j}x<0$, then
$\ip{u_j}x<0$ for all $u$ near $u^0$, and if $\ip{u^0_j}x>0$, then $\ip{u_j}x>0$ for all $u$ near
$u^0$; in both cases $0\le\ip{u_j}x$ holds if and only if $0\le\ip{u^0_j}x$ holds, for all $u$ in
a neighbourhood $U_j$ of $u^0$. Take $U=\bigcap_{j\in\nset N}U_j$, a finite intersection.

(e) Every $\pcone u$ is closed, hence measurable, so
$\mass{\pcone u}=\int\ind{\pcone u}\,\dd\gauss E$ and
$\smom{\pcone u}=\sqrt{2\pi}\int\ind{\pcone u}(x)\,x\,\dd\gauss E(x)$. The integrands are bounded
in norm by $1$ and by $\nrm x$, and both bounds are $\gauss E$-integrable (a Gaussian measure has
a finite first moment). Since the $u^0_j$ are nonzero, almost every $x$ satisfies
$\ip{u^0_j}x\ne0$ for every $j$ (\cref{lem:linear}(e)). For such $x$, by (d), the maps
$u\mapsto\ind{\pcone u}(x)$ and $u\mapsto\ind{\pcone u}(x)\,x$ are constant on a neighbourhood of
$u^0$, hence continuous at $u^0$. The theorem on continuity of integrals depending on a parameter
under a fixed integrable bound (dominated convergence) gives continuity at $u^0$ of both integrals,
and multiplication by the constant $\sqrt{2\pi}$ preserves it.

(f) Since $i\ne j$, we have $N\ge2$. Let $\tau\colon\nset{N-1}\to\nset N$ be given by $\tau(k)=k$
for $k<j$ and $\tau(k)=k+1$ for $k\ge j$; every $l\in\nset N$ with $l\ne j$ is of the form
$\tau(k)$. Put $u'=u\circ\tau$, so that every $u'_k$ is an entry of $u$. Every condition defining
$\pcone{u'}$ is one of the conditions defining $\pcone u$, so $\pcone u\subseteq\pcone{u'}$.
Conversely, let $y\in\pcone{u'}$ and $l\in\nset N$. If $l\ne j$, write $l=\tau(k)$; then
$\ip{u_l}y=\ip{u'_k}y\ge0$. If $l=j$, write $i=\tau(k)$; then
$\ip{u_j}y=\ip{u_i}y=\ip{u'_k}y\ge0$. Hence $y\in\pcone u$.
\end{proof}

\subsection{The bound at a vertex}\label{sec:proofA-vertex}

On the normal cone $\ncone a{a_j}$ the support function $\hsup a$ coincides with the linear
function $\ip{a_j}\cdot$. The density $\varphi(\ip{a_j}x)$ is absorbed by the stretch
$\stm{a_j}$ of \cref{def:stretch}, which carries $\gauss{\orth n}$ restricted to $\ncone a{a_j}$
with that density onto a multiple of $\gauss{\orth n}$ restricted to a new closed convex cone; the
first-order condition of \cref{lem:first-order} becomes the hypothesis of
\cref{thm:mills-comparison}.

\begin{proposition}[The bound at a vertex]\label{prop:vertex}
Let $n\in E$, let $N\in\N$ with $N\ge1$, let $a\colon\nset N\to\orth n$, let $j\in\nset N$ and let
$m\in\R$ with $0<m<1$. Write $h=\hsup a$ and $A=\ncone a{a_j}$. Assume
\begin{enumerate}[label=(\roman*)]
\item $h(x)\ge0$ for every $x\in\orth n$;
\item $\gauss{\orth n}(\{x\in\orth n : h(x)=0\})=0$;
\item for every $w\in\orth n$,
  $\int_A\varphi(h(x))\bigl(h(x)-\kap\sqrt{1-m^2}\bigr)\ip wx\,\dd\gauss{\orth n}(x)=0$.
\end{enumerate}
Then
\[
\int_A\varphi(h(x))\,\mills(h(x))\,\dd\gauss{\orth n}(x)
\le\Bigl(\int_A\varphi(h(x))\,\dd\gauss{\orth n}(x)\Bigr)\,
\Exp\,\mills\bigl(\sqrt{1-m^2}\,\abs Z\bigr).
\]
\end{proposition}

\begin{proof}
Write $\gamma_\perp=\gauss{\orth n}$, $r=\sqrt{1-m^2}$ and $c=\kap r$. From $0<m<1$ we get
$0<1-m^2<1$, so $0<r<1$ and $0<c<\kap$, and $c/\kap=r$. The set $A$ is closed, hence measurable,
and $h$ is continuous (\cref{lem:support}(a)). The function $\varphi\circ h$ is continuous with
$0\le\varphi(h)\le\varphi(0)$ (\cref{lem:phi}(b)), hence $\gamma_\perp$-integrable. The function
$\mills$ is nonincreasing, hence measurable, positive, and satisfies $\mills(h(x))\le\kap$ because
$h(x)\ge0$ by (i) (\cref{lem:mills}(b)); so $0\le\varphi(h)\mills(h)\le\varphi(0)\kap$ and
$\varphi(h)\mills(h)$ is $\gamma_\perp$-integrable. Put
$P_j=\int_A\varphi(h(x))\,\dd\gamma_\perp(x)\ge0$.

If $P_j=0$, then
\[
\int_A\varphi(h)\mills(h)\,\dd\gamma_\perp\le\int_A\varphi(h)\,\kap\,\dd\gamma_\perp=\kap P_j=0,
\]
and the right side of the claim is $0\cdot\Exp\mills(r\abs Z)=0$.

Let $P_j>0$. Put $\alpha=a_j\in\orth n$, $\rho=\sqrt{1+\nrm\alpha^2}>0$, and let $T=\stm\alpha$
be the stretch of the space $V=\orth n$ along $\alpha$, a linear homeomorphism of $\orth n$
(\cref{def:stretch}). Since $\alpha$ is an entry of $a$, $h(x)=\ip\alpha x$ for $x\in A$
(\cref{lem:support}(a)), and $e^{-t^2/2}=\sqrt{2\pi}\,\varphi(t)$ for every $t$. Hence
\cref{lem:stretch}(e) gives the transfer identity: for every closed $B\subseteq A$ and every
measurable $G\colon\orth n\to\R$,
\begin{equation*}\tag{TI}
\int_{T(B)}G\,\dd\gamma_\perp=\rho\sqrt{2\pi}\int_B\varphi(h(x))\,G(Tx)\,\dd\gamma_\perp(x).
\end{equation*}
Put $v=\rho^{-1}\alpha$ and $F=T(A)$. By \cref{lem:stretch}(a),
$\ip\alpha{Tx}=\rho\ip\alpha x$, so $\ip v{Tx}=\ip\alpha x$ for every $x\in\orth n$, and
$\ip v{Tx}=h(x)$ for $x\in A$. We verify the hypotheses of \cref{thm:mills-comparison} for the
space $H=\orth n$, the set $F$, the vector $v$ and the constant $c$.

The set $F$ is closed, as the image of the closed set $A$ under a homeomorphism; it is convex and
closed under multiplication by nonnegative reals, as the image under a linear map of $A$, which
has these properties (\cref{lem:support}(a)). By (TI) with $B=A$ and
$G=1$, $\gamma_\perp(F)=\rho\sqrt{2\pi}\,P_j>0$. For $y=Tx$ with $x\in A$,
$\ip vy=h(x)\ge0$ by (i). Let $B=A\cap\{x:\ip\alpha x=0\}$, a closed subset of $A$; then
$\{y\in F:\ip vy=0\}=T(B)$. Every $x\in B$ has $h(x)=\ip\alpha x=0$, so $B$ is
$\gamma_\perp$-null by (ii), and (TI) with $G=1$ gives
$\gamma_\perp(T(B))=\rho\sqrt{2\pi}\int_B\varphi(h)\,\dd\gamma_\perp=0$. Let $z\in\orth n$. The
function $y\mapsto(\ip vy-c)\ip zy$ is continuous, and by (TI) and the
self-adjointness $\ip{Tx}z=\ip x{Tz}$ of $T$ (\cref{lem:stretch}(a)),
\[
\int_F(\ip vy-c)\ip zy\,\dd\gamma_\perp(y)
=\rho\sqrt{2\pi}\int_A\varphi(h(x))\bigl(h(x)-c\bigr)\ip{Tz}x\,\dd\gamma_\perp(x)=0,
\]
by (iii) with $w=Tz$. Thus \cref{thm:mills-comparison} applies and gives
\[
\int_F\mills(\ip vy)\,\dd\gamma_\perp(y)\le\gamma_\perp(F)\,\Exp\,\mills\Bigl(\frac c\kap\abs Z\Bigr).
\]
The function $y\mapsto\mills(\ip vy)$ is measurable, and (TI) gives
$\int_F\mills(\ip vy)\,\dd\gamma_\perp(y)=\rho\sqrt{2\pi}\int_A\varphi(h)\mills(h)\,\dd\gamma_\perp$.
With $\gamma_\perp(F)=\rho\sqrt{2\pi}\,P_j$ and $c/\kap=r$ the inequality reads
\[
\rho\sqrt{2\pi}\int_A\varphi(h)\mills(h)\,\dd\gamma_\perp
\le\rho\sqrt{2\pi}\,P_j\,\Exp\,\mills(r\abs Z),
\]
and dividing by $\rho\sqrt{2\pi}>0$ gives the claim.
\end{proof}

\subsection{The polyhedral bound}\label{sec:proofA-polyhedral}

\begin{proposition}[No minimiser with negative deficit]\label{prop:no-minimiser}
There are no $N\in\N$ with $N\ge1$ and $u\colon\nset N\to E$ such that
\begin{enumerate}[label=(\roman*)]
\item $\nrm{u_j}=1$ for every $j\in\nset N$;
\item $u_i\ne u_j$ for all $i,j\in\nset N$ with $i\ne j$;
\item $\defic{\pcone u}<0$;
\item $\defic{\pcone u}\le\defic{\pcone v}$ for every $v\colon\nset N\to E$ with $\nrm{v_j}=1$
  for every $j\in\nset N$.
\end{enumerate}
\end{proposition}

\begin{proof}
Suppose that $N\ge1$ and $u$ satisfy (i) to (iv). Put $K=\pcone u$, $p=\mass K$ and
$m=\nrm{\smom K}$. The set $K$ is closed (\cref{lem:polyhedral}(c)), convex, and closed under
multiplication by nonnegative reals, since each condition $\ip{u_j}x\ge0$ is preserved by
nonnegative linear combinations; so $K$ is a closed convex cone, and it is measurable. By (i),
$u_j\ne0$ for every $j$.

Step 1. $K\subseteq\{x:\ip{u_0}x\ge0\}$, so $p\le1/2$ by \cref{lem:apriori}(a); also
$p\ge0$, and $m\le1$ by \cref{lem:apriori}(b). Hypothesis (iii) says $\arcsin m<\pi p$. If $p=0$,
this would give $\arcsin m<0$, against $m\ge0$; hence $p>0$ and $\gauss E(K)>0$. If $m=1$, it would
give $\pi/2=\arcsin1<\pi p\le\pi/2$; hence $m<1$.

Step 2. By \cref{lem:regularity}(c), $\ip{u_j}{\mom K}>0$, so
$\ip{u_j}{\smom K}=\sqrt{2\pi}\ip{u_j}{\mom K}>0$ for every $j$. Hence $\smom K\ne0$ and $m>0$. Put
$n=m^{-1}\smom K$. Then $\nrm n=1$, $\smom K=mn$, and $c_j=\ip{u_j}n=m^{-1}\ip{u_j}{\smom K}>0$
for every $j$.

Step 3. For $j\in\nset N$ put $a_j=n-c_j^{-1}u_j$. Then
$\ip n{a_j}=\nrm n^2-c_j^{-1}\ip{u_j}n=1-1=0$, so $a\colon\nset N\to\orth n$. Since
$n-a_j=c_j^{-1}u_j$ with $c_j^{-1}>0$, the conditions $\ip{n-a_j}y\ge0$ and $\ip{u_j}y\ge0$ are
equivalent, and $\epi na=K$ (\cref{def:epigraph}).

Step 4. Let $a'\colon\nset N\to\orth n$. For every $j$, $\ip n{n-a'_j}=1$, so
$n-a'_j\ne0$, and $v_j=\nrm{n-a'_j}^{-1}(n-a'_j)$ has norm $1$. Again by positive rescaling,
$\pcone v=\epi n{a'}$. Hypothesis (iv) gives $\defic K\le\defic{\pcone v}=\defic{\epi n{a'}}$.

Step 5. The $a_j$ are pairwise distinct. If $a_i=a_j$ with $i\ne j$, then
$c_i^{-1}u_i=c_j^{-1}u_j$; taking norms, with (i), $c_i^{-1}=c_j^{-1}$, hence $u_i=u_j$, against
(ii).

Write $h=\hsup a$, $\gamma_\perp=\gauss{\orth n}$ and $A_j=\ncone a{a_j}$ for $j\in\nset N$.

Step 6. For every $j\in\nset N$ and $w\in\orth n$,
\[
\int_{A_j}\varphi(h(x))\bigl(h(x)-\kap\sqrt{1-m^2}\bigr)\ip wx\,\dd\gamma_\perp(x)=0 .
\]
Indeed, $\smom{\epi na}=\smom K=mn$, and Step 4 applied to $a'=\pert a{a_j}ws$ gives
$\defic{\epi na}=\defic K\le\defic{\epi n{\pert a{a_j}ws}}$ for all $w\in\orth n$ and $s\in\R$;
\cref{lem:first-order} applies, with $\nrm n=1$ and $0<m<1$.

Step 7. $h(x)\ge0$ for every $x\in\orth n$. By \cref{lem:epigraph}(a), $tn+x\in\epi na$ if and
only if $h(x)\le t$; hence $h(x)n+x\in\epi na=K$. By \cref{lem:dual-moment}(c),
$\ip{h(x)n+x}{\mom K}\ge0$. On the other hand, with $\nrm n=1$ and $\ip nx=0$,
\[
\sqrt{2\pi}\,\ip{h(x)n+x}{\mom K}=\ip{h(x)n+x}{\smom K}=m\ip{h(x)n+x}n=m\,h(x).
\]
So $m\,h(x)\ge0$, and $h(x)\ge0$ because $m>0$.

Step 8. $\gamma_\perp(\{x\in\orth n:h(x)=0\})=0$. Let $x\in\orth n$ with $h(x)=0$. By
\cref{lem:epigraph}(a) with $t=0$, $x\in\epi na=K$. Further $\ip x{\smom K}=m\ip xn=0$, so
$\ip x{\mom K}=0$. By \cref{lem:regularity}(b), $-x\in K=\epi na$, and \cref{lem:epigraph}(a) with
$t=0$ gives $h(-x)\le0$. By \cref{lem:support}(a), $h(-x)\le0$ and $h(x)\le0$ mean
$-\ip{a_l}x\le0$ and $\ip{a_l}x\le0$ for every $l$; hence $\ip{a_l}x=0$ for every $l\in\nset N$.
If some $a_l\ne0$, the set $\{h=0\}$ lies in the hyperplane $\{x:\ip{a_l}x=0\}$ of $\orth n$, which
is $\gamma_\perp$-null (\cref{lem:linear}(d)). Otherwise every $a_l=0$; then $h(x)\le0$ for every $x$
(\cref{lem:support}(a)), so $h=0$ by Step 7, and \cref{lem:epigraph}(c) together with
$\sqrt{2\pi}\,\varphi(0)=1$ (\cref{lem:phi}(b)) gives
\[
m=\ip n{mn}=\ip n{\smom{\epi na}}=\sqrt{2\pi}\int\varphi(h(x))\,\dd\gamma_\perp(x)
=\sqrt{2\pi}\,\varphi(0)=1,
\]
against $m<1$.

Step 9. The functions $\varphi\circ h$ and $(\varphi\circ h)(\mills\circ h)$ are
$\gamma_\perp$-integrable: $h$ is continuous (\cref{lem:support}(a)), $\mills$ is monotone, and
$0\le\varphi(h)\le\varphi(0)$ and $0\le\varphi(h)\mills(h)\le\varphi(0)\kap$, by \cref{lem:phi}(b),
\cref{lem:mills}(b) and Step 7. By \cref{lem:epigraph}(c) and \cref{lem:mills}(a),
\[
p=\mass{\epi na}=\int\tail(h(x))\,\dd\gamma_\perp(x)
=\int\varphi(h(x))\,\mills(h(x))\,\dd\gamma_\perp(x),
\]
and by \cref{lem:epigraph}(c), $m=\ip n{\smom{\epi na}}=\sqrt{2\pi}\int\varphi(h)\,\dd\gamma_\perp$,
so $\int\varphi(h)\,\dd\gamma_\perp=m/\sqrt{2\pi}$.

Step 10. By \cref{lem:support}(e), the integral over $\orth n$ of each of the two integrable
functions of Step 9 is the sum, over the distinct entries $y$ of the family $a$, of its integrals
over $\ncone ay$. By Step 5 the map $j\mapsto a_j$ is injective, so this sum is the sum over
$j\in\nset N$ of the integrals over $A_j$. Steps 6, 7 and 8 are hypotheses (iii), (i) and (ii) of
\cref{prop:vertex} for every $j$, and that proposition gives
\[
p=\sum_{j\in\nset N}\int_{A_j}\varphi(h)\mills(h)\,\dd\gamma_\perp
\le\sum_{j\in\nset N}\Bigl(\int_{A_j}\varphi(h)\,\dd\gamma_\perp\Bigr)\Exp\,\mills\bigl(\sqrt{1-m^2}\abs Z\bigr)
=\frac m{\sqrt{2\pi}}\,\Exp\,\mills\bigl(\sqrt{1-m^2}\abs Z\bigr).
\]

Step 11. Put $\theta=\arcsin m$. Since $0<m<1$, $0<\theta<\pi/2$, and
$\cos\theta=\sqrt{1-m^2}$, $\sin\theta=m$. \Cref{lem:sector-moment} gives
\[
\Exp\,\mills\bigl(\sqrt{1-m^2}\abs Z\bigr)=\Exp\,\mills(\cos\theta\abs Z)
=\frac{\sqrt{2\pi}\,\theta}{\pi\sin\theta}=\frac{\sqrt{2\pi}\arcsin m}{\pi m}.
\]
With Step 10, $p\le\frac m{\sqrt{2\pi}}\cdot\frac{\sqrt{2\pi}\arcsin m}{\pi m}=\arcsin m/\pi$,
that is, $\pi p\le\arcsin m$. This contradicts (iii).
\end{proof}

\begin{proposition}[The polyhedral bound]\label{prop:polyhedral-bound}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every $N\in\N$ with $N\ge1$ and every $u\colon\nset N\to E$ with $\nrm{u_j}=1$ for every
  $j\in\nset N$, $\defic{\pcone u}\ge0$, that is, $\pi\mass{\pcone u}\le\arcsin\nrm{\smom{\pcone u}}$.
\item $\PB E$ holds.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Suppose the contrary. Then there are $N\ge1$ and a family of $N$ unit vectors whose cone has
negative deficit; let $N_0$ be the least such $N$, and $u^1\colon\nset{N_0}\to E$ a family of unit
vectors with $\defic{\pcone{u^1}}<0$. Let $\mathcal S$ be the set of maps $v\colon\nset{N_0}\to E$
with $\nrm{v_j}=1$ for every $j$, the product of $N_0$ copies of the unit sphere of $E$. Since $E$
is finite-dimensional, the unit sphere is compact, and so is the finite product $\mathcal S$. At
every $v\in\mathcal S$ all $v_j$ are nonzero, so by \cref{lem:regularity}(e) the maps
$v\mapsto\smom{\pcone v}$ and $v\mapsto\mass{\pcone v}$ are continuous at $v$; with the continuity of
the norm and of $\arcsin$, the function $v\mapsto\defic{\pcone v}=\arcsin\nrm{\smom{\pcone v}}
-\pi\mass{\pcone v}$ is continuous on $\mathcal S$. As $u^1\in\mathcal S$, this function attains
its minimum on $\mathcal S$ at some $v\in\mathcal S$. Then $\defic{\pcone v}\le\defic{\pcone w}$
for every $w\in\mathcal S$, and $\defic{\pcone v}\le\defic{\pcone{u^1}}<0$.

The entries of $v$ are pairwise distinct. Let $i\ne j$ with $v_i=v_j$. By
\cref{lem:regularity}(f) there is $v'\colon\nset{N_0-1}\to E$ whose entries are entries of $v$,
hence unit vectors, with $\pcone{v'}=\pcone v$, so $\defic{\pcone{v'}}<0$. Since $i\ne j$ lie in
$\nset{N_0}$, $N_0\ge2$, so $N_0-1\ge1$ and $N_0-1<N_0$, against the minimality of $N_0$.

Thus $v$ satisfies hypotheses (i) to (iv) of \cref{prop:no-minimiser} with $N=N_0\ge1$, which is
impossible.

(b) Let $N\in\N$ and $u\colon\nset N\to E$ with $\nrm{u_j}=1$ for every $j$. If $N=0$, then
$\pcone u=E$, $\mass E=1$, and $\sin(\pi\mass{\pcone u})=\sin\pi=0\le\nrm{\smom{\pcone u}}$. Let
$N\ge1$. By (a), $\pi\mass{\pcone u}\le\arcsin\nrm{\smom{\pcone u}}$. Since $u_0\ne0$ and
$\pcone u\subseteq\{x:\ip{u_0}x\ge0\}$, \cref{lem:apriori}(a) gives
$0\le\mass{\pcone u}\le1/2$; the set $\pcone u$ is closed, hence measurable, and
\cref{lem:apriori}(b) gives $0\le\nrm{\smom{\pcone u}}\le1$. By \cref{lem:apriori}(c),
$\sin(\pi\mass{\pcone u})\le\nrm{\smom{\pcone u}}$.
\end{proof}

\begin{theorem}[The first moment bound in every dimension]\label{thm:cone-bound}
For every $d\in\N$ and every closed convex cone $K\subseteq\R^d$,
\[
\frac{\sin(\pi\,\mass K)}{\sqrt{2\pi}}\le\nrm{\mom K}.
\]
\end{theorem}

\begin{proof}
By \cref{prop:polyhedral-bound}(b), $\PB{\R^d}$ holds, and \cref{lem:polyhedral}(b) gives
$\sin(\pi\mass K)\le\nrm{\smom K}=\nrm{\sqrt{2\pi}\,\mom K}=\sqrt{2\pi}\,\nrm{\mom K}$. Divide
by $\sqrt{2\pi}>0$.
\end{proof}

\subsection{Conclusion of the proof}\label{sec:proof-thmA}

Clause (i) of \cref{thm:A} is the case $d\ge1$ of \cref{thm:cone-bound}. Clause (ii) is
\cref{lem:sector}(e). This proves \cref{thm:A}.

For a closed convex cone other than the whole space the inequality of \cref{thm:cone-bound} takes
the following arcsine form.

\begin{corollary}[The arcsine form]\label{cor:arcsin}
Let $d\in\N$ and let $K\subseteq\R^d$ be a closed convex cone with $K\ne\R^d$. Then
$\mass K\le1/2$, $\sqrt{2\pi}\,\nrm{\mom K}\le1$ and
\[
\pi\,\mass K\le\arcsin\bigl(\sqrt{2\pi}\,\nrm{\mom K}\bigr).
\]
\end{corollary}

\begin{proof}
We have $\nrm{\smom K}=\sqrt{2\pi}\,\nrm{\mom K}$. First, $\mass K\le1/2$. If $K$ is empty,
$\mass K=0$. Otherwise take $k_0\in K$; then $0=0\cdot k_0\in K$. Since $K\ne\R^d$, there is
$x_0\in\R^d$ with $x_0\notin K$, and \cref{lem:polyhedral}(a) gives $y\in\R^d$ with $\nrm y=1$,
$\ip y{x_0}<0$ and $\ip yk\ge0$ for every $k\in K$. Then $y\ne0$ and
$K\subseteq\{x:\ip yx\ge0\}$, so $\mass K\le1/2$ by \cref{lem:apriori}(a).

Second, $K$ is closed, hence measurable, and \cref{lem:apriori}(b) gives
$\sqrt{2\pi}\,\nrm{\mom K}=\nrm{\smom K}\le1$.

Third, by \cref{prop:polyhedral-bound}(b) and \cref{lem:polyhedral}(b),
$\sin(\pi\mass K)\le\nrm{\smom K}=\sqrt{2\pi}\,\nrm{\mom K}$. With
$0\le\mass K\le1/2$ and $0\le\sqrt{2\pi}\,\nrm{\mom K}\le1$, \cref{lem:apriori}(c) turns this
into $\pi\mass K\le\arcsin(\sqrt{2\pi}\,\nrm{\mom K})$.
\end{proof}

\begin{corollary}\label{cor:sector-cone}
Let $d\in\N$ with $d\ge2$, and let $e_0,e_1$ be the first two standard basis vectors of $\R^d$.
\begin{enumerate}[label=(\alph*)]
\item Let $\theta\in\R$ with $0<\theta\le\pi/2$. For every $x\in\R^d$, $x\in\psec d\theta$ if and
only if there are real numbers $r,\psi$ with $r\ge0$, $\abs\psi\le\theta$, $x_0=r\cos\psi$ and
$x_1=r\sin\psi$.
\item Let $\theta\in\R$ with $0<\theta\le\pi/2$, and let $u\colon\nset2\to\R^d$ be given by
$u_0=(\sin\theta)\,e_0-(\cos\theta)\,e_1$ and $u_1=(\sin\theta)\,e_0+(\cos\theta)\,e_1$. Then
$\nrm{u_0}=\nrm{u_1}=1$ and $\psec d\theta=\pcone u$, and $\psec d\theta$ is a closed convex cone.
\item Let $p\in\R$ with $0<p\le1/2$. Then $\sin(\pi p)/\sqrt{2\pi}$ is the least element of the set
of numbers $\nrm{\mom K}$, where $K$ ranges over the closed convex cones $K\subseteq\R^d$ with
$\mass K=p$; the set $\psec d{\pi p}$ is a closed convex cone with $\mass{\psec d{\pi p}}=p$ and
$\nrm{\mom{\psec d{\pi p}}}=\sin(\pi p)/\sqrt{2\pi}$.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $0<\theta\le\pi/2$. Then $\sin\theta>0$ and $\cos\theta\ge0$, so
$\abs{x_1}\cos\theta=\abs{x_1\cos\theta}$, and $x\in\psec d\theta$ if and only if
$-x_0\sin\theta\le x_1\cos\theta\le x_0\sin\theta$.

(b) For $y\in\R^d$, $\ip{u_0}y=y_0\sin\theta-y_1\cos\theta$ and
$\ip{u_1}y=y_0\sin\theta+y_1\cos\theta$, so $\ip{u_0}x\ge0$ and $\ip{u_1}x\ge0$ hold together
exactly when the two inequalities above hold; hence $\psec d\theta=\pcone u$. The coordinates of
$u_0$ at $0$ and $1$ are $\sin\theta$ and $-\cos\theta$, so
$\nrm{u_0}^2=\sin^2\theta+\cos^2\theta=1$, and likewise $\nrm{u_1}=1$. The set $\pcone u$ is
closed by \cref{lem:polyhedral}(c), and it is convex and satisfies $tx\in\pcone u$ for $x\in\pcone u$
and $t\ge0$, since each condition $\ip{u_j}x\ge0$ has these properties.

(a) Let $x\in\psec d\theta$. Then $x_0\sin\theta\ge\abs{x_1}\cos\theta\ge0$, so $x_0\ge0$. Let
$r=\sqrt{x_0^2+x_1^2}$ and let $\psi$ be the argument in $(-\pi,\pi]$ of the complex number
$x_0+\mathrm ix_1$, so that $x_0=r\cos\psi$ and $x_1=r\sin\psi$; since $x_0\ge0$,
$\abs\psi\le\pi/2$. If $r=0$, the numbers $r=0$ and $\psi=0$ work. Let $r>0$ and suppose
$\abs\psi>\theta$. If $\psi\ge0$, then $-\pi<\theta-\psi<0$, so
$\sin(\theta-\psi)=\sin\theta\cos\psi-\cos\theta\sin\psi<0$, and multiplying by $r>0$ gives
$x_0\sin\theta-x_1\cos\theta<0$, against $x_1\cos\theta\le x_0\sin\theta$. If $\psi<0$, the same
argument with $\sin(\theta+\psi)<0$ gives $x_0\sin\theta+x_1\cos\theta<0$, against
$-x_0\sin\theta\le x_1\cos\theta$. So $\abs\psi\le\theta$. Conversely, let $r\ge0$,
$\abs\psi\le\theta$, $x_0=r\cos\psi$ and $x_1=r\sin\psi$. If $\psi\ge0$, then
$0\le\theta-\psi\le\pi$ and $0\le\psi\le\pi$, so $\sin(\theta-\psi)\ge0$ and $\sin\psi\ge0$;
the first gives $x_1\cos\theta\le x_0\sin\theta$, and the second, with $\cos\psi\ge0$, gives
$x_1\cos\theta\ge0\ge-x_0\sin\theta$. If $\psi<0$, the same argument with $\sin(\theta+\psi)\ge0$
and $-\sin\psi\ge0$ applies.

(c) We have $0<\pi p\le\pi/2$, so $\psec d{\pi p}$ is a closed convex cone by (b), and
\cref{thm:A}(ii) gives $\mass{\psec d{\pi p}}=p$ and $\nrm{\mom{\psec d{\pi p}}}=\sin(\pi p)/\sqrt{2\pi}$;
so $\sin(\pi p)/\sqrt{2\pi}$ belongs to the set. For every closed convex cone $K\subseteq\R^d$ with
$\mass K=p$, \cref{thm:cone-bound} gives $\sin(\pi p)/\sqrt{2\pi}\le\nrm{\mom K}$.
\end{proof}

The hypothesis $K\ne\R^d$ of \cref{cor:arcsin} cannot be dropped.

\begin{corollary}\label{cor:whole-space}
For every $d\in\N$, the set $\R^d$ is a closed convex cone with $\mass{\R^d}=1$ and
$\mom{\R^d}=0$. In particular $\mass{\R^d}>1/2$,
$\arcsin\bigl(\sqrt{2\pi}\,\nrm{\mom{\R^d}}\bigr)<\pi\,\mass{\R^d}$, and
$\sin(\pi\,\mass{\R^d})/\sqrt{2\pi}=0=\nrm{\mom{\R^d}}$.
\end{corollary}

\begin{proof}
The whole space is closed, convex and invariant under multiplication by $t\ge0$. Since $\gauss d$ is
a probability measure, $\mass{\R^d}=1$, and $\mom{\R^d}=\int x\,\dd\gauss d(x)=0$ is the mean of
the standard Gaussian measure. Then $\arcsin(\sqrt{2\pi}\cdot0)=0<\pi$ and $\sin\pi=0$.
\end{proof}

\begin{corollary}\label{cor:dim-one}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Every closed convex cone $K\subseteq\R^1$ is one of the sets $\emptyset$, $\{0\}$,
$\{x:x_0\ge0\}$, $\{x:x_0\le0\}$ and $\R^1$, and accordingly $\mass K$ is $0$, $0$, $1/2$, $1/2$ or
$1$. In particular $0<\mass K<1/2$ does not hold.
\item For every $d\in\N$ and every closed convex cone $K\subseteq\R^d$ with $\mass K=1/2$,
\[
\nrm{\mom K}=\frac1{\sqrt{2\pi}}=\frac{\sin(\pi\,\mass K)}{\sqrt{2\pi}} .
\]
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let $e_0$ be the standard basis vector of $\R^1$, so that $\ip{e_0}x=x_0$ and $x=y$ whenever
$x_0=y_0$. If $K$ is not empty, it contains some $k$ and hence $0=0\cdot k$. If $x\in K$ with
$x_0\ne0$ and $y\in\R^1$ with $y_0/x_0\ge0$, then $y=(y_0/x_0)\,x\in K$. If $K$ contains points
$x,x'$ with $x_0>0$ and $x'_0<0$, every $y$ is obtained in this way from $x$ or from $x'$, and
$K=\R^1$. If $K$ contains a point with positive coordinate and none with negative coordinate, then
$K=\{x:x_0\ge0\}$; symmetrically $K=\{x:x_0\le0\}$ in the opposite case. If every point of $K$
has coordinate $0$, then $K\subseteq\{0\}$, so $K=\emptyset$ or $K=\{0\}$. For the masses,
$\mass\emptyset=0$ and $\mass{\R^1}=1$; $\{0\}=\{x:\ip{e_0}x=0\}$ has mass $0$, and
$\{x:x_0\ge0\}=\{x:\ip{e_0}x\ge0\}$ and $\{x:x_0\le0\}=\{x:\ip{-e_0}x\ge0\}$ have mass $1/2$, by
\cref{lem:linear}(d). None of the five values lies in $(0,1/2)$.

(b) By \cref{thm:cone-bound} and $\sin(\pi/2)=1$, $1/\sqrt{2\pi}\le\nrm{\mom K}$. Since $K$ is
closed, hence measurable, \cref{lem:apriori}(b) gives $\sqrt{2\pi}\,\nrm{\mom K}=\nrm{\smom K}\le1$.
\end{proof}

\section{Arcsine sums and three-block values}\label{sec:blocks}


This section collects the elementary facts behind the constant $\bbv w$ of \cref{thm:B}. The
arcsine is convex and superadditive on $[0,1]$ (\cref{lem:arcsin}); for positive $a,b,c$ such that the
square of each is less than the sum of the squares of the other two, the arcsines of $a/D$, $b/D$
and $c/D$, where $D$ is the circumdiameter $2abc/\sqrt{\Pi(a,b,c)}$ of the triangle with sides
$a,b,c$ and $\Pi$ is the product defined below, add up to $\pi$ (\cref{lem:acute}); so an arcsine budget bounds the three-block value $\obv$ from below
(\cref{lem:criterion}); and a finite family of nonnegative weights below $\lambda$ with such a budget at
level $\lambda$, no splitting of which into two parts gives both parts total weight at least
$\lambda$, can be merged into three blocks without losing it
(\cref{lem:merge}). In \cref{sec:median} the budget is produced by
the first-moment inequality (\cref{lem:polyhedral}(b) with \cref{prop:polyhedral-bound}(b)) applied to
the normal cones of an extremal configuration, and
\cref{lem:criterion,lem:merge} turn it into a lower bound for a block value. Throughout, for real
numbers $a,b,c$ we write
\[
\Pi(a,b,c)=(a+b+c)(-a+b+c)(a-b+c)(a+b-c),
\]
so that $\obv(a,b,c)=2abc/\sqrt{\Pi(a,b,c)}$ whenever $b^2+c^2>a^2$ (\cref{def:blocks}).

\subsection{The arcsine}\label{sec:blocks-arcsin}

\begin{lemma}\label{lem:arcsin}
\begin{enumerate}[label=(\alph*)]
\item The function $\arcsin$ is convex on $[0,1]$.
\item For real numbers $x,y$ with $x\ge0$, $y\ge0$ and $x+y\le1$,
$\arcsin x+\arcsin y\le\arcsin(x+y)$.
\item Let $I$ be a set, $S\subseteq I$ a finite subset and $g\colon I\to\R$ with $g_i\ge0$ for
every $i\in S$ and $\sum_{i\in S}g_i\le1$. Then
$\sum_{i\in S}\arcsin g_i\le\arcsin\bigl(\sum_{i\in S}g_i\bigr)$.
\item For real numbers $x,y$ with $x\ge0$, $y\ge0$ and $x^2+y^2\le1$,
$\arcsin x+\arcsin y\le\pi/2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $\arcsin$ is continuous on $[0,1]$ and differentiable on the interior $(0,1)$,
with derivative $x\mapsto1/\sqrt{1-x^2}$ there. For $0<x\le y<1$ we have
$0<1-y^2\le1-x^2$, hence $\sqrt{1-y^2}\le\sqrt{1-x^2}$ and $1/\sqrt{1-x^2}\le1/\sqrt{1-y^2}$; so the
derivative is monotone on $(0,1)$. A function that is continuous on a convex subset of $\R$,
differentiable on its interior and has a monotone derivative there is convex on the set.

(b) If $x+y=0$, then $x=y=0$ and both sides vanish. Otherwise put $t=x+y\in(0,1]$. For
$0\le z\le t$ the point $z$ is the convex combination $(z/t)\cdot t+(1-z/t)\cdot0$ of the points
$t$ and $0$ of $[0,1]$, so (a) and $\arcsin0=0$ give the chord bound
$\arcsin z\le(z/t)\arcsin t$. Applying it to $z=x$ and to $z=y$ and adding gives
$\arcsin x+\arcsin y\le(x/t+y/t)\arcsin t=\arcsin t$.

(c) Induction on $S$. For $S=\emptyset$ both sides are $0$. Let $S=S'\cup\{a\}$ with $a\notin S'$,
and let $g$ satisfy the hypotheses for $S$. Then $g_i\ge0$ for $i\in S'$, so
$0\le\sum_{i\in S'}g_i\le\sum_{i\in S}g_i\le1$ since $g_a\ge0$, and the induction hypothesis gives
$\sum_{i\in S'}\arcsin g_i\le\arcsin\sum_{i\in S'}g_i$. By (b) with $x=g_a$ and
$y=\sum_{i\in S'}g_i$,
\[
\sum_{i\in S}\arcsin g_i\le\arcsin g_a+\arcsin\sum_{i\in S'}g_i\le
\arcsin\Bigl(g_a+\sum_{i\in S'}g_i\Bigr)=\arcsin\sum_{i\in S}g_i .
\]

(d) Since $y\ge0$ and $y^2\le1-x^2$, we have $y=\sqrt{y^2}\le\sqrt{1-x^2}$, and the monotonicity of
$\arcsin$ gives $\arcsin y\le\arcsin\sqrt{1-x^2}$. For $x\ge0$ one has
$\arcsin\sqrt{1-x^2}=\arccos x=\pi/2-\arcsin x$, which gives the claim.
\end{proof}

\begin{lemma}\label{lem:acute}
Let $a,b,c$ be real numbers with $a>0$, $b>0$, $c>0$ and
\[
a^2<b^2+c^2,\qquad b^2<a^2+c^2,\qquad c^2<a^2+b^2 .
\]
\begin{enumerate}[label=(\alph*)]
\item Put $u=(b^2+c^2-a^2)/(2bc)$. Then $0<u<1$ and
$\sin(\arccos u)=\sqrt{\Pi(a,b,c)}/(2bc)$.
\item Put $D=2abc/\sqrt{\Pi(a,b,c)}$. Then $a<D$, $b<D$, $c<D$ and
\[
\arcsin(a/D)+\arcsin(b/D)+\arcsin(c/D)=\pi .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $a^2<b^2+c^2<(b+c)^2$, $b^2<a^2+c^2<(a+c)^2$ and $c^2<a^2+b^2<(a+b)^2$, we have
$a<b+c$, $b<a+c$ and $c<a+b$, so the four factors of $\Pi(a,b,c)$ are positive and
$\Pi(a,b,c)>0$. The inequality $u>0$ is $a^2<b^2+c^2$. The inequality $u<1$ is
$b^2+c^2-a^2<2bc$, that is $(b-c)^2<a^2$, which holds because $\abs{b-c}<a$ by the triangle
inequalities just proved. Since $\sin(\arccos u)=\sqrt{1-u^2}$ for $\abs u\le1$, it remains to
note the polynomial identity
\[
(2bc)^2-(b^2+c^2-a^2)^2=\bigl(a^2-(b-c)^2\bigr)\bigl((b+c)^2-a^2\bigr)=\Pi(a,b,c),
\]
which gives $1-u^2=\bigl(\sqrt{\Pi(a,b,c)}/(2bc)\bigr)^2$, and the square root of the square of a
nonnegative number is the number.

(b) As in (a), $\Pi=\Pi(a,b,c)>0$; let $r=\sqrt\Pi>0$, so $r^2=\Pi$ and $D=2abc/r>0$. Put
\[
\alpha_a=\arccos\frac{b^2+c^2-a^2}{2bc},\qquad
\alpha_b=\arccos\frac{a^2+c^2-b^2}{2ac},\qquad
\alpha_c=\arccos\frac{a^2+b^2-c^2}{2ab}.
\]
Part (a), applied to $(a,b,c)$, to $(b,a,c)$ and to $(c,a,b)$ (the hypotheses are symmetric, and
$\Pi$ is unchanged under any permutation of its arguments), shows that the three arguments of
$\arccos$ lie in $(0,1)$, so $\alpha_a,\alpha_b,\alpha_c\in(0,\pi/2)$, and that
\[
\sin\alpha_a=\frac r{2bc}=\frac aD,\qquad\sin\alpha_b=\frac r{2ac}=\frac bD,\qquad
\sin\alpha_c=\frac r{2ab}=\frac cD .
\]
Since $\sin\theta<1$ for $0<\theta<\pi/2$, we get $a/D<1$, $b/D<1$, $c/D<1$, hence $a,b,c<D$.
Since $\alpha_a,\alpha_b,\alpha_c\in[-\pi/2,\pi/2]$, we have $\arcsin(a/D)=\alpha_a$,
$\arcsin(b/D)=\alpha_b$ and $\arcsin(c/D)=\alpha_c$, and it remains to show
$\alpha_a+\alpha_b+\alpha_c=\pi$. Now $\cos\alpha_a=(b^2+c^2-a^2)/(2bc)$, and likewise for $\alpha_b$ and
$\alpha_c$, and $\sin\alpha_a\sin\alpha_b=r^2/(4abc^2)=\Pi/(4abc^2)$. Hence
$\cos(\alpha_a+\alpha_b)=\cos\alpha_a\cos\alpha_b-\sin\alpha_a\sin\alpha_b$ equals
$-\cos\alpha_c=\cos(\pi-\alpha_c)$, because, after multiplication by $4abc^2$, this is the identity
\[
(b^2+c^2-a^2)(a^2+c^2-b^2)-\Pi(a,b,c)=-2c^2(a^2+b^2-c^2),
\]
which follows from $(c^2+b^2-a^2)(c^2-b^2+a^2)=c^4-(a^2-b^2)^2$ and
$\Pi(a,b,c)=2a^2b^2+2b^2c^2+2c^2a^2-a^4-b^4-c^4$. Both $\alpha_a+\alpha_b$ and $\pi-\alpha_c$ lie in
$[0,\pi]$, where $\cos$ is injective, so $\alpha_a+\alpha_b=\pi-\alpha_c$.
\end{proof}

\subsection{Three-block values}\label{sec:blocks-values}

\begin{lemma}\label{lem:criterion}
\begin{enumerate}[label=(\alph*)]
\item Let $a,b,c$ be real numbers with $b\le a$, $c\le b$, $0\le c$, $a<1$ and
$\pi\le\arcsin a+\arcsin b+\arcsin c$. Then $1\le\obv(a,b,c)$.
\item For all real $a,b,c\ge0$, $\obv(a,b,c)\ge0$. For real $a,b$ with $b\le a$ and $0\le b$,
$\obv(a,b,0)=b$. For all real $a,b,c$ and every real $t>0$,
$\obv(ta,tb,tc)=t\,\obv(a,b,c)$.
\item For every commutative additive monoid $A$, every permutation $\sigma$ of $\nset3$ and every
$f\colon\nset3\to A$, $f(\sigma(0))+f(\sigma(1))+f(\sigma(2))=f(0)+f(1)+f(2)$. For every
$s\colon\nset3\to\R$ there is a permutation $\sigma$ of $\nset3$ with
\[
\max(s_0,\max(s_1,s_2))=s_{\sigma(2)},\qquad \min(s_0,\min(s_1,s_2))=s_{\sigma(0)},
\]
\[
s_0+s_1+s_2-\max(s_0,\max(s_1,s_2))-\min(s_0,\min(s_1,s_2))=s_{\sigma(1)},
\]
and $s_{\sigma(0)}\le s_{\sigma(1)}\le s_{\sigma(2)}$. Consequently, for all $k\in\N$,
$w\colon\nset k\to\R$ and $\beta\colon\nset k\to\nset3$ there is a permutation $\sigma$ of $\nset3$
such that, with $s_j=\bsum w\beta j$,
\[
\bv w\beta=\obv\bigl(s_{\sigma(2)},s_{\sigma(1)},s_{\sigma(0)}\bigr),\qquad
s_{\sigma(0)}\le s_{\sigma(1)}\le s_{\sigma(2)} .
\]
\item Let $k\in\N$, $w\colon\nset k\to\R$, $\beta\colon\nset k\to\nset3$ and $\lambda>0$ a real
number, and write $s_j=\bsum w\beta j$. If $0\le s_j<\lambda$ for every $j\in\nset3$ and
$\pi\le\sum_{j\in\nset3}\arcsin(s_j/\lambda)$, then $\lambda\le\bv w\beta$.
\item Let $k\in\N$ and $w\colon\nset k\to\R$. Then $\bv w\beta\le\bbv w$ for every
$\beta\colon\nset k\to\nset3$. If $w_i\ge0$ for every $i\in\nset k$, then $\bv w\beta\ge0$ for
every $\beta$ and $\bbv w\ge0$. If $\beta\colon\nset k\to\nset3$ satisfies $\bsum w\beta0\ge0$,
$\bsum w\beta1\ge0$ and $\bsum w\beta2=0$, then $\bv w\beta=\min(\bsum w\beta0,\bsum w\beta1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose first $b^2+c^2\le a^2$. Then $b^2+c^2<1$, so \cref{lem:arcsin}(d) (with $b\ge c\ge0$)
gives $\arcsin b+\arcsin c\le\pi/2$, and $\arcsin a<\pi/2$ because $a<1$; the sum of the three
arcsines is then less than $\pi$, against the hypothesis. Hence $a^2<b^2+c^2$, and
$\obv(a,b,c)=2abc/\sqrt{\Pi(a,b,c)}$. Then $c>0$: for $c=0$ we would have $a^2<b^2$, whereas
$0\le b\le a$. So $0<c\le b\le a$, and $b^2\le a^2<a^2+c^2$, $c^2\le b^2<a^2+b^2$.
\Cref{lem:acute}(b) applies: with $D=2abc/\sqrt{\Pi(a,b,c)}$ we have $a,b,c<D$ and
$\arcsin(a/D)+\arcsin(b/D)+\arcsin(c/D)=\pi$. Suppose $D<1$. Since $0<a<D$, we have $0<D<1$. For $t\in\{a,b,c\}$ we have $t>0$,
hence $t<t/D$, and $t/D<1$; since $\arcsin$ is strictly increasing on $[-1,1]$,
$\arcsin t<\arcsin(t/D)$. Adding the three inequalities gives
$\arcsin a+\arcsin b+\arcsin c<\pi$, a contradiction. So $\obv(a,b,c)=D\ge1$.

(b) For $a,b,c\ge0$ both branches of \cref{def:blocks} are nonnegative. If $0\le b\le a$, then
$b^2+0^2\le a^2$, so $\obv(a,b,0)=\min(a,b+0)=b$. Let $t>0$. Since $t^2>0$, the condition
$(tb)^2+(tc)^2\le(ta)^2$ is equivalent to $b^2+c^2\le a^2$, so both sides are computed in the same
branch. In the first branch $\min(ta,tb+tc)=t\min(a,b+c)$. In the second,
$\Pi(ta,tb,tc)=(t^2)^2\,\Pi(a,b,c)$, hence $\sqrt{\Pi(ta,tb,tc)}=t^2\sqrt{\Pi(a,b,c)}$. If
$\sqrt{\Pi(a,b,c)}=0$, both sides vanish by the convention $x/0=0$; otherwise
$2t^3abc/\bigl(t^2\sqrt{\Pi(a,b,c)}\bigr)=t\cdot2abc/\sqrt{\Pi(a,b,c)}$.

(c) The first statement is the invariance of a finite sum under a bijection of the index set. For
$s\colon\nset3\to\R$ let $\sigma$ be a permutation of $\nset3$ for which $j\mapsto s_{\sigma(j)}$ is
monotone (a sorting permutation). Every $i\in\nset3$ is $\sigma(j)$ for some $j$, so
$s_{\sigma(0)}\le s_i\le s_{\sigma(2)}$; hence $\max(s_0,\max(s_1,s_2))=s_{\sigma(2)}$ and
$\min(s_0,\min(s_1,s_2))=s_{\sigma(0)}$, and the first statement with $f=s$ gives the formula for
$s_{\sigma(1)}$. For the last statement apply this to $s_j=\bsum w\beta j$ and insert the three
identities into the definition of $\bv w\beta$ (\cref{def:blocks}).

(d) Take $\sigma$ from (c), so that $\bv w\beta=\obv(s_{\sigma(2)},s_{\sigma(1)},s_{\sigma(0)})$
and $s_{\sigma(0)}\le s_{\sigma(1)}\le s_{\sigma(2)}$. Put $a=s_{\sigma(2)}/\lambda$,
$b=s_{\sigma(1)}/\lambda$ and $c=s_{\sigma(0)}/\lambda$. Then $c\le b\le a$, $c\ge0$, $a<1$, and by
the first statement of (c) $\arcsin a+\arcsin b+\arcsin c=\sum_j\arcsin(s_j/\lambda)\ge\pi$. By (a),
$\obv(a,b,c)\ge1$. Since $s_{\sigma(j)}=\lambda\cdot(s_{\sigma(j)}/\lambda)$, the homogeneity of (b)
gives $\bv w\beta=\lambda\,\obv(a,b,c)\ge\lambda$.

(e) The first statement holds because $\bbv w$ is the maximum of $\bv w{\beta'}$ over all $\beta'$.
If $w\ge0$, every block sum is nonnegative, and $\bv w\beta\ge0$ by (c) and the first statement of
(b); then $\bbv w\ge\bv w{\beta_0}\ge0$ for the constant map $\beta_0=0$. For the last statement
write $s_j=\bsum w\beta j$; with $s_2=0$ and $s_0,s_1\ge0$ the definition gives
$\max(s_0,\max(s_1,0))=\max(s_0,s_1)$, $\min(s_0,\min(s_1,0))=0$ and middle term
$s_0+s_1-\max(s_0,s_1)=\min(s_0,s_1)$, so
$\bv w\beta=\obv(\max(s_0,s_1),\min(s_0,s_1),0)=\min(s_0,s_1)$ by (b).
\end{proof}

Part (d) is the form in which the constant enters the proof of \cref{prop:upper}: three blocks
whose weights are nonnegative and stay below $\lambda$ and whose normalised arcsines add up to at least $\pi$ force
$\lambda\le\bv w\beta\le\bbv w$.

\subsection{Merging into three blocks}\label{sec:blocks-merge}

For a set $A$, a finite subset $P\subseteq A$, a function $\omega\colon A\to\R$ and a subset
$T\subseteq A$ we write $\omega(P\cap T)=\sum_{y\in P\cap T}\omega(y)$ and
$\omega(P\setminus T)=\sum_{y\in P\setminus T}\omega(y)$.

\begin{lemma}\label{lem:merge}
\begin{enumerate}[label=(\alph*)]
\item Let $A$ and $C$ be sets, $P\subseteq A$ finite, $\omega\colon A\to\R$, $\beta\colon A\to C$
and $T\subseteq C$ finite. Then
\[
\sum_{y\in P,\ \beta(y)\in T}\omega(y)=\sum_{l\in T}\ \sum_{y\in P,\ \beta(y)=l}\omega(y).
\]
\item Let $A$ be a set, $P\subseteq A$ finite, $\omega\colon A\to\R$ with $\omega(y)\ge0$ for
$y\in P$, and $\lambda>0$ a real number. Assume
\begin{enumerate}[label=(\arabic*)]
\item $\omega(y)<\lambda$ for every $y\in P$;
\item $\pi\le\sum_{y\in P}\arcsin(\omega(y)/\lambda)$;
\item for every finite $T\subseteq A$, $\omega(P\cap T)<\lambda$ or $\omega(P\setminus T)<\lambda$.
\end{enumerate}
Then there is a map $\ell\colon A\to\nset3$ such that, with
$\Omega_j=\sum_{y\in P,\ \ell(y)=j}\omega(y)$, we have $\Omega_j<\lambda$ for every $j\in\nset3$ and
$\pi\le\sum_{j\in\nset3}\arcsin(\Omega_j/\lambda)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The sets $\{y\in P:\beta(y)=l\}$, $l\in T$, are pairwise disjoint and their union is
$\{y\in P:\beta(y)\in T\}$; sum over this partition.

(b) For a map $\beta\colon A\to A$ and $l\in A$ put $G_\beta(l)=\sum_{y\in P,\ \beta(y)=l}\omega(y)$,
the weight of the group $\{y\in P:\beta(y)=l\}$; it is nonnegative. Let $L_\beta=\beta(P)$ be the
finite set of labels in use. By (a) with $C=A$, for every finite $T\subseteq A$,
\[
\sum_{y\in P,\ \beta(y)\in T}\omega(y)=\sum_{l\in T}G_\beta(l),\qquad
\sum_{y\in P,\ \beta(y)\notin T}\omega(y)=\sum_{l\in L_\beta\setminus T}G_\beta(l),
\]
the second because $\{y\in P:\beta(y)\notin T\}$ is the union of the groups with labels in
$L_\beta\setminus T$. Hypothesis (3), applied to the finite set $\{y\in P:\beta(y)\in T\}$, shows:
\begin{equation*}
\text{for every }\beta\text{ and finite }T\subseteq A,\quad
\sum_{l\in T}G_\beta(l)<\lambda\quad\text{or}\quad\sum_{l\in L_\beta\setminus T}G_\beta(l)<\lambda .
\tag{S}
\end{equation*}
Call $\beta$ admissible if $G_\beta(l)<\lambda$ for every $l\in L_\beta$ and
$\pi\le\sum_{l\in L_\beta}\arcsin(G_\beta(l)/\lambda)$. The identity map is admissible: for
$l\in P$ its only group is $\{l\}$, so $G_{\mathrm{id}}(l)=\omega(l)$, and $L_{\mathrm{id}}=P$;
hypotheses (1) and (2) give admissibility. Let $n$ be the least cardinality of $L_\beta$ over all
admissible $\beta$, and fix an admissible $\beta$ with $\abs{L_\beta}=n$; write $L=L_\beta$ and
$G=G_\beta$.

We show $n\le3$. Suppose $n\ge4$; we construct an admissible $\beta'$ with $\abs{L_{\beta'}}=n-1$,
against the minimality of $n$.

First, there are $l_1\ne l_2$ in $L$ with $G(l_1)+G(l_2)\le\lambda$. Otherwise
$G(l)+G(l')>\lambda$ for all distinct $l,l'\in L$. Choose four distinct labels $a,b,c,d\in L$. By
(S) for $T=\{a,b\}$, either $G(a)+G(b)<\lambda$, which is excluded, or
$\sum_{l\in L\setminus\{a,b\}}G(l)<\lambda$; but this sum is at least $G(c)+G(d)>\lambda$, since
all terms are nonnegative. Both are impossible.

Second, $G(l_1)+G(l_2)<\lambda$. Suppose $G(l_1)+G(l_2)=\lambda$. By (S) for
$T=\{l_1,l_2\}$, since $G(l_1)+G(l_2)<\lambda$ fails, $R=\sum_{l\in L\setminus\{l_1,l_2\}}G(l)<\lambda$.
By \cref{lem:arcsin}(b), applied to $G(l_1)/\lambda$ and $G(l_2)/\lambda$, whose sum is $1$,
$\arcsin(G(l_1)/\lambda)+\arcsin(G(l_2)/\lambda)\le\arcsin1=\pi/2$. By \cref{lem:arcsin}(c),
applied to the numbers $G(l)/\lambda\ge0$, $l\in L\setminus\{l_1,l_2\}$, with sum $R/\lambda\le1$,
\[
\sum_{l\in L\setminus\{l_1,l_2\}}\arcsin(G(l)/\lambda)\le\arcsin(R/\lambda)<\pi/2,
\]
because $R/\lambda<1$. Adding, $\sum_{l\in L}\arcsin(G(l)/\lambda)<\pi$, against admissibility.

Third, define $\beta'(y)=l_1$ if $\beta(y)=l_2$ and $\beta'(y)=\beta(y)$ otherwise. Then
$L_{\beta'}=L\setminus\{l_2\}$, which has $n-1$ elements; the group of $l_1$ under $\beta'$ is the
union of the groups of $l_1$ and $l_2$ under $\beta$, so $G_{\beta'}(l_1)=G(l_1)+G(l_2)<\lambda$ by
(a) with $T=\{l_1,l_2\}$; and $G_{\beta'}(l)=G(l)$ for $l\notin\{l_1,l_2\}$. So all group weights of
$\beta'$ are less than $\lambda$, and by \cref{lem:arcsin}(b), applicable since
$G(l_1)/\lambda+G(l_2)/\lambda\le1$,
\[
\sum_{l\in L_{\beta'}}\arcsin\frac{G_{\beta'}(l)}\lambda
=\arcsin\frac{G(l_1)+G(l_2)}\lambda+\sum_{l\in L\setminus\{l_1,l_2\}}\arcsin\frac{G(l)}\lambda
\ge\sum_{l\in L}\arcsin\frac{G(l)}\lambda\ge\pi .
\]
Thus $\beta'$ is admissible, which is the announced contradiction. Hence $n\le3$.

Since $\abs L\le3$, there is an injective map $e\colon L\to\nset3$. Put $\ell(y)=e(\beta(y))$ if
$\beta(y)\in L$ and $\ell(y)=0$ otherwise; for $y\in P$ we have $\beta(y)\in L$, so
$\ell(y)=e(\beta(y))$. For $l\in L$, injectivity of $e$ gives
$\{y\in P:\ell(y)=e(l)\}=\{y\in P:\beta(y)=l\}$, so $\Omega_{e(l)}=G(l)<\lambda$. For
$j\in\nset3$ outside $e(L)$ no $y\in P$ has $\ell(y)=j$, so $\Omega_j=0<\lambda$. Finally, all terms
$\arcsin(\Omega_j/\lambda)$ are nonnegative because $\Omega_j\ge0$, so
\[
\sum_{j\in\nset3}\arcsin(\Omega_j/\lambda)\ge\sum_{j\in e(L)}\arcsin(\Omega_j/\lambda)
=\sum_{l\in L}\arcsin(G(l)/\lambda)\ge\pi .\qedhere
\]
\end{proof}

For the side lengths of a triangle the three-block value is the least level at which the arcsine
sum drops to $\pi$.

\begin{lemma}\label{lem:W-threshold}
Let $a,b,c$ be real numbers with $0\le c\le b\le a$, $a>0$ and $a\le b+c$, and put
$W=\obv(a,b,c)$. Then $a\le W$,
\[
\arcsin(a/W)+\arcsin(b/W)+\arcsin(c/W)\le\pi,
\]
and $\pi<\arcsin(a/D)+\arcsin(b/D)+\arcsin(c/D)$ for every real $D$ with $a\le D<W$. Hence $W$ is
the least element of the set of real numbers $D$ with $a\le D$ and
$\arcsin(a/D)+\arcsin(b/D)+\arcsin(c/D)\le\pi$.
\end{lemma}

\begin{proof}
Suppose first $b^2+c^2\le a^2$. Then $W=\min(a,b+c)=a$, and $\arcsin(a/a)=\pi/2$. The numbers
$b/a$ and $c/a$ are nonnegative with $(b/a)^2+(c/a)^2\le1$, so
$\arcsin(b/a)+\arcsin(c/a)\le\pi/2$ by \cref{lem:arcsin}(d), and the sum of the three arcsines is
at most $\pi$. No $D$ satisfies $a\le D<a$, and every $D$ in the set satisfies $D\ge a=W$.

Otherwise $a^2<b^2+c^2$. Then $c>0$, since $c=0$ would give $a^2<b^2$, whereas $0\le b\le a$; so
$b>0$, and $b^2\le a^2<a^2+c^2$, $c^2\le b^2<a^2+b^2$. \Cref{lem:acute}(b) gives $a,b,c<W$ and
$\arcsin(a/W)+\arcsin(b/W)+\arcsin(c/W)=\pi$; in particular $a\le W$. Let $a\le D<W$. Then $D>0$,
and for $t\in\{a,b,c\}$ we have $t>0$ and $t\le a\le D$, so $0<t/W<t/D\le1$, and the strict
monotonicity of $\arcsin$ on $[-1,1]$ gives $\arcsin(t/W)<\arcsin(t/D)$. Adding the three
inequalities gives $\pi<\arcsin(a/D)+\arcsin(b/D)+\arcsin(c/D)$. Hence a $D$ with $a\le D$ and
arcsine sum at most $\pi$ cannot satisfy $D<W$, and $W$ itself lies in the set.
\end{proof}

\section{The weighted median and proof of Theorem~B}\label{sec:median}


This section proves \cref{thm:B}. We first collect the properties of $\mu$ and of the weighted
median value $M$ that the argument needs: continuity, translation invariance and homogeneity, the
comparison of $\mu$ with distances (\cref{lem:mu}), weak and strong duality for $M$
(\cref{lem:median}), and the derivative of $\mu$ when the copies of one point are moved, which is
the scaled first moment of the normal cone at that point (\cref{lem:gradient}). The upper bound
$M\le\bbv w\,\mu$ (\cref{prop:upper}) is proved by an extremal argument: at a configuration that
maximises $M$ under the normalisation $\mu=1$, with maximum value $\lambda$, the first-order
condition gives $\lambda\nrm{\smom{N_y}}\le\fw y$ for the normal cone $N_y$ at every distinct point
$y$ of the configuration, where $\fw y$ is the weight carried by $y$; the first-moment inequality for closed
convex cones, in the form of \cref{lem:polyhedral}(b) and \cref{prop:polyhedral-bound}(b), turns this
into an arcsine budget, and \cref{lem:merge,lem:criterion} convert the budget into a
three-block value that would exceed $\bbv w$. Planar configurations of three points give equality
(\cref{prop:attain}), and for nonnegative weights with $\bbv w>0$ the configurations with
equality and $\mu>0$ are determined in \cref{sec:equality}. For $2m+1$ unit weights $\bbv w$ is computed explicitly
(\cref{prop:odd}). In this section $E$ is a finite-dimensional real inner product space, as in
\cref{sec:conventions}, and $E^k$ carries the product topology and the distance
$\operatorname{dist}(x,y)=\max_i\nrm{x_i-y_i}$. For $k\in\N$, $x\colon\nset k\to E$ and $c\in E$ we
write $x+c$ for the family $i\mapsto x_i+c$, and $tx$ for $i\mapsto tx_i$ when $t\in\R$. We write
$\mathbf 1$ for the family of unit weights $i\mapsto1$ on $\nset k$.

\subsection{The quantity \texorpdfstring{$\mu$}{mu} and the weighted median value}\label{sec:median-mu}

\begin{lemma}\label{lem:mu}
Let $k\in\N$ with $k\ge1$, and let $x,y\colon\nset k\to E$.
\begin{enumerate}[label=(\alph*)]
\item For every $g\in E$: $\hsup0(g)=0$ for the constant family $0$;
$\abs{\hsup x(g)-\hsup y(g)}\le\bigl(\sum_{i\in\nset k}\nrm{x_i-y_i}\bigr)\nrm g$;
$\hsup{x+c}(g)=\hsup x(g)+\ip cg$ for every $c\in E$; and $\hsup{tx}(g)=t\,\hsup x(g)$ for every
real $t\ge0$.
\item The function $\hsup x$ is $\gauss E$-integrable, and
\[
\abs{\iv x-\iv y}\le\sqrt{2\pi}\Bigl(\int\nrm g\,\dd\gauss E(g)\Bigr)\sum_{i\in\nset k}\nrm{x_i-y_i}.
\]
The map $x\mapsto\iv x$ is continuous on $E^k$.
\item $\iv{x+c}=\iv x$ for every $c\in E$, and $\iv{tx}=t\,\iv x$ for every real $t\ge0$.
\item $\nrm{x_i-x_l}\le\iv x$ for all $i,l\in\nset k$; in particular $\iv x\ge0$.
\item For every $q\colon\nset3\to E$ and every $\beta\colon\nset k\to\nset3$,
\[
\iv{(q_{\beta(i)})_{i\in\nset k}}\le\tfrac12\bigl(\nrm{q_0-q_1}+\nrm{q_1-q_2}+\nrm{q_2-q_0}\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Since $k\ge1$, $\hsup x(g)$ is the maximum of the numbers $\ip{x_i}g$: we have
$\ip{x_i}g\le\hsup x(g)$ for every $i$, and $\hsup x(g)\le t$ if and only if $\ip{x_i}g\le t$ for
every $i$; moreover $\hsup x$ is continuous (\cref{lem:support}(a)). By definition
$\iv x=\sqrt{2\pi}\int\hsup x\,\dd\gauss E$ (\cref{def:median}).

(a) All $\ip0g$ vanish, so $\hsup0(g)\le0$, and $\hsup0(g)\ge\ip0g=0$. For every $i$, by the
Cauchy--Schwarz inequality,
$\ip{x_i}g\le\ip{y_i}g+\nrm{x_i-y_i}\nrm g\le\hsup y(g)+(\sum_j\nrm{x_j-y_j})\nrm g$; taking the
maximum over $i$ gives $\hsup x(g)\le\hsup y(g)+(\sum_j\nrm{x_j-y_j})\nrm g$, and exchanging $x$
and $y$ gives the bound for the absolute value. Next, $\ip{x_i+c}g=\ip{x_i}g+\ip cg$ for every
$i$, so both $\hsup{x+c}(g)\le\hsup x(g)+\ip cg$ and $\hsup x(g)\le\hsup{x+c}(g)-\ip cg$ follow
from the characterisation of the maximum. For $t=0$ the family $tx$ is $0$ and both sides vanish.
For $t>0$, $\ip{tx_i}g=t\ip{x_i}g\le t\hsup x(g)$ gives $\hsup{tx}(g)\le t\hsup x(g)$, and
$\ip{x_i}g\le t^{-1}\hsup{tx}(g)$ gives the reverse inequality.

(b) By (a) with $y=0$, $\abs{\hsup x(g)}\le(\sum_i\nrm{x_i})\nrm g$. The function
$g\mapsto\nrm g$ is $\gauss E$-integrable, since the identity map of $E$ is (a Gaussian measure has
a finite first moment), and $\hsup x$ is continuous, hence
measurable; so $\hsup x$ is integrable. Then
\[
\abs{\iv x-\iv y}=\sqrt{2\pi}\,\Bigl|\int(\hsup x-\hsup y)\,\dd\gauss E\Bigr|
\le\sqrt{2\pi}\int\abs{\hsup x-\hsup y}\,\dd\gauss E
\le\sqrt{2\pi}\Bigl(\sum_i\nrm{x_i-y_i}\Bigr)\int\nrm g\,\dd\gauss E(g)
\]
by (a). Since $\nrm{x_i-y_i}\le\operatorname{dist}(x,y)$ for every $i$, the map $\mu$ is Lipschitz
on $E^k$ with constant $\sqrt{2\pi}\,k\int\nrm g\,\dd\gauss E(g)$, hence continuous.

(c) The identity map is $\gauss E$-integrable, and $\int g\,\dd\gauss E(g)=0$ because $\gauss E$ is
invariant under $g\mapsto-g$ (\cref{lem:linear}(f)), so
$\int\ip cg\,\dd\gauss E(g)=\ip c{\int g\,\dd\gauss E(g)}=0$. Integrating (a) gives
$\int\hsup{x+c}\,\dd\gauss E=\int\hsup x\,\dd\gauss E$ (both integrands are integrable by (b)). The
second statement follows by integrating $\hsup{tx}=t\,\hsup x$.

(d) For every $g$,
\[
\hsup x(g)\ge\max\bigl(\ip{x_i}g,\ip{x_l}g\bigr)
=\tfrac12\bigl(\ip{x_i}g+\ip{x_l}g\bigr)+\tfrac12\abs{\ip{x_i-x_l}g}.
\]
The right-hand side is integrable. The linear terms have integral $0$, as in (c), and
$\int\abs{\ip vg}\,\dd\gauss E(g)=\nrm v/\kap$ for every $v\in E$ (\cref{lem:linear}(h)). Integrating
gives $\int\hsup x\,\dd\gauss E\ge\nrm{x_i-x_l}/(2\kap)$; multiplying by $\sqrt{2\pi}=2\kap$ gives
$\nrm{x_i-x_l}\le\iv x$. The case $i=l=0$ gives $\iv x\ge0$.

(e) Write $p=(q_{\beta(i)})_i$. For three real numbers $a_0,a_1,a_2$,
\[
\max(a_0,\max(a_1,a_2))-\min(a_0,\min(a_1,a_2))\le\tfrac12\bigl(\abs{a_0-a_1}+\abs{a_1-a_2}+\abs{a_2-a_0}\bigr).
\]
Indeed, the maximum is $a_j$ and the minimum is $a_l$ for some $j,l\in\nset3$, which gives nine
cases. If $j=l$, the left side is $0$. If $j\ne l$, let $r$ be the third index; then
$a_j-a_l\le\abs{a_j-a_l}$ and $a_j-a_l=(a_j-a_r)+(a_r-a_l)\le\abs{a_j-a_r}+\abs{a_r-a_l}$, and
the mean of these two bounds is the right side.
For a family $q$ of three points, $\hsup q(g)=\max(\ip{q_0}g,\max(\ip{q_1}g,\ip{q_2}g))$. Every
$\ip{p_i}g=\ip{q_{\beta(i)}}g$ is at most $\hsup q(g)$, so $\hsup p\le\hsup q$ pointwise and
$\int\hsup p\,\dd\gauss E\le\int\hsup q\,\dd\gauss E$. Let $-q$ be the family $j\mapsto-q_j$. Then
$\hsup{-q}(g)=\hsup q(-g)$; since $\gauss E$ is invariant under $g\mapsto-g$ (\cref{lem:linear}(f)) and
$\hsup q$ is continuous, the change of variables $g\mapsto-g$ gives
$\int\hsup{-q}\,\dd\gauss E=\int\hsup q\,\dd\gauss E$. Moreover
$\hsup{-q}(g)=-\min(\ip{q_0}g,\min(\ip{q_1}g,\ip{q_2}g))$, so the three-number inequality with
$a_j=\ip{q_j}g$ gives
\[
\hsup q(g)+\hsup{-q}(g)\le\tfrac12\bigl(\abs{\ip{q_0-q_1}g}+\abs{\ip{q_1-q_2}g}+\abs{\ip{q_2-q_0}g}\bigr).
\]
Integrating, with $\int\abs{\ip vg}\,\dd\gauss E(g)=\nrm v/\kap$, gives
$2\int\hsup q\,\dd\gauss E\le(\nrm{q_0-q_1}+\nrm{q_1-q_2}+\nrm{q_2-q_0})/(2\kap)$. Hence
$\iv p=2\kap\int\hsup p\,\dd\gauss E\le2\kap\int\hsup q\,\dd\gauss E\le
\frac12(\nrm{q_0-q_1}+\nrm{q_1-q_2}+\nrm{q_2-q_0})$.
\end{proof}

\begin{lemma}\label{lem:median}
Let $k\in\N$, $w\colon\nset k\to\R$ and $x,y\colon\nset k\to E$.
\begin{enumerate}[label=(\alph*)]
\item If $w_i\ge0$ for all $i$, then $\med wx\le\sum_iw_i\nrm{x_i-z}$ for every $z\in E$.
\item If $c\in\R$ satisfies $c\le\sum_iw_i\nrm{x_i-z}$ for every $z\in E$, then $c\le\med wx$.
\item Let $w_i\ge0$ for all $i$. Then $\med wx\ge0$; $\med w{x+c}=\med wx$ for every $c\in E$;
$\med w{tx}=t\,\med wx$ for every real $t>0$; $\med wx\le\med wy+\sum_iw_i\nrm{x_i-y_i}$; and the
map $x\mapsto\med wx$ is continuous on $E^k$.
\item (Weak duality.) If $f\colon\nset k\to E$ satisfies $\sum_if_i=0$ and $\nrm{f_i}\le w_i$ for
every $i$, then $\sum_i\ip{f_i}{x_i}\le\med wx$.
\item If $w_i\ge0$ for all $i$, there is $z\in E$ with $\sum_iw_i\nrm{x_i-z}=\med wx$.
\item (Strong duality.) If $w_i\ge0$ for all $i$, there is $f\colon\nset k\to E$ with
$\sum_if_i=0$, $\nrm{f_i}\le w_i$ for every $i$, and $\sum_i\ip{f_i}{x_i}=\med wx$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $w\ge0$ the numbers $\sum_iw_i\nrm{x_i-z}$, $z\in E$, are bounded below by $0$, so their
infimum is at most each of them. (b) The family is nonempty, since $E$ is, and $c$ is a lower bound.

(c) $\med wx\ge0$ by (b) with $c=0$. For the translation, by (b) it suffices to bound each
$\sum_iw_i\nrm{x_i-z}$ from below by $\med w{x+c}$, which is (a) at the point $z+c$ for the family
$x+c$, and conversely each $\sum_iw_i\nrm{x_i+c-z}$ by $\med wx$, which is (a) at $z-c$. For
$t>0$, $\sum_iw_i\nrm{tx_i-tz}=t\sum_iw_i\nrm{x_i-z}$ for every $z$; (a) at $tz$ and (b) give
$\med w{tx}/t\le\med wx$, and (a) at $t^{-1}z$ and (b) give $t\,\med wx\le\med w{tx}$. For the
fourth statement, $\nrm{x_i-z}\le\nrm{y_i-z}+\nrm{x_i-y_i}$, so by (a)
$\med wx-\sum_iw_i\nrm{x_i-y_i}\le\sum_iw_i\nrm{y_i-z}$ for every $z$, and (b) gives the claim.
Since $\sum_iw_i\nrm{x_i-y_i}\le(\sum_iw_i)\operatorname{dist}(x,y)$, applying the fourth statement
in both directions shows that $x\mapsto\med wx$ is Lipschitz with constant $\sum_iw_i$.

(d) For every $z$, since $\sum_if_i=0$, the Cauchy--Schwarz inequality gives
$\sum_i\ip{f_i}{x_i}=\sum_i\ip{f_i}{x_i-z}\le\sum_i\nrm{f_i}\nrm{x_i-z}\le\sum_iw_i\nrm{x_i-z}$;
apply (b).

(e) The function $J(z)=\sum_iw_i\nrm{x_i-z}$ is continuous. If $\sum_iw_i=0$, all $w_i$ vanish
and $z=0$ works, since $0\le\med wx\le J(0)=0$ by (c) and (a). Otherwise $\sum_iw_i>0$ and
$J(z)\ge(\sum_iw_i)\nrm z-\sum_iw_i\nrm{x_i}$, because $\nrm{x_i-z}\ge\nrm z-\nrm{x_i}$; so
$J(z)\to\infty$ as $\nrm z\to\infty$. Since $E$ is finite-dimensional, a continuous function
with this property attains its infimum: there is $z$ with $J(z)\le J(z')$ for every $z'$. By
(b) and (a), $J(z)=\med wx$.

(f) We use the following inequality: for $v,e\in E$ with $v\ne0$, $\nrm e=1$ and every real $t$,
\begin{equation*}
\nrm{v-te}\le\nrm v-\frac{t\ip ev}{\nrm v}+\frac{t^2}{2\nrm v}.\tag{Q}
\end{equation*}
Indeed $\nrm{v-te}^2=\nrm v^2-2t\ip ev+t^2$, so the right-hand side equals
$(\nrm v^2+\nrm{v-te}^2)/(2\nrm v)$, which is at least $\nrm{v-te}$ because
$(\nrm{v-te}-\nrm v)^2\ge0$.

Take $z$ from (e), so that $J(z)=\med wx\le J(z')$ for every $z'$ by (a). Let
$I_0=\{i:x_i=z\}$, $W_0=\sum_{i\in I_0}w_i\ge0$, and
\[
F=\sum_{i\notin I_0}\frac{w_i}{\nrm{x_i-z}}(x_i-z).
\]
We claim $\nrm F\le W_0$. This is clear if $F=0$. Otherwise let $e=F/\nrm F$, so $\nrm e=1$ and
$\ip eF=\nrm F$, and let $C=\sum_{i\notin I_0}w_i/(2\nrm{x_i-z})\ge0$. For $t>0$ compare
$J(z)\le J(z+te)$. The indices of $I_0$ contribute $0$ to $J(z)$ and $tW_0$ to
$J(z+te)$. For $i\notin I_0$, (Q) with $v=x_i-z$, multiplied by $w_i\ge0$, gives
\[
w_i\nrm{x_i-z-te}\le w_i\nrm{x_i-z}-t\,\frac{w_i}{\nrm{x_i-z}}\ip e{x_i-z}+t^2\frac{w_i}{2\nrm{x_i-z}},
\]
and the sum over $i\notin I_0$ of the middle terms is $-t\ip eF$. Hence
$J(z)\le tW_0+J(z)-t\ip eF+t^2C$, that is $t\ip eF\le t(W_0+tC)$, and after division by $t$,
$\nrm F=\ip eF\le W_0+tC$ for every $t>0$. Given $\delta>0$, take $t=1$ if $C=0$ and
$t=\delta/C$ otherwise; in both cases $\nrm F\le W_0+\delta$. So $\nrm F\le W_0$.

Define $f_i=(w_i/\nrm{x_i-z})(x_i-z)$ for $i\notin I_0$; for $i\in I_0$ put $f_i=0$ if $W_0=0$ and
$f_i=-(w_i/W_0)F$ if $W_0\ne0$. Then $\sum_{i\notin I_0}f_i=F$. If $W_0=0$, then $\nrm F\le0$, so
$F=0$ and $\sum_if_i=0$. If $W_0\ne0$, then $\sum_{i\in I_0}f_i=-(\sum_{i\in I_0}w_i/W_0)F=-F$ and
again $\sum_if_i=0$. For $i\notin I_0$, $\nrm{f_i}=w_i$; for $i\in I_0$, $\nrm{f_i}=0\le w_i$ or
$\nrm{f_i}=(w_i/W_0)\nrm F\le w_i$. Finally, since $\sum_if_i=0$,
\[
\sum_i\ip{f_i}{x_i}=\sum_i\ip{f_i}{x_i-z}=\sum_{i\notin I_0}\frac{w_i}{\nrm{x_i-z}}\nrm{x_i-z}^2
=\sum_{i\notin I_0}w_i\nrm{x_i-z}=J(z)=\med wx .\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:gradient}
Let $k\in\N$ with $k\ge1$, $x\colon\nset k\to E$, $p\in E$ with $x_i=p$ for some $i\in\nset k$,
and $u\in E$. Then the function $s\mapsto\iv{\pert xpus}$ on $\R$ is differentiable at $s=0$ with
derivative $\ip u{\smom{\ncone xp}}$.
\end{lemma}

\begin{proof}
Let $N=\ncone xp$ and $F(s,g)=\hsup{\pert xpus}(g)$. We differentiate
$s\mapsto\int F(s,g)\,\dd\gauss E(g)$ under the integral sign at $s=0$, by the theorem on
differentiation of parametric integrals with a Lipschitz bound: it requires that each $F(s,\cdot)$
be measurable, that $F(0,\cdot)$ be integrable, that $F(\cdot,g)$ be Lipschitz with a constant
$L(g)$ for an integrable $L$, and that for almost every $g$ the derivative of $F(\cdot,g)$ at $0$
exist and equal $F'(g)$ for a measurable $F'$; then the integral is differentiable at $0$ with
derivative $\int F'\,\dd\gauss E$. Each $F(s,\cdot)$ is continuous (\cref{lem:support}(a)), hence
measurable, and integrable by \cref{lem:mu}(b). By \cref{lem:support}(b),
$\abs{F(s,g)-F(s',g)}\le\abs{s-s'}\abs{\ip ug}$, and $g\mapsto\abs{\ip ug}$ is integrable since
$g\mapsto\ip ug$ is (\cref{lem:linear}(g)). For
$\gauss E$-almost every $g$ the points of $x$ are separated by $g$, that is
$\ip{x_i}g\ne\ip{x_l}g$ whenever $x_i\ne x_l$ (\cref{lem:support}(d)); for such $g$,
\cref{lem:support}(c) with the identity function (derivative $1$) shows that $F(\cdot,g)$ has
derivative $F'(g)=\ind N(g)\ip ug$ at $0$. The function $F'$ is measurable because $N$ is closed.
Hence $s\mapsto\int F(s,g)\,\dd\gauss E(g)$ has derivative
\[
\int\ind N(g)\ip ug\,\dd\gauss E(g)=\Bigl\langle u,\int_Ng\,\dd\gauss E(g)\Bigr\rangle=\ip u{\mom N}
\]
at $0$, where the inner product is taken out of the integral because the identity is integrable.
Multiplying by $\sqrt{2\pi}$ gives the derivative $\sqrt{2\pi}\ip u{\mom N}=\ip u{\smom N}$ of
$s\mapsto\iv{\pert xpus}$.
\end{proof}

\subsection{The upper bound}\label{sec:median-upper}

\begin{proposition}\label{prop:upper}
Let $k\in\N$ with $k\ge1$, $w\colon\nset k\to\R$ with $w_i\ge0$ for every $i$, and
$x\colon\nset k\to E$. Then $\med wx\le\bbv w\,\iv x$. In particular, for all $d,k\in\N$ with
$k\ge1$, every $w\colon\nset k\to\R$ with $w\ge0$ and every $x\colon\nset k\to\R^d$,
$\med wx\le\bbv w\,\iv x$.
\end{proposition}

\begin{proof}
The second statement is the first for $E=\R^d$. We prove the first.

Step 1 (normalisation). By \cref{lem:criterion}(e), $\bbv w\ge0$. Let
\[
S=\{y\in E^k : y_0=0,\ \iv y=1\}.
\]
$S$ is closed, since $\mu$ is continuous (\cref{lem:mu}(b)). For $y\in S$ and every $i$,
$\nrm{y_i}=\nrm{y_i-y_0}\le\iv y=1$ (\cref{lem:mu}(d)), so $S$ lies in the closed unit ball of
$E^k$ and is compact. We claim: if $\lambda\ge0$ and $\med wy\le\lambda$ for every $y\in S$, then
$\med wy\le\lambda\,\iv y$ for every $y\in E^k$. Indeed, let $y\in E^k$. If $\iv y=0$, then
$\nrm{y_i-y_0}\le0$ for all $i$ by \cref{lem:mu}(d), so all $y_i$ equal $y_0$ and
$\med wy\le\sum_iw_i\nrm{y_i-y_0}=0$ by \cref{lem:median}(a). If $c=\iv y>0$, the family
$y'=c^{-1}(y-y_0)$ satisfies $y'_0=0$ and $\iv{y'}=c^{-1}\iv{y-y_0}=c^{-1}\iv y=1$ by
\cref{lem:mu}(c), so $y'\in S$; by \cref{lem:median}(c), $\med w{y'}=c^{-1}\med wy$, and
$c^{-1}\med wy\le\lambda$ is the claim.

If $S=\emptyset$, the claim with $\lambda=0$ gives $\med wx\le0\le\bbv w\,\iv x$. Assume now
$S\ne\emptyset$. The function $\med w\cdot$ is continuous (\cref{lem:median}(c)) and attains its
maximum on the compact set $S$ at some $\hat x\in S$; put $\lambda=\med w{\hat x}\ge0$. By the
claim,
\begin{equation*}
\med wy\le\lambda\,\iv y\quad\text{for every }y\in E^k. \tag{G}
\end{equation*}
Since $\iv x\ge0$, it suffices to show $\lambda\le\bbv w$. Suppose, to the contrary, that
$\bbv w<\lambda$; then $\lambda>0$. Let $P=\{\hat x_i:i\in\nset k\}\subseteq E$ be the finite set of
distinct points of $\hat x$ and, for $y\in E$, $\fw y=\sum_{i:\hat x_i=y}w_i\ge0$. For a subset
$T\subseteq E$ we write $\omega(P\cap T)$ and $\omega(P\setminus T)$ as in \cref{sec:blocks-merge}.
For every subset $T\subseteq E$, \cref{lem:merge}(a), applied to the index set $\nset k$, the
weights $w$, the map $i\mapsto\hat x_i$ and the finite set $P\cap T$, gives, since every $\hat x_i$
lies in $P$,
\begin{equation*}
\sum_{i:\ \hat x_i\in T}w_i=\omega(P\cap T). \tag{R}
\end{equation*}

Step 2 (two blocks). Let $T\subseteq E$ and let $\beta_T(i)=0$ if $\hat x_i\in T$ and
$\beta_T(i)=1$ otherwise. By (R), the block sums of $\beta_T$ are $\omega(P\cap T)$,
$\omega(P\setminus T)$ and $0$, the first two nonnegative. By \cref{lem:criterion}(e),
$\min(\omega(P\cap T),\omega(P\setminus T))=\bv w{\beta_T}\le\bbv w<\lambda$. Hence
\begin{equation*}
\omega(P\cap T)<\lambda\quad\text{or}\quad\omega(P\setminus T)<\lambda\qquad\text{for every }T\subseteq E. \tag{T}
\end{equation*}

Step 3 (every point is light). Let $y\in P$, say $y=\hat x_{i_0}$, and suppose
$\fw y\ge\lambda$. Since $\nrm{\hat x_i-y}\le\iv{\hat x}=1$ by \cref{lem:mu}(d), and the terms with
$\hat x_i=y$ vanish,
\[
\lambda=\med w{\hat x}\le\sum_iw_i\nrm{\hat x_i-y}=\sum_{i:\ \hat x_i\ne y}w_i\nrm{\hat x_i-y}
\le\sum_{i:\ \hat x_i\ne y}w_i=\omega(P\setminus\{y\}),
\]
by \cref{lem:median}(a) and (R). Also $\omega(P\cap\{y\})=\fw y\ge\lambda$. This contradicts (T)
for $T=\{y\}$. Hence $\fw y<\lambda$ for every $y\in P$.

Step 4 (dual vectors and a second point). By \cref{lem:median}(f) there is
$f\colon\nset k\to E$ with $\sum_if_i=0$, $\nrm{f_i}\le w_i$ and
$\sum_i\ip{f_i}{\hat x_i}=\lambda$. The value of $\mu$ on a constant family $(c)_{i\in\nset k}$ is
$0$: by \cref{lem:mu}(c) and (a) it equals $\iv{0+c}=\iv0=\sqrt{2\pi}\int\hsup0\,\dd\gauss E=0$.
Since $\iv{\hat x}=1$, the family $\hat x$ is not constant, so every $y\in P$ has a point
$q\in P$ with $q\ne y$.

Step 5 (the first-order condition). Let $y=\hat x_{i_0}\in P$, $N_y=\ncone{\hat x}y$,
$b_y=\smom{N_y}$ and $F_y=\sum_{i:\ \hat x_i=y}f_i$. Fix $u\in E$ and write
$\hat x^{(s)}=\pert{\hat x}yus$. Since $\hat x^{(s)}_i=\hat x_i+su$ if $\hat x_i=y$ and
$\hat x^{(s)}_i=\hat x_i$ otherwise,
\[
\sum_i\ip{f_i}{\hat x^{(s)}_i}=\sum_i\ip{f_i}{\hat x_i}+s\ip{F_y}u ,
\]
which has derivative $\ip{F_y}u$ in $s$. Let $\psi(s)=\lambda\,\iv{\hat x^{(s)}}-\sum_i\ip{f_i}{\hat x^{(s)}_i}$.
For every $s$, weak duality (\cref{lem:median}(d)) and (G) give
$\sum_i\ip{f_i}{\hat x^{(s)}_i}\le\med w{\hat x^{(s)}}\le\lambda\,\iv{\hat x^{(s)}}$, so
$\psi(s)\ge0$, while $\psi(0)=\lambda\cdot1-\lambda=0$ because $\hat x^{(0)}=\hat x$
(\cref{lem:support}(b)). So $\psi$ has a minimum at $0$. By \cref{lem:gradient}, $\psi$ is
differentiable at $0$ with derivative $\lambda\ip u{b_y}-\ip{F_y}u$, which therefore vanishes:
\[
\lambda\ip u{b_y}=\ip{F_y}u\qquad\text{for every }u\in E.
\]
Moreover $\nrm{F_y}\le\sum_{i:\hat x_i=y}\nrm{f_i}\le\fw y$. With $u=b_y$ we get
$\lambda\nrm{b_y}^2=\ip{F_y}{b_y}\le\fw y\nrm{b_y}$. If $b_y=0$, then
$\lambda\nrm{b_y}=0\le\fw y$; otherwise division by $\nrm{b_y}$ gives
$\lambda\nrm{b_y}\le\fw y$. In both cases $\nrm{b_y}\le\fw y/\lambda$.

Step 6 (the cone inequality). The normal cone $N_y$ is closed, convex and closed under
multiplication by nonnegative reals (\cref{lem:support}(a)). By \cref{lem:polyhedral}(b), whose
hypothesis $\PB E$ holds by \cref{prop:polyhedral-bound}(b),
\[
\sin(\pi\,\mass{N_y})\le\nrm{\smom{N_y}}=\nrm{b_y}.
\]
Take $q=\hat x_l\in P$ with $q\ne y$ (Step 4). Every $g\in N_y$ satisfies $\ip{\hat x_l}g\le\ip yg$,
that is $\ip{y-q}g\ge0$; since $y-q\ne0$, \cref{lem:apriori}(a) gives $\mass{N_y}\le1/2$. As $N_y$ is
closed, hence measurable, \cref{lem:apriori}(b) gives $\nrm{b_y}\le1$. By \cref{lem:apriori}(c) with
$p=\mass{N_y}\in[0,1/2]$ and $m=\nrm{b_y}\in[0,1]$, and by Step 5 and the monotonicity of $\arcsin$,
\[
\pi\,\mass{N_y}\le\arcsin\nrm{b_y}\le\arcsin(\fw y/\lambda).
\]

Step 7 (the arcsine budget). The function $1$ is $\gauss E$-integrable, and by
\cref{lem:support}(e) the integral over $E$ of an integrable function is the sum over $y\in P$ of its
integrals over the normal cones $N_y$; with the function $1$ this gives
$\sum_{y\in P}\mass{N_y}=1$. By Step 6,
\[
\pi=\sum_{y\in P}\pi\,\mass{N_y}\le\sum_{y\in P}\arcsin(\fw y/\lambda).
\]

Step 8 (three blocks). \Cref{lem:merge}(b), with $A=E$, the finite set $P$, the function
$\omega$ and $\lambda$, applies: its hypothesis (1) is Step 3, (2) is Step 7, and (3) is (T) for
finite $T$. It gives $\ell\colon E\to\nset3$ with $\Omega_j=\sum_{y\in P,\ \ell(y)=j}\fw y<\lambda$
for every $j$ and $\pi\le\sum_j\arcsin(\Omega_j/\lambda)$. Consider the labelling
$\beta(i)=\ell(\hat x_i)$. By (R) with $T=\{y:\ell(y)=j\}$, its block sums are
$\bsum w\beta j=\Omega_j$, which are nonnegative. \Cref{lem:criterion}(d) gives
$\lambda\le\bv w\beta$, and \cref{lem:criterion}(e) gives $\bv w\beta\le\bbv w<\lambda$, a
contradiction. Hence $\lambda\le\bbv w$, and by (G), $\med wx\le\lambda\,\iv x\le\bbv w\,\iv x$.
\end{proof}

\subsection{Planar configurations with equality}\label{sec:median-attain}

For $\theta\in\R$ let $\varepsilon_\theta=(\cos\theta,\sin\theta)\in\R^2$. Then
$\ip{\varepsilon_\alpha}{\varepsilon_{\alpha'}}=\cos(\alpha-\alpha')$ by the subtraction formula,
$\nrm{\varepsilon_\theta}=1$ and $\varepsilon_\theta\ne0$.

In part (b) of the next proposition the dual vectors and the configuration come from two
triangles. With the number $D$ and the unit vectors $e_j$ of its proof, the points
$\frac D2e_j$ lie on the circle of radius $D/2$ about $0$, and the dual vectors $F_j$ are the
sides of the triangle they span, of lengths $s_j$. The configuration $q$ is a second triangle, of
perimeter $2$, whose sides $q_1-q_0$, $q_2-q_1$ and $q_0-q_2$ are positive multiples $v_0$, $v_1$,
$v_2$ of $e_0$, $e_1$, $e_2$. Hence $\ip{e_j}{v_j}=\nrm{v_j}$ for every $j$, the sum
$\sum_j\ip{F_j}{q_j}$ equals $\frac D2\sum_j\nrm{v_j}$, which is $D$ times half the perimeter of
$q$, and part (a) turns this into a lower bound for the weighted median value.

\begin{proposition}\label{prop:attain}
\begin{enumerate}[label=(\alph*)]
\item Let $k\in\N$, $w\colon\nset k\to\R$ with $w_i\ge0$ for every $i$, $\beta\colon\nset k\to\nset3$,
and $q,F\colon\nset3\to E$ with $F_0+F_1+F_2=0$ and $\nrm{F_j}\le\bsum w\beta j$ for every $j$.
Then $\sum_{j\in\nset3}\ip{F_j}{q_j}\le\med w{(q_{\beta(i)})_{i\in\nset k}}$.
\item Let $s\colon\nset3\to\R$ with $s_j>0$ and $2s_j^2<s_0^2+s_1^2+s_2^2$ for every $j$, and put
$D=2s_0s_1s_2/\sqrt{\Pi(s_0,s_1,s_2)}$. There are $q,F\colon\nset3\to\R^2$ with
$F_0+F_1+F_2=0$, $\nrm{F_j}\le s_j$ for every $j$,
\[
D\cdot\tfrac12\bigl(\nrm{q_0-q_1}+\nrm{q_1-q_2}+\nrm{q_2-q_0}\bigr)\le\sum_{j\in\nset3}\ip{F_j}{q_j},
\]
and $q_0\ne q_1$.
\item Let $s\colon\nset3\to\R$ with $s_j\ge0$ for every $j$, and $\sigma$ a permutation of $\nset3$
with $s_{\sigma(0)}\le s_{\sigma(1)}\le s_{\sigma(2)}$; put
$\lambda=\obv(s_{\sigma(2)},s_{\sigma(1)},s_{\sigma(0)})$. There are $q,F\colon\nset3\to\R^2$ with
$F_0+F_1+F_2=0$, $\nrm{F_j}\le s_j$ for every $j$,
$\lambda\cdot\frac12(\nrm{q_0-q_1}+\nrm{q_1-q_2}+\nrm{q_2-q_0})\le\sum_j\ip{F_j}{q_j}$, and such that, if
$\lambda>0$, there are $j,j'\in\nset3$ with $s_j>0$, $s_{j'}>0$ and $q_j\ne q_{j'}$.
\item Let $k\in\N$ with $k\ge1$, $w\colon\nset k\to\R$ with $w_i\ge0$ for every $i$, and
$\beta\colon\nset k\to\nset3$ with $\bv w\beta=\bbv w$ and $\bbv w>0$. There is
$q\colon\nset3\to\R^2$ such that the family $x=(q_{\beta(i)})_{i\in\nset k}$ satisfies $\iv x>0$
and $\med wx=\bbv w\,\iv x$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Write $s_j=\bsum w\beta j\ge0$. If $s_j\ge0$ and $\nrm v\le s_j$, then $(s_j/s_j)v=v$: for
$s_j>0$ this is clear, and for $s_j=0$ both sides are $0$ since $v=0$. Distribute $F_j$ over its
block: $f_i=(w_i/s_{\beta(i)})F_{\beta(i)}$. Then
$\sum_{i:\beta(i)=j}f_i=(s_j/s_j)F_j=F_j$, so $\sum_if_i=\sum_jF_j=0$. Next
$\nrm{f_i}=(w_i/s_{\beta(i)})\nrm{F_{\beta(i)}}$, which is $0\le w_i$ if $s_{\beta(i)}=0$ and at
most $w_i$ otherwise. Finally
$\sum_i\ip{f_i}{q_{\beta(i)}}=\sum_j(s_j/s_j)\ip{F_j}{q_j}=\sum_j\ip{F_j}{q_j}$. Weak duality
(\cref{lem:median}(d)) gives the claim.

(b) The hypotheses give $s_0^2<s_1^2+s_2^2$, $s_1^2<s_0^2+s_2^2$ and $s_2^2<s_0^2+s_1^2$, so by
\cref{lem:acute}(b) $s_j<D$ for every $j$ and the numbers $\alpha_j=\arcsin(s_j/D)$ satisfy
$\alpha_0+\alpha_1+\alpha_2=\pi$. Since $0<s_j/D<1$, we have $0<\alpha_j<\pi/2$ and
$\sin\alpha_j=s_j/D$. Put $\theta_0=0$, $\theta_1=2\alpha_1$, $\theta_2=2\alpha_1+2\alpha_2$ and
$e_j=\varepsilon_{\theta_j}$.

For $0\le\alpha\le\pi$ and reals $\theta,\theta'$ with $\cos(\theta-\theta')=\cos2\alpha$ we have
$\nrm{\varepsilon_\theta-\varepsilon_{\theta'}}=2\sin\alpha$, because
$\nrm{\varepsilon_\theta-\varepsilon_{\theta'}}^2=2-2\cos2\alpha=4\sin^2\alpha$ and $\sin\alpha\ge0$.
Since $\cos(-2\alpha_1)=\cos2\alpha_1$, $\cos(-2\alpha_2)=\cos2\alpha_2$ and
$\cos(2\alpha_1+2\alpha_2)=\cos(2\pi-2\alpha_0)=\cos2\alpha_0$, this gives
\[
\nrm{e_0-e_1}=2\sin\alpha_1,\qquad\nrm{e_1-e_2}=2\sin\alpha_2,\qquad\nrm{e_2-e_0}=2\sin\alpha_0 .
\]
Put $F_0=\frac D2(e_2-e_0)$, $F_1=\frac D2(e_0-e_1)$, $F_2=\frac D2(e_1-e_2)$. Then
$F_0+F_1+F_2=0$ and $\nrm{F_0}=D\sin\alpha_0=s_0$, $\nrm{F_1}=D\sin\alpha_1=s_1$,
$\nrm{F_2}=D\sin\alpha_2=s_2$.

For all reals $\eta_0,\eta_1,\eta_2$,
\[
\sin(\eta_2-\eta_1)\,\varepsilon_{\eta_0}+\sin(\eta_0-\eta_2)\,\varepsilon_{\eta_1}+\sin(\eta_1-\eta_0)\,\varepsilon_{\eta_2}=0,
\]
as one sees by expanding each coordinate with $\sin(\eta-\eta')=\sin\eta\cos\eta'-\cos\eta\sin\eta'$.
With $\eta_j=\theta_j$ the coefficients are $\tau_0=\sin(\theta_2-\theta_1)=\sin2\alpha_2$,
$\tau_1=\sin(\theta_0-\theta_2)=\sin(2\alpha_0-2\pi)=\sin2\alpha_0$ and
$\tau_2=\sin(\theta_1-\theta_0)=\sin2\alpha_1$, all positive because $0<2\alpha_j<\pi$; so
$\tau_0e_0+\tau_1e_1+\tau_2e_2=0$. Let $S=\tau_0+\tau_1+\tau_2>0$ and $v_j=(2\tau_j/S)e_j$; then
$v_0+v_1+v_2=0$ and $\nrm{v_j}=2\tau_j/S$. Put $q_0=0$, $q_1=v_0$ and $q_2=v_0+v_1=-v_2$. Then
\[
\nrm{q_0-q_1}+\nrm{q_1-q_2}+\nrm{q_2-q_0}=\nrm{v_0}+\nrm{v_1}+\nrm{v_2}=\frac{2(\tau_0+\tau_1+\tau_2)}S=2 .
\]
Using $q_2=-v_2$ in the last term,
\[
\sum_j\ip{F_j}{q_j}=\tfrac D2\bigl(\ip{e_0-e_1}{v_0}+\ip{e_1}{v_0+v_1}-\ip{e_2}{v_0+v_1}\bigr)
=\tfrac D2\bigl(\ip{e_0}{v_0}+\ip{e_1}{v_1}+\ip{e_2}{v_2}\bigr)
=\tfrac D2\cdot\frac{2(\tau_0+\tau_1+\tau_2)}S=D ,
\]
since $\ip{e_j}{v_j}=2\tau_j/S$. So the required inequality holds with equality,
$D\cdot\frac12\cdot2=D$. Finally $q_1-q_0=v_0$ has norm $2\tau_0/S>0$, so $q_0\ne q_1$.

(c) Write $a=s_{\sigma(2)}$, $b=s_{\sigma(1)}$, $c=s_{\sigma(0)}$, so $0\le c\le b\le a$; the indices
$\sigma(0),\sigma(1)$ are different from $\sigma(2)$.

Suppose first $b^2+c^2\le a^2$, so $\lambda=\min(a,b+c)$. If $b+c=0$, take $q=F=0$: then $\lambda=\min(a,0)=0$,
both sides of the inequality are $0$, and $\lambda>0$ does not occur. Otherwise $b+c>0$. Put
$e=\varepsilon_0$, $q_{\sigma(2)}=0$ and $q_j=e$ for $j\ne\sigma(2)$; $F_{\sigma(2)}=-\lambda e$ and
$F_j=(\lambda s_j/(b+c))e$ for $j\ne\sigma(2)$. Summing in the order $\sigma(0),\sigma(1),\sigma(2)$,
$\sum_jF_j=(\lambda c/(b+c)+\lambda b/(b+c)-\lambda)e=0$. Next $\nrm{F_{\sigma(2)}}=\lambda\le a=s_{\sigma(2)}$, and for
$j\ne\sigma(2)$, $\nrm{F_j}=\lambda s_j/(b+c)\le s_j$ because $\lambda\le b+c$. Exactly one of the three points
is $0$ and the two others are $e$, so the half perimeter is $\frac12\cdot2=1$, and
$\sum_j\ip{F_j}{q_j}=\ip{F_{\sigma(0)}+F_{\sigma(1)}}e=\lambda(c+b)/(b+c)=\lambda$. If $\lambda>0$, then
$a\ge \lambda>0$, and $b+c\ge \lambda>0$ with $c\le b$ gives $b>0$; and $q_{\sigma(2)}=0\ne e=q_{\sigma(1)}$.

Suppose now $b^2+c^2>a^2$, so $\lambda=2abc/\sqrt{\Pi(a,b,c)}$. Then $c>0$, since $c=0$ would give
$a^2<b^2\le a^2$. Every $s_j$ is one of $a,b,c$, so $c\le s_j\le a$ and $s_j>0$. The sum
$s_0^2+s_1^2+s_2^2$ equals $a^2+b^2+c^2$ (first statement of \cref{lem:criterion}(c)), and
$2s_j^2\le2a^2<a^2+b^2+c^2$. Part (b) gives $q,F$ with the required properties for the number
$D=2s_0s_1s_2/\sqrt{\Pi(s_0,s_1,s_2)}$, and with $q_0\ne q_1$, $s_0,s_1>0$. It remains to see
$D=\lambda$. The product $s_0s_1s_2$ equals $abc$, and
$\Pi(x,y,z)=(x^2+y^2+z^2)^2-2(x^4+y^4+z^4)$ for all reals $x,y,z$; since the sums of squares and of
fourth powers are invariant under permutations, $\Pi(s_0,s_1,s_2)=\Pi(a,b,c)$.

(d) Write $s_j=\bsum w\beta j\ge0$ and take $\sigma$ from \cref{lem:criterion}(c), so that
$\bv w\beta=\obv(s_{\sigma(2)},s_{\sigma(1)},s_{\sigma(0)})=\lambda$ and the block sums are sorted by
$\sigma$. Take $q,F$ from (c). Since $\lambda=\bbv w>0$, there are $j,j'$ with $s_j>0$, $s_{j'}>0$ and
$q_j\ne q_{j'}$. A block with positive sum contains an index with nonzero weight; so there are
$i,i'\in\nset k$ with $\beta(i)=j$ and $\beta(i')=j'$. By \cref{lem:mu}(d),
$\iv x\ge\nrm{x_i-x_{i'}}=\nrm{q_j-q_{j'}}>0$. By \cref{prop:upper}, $\med wx\le\bbv w\,\iv x$.
Conversely, since $\lambda\ge0$ (\cref{lem:criterion}(b)), \cref{lem:mu}(e), the inequality of (c) and
part (a) give
\[
\bbv w\,\iv x=\lambda\,\iv x\le \lambda\cdot\tfrac12\bigl(\nrm{q_0-q_1}+\nrm{q_1-q_2}+\nrm{q_2-q_0}\bigr)
\le\sum_j\ip{F_j}{q_j}\le\med wx .\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:odd}
For a real number $m$ write $D_m=m^2/\sqrt{m^2-1/4}$.
\begin{enumerate}[label=(\alph*)]
\item For every real $m\ge1$, $\obv(m,m,1)=D_m$ and $m<D_m$.
\item Let $A,B,C,m$ be real numbers with $m\ge1$, $1\le C\le B\le A\le m$, $A+B+C=2m+1$ and
$A^2<B^2+C^2$. Then $2ABC/\sqrt{\Pi(A,B,C)}\le D_m$.
\item For every natural number $m\ge1$ and every $\beta\colon\nset{2m+1}\to\nset3$,
$\bv{\mathbf 1}\beta\le D_m$, where $\mathbf 1$ is the family of $2m+1$ unit weights.
\item For every natural number $m\ge1$, $\bv{\mathbf 1}{\oddsp m}=D_m$ and $\bbv{\mathbf 1}=D_m$ for the $2m+1$ unit
weights.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Since $m^2+1^2>m^2$, the second branch of \cref{def:blocks} applies:
$\obv(m,m,1)=2m^2/\sqrt{\Pi(m,m,1)}$ with
$\Pi(m,m,1)=(2m+1)\cdot1\cdot1\cdot(2m-1)=2^2(m^2-1/4)$. As $m^2-1/4\ge0$,
$\sqrt{2^2(m^2-1/4)}=2\sqrt{m^2-1/4}$ and $\obv(m,m,1)=D_m$. Moreover
$0<\sqrt{m^2-1/4}<m$, because $0<m^2-1/4<m^2$; hence $m\sqrt{m^2-1/4}<m^2$, that is $m<D_m$.

(b) The numbers $A,B,C$ are positive, $A^2<B^2+C^2$ by hypothesis, and $B^2\le A^2<A^2+C^2$,
$C^2\le B^2<A^2+B^2$. Let $D=2ABC/\sqrt{\Pi(A,B,C)}$. By \cref{lem:acute}(b), $A,B,C<D$ and
$\arcsin(A/D)+\arcsin(B/D)+\arcsin(C/D)=\pi$. The triple $(m,m,1)$ also satisfies the hypotheses of
\cref{lem:acute}, and by (a) its number $2m\cdot m\cdot1/\sqrt{\Pi(m,m,1)}$ is $D_m$; so
$2\arcsin(m/D_m)+\arcsin(1/D_m)=\pi$. By (a), $D_m>m>0$.

Suppose $D>D_m$. For $t\in\{A,B,C\}$ we have $0<t<D$ and $t\le m$, so $t/D<t/D_m\le1$, and by
strict monotonicity of $\arcsin$ on $[-1,1]$,
\[
\arcsin(t/D)<\arcsin(t/D_m).
\]
For every real $t$ with $1\le t\le m$,
\begin{equation*}
(m-1)\arcsin(t/D_m)\le(m-t)\arcsin(1/D_m)+(t-1)\arcsin(m/D_m). \tag{C}
\end{equation*}
For $m=1$ this reads $0\le0$. For $m>1$, the numbers $1/D_m$ and $m/D_m$ lie in $[0,1]$, the
coefficients $(m-t)/(m-1)$ and $(t-1)/(m-1)$ are nonnegative with sum $1$, and
$\frac{m-t}{m-1}\cdot\frac1{D_m}+\frac{t-1}{m-1}\cdot\frac m{D_m}=\frac t{D_m}$; convexity of
$\arcsin$ on $[0,1]$ (\cref{lem:arcsin}(a)), multiplied by $m-1>0$, gives (C).

If $m=1$, then $A=B=C=1$, and the three strict inequalities give
$\pi=3\arcsin(1/D)<3\arcsin(1/D_1)=\pi$. If $m>1$, add (C) for $t=A,B,C$: since $A+B+C=2m+1$, we
have $(m-A)+(m-B)+(m-C)=m-1$ and $(A-1)+(B-1)+(C-1)=2(m-1)$, so
\[
(m-1)\sum_{t\in\{A,B,C\}}\arcsin(t/D_m)\le(m-1)\bigl(\arcsin(1/D_m)+2\arcsin(m/D_m)\bigr)=(m-1)\pi ,
\]
where the sum is over the three numbers $A,B,C$ counted with multiplicity. Dividing by $m-1>0$ and
using the strict inequalities, $\pi=\sum\arcsin(t/D)<\sum\arcsin(t/D_m)\le\pi$. In both cases we
reach a contradiction, so $D\le D_m$.

(c) For $j\in\nset3$ the block sum $\bsum{\mathbf 1}\beta j$ is the number $n_j$ of indices $i$ with
$\beta(i)=j$, and $n_0+n_1+n_2=2m+1$, since the three blocks partition $\nset{2m+1}$. Take $\sigma$
from \cref{lem:criterion}(c) and write $A=n_{\sigma(2)}$, $B=n_{\sigma(1)}$ and $C=n_{\sigma(0)}$.
Then $\bv{\mathbf 1}\beta=\obv(A,B,C)$ and $C\le B\le A$, and $A+B+C=2m+1$ by the first
statement of \cref{lem:criterion}(c).

If $B^2+C^2\le A^2$, then $\bv{\mathbf 1}\beta=\min(A,B+C)$; the two natural numbers in the
minimum add up to $2m+1$, so the smaller one is at most $m$, and $m<D_m$ by (a).

Otherwise $A^2<B^2+C^2$ and
\[
\bv{\mathbf 1}\beta=\frac{2ABC}{\sqrt{\Pi(A,B,C)}} .
\]
Then $A\le m$: otherwise $A\ge m+1$ and $B+C\le m$, whence $A^2\ge(B+C)^2\ge B^2+C^2$. And
$C\ge1$: otherwise $A^2<B^2$, against $B\le A$. Part (b) gives $\bv{\mathbf 1}\beta\le D_m$.

(d) By definition of $\oddsp m$, the blocks $\oddsp m^{-1}(0)=\{i:i<m\}$,
$\oddsp m^{-1}(1)=\{i:m\le i<2m\}$ and $\oddsp m^{-1}(2)=\{2m\}$ have $m$, $m$ and $1$ elements, so
the block sums of the unit weights are $m,m,1$. In \cref{def:blocks},
$\max(m,\max(m,1))=m$, $\min(m,\min(m,1))=1$ and the middle term is $m+m+1-m-1=m$; so
$\bv{\mathbf 1}{\oddsp m}=\obv(m,m,1)=D_m$ by (a). Then $\bbv{\mathbf 1}\le D_m$ by (c), and
$\bbv{\mathbf 1}\ge\bv{\mathbf 1}{\oddsp m}=D_m$.
\end{proof}

\begin{lemma}\label{lem:half-weight}
\begin{enumerate}[label=(\alph*)]
\item For every real $t$ with $0\le t\le1$, $\arcsin t\le(\pi/2)\,t$.
\item For all reals $a,b,c$ with $0\le c\le b\le a$, $\obv(a,b,c)\le(a+b+c)/2$.
\item For every $k\in\N$, $w\colon\nset k\to\R$ and $\beta\colon\nset k\to\nset3$,
$\bsum w\beta0+\bsum w\beta1+\bsum w\beta2=\sum_{i\in\nset k}w_i$.
\item Let $k\in\N$ and $w\colon\nset k\to\R$ with $w_i\ge0$ for every $i$. Then
$\bv w\beta\le\frac12\sum_iw_i$ for every $\beta\colon\nset k\to\nset3$, and
$\bbv w\le\frac12\sum_iw_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:arcsin}(a) at the points $1$ and $0$ of $[0,1]$ with the coefficients $t$ and
$1-t$: $\arcsin t=\arcsin(t\cdot1+(1-t)\cdot0)\le t\arcsin1+(1-t)\arcsin0=t\pi/2$.

(b) If $b^2+c^2\le a^2$, then $\obv(a,b,c)=\min(a,b+c)$, and
$2\min(a,b+c)\le a+(b+c)$. Otherwise $a^2<b^2+c^2$ and $\obv(a,b,c)=D=2abc/\sqrt{\Pi(a,b,c)}$.
Then $c>0$: for $c=0$ we would have $a^2<b^2$, whereas $0\le b\le a$. Hence $0<c\le b\le a$, and
$b^2\le a^2<a^2+c^2$, $c^2\le b^2<a^2+b^2$. \Cref{lem:acute}(b) gives $a,b,c<D$ and
$\arcsin(a/D)+\arcsin(b/D)+\arcsin(c/D)=\pi$. For $t\in\{a,b,c\}$ we have $0\le t/D\le1$, so
$\arcsin(t/D)\le(\pi/2)(t/D)$ by (a). Hence
\[
\pi D=\bigl(\arcsin(a/D)+\arcsin(b/D)+\arcsin(c/D)\bigr)D\le\frac\pi2\Bigl(\frac aD+\frac bD+\frac cD\Bigr)D
=\frac\pi2(a+b+c),
\]
and $D\le(a+b+c)/2$.

(c) The three blocks $\beta^{-1}(j)$ partition $\nset k$; sum over this partition.

(d) By \cref{lem:criterion}(c) there is $\sigma$ with
$\bv w\beta=\obv(s_{\sigma(2)},s_{\sigma(1)},s_{\sigma(0)})$ and
$s_{\sigma(0)}\le s_{\sigma(1)}\le s_{\sigma(2)}$, where $s_j=\bsum w\beta j$; and
$s_{\sigma(0)}\ge0$ since $w\ge0$. By (b),
$\bv w\beta\le\frac12(s_{\sigma(2)}+s_{\sigma(1)}+s_{\sigma(0)})=\frac12(s_0+s_1+s_2)
=\frac12\sum_iw_i$, by the first statement of \cref{lem:criterion}(c) and by (c). The bound for
$\bbv w$ follows since it is the maximum of the $\bv w\beta$.
\end{proof}

\subsection{Proof of Theorem~B}\label{sec:proof-thmB}

We prove the three clauses of \cref{thm:B}.

(i) Let $d,k\ge1$, $w\colon\nset k\to\R$ with $w\ge0$ and $x\colon\nset k\to\R^d$. Then
$\med wx\le\bbv w\,\iv x$ by \cref{prop:upper} for $E=\R^d$; the hypothesis $d\ge1$ is not used.

(ii) Let $k\ge2$ and $w\colon\nset k\to\R$ with $w\ge0$. By \cref{lem:criterion}(e), $\bbv w\ge0$.

Suppose $\bbv w=0$. Let $\beta(0)=0$ and $\beta(i)=1$ for $i\ne0$. By \cref{lem:criterion}(e),
$0\le\bv w\beta\le\bbv w=0$, so $\bv w\beta=\bbv w$. Let $q_0=0$ and $q_1=q_2=\varepsilon_0$, and
$x_i=q_{\beta(i)}$. Since $k\ge2$, the indices $0$ and $1$ exist, and \cref{lem:mu}(d) gives
$\iv x\ge\nrm{x_0-x_1}=\nrm{0-\varepsilon_0}=1>0$. By \cref{prop:upper},
$\med wx\le\bbv w\,\iv x=0$, and $\med wx\ge0$ by \cref{lem:median}(c); so
$\med wx=0=\bbv w\,\iv x$.

Suppose $\bbv w>0$. The finite nonempty set of maps $\nset k\to\nset3$ contains a $\beta$ at which
$\bv w\cdot$ is largest, and then $\bv w\beta=\bbv w$. \Cref{prop:attain}(d) gives
$q\colon\nset3\to\R^2$ with $\iv x>0$ and $\med wx=\bbv w\,\iv x$ for $x_i=q_{\beta(i)}$.

(iii) Let $m\ge1$ and let $\mathbf 1$ be the family of $2m+1$ unit weights. (a) By \cref{prop:odd}(d),
$m^2/\sqrt{m^2-1/4}=\bbv{\mathbf 1}$, and \cref{prop:upper} with $k=2m+1\ge1$ gives, for every $d\ge1$ and
every $x\colon\nset{2m+1}\to\R^d$, $\med{\mathbf 1}x\le(m^2/\sqrt{m^2-1/4})\,\iv x$. (b) By
\cref{prop:odd}(d), $\bv{\mathbf 1}{\oddsp m}=m^2/\sqrt{m^2-1/4}=\bbv{\mathbf 1}$, and by \cref{prop:odd}(a)
$\bbv{\mathbf 1}>m\ge1>0$. \Cref{prop:attain}(d) with $\beta=\oddsp m$ gives $q\colon\nset3\to\R^2$ such
that $x_i=q_{\oddsp m(i)}$ satisfies $\iv x>0$ and $\med{\mathbf 1}x=(m^2/\sqrt{m^2-1/4})\,\iv x$.
This proves \cref{thm:B}.

\subsection{Three weights and the total weight}\label{sec:median-half}

\begin{corollary}\label{cor:half-weight}
\begin{enumerate}[label=(\alph*)]
\item For every $d\in\N$, every $k\in\N$ with $k\ge1$, every $w\colon\nset k\to\R$ with
$w_i\ge0$ for every $i$ and every $x\colon\nset k\to\R^d$,
$\med wx\le\bigl(\frac12\sum_{i\in\nset k}w_i\bigr)\iv x$.
\item For every $m\in\N$ with $m\ge1$, every $d\in\N$ and every $x\colon\nset{2m}\to\R^d$,
$\med{\mathbf 1}x\le m\,\iv x$, where $\mathbf 1$ is the family of $2m$ unit weights.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By \cref{prop:upper}, $\med wx\le\bbv w\,\iv x$. Since $\iv x\ge0$ (\cref{lem:mu}(d)) and
$\bbv w\le\frac12\sum_iw_i$ (\cref{lem:half-weight}(d)), the claim follows. (b) Apply (a) with
$k=2m\ge1$ and unit weights, for which $\frac12\sum_iw_i=m$.
\end{proof}

For three nonnegative weights the best three-block value is the value of the partition into singletons.

\begin{lemma}\label{lem:three-weights}
Let $w\colon\nset3\to\R$ with $w_i\ge0$ for every $i\in\nset3$, let $\sigma$ be a permutation of
$\nset3$ with $w_{\sigma(1)}\le w_{\sigma(0)}$ and $w_{\sigma(2)}\le w_{\sigma(1)}$, and put
$a=w_{\sigma(0)}$, $b=w_{\sigma(1)}$ and $c=w_{\sigma(2)}$.
\begin{enumerate}[label=(\alph*)]
\item $\bbv w=\obv(a,b,c)$ and $\bv w{\mathrm{id}}=\obv(a,b,c)$.
\item For every $x\colon\nset3\to E$, $\med wx\le\obv(a,b,c)\,\iv x$.
\item For the families $(2,1,0)$ and $(3,1,0)$ of three weights,
$\bbv{(2,1,0)}=\bbv{(3,1,0)}=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Every $w_t$ lies between $c$ and $a$. We first note that $\min(a,b+c)\le\obv(a,b,c)$: if
$b^2+c^2\le a^2$ both sides agree; otherwise, as in the proof of \cref{lem:W-threshold},
$c>0$ and \cref{lem:acute}(b) gives $\min(a,b+c)\le a<\obv(a,b,c)$. Next, if $\rho$ is a
permutation of $\nset3$ with $w_{\rho(0)}\le w_{\rho(1)}\le w_{\rho(2)}$, then $w_{\rho(2)}=a$,
$w_{\rho(0)}=c$, and $w_{\rho(1)}=b$ by the first statement of \cref{lem:criterion}(c); so
$\obv(w_{\rho(2)},w_{\rho(1)},w_{\rho(0)})=\obv(a,b,c)$. Consequently, if
$\beta\colon\nset3\to\nset3$ and a permutation $\rho$ satisfy $\bsum w\beta j=w_{\rho(j)}$ for
every $j$, then \cref{lem:criterion}(c) gives $\bv w\beta=\obv(a,b,c)$. This applies to
$\beta=\mathrm{id}$ with $\rho=\mathrm{id}$, and to every injective $\beta$, which is a bijection,
with $\rho=\beta^{-1}$, since the block $\beta^{-1}(j)$ is then $\{\beta^{-1}(j)\}$.

Let $\beta$ be not injective. Then $\beta$ is not surjective, so some block $j_0$ is empty and has
sum $0$, and there are $i\ne i'$ with $\beta(i)=\beta(i')$. By \cref{lem:criterion}(c) there is a
permutation $\tau$ with $\bv w\beta=\obv(s_{\tau(2)},s_{\tau(1)},s_{\tau(0)})$ and
$s_{\tau(0)}\le s_{\tau(1)}\le s_{\tau(2)}$, where $s_j=\bsum w\beta j\ge0$; then
$s_{\tau(0)}=0$, and \cref{lem:criterion}(b) gives $\bv w\beta=s_{\tau(1)}$. The three sums add up
to $a+b+c$. The block of $i$ contains $i$ and $i'$, so its sum is at least $w_i+w_{i'}\ge b+c$,
and the block of $\sigma(0)$ has sum at least $a$. Since $s_{\tau(2)}$ is the largest sum,
$s_{\tau(1)}=a+b+c-s_{\tau(2)}$ is at most $a$ and at most $b+c$. Hence
$\bv w\beta\le\min(a,b+c)\le\obv(a,b,c)$.

So $\bv w\beta\le\obv(a,b,c)$ for every $\beta$, with equality for $\beta=\mathrm{id}$, and
$\bbv w=\obv(a,b,c)$.

(b) By \cref{prop:upper} and (a).

(c) By (a) with $\sigma=\mathrm{id}$: since $1^2+0^2\le2^2$ and $1^2+0^2\le3^2$,
$\obv(2,1,0)=\min(2,1)=1$ and $\obv(3,1,0)=\min(3,1)=1$.
\end{proof}

\begin{corollary}\label{cor:half-sharp}
Let $k\in\N$ and $w\colon\nset k\to\R$ with $w_i\ge0$ for every $i\in\nset k$.
\begin{enumerate}[label=(\alph*)]
\item $\bbv w=\frac12\sum_{i\in\nset k}w_i$ if and only if there is $T\subseteq\nset k$ with
$\sum_{i\in T}w_i=\sum_{i\in\nset k\setminus T}w_i$.
\item If $k\ge2$, there is $x\colon\nset k\to\R^2$ with $\iv x>0$ and
$\med wx=\bigl(\frac12\sum_{i\in\nset k}w_i\bigr)\iv x$ if and only if there is
$T\subseteq\nset k$ with $\sum_{i\in T}w_i=\sum_{i\in\nset k\setminus T}w_i$.
\end{enumerate}
\end{corollary}

\begin{proof}
We first sharpen \cref{lem:half-weight}(a) and (b). For $0<t<1$ put $\vartheta=\arcsin t$, so
$0<\vartheta<\pi/2$ and $\sin\vartheta=t$; the strict form $(2/\pi)\vartheta<\sin\vartheta$ of
Jordan's inequality, proved in Mathlib, gives $\arcsin t<(\pi/2)\,t$. Let $0\le c\le b\le a$ with
$a^2<b^2+c^2$. As in the proof of \cref{lem:half-weight}(b), $0<c\le b\le a$ and
$D=\obv(a,b,c)$ satisfies $a,b,c<D$ and $\sum_{t\in\{a,b,c\}}\arcsin(t/D)=\pi$, now with
$0<t/D<1$; the strict bound gives $\pi D<(\pi/2)(a+b+c)$, that is $\obv(a,b,c)<(a+b+c)/2$.

(a) Let $\bbv w=\frac12\sum_iw_i$. Take $\beta$ with $\bv w\beta=\bbv w$, and $\tau$ from
\cref{lem:criterion}(c), so that with $A=\bsum w\beta{\tau(2)}$, $B=\bsum w\beta{\tau(1)}$ and
$C=\bsum w\beta{\tau(0)}$ we have $0\le C\le B\le A$, $\bv w\beta=\obv(A,B,C)$ and, by
\cref{lem:half-weight}(c) and the first statement of \cref{lem:criterion}(c),
$A+B+C=\sum_iw_i$. So $\obv(A,B,C)=(A+B+C)/2$. By the strict bound $A^2\ge B^2+C^2$, so
$\obv(A,B,C)=\min(A,B+C)$; since $\min(A,B+C)$ is at most $A$ and at most $B+C$ and equals half
their sum, $A=B+C$. The set $T=\beta^{-1}(\tau(2))$ has sum $A$, and its complement has sum
$\sum_iw_i-A=A$. Conversely, let $T$ be as stated, and let $\beta(i)=0$ for $i\in T$ and
$\beta(i)=1$ otherwise. The block sums are $\sum_{i\in T}w_i$, $\sum_{i\notin T}w_i$ and $0$, so
\cref{lem:criterion}(e) gives $\bv w\beta=\sum_{i\in T}w_i=\frac12\sum_iw_i$, and
$\frac12\sum_iw_i\le\bbv w\le\frac12\sum_iw_i$ by \cref{lem:criterion}(e) and
\cref{lem:half-weight}(d).

(b) Let $x$ be as stated. By \cref{thm:B}(i) for $d=2$,
$(\frac12\sum_iw_i)\,\iv x=\med wx\le\bbv w\,\iv x$; dividing by $\iv x>0$ and using
\cref{lem:half-weight}(d) gives $\bbv w=\frac12\sum_iw_i$, and (a) gives $T$. Conversely, given
$T$, \cref{thm:B}(ii) gives $x=y\circ\beta\colon\nset k\to\R^2$ with $\iv x>0$ and
$\med wx=\bbv w\,\iv x$, and $\bbv w=\frac12\sum_iw_i$ by (a).
\end{proof}

\section{Configurations with equality in the median bound}\label{sec:equality}


This section proves \cref{thm:C,thm:D}. For nonnegative weights $w$ with $\bbv w>0$ and families
$x$ with $\iv x>0$, \cref{thm:C} determines all configurations with equality in \cref{thm:B}(i),
and \cref{thm:D} determines all configurations with equality in \cref{thm:B}(iii)(a). Both
directions are proved for points of every finite-dimensional real inner product space, in the
forms of \cref{prop:necessity,prop:sufficiency}, and so is the equivalence behind \cref{thm:D}
(\cref{prop:odd-equality}); the theorems follow by taking $E=\R^d$. In this section $E$ is a
finite-dimensional real inner product space, as in \cref{sec:conventions}, and $\mathbf 1$ is the
family of unit weights, as in \cref{sec:median}. In this section the letter $V$ alone denotes a real
number, not an inner product space as in \cref{sec:conventions}; with two arguments, as in
$\bv w\beta$, it is the block value of \cref{def:blocks}.

At a configuration with $\med wx=\bbv w\,\iv x$ the variational argument of the proof of
\cref{prop:upper} can be carried out at $x$ itself; together with the cone inequality in $E$
(\cref{lem:polyhedral}(b) and \cref{prop:polyhedral-bound}(b)) it gives $\bbv w\sin(\pi\,\mass{\ncone xy})\le\fw y$ at every point $y$ of the family
(\cref{prop:first-order-eq}). The masses $\mass{\ncone xy}$ add up to $1$ and, when the family has two distinct points, none
exceeds $1/2$ (\cref{prop:normal-cones}(a)), so at least two points of the family have normal cones of positive mass. If at least three
distinct points do, all these masses are less than $1/2$, and the lemmas of
\cref{sec:equality-blocks} produce a three-block value above $\bbv w$ unless there is no fourth
such point, the inequalities at the three points are equalities and no positive weight lies
elsewhere; the three points form a triangle whose vertex $y_j$ has a normal cone of mass
$(\pi-\alpha_j)/(2\pi)$, where $\alpha_j$ is the angle at $y_j$ (\cref{prop:normal-cones}). If
exactly two points have normal cones of positive mass, both masses equal $1/2$, and a separate
argument shows that all positive weight lies at these two points and that the smaller of their
total weights is $\bbv w$. The converse is proved with explicit dual vectors
and \cref{prop:attain}(a).

We use the following notation. Let $X$ be a real inner product space. For $u,v\in X$ the angle of
$u$ and $v$ is
\[
\vang uv=\arccos\frac{\ip uv}{\nrm u\,\nrm v}\in[0,\pi],
\]
so that $\vang uv=\pi/2$ if $u=0$ or $v=0$, by the convention $x/0=0$ of \cref{sec:conventions}.
For $a,b,c\in X$ the angle at $b$ is $\pang abc=\vang{a-b}{c-b}$; thus $\pang abc=\pang cba$. For
$y\colon\nset3\to X$ and $j\in\nset3$ we write $\alpha_j=\pang{y_{j+1}}{y_j}{y_{j+2}}$, where
$j+1$ and $j+2$ are taken modulo $3$; so $\alpha_0=\pang{y_1}{y_0}{y_2}$,
$\alpha_1=\pang{y_2}{y_1}{y_0}$ and $\alpha_2=\pang{y_0}{y_2}{y_1}$. A set $S\subseteq X$ is
\emph{collinear} if the linear span of the vectors $a-b$, $a,b\in S$, has dimension at most $1$.
A family $y\colon\nset3\to X$ is \emph{affinely independent} if the only real numbers
$t_0,t_1,t_2$ with $t_0+t_1+t_2=0$ and $t_0y_0+t_1y_1+t_2y_2=0$ are $t_0=t_1=t_2=0$; this holds
if and only if the set $\{y_0,y_1,y_2\}$ is not collinear, and an affinely independent family is
injective. A point $y\in X$ is \emph{strictly between} $y_1$ and $y_2$ if $y=(1-t)y_1+ty_2$ for
some real $t$ with $0<t<1$, and $y\ne y_1$, $y\ne y_2$. For $u,v\in X$ the \emph{wedge} of $u$ and
$v$ is
\[
\wdg uv=\{g\in X:\ip ug\le0\text{ and }\ip vg\le0\}.
\]
For a set $X$, an injective family $y\colon\nset3\to X$ and $z\in X$, the \emph{vertex label}
$\vlab yz\in\nset3$ is $\vlab yz=0$ if $z=y_0$, $\vlab yz=1$ if $z\ne y_0$ and $z=y_1$, and
$\vlab yz=2$ otherwise. For $k\in\N$, $w\colon\nset k\to\R$ and $x\colon\nset k\to X$ let
\[
\wpts wx=\{x_i : i\in\nset k,\ w_i>0\}
\]
be the set of points carrying positive weight, and, as after \cref{def:blocks}, let
$\fw y=\sum_{i\in\nset k,\ x_i=y}w_i$ for $y\in X$; the sum runs over all $i$ with $x_i=y$,
including those with $w_i=0$. A family $t\colon\nset3\to\R$ is a family of three weights, and
$\bbv t$ is given by \cref{def:blocks} with $k=3$. As in \cref{prop:odd}, $D_m=m^2/\sqrt{m^2-1/4}$
for real $m$.

\subsection{Elementary facts}\label{sec:equality-basic}

On the set $\{y_0,y_1,y_2\}$ the vertex label is the inverse of the injective labelling
$j\mapsto y_j$, and its value at other points is immaterial; block sums can be computed fibre by
fibre.

\begin{lemma}\label{lem:vertex-label}
Let $X$ be a set and $y\colon\nset3\to X$ an injective family.
\begin{enumerate}[label=(\alph*)]
\item For every $z\in X$ and every $j\in\nset3$ with $z=y_j$, $\vlab yz=j$.
\item For every $z\in\{y_0,y_1,y_2\}$, $z=y_{\vlab yz}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Substitute $z=y_j$; the index $j$ is $0$, $1$ or $2$. For $j=0$, $\vlab y{y_0}=0$ by
definition. For $j=1$, $y_1\ne y_0$ by injectivity, so $\vlab y{y_1}=1$. For $j=2$, $y_2\ne y_0$
and $y_2\ne y_1$ by injectivity, so $\vlab y{y_2}=2$.

(b) Write $z=y_j$ with $j\in\nset3$. By (a), $\vlab yz=j$, so $z=y_{\vlab yz}$.
\end{proof}

\begin{lemma}\label{lem:block-sums}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $X$ be a set, $k\in\N$, $w\colon\nset k\to\R$ with $w_i\ge0$ for every $i\in\nset k$,
$x\colon\nset k\to X$, $z\in X$, $\beta\colon\nset k\to\nset3$ and $j\in\nset3$ such that
$\beta(i)=j$ for every $i$ with $x_i=z$. Then $\sum_{i\in\nset k,\ x_i=z}w_i\le\bsum w\beta j$.
\item Let $k\in\N$, $w\colon\nset k\to\R$, $\beta\colon\nset k\to\nset3$, $j\in\nset3$ and
$I\subseteq\nset k$ such that, for every $i\in\nset k$, $\beta(i)=j$ if and only if $i\in I$. Then
$\bsum w\beta j=\sum_{i\in I}w_i$.
\item For every $t\colon\nset3\to\R$ and every $j\in\nset3$, $\bsum t{\mathrm{id}}j=t_j$, where
$\mathrm{id}$ is the identity map of $\nset3$.
\item Let $X$ be a set, $S\subseteq X$ a finite subset, $k\in\N$, $w\colon\nset k\to\R$,
$\rho\colon\nset k\to X$ with $\rho(i)\in S$ for every $i\in\nset k$, $\tau\colon X\to\nset3$ and
$j\in\nset3$. Then
\[
\sum_{y\in S,\ \tau(y)=j}\ \sum_{i\in\nset k,\ \rho(i)=y}w_i=\bsum w{\tau\circ\rho}j .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Recall $\bsum w\beta j=\sum_{i\in\nset k,\ \beta(i)=j}w_i$ (\cref{def:blocks}).

(a) The set $\{i:x_i=z\}$ is contained in $\{i:\beta(i)=j\}$, and the terms $w_i$ are
nonnegative, so the sum over the smaller set is at most the sum over the larger one.

(b) The index sets $\{i:\beta(i)=j\}$ and $I$ coincide.

(c) For $\beta=\mathrm{id}$ the only index $l\in\nset3$ with $\beta(l)=j$ is $l=j$, so
$\bsum t{\mathrm{id}}j=t_j$.

(d) Put $\beta=\tau\circ\rho$ and $I=\{i:\beta(i)=j\}$. For $i\in I$ the point $\rho(i)$ lies in
$S$ and satisfies $\tau(\rho(i))=j$, so $\rho$ maps $I$ into $S_j=\{y\in S:\tau(y)=j\}$. Grouping
the terms of $\sum_{i\in I}w_i$ according to the value of $\rho(i)$ gives
$\bsum w\beta j=\sum_{y\in S_j}\sum_{i\in I,\ \rho(i)=y}w_i$. For $y\in S_j$ the conditions
$i\in I$ and $\rho(i)=y$ are equivalent to $\rho(i)=y$ alone, since $\rho(i)=y$ implies
$\tau(\rho(i))=\tau(y)=j$. This gives the claim.
\end{proof}

\Cref{lem:hull-halfspace,lem:unit-sum} are stated for an arbitrary real inner product space $X$,
and \cref{lem:median-mono} for an arbitrary normed additive commutative group $X$; there $\med wx$ is defined for
$w\colon\nset k\to\R$ and $x\colon\nset k\to X$ by the formula of \cref{def:median} with the norm
of $X$, $\med wx=\inf_{z\in X}\sum_{i\in\nset k}w_i\nrm{x_i-z}$.

\begin{lemma}\label{lem:hull-halfspace}
Let $X$ be a real inner product space, $s\subseteq X$, $z,g\in X$ and $c\in\R$ with
$z\in\conv s$ and $\ip pg\le c$ for every $p\in s$. Then $\ip zg\le c$.
\end{lemma}

\begin{proof}
The set $\{p\in X:\ip pg\le c\}$ is a half-space of the linear functional $p\mapsto\ip pg$, hence
convex, and it contains $s$. So it contains the convex hull of $s$, and in particular $z$.
\end{proof}

\begin{lemma}\label{lem:unit-sum}
Let $X$ be a real inner product space and $u,v\in X$ with $u\ne0$ and $v\ne0$. Then
\[
\Bigl\lVert\frac u{\nrm u}+\frac v{\nrm v}\Bigr\rVert=2\cos\bigl(\tfrac12\vang uv\bigr).
\]
\end{lemma}

\begin{proof}
Write $\theta=\vang uv\in[0,\pi]$. Then $\theta/2\in[0,\pi/2]$ and $\cos(\theta/2)\ge0$, so both
sides are nonnegative and it suffices to show that their squares agree. The vectors
$a=u/\nrm u$ and $b=v/\nrm v$ have norm $1$, so
\[
\nrm{a+b}^2=\nrm a^2+2\ip ab+\nrm b^2=2+2\,\frac{\ip uv}{\nrm u\,\nrm v}=2+2\cos\theta,
\]
because $\cos\theta=\ip uv/(\nrm u\,\nrm v)$ by the definition of $\theta$ and since this
quotient lies in $[-1,1]$. On the other side, $(2\cos(\theta/2))^2=4\cos^2(\theta/2)=2+2\cos\theta$
by the double-angle formula $\cos^2(\theta/2)=\frac12+\frac12\cos\theta$.
\end{proof}

\begin{lemma}\label{lem:median-mono}
Let $X$ be a normed additive commutative group and $k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $t,A\colon\nset k\to\R$ with $0\le t_i$ and $t_i\le A_i$ for every $i\in\nset k$, and
$x\colon\nset k\to X$. Then $\med tx\le\med Ax$.
\item Let $w\colon\nset k\to\R$ with $w_i\ge0$ for every $i\in\nset k$, and
$x,x'\colon\nset k\to X$ with $x_i=x'_i$ for every $i$ with $w_i>0$. Then
$\med wx=\med w{x'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For weights $t\ge0$ the numbers $\sum_it_i\nrm{x_i-z}$, $z\in X$, are nonnegative, so their
infimum $\med tx$ is at most each of them; and a real number that is at most each of the numbers
$\sum_iA_i\nrm{x_i-z}$, $z\in X$, is at most their infimum $\med Ax$, since $X$ is nonempty. These
are the arguments of \cref{lem:median}(a) and (b), which use only the norm.

(a) For every $z\in X$, $\med tx\le\sum_it_i\nrm{x_i-z}\le\sum_iA_i\nrm{x_i-z}$, since
$t_i\le A_i$ and $\nrm{x_i-z}\ge0$. Hence $\med tx\le\med Ax$.

(b) For every $z\in X$ the sums $\sum_iw_i\nrm{x_i-z}$ and $\sum_iw_i\nrm{x'_i-z}$ agree term by
term: if $w_i=0$ both terms vanish, and if $w_i>0$ then $x_i=x'_i$. So both infima are taken over
the same family of numbers.
\end{proof}

\begin{lemma}\label{lem:mu-const}
Let $k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $x\colon\nset k\to E$ satisfies $\iv x>0$, then $k\ge1$.
\item If $k\ge1$, then for every $c\in E$ the constant family $(c)_{i\in\nset k}$ satisfies
$\iv{(c)_{i\in\nset k}}=0$.
\item If $k\ge1$ and $x\colon\nset k\to E$ satisfies $\iv x>0$, then for every $y\in E$ there is
$l\in\nset k$ with $x_l\ne y$.
\item If $k\ge1$, $x\colon\nset k\to E$ and $y\colon\nset3\to E$ satisfy
$x_i\in\conv\{y_0,y_1,y_2\}$ for every $i\in\nset k$, then
\[
\iv x\le\tfrac12\bigl(\nrm{y_0-y_1}+\nrm{y_1-y_2}+\nrm{y_2-y_0}\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $k=0$ the function $\hsup x$ is the supremum of the empty family, which is $0$
(\cref{def:support}), so $\iv x=\sqrt{2\pi}\int0\,\dd\gauss E=0$. Hence $\iv x>0$ forces $k\ge1$.

(b) The constant family $(c)_i$ is $0+c$, the constant family $0$ translated by $c$. By
\cref{lem:mu}(c) and (a), $\iv{0+c}=\iv0=\sqrt{2\pi}\int\hsup0\,\dd\gauss E=0$, since $\hsup0=0$.

(c) Otherwise $x_l=y$ for every $l$, so $x$ is the constant family $(y)_i$ and $\iv x=0$ by (b),
against $\iv x>0$.

(d) Let $g\in E$. By \cref{lem:support}(a), $\ip{y_j}g\le\hsup y(g)$ for every $j\in\nset3$, so
\cref{lem:hull-halfspace} with $s=\{y_0,y_1,y_2\}$ and $c=\hsup y(g)$ gives
$\ip{x_i}g\le\hsup y(g)$ for every $i$. Since $k\ge1$, the characterisation of
\cref{lem:support}(a) gives $\hsup x(g)\le\hsup y(g)$. Both functions are $\gauss E$-integrable by
\cref{lem:mu}(b), so $\int\hsup x\,\dd\gauss E\le\int\hsup y\,\dd\gauss E$, and multiplication by
$\sqrt{2\pi}\ge0$ gives $\iv x\le\iv y$. Finally \cref{lem:mu}(e), with $3$ in place of $k$, $q=y$
and $\beta$ the identity map of $\nset3$, gives
$\iv y\le\frac12(\nrm{y_0-y_1}+\nrm{y_1-y_2}+\nrm{y_2-y_0})$.
\end{proof}

\subsection{Gaussian masses of normal cones}\label{sec:equality-cones}

We compute, or bound, the Gaussian masses of the normal cones $\ncone xy$ of a finite family $x$.
The Gaussian measure charges every nonempty open set, the mass of a wedge is computed by turning
it into the planar sector of \cref{lem:sector}(c), and in the plane of a triangle the normal cone
at a vertex is the wedge of the two edges at that vertex.

\begin{lemma}\label{lem:open-positive}
For every nonempty open set $U\subseteq E$, $\gauss E(U)>0$.
\end{lemma}

\begin{proof}
Lebesgue measure on $\R$ is absolutely continuous with respect to $\gauss1$, since $\gauss1$ has
the density $\varphi>0$; as Lebesgue measure charges every nonempty open subset of $\R$, so does
$\gauss1$. Every nonempty open subset of $\R^n$ contains a product $U_0\times\dots\times U_{n-1}$
of nonempty open intervals, whose measure for $\gauss1^{\otimes n}$ is
$\prod_i\gauss1(U_i)>0$; so $\gauss1^{\otimes n}$ charges every nonempty open set. Let $n=\dim E$
and $b_0,\dots,b_{n-1}$ the orthonormal basis of \cref{def:gaussian}, and let
$T(t_0,\dots,t_{n-1})=\sum_it_ib_i$. The map $T$ is continuous and surjective, since
$z=\sum_i\ip z{b_i}b_i$ for every $z\in E$. For a nonempty open $U\subseteq E$ the preimage
$T^{-1}(U)$ is therefore open and nonempty, and $\gauss E(U)=\gauss1^{\otimes n}(T^{-1}(U))>0$.
\end{proof}

\begin{lemma}\label{lem:wedge}
Let $u,v\in E$ with $u\ne0$, $v\ne0$, $0<\vang uv$ and $\vang uv<\pi$. Then
\[
\mass{\wdg uv}=\frac{\pi-\vang uv}{2\pi}.
\]
\end{lemma}

\begin{proof}
Write $\theta=\vang uv$, $c=\cos(\theta/2)$ and $s=\sin(\theta/2)$. Since $0<\theta/2<\pi/2$, we
have $c>0$ and $s>0$. Let $a=u/\nrm u$ and $b=v/\nrm v$, unit vectors. By \cref{lem:unit-sum} for
$u$ and $v$, $\nrm{a+b}=2c$. The angle of $u$ and $-v$ is $\vang u{-v}=\pi-\theta$, because
$\arccos(-r)=\pi-\arccos r$ for $-1\le r\le1$, and the argument of the arccosine lies in $[-1,1]$
by the Cauchy--Schwarz inequality; and $\cos((\pi-\theta)/2)=\cos(\pi/2-\theta/2)=s$. Since
$-v/\nrm{-v}=-b$, \cref{lem:unit-sum} for $u$ and $-v$ gives $\nrm{a-b}=2s$.

Put $e_0=-(2c)^{-1}(a+b)$ and $e_1=(2s)^{-1}(a-b)$. Then $\nrm{e_0}=\nrm{e_1}=1$, and
$\ip{e_0}{e_1}=-(4cs)^{-1}\ip{a+b}{a-b}=-(4cs)^{-1}(\nrm a^2-\nrm b^2)=0$. Moreover
$-ce_0=\frac12(a+b)$ and $se_1=\frac12(a-b)$, so
\[
a=-c\,e_0+s\,e_1,\qquad b=-c\,e_0-s\,e_1 .
\]
Since $u=\nrm u\,a$ and $v=\nrm v\,b$, for every $g\in E$
\[
\ip ug=\nrm u\bigl(-c\ip{e_0}g+s\ip{e_1}g\bigr),\qquad
\ip vg=\nrm v\bigl(-c\ip{e_0}g-s\ip{e_1}g\bigr).
\]
As $\nrm u,\nrm v>0$, $g\in\wdg uv$ if and only if $s\ip{e_1}g\le c\ip{e_0}g$ and
$-s\ip{e_1}g\le c\ip{e_0}g$, that is, if and only if $s\abs{\ip{e_1}g}\le c\ip{e_0}g$. Let
$\psi=\pi/2-\theta/2$; then $\cos\psi=s$ and $\sin\psi=c$, so
\[
\wdg uv=\{g\in E:\abs{\ip{e_1}g}\cos\psi\le\ip{e_0}g\sin\psi\}.
\]
Since $0<\psi\le\pi/2$, \cref{lem:sector}(c) gives
$\mass{\wdg uv}=\psi/\pi=(\pi-\theta)/(2\pi)$.
\end{proof}

\begin{lemma}\label{lem:angle-pos}
Let $X$ be a real inner product space and $a,b,c\in X$ such that $\{a,b,c\}$ is not collinear.
Then $a\ne b$, $c\ne b$, $0<\pang abc$ and $\pang abc<\pi$.
\end{lemma}

\begin{proof}
A set $\{a,b,c\}$ is collinear if and only if $a=b$, or $c=b$, or $\pang abc=0$, or
$\pang abc=\pi$ (a classical fact). Since $\{a,b,c\}$ is not collinear,
none of the four holds, and $0\le\pang abc\le\pi$ gives the claim.
\end{proof}

\begin{proposition}\label{prop:normal-cones}
Let $k\in\N$ and $x\colon\nset k\to E$.
\begin{enumerate}[label=(\alph*)]
\item Let $y\in E$ and $l\in\nset k$ with $x_l\ne y$. Then $\mass{\ncone xy}\le1/2$.
\item Let $y\in E$ with $y\notin\conv\bigl(\{x_i:i\in\nset k\}\setminus\{y\}\bigr)$. Then
$\mass{\ncone xy}>0$.
\item Let $y,y_1,y_2\in E$ with $y_1,y_2\in\{x_i:i\in\nset k\}$ and $y$ strictly between $y_1$ and
$y_2$. Then $\mass{\ncone xy}=0$.
\item Let $a,b,c\in\{x_i:i\in\nset k\}$ with $a\ne b$, $a\ne c$, $b\ne c$, $\mass{\ncone xa}>0$,
$\mass{\ncone xb}>0$ and $\mass{\ncone xc}>0$. Then $\{a,b,c\}$ is not collinear.
\item Let $y,y_1,y_2\in E$ with $y_1,y_2\in\{x_i:i\in\nset k\}$ such that $\{y_1,y,y_2\}$ is not
collinear. Then $\mass{\ncone xy}<1/2$.
\item Let $y\colon\nset3\to E$ with $y_j\in\{x_i:i\in\nset k\}$ for every $j\in\nset3$, affinely
independent, and such that $x_i\in\conv\{y_0,y_1,y_2\}$ for every $i\in\nset k$. Then for every
$j\in\nset3$, with $j+1$ and $j+2$ taken modulo $3$,
\[
\mass{\ncone x{y_j}}=\frac{\pi-\pang{y_{j+1}}{y_j}{y_{j+2}}}{2\pi}.
\]
\item For every $i\in\nset k$,
$x_i\in\conv\{y\in\{x_l:l\in\nset k\}:\mass{\ncone xy}>0\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Recall $\ncone xy=\{g\in E:\ip{x_i}g\le\ip yg\text{ for every }i\in\nset k\}$
(\cref{def:support}), a closed set (\cref{lem:support}(a)).

(a) Every $g\in\ncone xy$ satisfies $\ip{x_l}g\le\ip yg$, that is $\ip{y-x_l}g\ge0$. Since
$y-x_l\ne0$, \cref{lem:apriori}(a) with $v=y-x_l$ gives $\mass{\ncone xy}\le1/2$.

(b) Let $Q=\{x_i:i\in\nset k\}\setminus\{y\}$. If $Q$ is empty, then $x_i=y$ for every $i$, so
$\ncone xy=E$ and $\mass{\ncone xy}=1>0$. Otherwise $Q$ is finite, so its convex hull $C$ is
compact, hence closed, and convex, and $y\notin C$ by hypothesis. The Hahn--Banach separation theorem for a point and a
closed convex set gives a continuous linear functional $f$ on $E$ and $r\in\R$ with $f(y)<r$ and
$r<f(z)$ for every $z\in C$. By the Riesz representation theorem there is $g_0\in E$ with
$\ip z{g_0}=-f(z)$ for every $z\in E$. For every $i$ with $x_i\ne y$ we have $x_i\in Q\subseteq C$,
so $f(y)<f(x_i)$, that is $\ip{x_i}{g_0}<\ip y{g_0}$. Let
\[
U=\{g\in E:\ip{x_i}g<\ip yg\text{ for every }i\in\nset k\text{ with }x_i\ne y\}.
\]
It is a finite intersection of open half-spaces, hence open, and $g_0\in U$. Moreover
$U\subseteq\ncone xy$: for $i$ with $x_i=y$ the defining inequality of $\ncone xy$ is an equality,
and for the other $i$ it holds strictly on $U$. By \cref{lem:open-positive},
$\gauss E(\ncone xy)\ge\gauss E(U)>0$, and since $\gauss E$ is finite the real number
$\mass{\ncone xy}$ is positive.

(c) Write $y=(1-t)y_1+ty_2$ with $0<t<1$, and $y_1=x_{i_1}$, $y_2=x_{i_2}$. Let
$g\in\ncone xy$. Then $\ip yg-\ip{y_1}g\ge0$ and $\ip yg-\ip{y_2}g\ge0$, and
\[
(1-t)\bigl(\ip yg-\ip{y_1}g\bigr)+t\bigl(\ip yg-\ip{y_2}g\bigr)
=\ip yg-\ip{(1-t)y_1+ty_2}g=0 .
\]
Both terms are nonnegative, so both vanish, and since $1-t>0$ we get $\ip{y-y_1}g=0$. Hence
$\ncone xy\subseteq\{g\in E:\ip{y-y_1}g=0\}$. Since $y\ne y_1$, this hyperplane is a
$\gauss E$-null set by \cref{lem:linear}(d), and so $\mass{\ncone xy}=0$.

(d) Suppose $\{a,b,c\}$ is collinear. Of three collinear points one lies between the two others
(a classical fact): $b=(1-t)a+tc$, or $c=(1-t)b+ta$, or $a=(1-t)c+tb$, for some
$t\in[0,1]$. Since $a,b,c$ are pairwise distinct, $t\ne0$ and $t\ne1$, so the middle point is
strictly between the two others. By (c) its normal cone has mass $0$, against the hypothesis.

(e) Write $y_1=x_{i_1}$ and $y_2=x_{i_2}$. Every $g\in\ncone xy$ satisfies
$\ip{y_1-y}g=\ip{x_{i_1}}g-\ip yg\le0$ and likewise $\ip{y_2-y}g\le0$, so
$\ncone xy\subseteq\wdg{y_1-y}{y_2-y}$. By \cref{lem:angle-pos} for $(y_1,y,y_2)$,
$y_1-y\ne0$, $y_2-y\ne0$ and $\theta=\pang{y_1}y{y_2}=\vang{y_1-y}{y_2-y}$ satisfies
$0<\theta<\pi$. \Cref{lem:wedge} gives $\mass{\wdg{y_1-y}{y_2-y}}=(\pi-\theta)/(2\pi)$, which is
less than $1/2$ because $\theta>0$. By monotonicity of the finite measure $\gauss E$,
$\mass{\ncone xy}<1/2$.

(f) Fix $j\in\nset3$. Every $l\in\nset3$ is one of $j$, $j+1$, $j+2$, so
$\{y_{j+1},y_j,y_{j+2}\}=\{y_0,y_1,y_2\}$, which is not collinear since $y$ is affinely
independent. By \cref{lem:angle-pos}, $y_{j+1}\ne y_j$, $y_{j+2}\ne y_j$ and
$\alpha_j=\pang{y_{j+1}}{y_j}{y_{j+2}}=\vang{y_{j+1}-y_j}{y_{j+2}-y_j}$ satisfies
$0<\alpha_j<\pi$. We show
\[
\ncone x{y_j}=\wdg{y_{j+1}-y_j}{y_{j+2}-y_j}.
\]
If $g\in\ncone x{y_j}$, then, since $y_{j+1}$ and $y_{j+2}$ are points of $x$,
$\ip{y_{j+1}}g\le\ip{y_j}g$ and $\ip{y_{j+2}}g\le\ip{y_j}g$, which says that $g$ lies in the wedge.
Conversely, if $g$ lies in the wedge, then $\ip pg\le\ip{y_j}g$ for every
$p\in\{y_{j+1},y_j,y_{j+2}\}=\{y_0,y_1,y_2\}$, and \cref{lem:hull-halfspace}, applied to each
$x_i\in\conv\{y_0,y_1,y_2\}$ with $c=\ip{y_j}g$, gives $\ip{x_i}g\le\ip{y_j}g$ for every $i$; so
$g\in\ncone x{y_j}$. \Cref{lem:wedge} gives the claim.

(g) Let $P=\{y\in\{x_l:l\in\nset k\}:\mass{\ncone xy}>0\}$, a finite set, and let
$C=\conv\{x_l:l\in\nset k\}$, a compact convex set. An extreme point of $C$ is a point $y\in C$
such that $y=z$ and $y=z'$ whenever $z,z'\in C$ and $y=(1-t)z+tz'$ for some $t\in(0,1)$. Let $y$
be an extreme point of $C$. The extreme points of the convex hull of a set lie in the set, so
$y\in\{x_l\}$; and an extreme point $y$ of the convex set $C$ satisfies
$y\notin\conv(C\setminus\{y\})$. Since $\{x_l\}\setminus\{y\}\subseteq C\setminus\{y\}$, also
$y\notin\conv(\{x_l\}\setminus\{y\})$, and (b) gives $\mass{\ncone xy}>0$. Hence every extreme
point of $C$ lies in $P$. By the Krein--Milman theorem, the compact convex set $C$ is the closure
of the convex hull of its extreme points, which is contained in the closure of $\conv P$. As $P$ is
finite, $\conv P$ is closed, so $C\subseteq\conv P$. Finally $x_i\in C$.
\end{proof}

\subsection{The first-order condition at a configuration with equality}\label{sec:equality-first}

Step~5 of the proof of \cref{prop:upper} derives a first-order condition at a maximiser of $M$
under the normalisation $\mu=1$. If $\med wx=\bbv w\,\iv x$, the same argument applies at $x$,
with the dual vectors of $x$ itself and with \cref{prop:upper} in place of the maximality.

\begin{proposition}\label{prop:first-order-eq}
Let $k\in\N$ with $k\ge1$, $w\colon\nset k\to\R$ with $w_i\ge0$ for every $i\in\nset k$, and
$x\colon\nset k\to E$ with $\med wx=\bbv w\,\iv x$. Let $i_0\in\nset k$ and $p=x_{i_0}$. Then
\begin{enumerate}[label=(\alph*)]
\item $\bbv w\,\nrm{\smom{\ncone xp}}\le\sum_{i\in\nset k,\ x_i=p}w_i$;
\item $\bbv w\,\sin\bigl(\pi\,\mass{\ncone xp}\bigr)\le\sum_{i\in\nset k,\ x_i=p}w_i$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $V=\bbv w$, $\fw p=\sum_{i:\ x_i=p}w_i$, $N=\ncone xp$ and $B_N=\smom N$.

(a) By strong duality (\cref{lem:median}(f)) there is $f\colon\nset k\to E$ with $\sum_if_i=0$,
$\nrm{f_i}\le w_i$ for every $i$, and $\sum_i\ip{f_i}{x_i}=\med wx$. Let
$F=\sum_{i:\ x_i=p}f_i$. We claim
\begin{equation*}
V\ip u{B_N}=\ip Fu\qquad\text{for every }u\in E. \tag{F}
\end{equation*}
Fix $u\in E$ and write $x^{(s)}=\pert xpus$ for $s\in\R$. Since $x^{(s)}_i=x_i+su$ if $x_i=p$
and $x^{(s)}_i=x_i$ otherwise,
\[
\sum_i\ip{f_i}{x^{(s)}_i}=\sum_i\ip{f_i}{x_i}+s\ip Fu ,
\]
a function of $s$ with derivative $\ip Fu$. Let
$h(s)=V\,\iv{x^{(s)}}-\sum_i\ip{f_i}{x^{(s)}_i}$. For every $s$, weak duality
(\cref{lem:median}(d)) and \cref{prop:upper} give
$\sum_i\ip{f_i}{x^{(s)}_i}\le\med w{x^{(s)}}\le V\,\iv{x^{(s)}}$, so $h(s)\ge0$. Since
$x^{(0)}=x$ (\cref{lem:support}(b)), $h(0)=V\,\iv x-\med wx=0$. Hence $h$ has a minimum at
$0$. By \cref{lem:gradient}, applicable since $p=x_{i_0}$, the function $s\mapsto\iv{x^{(s)}}$ has
derivative $\ip u{B_N}$ at $0$, so $h$ has derivative $V\ip u{B_N}-\ip Fu$ at $0$, and this derivative
vanishes at the minimum. This proves (F).

Moreover $\nrm F\le\sum_{i:\ x_i=p}\nrm{f_i}\le\fw p$. Taking $u=B_N$ in (F),
\[
V\nrm{B_N}^2=\ip F{B_N}\le\nrm F\,\nrm{B_N}\le\fw p\,\nrm{B_N} .
\]
If $B_N=0$, the claim reads $0\le\fw p$, which holds since $w\ge0$. Otherwise division by
$\nrm{B_N}>0$ gives $V\nrm{B_N}\le\fw p$.

(b) The normal cone $N$ is closed and convex, and $tg\in N$ for all $g\in N$ and $t\ge0$
(\cref{lem:support}(a)). By \cref{lem:polyhedral}(b), whose hypothesis $\PB E$ holds by
\cref{prop:polyhedral-bound}(b), $\sin(\pi\,\mass N)\le\nrm{B_N}$. Multiplying by $V\ge0$
(\cref{lem:criterion}(e)) and using (a) gives
$V\sin(\pi\,\mass N)\le V\nrm{B_N}\le\fw p$.
\end{proof}

\subsection{Strict inequalities for three-block values}\label{sec:equality-blocks}

The proof of \cref{prop:upper} turns an arcsine budget into a three-block value at least
$\lambda$ (\cref{lem:criterion}(d) and \cref{lem:merge}(b)). At a configuration with equality we
need a strict form: if $V>0$, the weights $a(y)$ of the points $y$ of a finite set $S$ satisfy
$0\le a(y)<V$, and
$\sum_{y\in S}\arcsin(a(y)/V)>\pi$, then the weights can be merged into three blocks whose best
three-block value exceeds $V$ (\cref{lem:strict-arcsin}). Its proof uses \cref{lem:two-split};
\cref{lem:strict-weight} applies it with \cref{lem:best-mono}, \cref{lem:four-points} applies
\cref{lem:strict-weight} or \cref{lem:two-split} with \cref{lem:two-sines}, and
\cref{lem:merge-lower} is used in \cref{prop:necessity}. Throughout this subsection $X$ is a set, $S\subseteq X$ is a finite subset, and for
$a\colon X\to\R$ and $\tau\colon X\to\nset3$ the merged weights are the family of three weights
\[
\Bigl(\sum_{y\in S,\ \tau(y)=j}a(y)\Bigr)_{j\in\nset3}.
\]

\begin{lemma}\label{lem:merge-lower}
Let $X$ be a set, $S\subseteq X$ a finite subset, $k\in\N$, $w\colon\nset k\to\R$,
$\rho\colon\nset k\to X$ with $\rho(i)\in S$ for every $i\in\nset k$, and $\tau\colon X\to\nset3$.
Then
\[
\bbv{\Bigl(\sum_{y\in S,\ \tau(y)=j}\ \sum_{i\in\nset k,\ \rho(i)=y}w_i\Bigr)_{j\in\nset3}}
\le\bbv w .
\]
\end{lemma}

\begin{proof}
Let $\beta=\tau\circ\rho$ and $t_j=\bsum w\beta j$. By \cref{lem:block-sums}(d), the family on the
left is $t$. The number $\bbv t$ is the maximum of $\bv t\sigma$ over the maps
$\sigma\colon\nset3\to\nset3$; fix such a $\sigma$. \Cref{lem:block-sums}(d), applied to the set
$\nset3$, its subset $S=\nset3$, the map $\beta$ and the map $\sigma$, gives for every $j$
\[
\bsum t\sigma j=\sum_{l\in\nset3,\ \sigma(l)=j}\ \sum_{i\in\nset k,\ \beta(i)=l}w_i
=\bsum w{\sigma\circ\beta}j .
\]
By \cref{def:blocks} the block value is a function of the three block sums, so
$\bv t\sigma=\bv w{\sigma\circ\beta}\le\bbv w$ by \cref{lem:criterion}(e). Taking the maximum over
$\sigma$ gives $\bbv t\le\bbv w$.
\end{proof}

\begin{lemma}\label{lem:best-mono}
Let $t,A\colon\nset3\to\R$ with $0\le t_j$ and $t_j\le A_j$ for every $j\in\nset3$. Then
$\bbv t\le\bbv A$.
\end{lemma}

\begin{proof}
The weights $A_j\ge t_j\ge0$ are nonnegative, and $\bbv t\ge0$ by \cref{lem:criterion}(e). If
$\bbv t=0$, then $\bbv t=0\le\bbv A$ by \cref{lem:criterion}(e). Let $\bbv t>0$. The finite
nonempty set of maps $\nset3\to\nset3$ contains a $\beta$ with $\bv t\beta=\bbv t$.
\Cref{prop:attain}(d), with $3$ in place of $k$ and the weights $t$, gives $q\colon\nset3\to\R^2$
such that the family $z=(q_{\beta(j)})_{j\in\nset3}$ satisfies $\iv z>0$ and
$\med tz=\bbv t\,\iv z$. By \cref{lem:median-mono}(a) and by \cref{prop:upper} for the weights
$A\ge0$,
\[
\bbv t\,\iv z=\med tz\le\med Az\le\bbv A\,\iv z .
\]
Division by $\iv z>0$ gives $\bbv t\le\bbv A$.
\end{proof}

\begin{lemma}\label{lem:two-sines}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For all real $x,y$ with $0<x<\pi/2$ and $0<y<\pi/2$, $\sin(x+y)<\sin x+\sin y$.
\item For all real $x,y$ with $0<x<\pi/2$, $y<\pi/2$ and $\pi/2\le x+y$, $1<\sin x+\sin y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The cosine is strictly decreasing on $[0,\pi]$ and $\cos0=1$, so $\cos x<1$ and $\cos y<1$;
moreover $\sin x>0$ and $\sin y>0$. Hence
$\sin(x+y)=\sin x\cos y+\cos x\sin y<\sin x+\sin y$.

(b) We have $-\pi/2\le\pi/2-x\le y\le\pi/2$, and the sine is nondecreasing on $[-\pi/2,\pi/2]$,
so $\cos x=\sin(\pi/2-x)\le\sin y$. Since $0<x<\pi/2$, $\sin x>0$ and $\cos x>0$, so
$(\sin x+\cos x)^2=1+2\sin x\cos x>1$ and $\sin x+\cos x>0$; hence $\sin x+\cos x>1$. Therefore
$1<\sin x+\cos x\le\sin x+\sin y$.
\end{proof}

\begin{lemma}\label{lem:two-split}
Let $X$ be a set, $S\subseteq X$ a finite subset, $a\colon X\to\R$ with $a(y)\ge0$ for every
$y\in S$, $T\subseteq X$ a finite subset and $V\in\R$ with
\[
V<\sum_{y\in S\cap T}a(y)\qquad\text{and}\qquad V<\sum_{y\in S\setminus T}a(y).
\]
Then there is $\tau\colon X\to\nset3$ with
$V<\bbv{\bigl(\sum_{y\in S,\ \tau(y)=j}a(y)\bigr)_{j\in\nset3}}$.
\end{lemma}

\begin{proof}
Let $\tau(y)=0$ for $y\in T$ and $\tau(y)=1$ for $y\notin T$, and let $A_j=\sum_{y\in S,\ \tau(y)=j}a(y)$.
Then $A_0=\sum_{y\in S\cap T}a(y)\ge0$, $A_1=\sum_{y\in S\setminus T}a(y)\ge0$ and $A_2=0$. By
\cref{lem:block-sums}(c) these are the block sums $\bsum A{\mathrm{id}}j$, so
\cref{lem:criterion}(e) gives $\bv A{\mathrm{id}}=\min(A_0,A_1)>V$, and
$\bv A{\mathrm{id}}\le\bbv A$ by \cref{lem:criterion}(e).
\end{proof}

\begin{lemma}\label{lem:strict-arcsin}
Let $X$ be a set, $S\subseteq X$ a finite subset, $a\colon X\to\R$ and $V>0$ a real number with
$0\le a(y)$ and $a(y)<V$ for every $y\in S$, and
\[
\pi<\sum_{y\in S}\arcsin\bigl(a(y)/V\bigr).
\]
Then there is $\tau\colon X\to\nset3$ with
$V<\bbv{\bigl(\sum_{y\in S,\ \tau(y)=j}a(y)\bigr)_{j\in\nset3}}$.
\end{lemma}

\begin{proof}
The function $t\mapsto\sum_{y\in S}\arcsin(a(y)/t)$ is continuous at $t=V$, since $V\ne0$ and
$\arcsin$ is continuous. As its value at $V$ exceeds $\pi$, there is $\varepsilon>0$ such that
$\pi<\sum_{y\in S}\arcsin(a(y)/t)$ for every $t$ with $\abs{t-V}<\varepsilon$. Put
$V'=V+\varepsilon/2$; then $V<V'$ and
\[
\pi<\sum_{y\in S}\arcsin\bigl(a(y)/V'\bigr).
\]

Suppose that there is a finite $T\subseteq X$ with $V'\le\sum_{y\in S\cap T}a(y)$ and
$V'\le\sum_{y\in S\setminus T}a(y)$. Both sums then exceed $V$, and \cref{lem:two-split} gives
$\tau$.

Otherwise, for every finite $T\subseteq X$, $\sum_{y\in S\cap T}a(y)<V'$ or
$\sum_{y\in S\setminus T}a(y)<V'$. We apply \cref{lem:merge}(b) to the set $X$, the finite set
$S$, the function $a$, which is nonnegative on $S$, and $\lambda=V'>0$: hypothesis (1) holds since
$a(y)<V<V'$ for $y\in S$, (2) holds by the choice of $V'$, and (3) is the present case. It gives
$\tau\colon X\to\nset3$ such that $A_j=\sum_{y\in S,\ \tau(y)=j}a(y)$ satisfies $A_j<V'$ for every
$j$ and $\pi\le\sum_j\arcsin(A_j/V')$; also $A_j\ge0$. By \cref{lem:block-sums}(c) the block sums
$\bsum A{\mathrm{id}}j$ are the numbers $A_j$, so \cref{lem:criterion}(d), with $3$ in place of
$k$, the weights $A$, $\beta=\mathrm{id}$ and $\lambda=V'$, gives $V'\le\bv A{\mathrm{id}}$, and
$\bv A{\mathrm{id}}\le\bbv A$ by \cref{lem:criterion}(e). Hence $V<V'\le\bbv A$, so $\tau$
works.
\end{proof}

\begin{lemma}\label{lem:strict-weight}
Let $X$ be a set, $S\subseteq X$ a finite subset, $q,a\colon X\to\R$ and $V>0$ a real number such
that $0\le q(y)$ and $q(y)<1/2$ for every $y\in S$, $\sum_{y\in S}q(y)=1$, and
$V\sin(\pi q(y))\le a(y)$ for every $y\in S$. Let $y_0\in S$ with
$V\sin(\pi q(y_0))<a(y_0)$. Then there is $\tau\colon X\to\nset3$ with
$V<\bbv{\bigl(\sum_{y\in S,\ \tau(y)=j}a(y)\bigr)_{j\in\nset3}}$.
\end{lemma}

\begin{proof}
For $y\in S$ we have $0\le\pi q(y)<\pi/2$, so $0\le\sin(\pi q(y))<1$ and
$\arcsin(\sin(\pi q(y)))=\pi q(y)$. Write $\sigma_0=\sin(\pi q(y_0))$ and define $b\colon X\to\R$
by
\[
b(y_0)=\min\bigl(a(y_0),\,V(1+\sigma_0)/2\bigr),\qquad b(y)=V\sin(\pi q(y))\quad(y\ne y_0).
\]
Since $V\sigma_0<a(y_0)$ and $V\sigma_0<V(1+\sigma_0)/2$ (as $\sigma_0<1$), we have
$\sigma_0<b(y_0)/V$. Also $b(y_0)\le V(1+\sigma_0)/2<V$, and $b(y_0)\ge0$ because
$a(y_0)>V\sigma_0\ge0$ and $V(1+\sigma_0)/2>0$. For $y\in S$ with $y\ne y_0$, $0\le b(y)<V$. So $0\le b(y)<V$ for every
$y\in S$, and $b(y)\le a(y)$ for every $y\in S$: at $y_0$ by the minimum, elsewhere by hypothesis.
For $y\in S$ with $y\ne y_0$, $\arcsin(b(y)/V)=\arcsin(\sin(\pi q(y)))=\pi q(y)$. At $y_0$, since
$-1\le\sigma_0<b(y_0)/V\le1$ and $\arcsin$ is strictly increasing on $[-1,1]$,
$\pi q(y_0)=\arcsin\sigma_0<\arcsin(b(y_0)/V)$. Summing over $S$,
\[
\pi=\sum_{y\in S}\pi q(y)<\sum_{y\in S}\arcsin\bigl(b(y)/V\bigr).
\]
\Cref{lem:strict-arcsin} for $b$ gives $\tau\colon X\to\nset3$ with $V<\bbv B$, where
$B_j=\sum_{y\in S,\ \tau(y)=j}b(y)$. With $A_j=\sum_{y\in S,\ \tau(y)=j}a(y)$ we have
$0\le B_j\le A_j$ for every $j$, since $0\le b\le a$ on $S$, and \cref{lem:best-mono} gives
$V<\bbv B\le\bbv A$.
\end{proof}

\begin{lemma}\label{lem:four-points}
Let $X$ be a set, $S\subseteq X$ a finite subset with at least $4$ elements, $q,a\colon X\to\R$
and $V>0$ a real number such that $0<q(y)$ and $q(y)<1/2$ for every $y\in S$,
$\sum_{y\in S}q(y)=1$, and $V\sin(\pi q(y))\le a(y)$ for every $y\in S$. Then there is
$\tau\colon X\to\nset3$ with $V<\bbv{\bigl(\sum_{y\in S,\ \tau(y)=j}a(y)\bigr)_{j\in\nset3}}$.
\end{lemma}

\begin{proof}
For $y\in S$ we have $0<\pi q(y)<\pi/2$, hence $\sin(\pi q(y))\ge0$ and $a(y)\ge0$.

Case 1: there are $b,c\in S$ with $b\ne c$ and $q(b)+q(c)<1/2$. Let $S'=S\setminus\{c\}$, which
contains $b$, and define $q',a'\colon X\to\R$ by $q'(b)=q(b)+q(c)$, $a'(b)=a(b)+a(c)$, and
$q'(y)=q(y)$, $a'(y)=a(y)$ for $y\ne b$. We check the hypotheses of \cref{lem:strict-weight} for
$S'$, $q'$, $a'$, $V$ and $y_0=b$. For $y\in S'$: $0\le q'(y)<1/2$, at $b$ because
$0<q(b)+q(c)<1/2$. Next $\sum_{y\in S'}q'(y)=\sum_{y\in S'}q(y)+q(c)=\sum_{y\in S}q(y)=1$. For
$y\in S'$ with $y\ne b$, $V\sin(\pi q'(y))\le a'(y)$ is the hypothesis. At $b$, by
\cref{lem:two-sines}(a) with $\pi q(b),\pi q(c)\in(0,\pi/2)$ and since $V>0$,
\[
V\sin(\pi q'(b))=V\sin\bigl(\pi q(b)+\pi q(c)\bigr)<V\sin(\pi q(b))+V\sin(\pi q(c))\le a(b)+a(c)=a'(b).
\]
\Cref{lem:strict-weight} gives $\tau\colon X\to\nset3$ with
$V<\bbv{\bigl(\sum_{y\in S',\ \tau(y)=j}a'(y)\bigr)_j}$. Let $\tau'$ agree with $\tau$ except at
$c$, where $\tau'(c)=\tau(b)$. For every $j\in\nset3$,
\[
\sum_{y\in S,\ \tau'(y)=j}a(y)=\sum_{y\in S',\ \tau(y)=j}a(y)+\bigl[\tau(b)=j\bigr]\,a(c)
=\sum_{y\in S',\ \tau(y)=j}a'(y),
\]
where $[\tau(b)=j]$ is $1$ if $\tau(b)=j$ and $0$ otherwise; the second equality holds because $a'$
differs from $a$ only at $b\in S'$, by $a(c)$. Hence $\tau'$ works.

Case 2: $q(y)+q(z)\ge1/2$ for all $y,z\in S$ with $y\ne z$. For such $y,z$,
\cref{lem:two-sines}(b) with $x=\pi q(y)\in(0,\pi/2)$ and $\pi q(z)<\pi/2$, $\pi q(y)+\pi q(z)\ge\pi/2$,
gives $1<\sin(\pi q(y))+\sin(\pi q(z))$, so
\[
V<V\sin(\pi q(y))+V\sin(\pi q(z))\le a(y)+a(z).
\]
Choose $b\in S$; then $S\setminus\{b\}$ has at least $3$ elements, so there are pairwise distinct
$c,d,e\in S\setminus\{b\}$. Let $T=\{b,c\}$. Since $a\ge0$ on $S$, $b,c\in S\cap T$ and
$d,e\in S\setminus T$,
\[
\sum_{y\in S\cap T}a(y)\ge a(b)+a(c)>V,\qquad\sum_{y\in S\setminus T}a(y)\ge a(d)+a(e)>V,
\]
and \cref{lem:two-split} gives $\tau$.
\end{proof}

\subsection{Proof of Theorem~C}\label{sec:proof-thmC}

Both directions are proved for points of $E$, in the forms of
\cref{prop:necessity,prop:sufficiency}. Necessity combines the first-order
condition with the lemmas of \cref{sec:equality-blocks}; sufficiency is proved by explicit dual
vectors.

\begin{proposition}\label{prop:necessity}
Let $k\in\N$, $w\colon\nset k\to\R$ and $x\colon\nset k\to E$ with $w_i\ge0$ for every
$i\in\nset k$, $\bbv w>0$, $\iv x>0$ and $\med wx=\bbv w\,\iv x$, and let
$\fw y=\sum_{i\in\nset k,\ x_i=y}w_i$ for $y\in E$. Then $x_i\in\conv\wpts wx$ for every
$i\in\nset k$, and one of the following holds:
\begin{enumerate}[label=(\roman*)]
\item there are $y_1,y_2\in E$ with $y_1\ne y_2$, $\wpts wx=\{y_1,y_2\}$ and
$\min(\fw{y_1},\fw{y_2})=\bbv w$;
\item there is an affinely independent $y\colon\nset3\to E$ with $\wpts wx=\{y_0,y_1,y_2\}$ and
\[
\fw{y_j}=\bbv w\cos\bigl(\tfrac12\pang{y_{j+1}}{y_j}{y_{j+2}}\bigr)\qquad\text{for every }j\in\nset3,
\]
where $j+1$ and $j+2$ are taken modulo $3$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $V=\bbv w>0$, $Y=\wpts wx$ and $q_y=\mass{\ncone xy}$ for $y\in E$. By
\cref{lem:mu-const}(a), $k\ge1$.

Step 1. Let $i\in\nset k$. By \cref{lem:mu-const}(c) there is $l$ with $x_l\ne x_i$, so
$q_{x_i}\le1/2$ by \cref{prop:normal-cones}(a). By \cref{prop:first-order-eq}(b),
$V\sin(\pi q_{x_i})\le\fw{x_i}$. This is the only place where the hypothesis
$\med wx=\bbv w\,\iv x$ is used.

Step 2. Let $P=\{y\in\{x_i:i\in\nset k\}:q_y>0\}$, a finite set. By \cref{lem:support}(e) with
the integrable function $1$, $\sum_{y\in\{x_i\}}q_y=1$; the terms with $q_y=0$ do not contribute,
so $\sum_{y\in P}q_y=1$.

Step 3. Let $y\in P$, say $y=x_{i_0}$. Then $0<\pi q_y\le\pi/2$ by Step 1, so
$\sin(\pi q_y)>0$ and $\fw y\ge V\sin(\pi q_y)>0$. If every $i$ with $x_i=y$ had $w_i\le0$, then
$\fw y\le0$. Hence some $i$ with $x_i=y$ has $w_i>0$, and $P\subseteq Y$. By
\cref{prop:normal-cones}(g), $x_i\in\conv P\subseteq\conv Y$ for every $i$; this is the convex hull
claim.

Step 4. Since $q_y\le1/2$ for $y\in P$ and $\sum_{y\in P}q_y=1$, the set $P$ has at least $2$
elements: otherwise $\sum_{y\in P}q_y\le1/2$.

Case $P$ has exactly $2$ elements, $P=\{y_1,y_2\}$ with $y_1\ne y_2$. Then $q_{y_1}+q_{y_2}=1$ and
both are at most $1/2$, so $q_{y_1}=q_{y_2}=1/2$. For every $i$ with $x_i\in\{y_1,y_2\}$ we get
$\sin(\pi q_{x_i})=\sin(\pi/2)=1$, and Step 1 gives $V\le\fw{x_i}$; as $y_1$ and $y_2$ are points
of $x$, $V\le\fw{y_1}$ and $V\le\fw{y_2}$.

We show that every $i$ with $w_i>0$ has $x_i\in\{y_1,y_2\}$. Suppose that $w_{i_0}>0$ and
$x_{i_0}\notin\{y_1,y_2\}$, and let $c=\sum_{i:\ x_i\ne y_1,\ x_i\ne y_2}w_i$; then
$c\ge w_{i_0}>0$. Let $\beta(i)=0$ if $x_i=y_1$, $\beta(i)=2$ if $x_i\ne y_1$ and $x_i=y_2$, and
$\beta(i)=1$ otherwise. By \cref{lem:block-sums}(b), and since $y_1\ne y_2$,
\[
\bsum w\beta0=\fw{y_1},\qquad\bsum w\beta1=c,\qquad\bsum w\beta2=\fw{y_2}.
\]
Let $t=\min(c/V,1)/4$, so $0<t\le1/4$ and $Vt\le c/4$, and let $q'\colon\nset3\to\R$ be
$q'_0=q'_2=1/2-t/2$, $q'_1=t$. Then $0\le q'_j<1/2$ for every $j$ and $q'_0+q'_1+q'_2=1$. Since
$\sin\le1$ and $V>0$, $V\sin(\pi q'_0)\le V\le\fw{y_1}$ and $V\sin(\pi q'_2)\le V\le\fw{y_2}$.
Since $\sin r<r$ for $r>0$, $V>0$ and $\pi\le4$,
\[
V\sin(\pi t)<V\pi t\le\pi c/4\le c .
\]
\Cref{lem:strict-weight}, applied to the set $\nset3$, its subset $\nset3$, the functions $q'$ and
$j\mapsto\bsum w\beta j$, and $y_0=1$, gives $\tau\colon\nset3\to\nset3$ with
\[
V<\bbv{\Bigl(\sum_{l\in\nset3,\ \tau(l)=j}\bsum w\beta l\Bigr)_{j\in\nset3}} .
\]
Since $\bsum w\beta l=\sum_{i:\ \beta(i)=l}w_i$, \cref{lem:merge-lower}, applied to the set
$\nset3$, its subset $\nset3$, $\rho=\beta$ and $\tau$, bounds the right-hand side by
$\bbv w=V$: a contradiction.

Hence $Y\subseteq\{y_1,y_2\}$, and $\{y_1,y_2\}=P\subseteq Y$ by Step 3; so $Y=\{y_1,y_2\}$. We
already have $\min(\fw{y_1},\fw{y_2})\ge V$. For the reverse inequality let $\beta'(i)=0$ if
$x_i=y_1$ and $\beta'(i)=1$ otherwise. By \cref{lem:block-sums}(b), $\bsum w{\beta'}0=\fw{y_1}$;
by \cref{lem:block-sums}(a), since $x_i=y_2$ implies $x_i\ne y_1$ and so $\beta'(i)=1$,
$\fw{y_2}\le\bsum w{\beta'}1$; and $\bsum w{\beta'}2=0$, no index being mapped to $2$. All block
sums are nonnegative, and \cref{lem:criterion}(e) gives
\[
\min(\fw{y_1},\fw{y_2})\le\min\bigl(\bsum w{\beta'}0,\bsum w{\beta'}1\bigr)=\bv w{\beta'}\le\bbv w=V .
\]
So (i) holds.

Case $P$ has at least $3$ elements.

(P1) For every $y\in P$, $q_y<1/2$. Indeed $P\setminus\{y\}$ has at least $2$ elements; choose
$y_1\ne y_2$ in it. The points $y_1,y,y_2$ of $x$ are pairwise distinct and have normal cones of
positive mass, so $\{y_1,y,y_2\}$ is not collinear by \cref{prop:normal-cones}(d), and
\cref{prop:normal-cones}(e) gives $q_y<1/2$.

(P2) Fix $z_*\in P$, and let $r\colon E\to E$ be $r(z)=z$ for $z\in P$ and $r(z)=z_*$ for
$z\notin P$; so $r(x_i)\in P$ for every $i$. Put $a(y)=\sum_{i:\ r(x_i)=y}w_i$ for $y\in E$. For
$y\in P$, every $i$ with $x_i=y$ has $r(x_i)=y$, so $\fw y\le a(y)$ as $w\ge0$; together with
Step 1, $V\sin(\pi q_y)\le\fw y\le a(y)$ for $y\in P$. For every $\tau\colon E\to\nset3$,
\cref{lem:merge-lower} with the set $E$, $S=P$ and $\rho(i)=r(x_i)$ gives
\begin{equation*}
\bbv{\Bigl(\sum_{y\in P,\ \tau(y)=j}a(y)\Bigr)_{j\in\nset3}}\le V . \tag{B}
\end{equation*}

(P3) $P$ has exactly $3$ elements. Otherwise it has at least $4$, and \cref{lem:four-points}
with $S=P$, the functions $y\mapsto q_y$ and $a$, and $V$ (its hypotheses hold by the definition
of $P$, (P1), Step 2 and (P2)) gives a $\tau$ that contradicts (B).

(P4) $a(y)=V\sin(\pi q_y)$ for every $y\in P$. We have $V\sin(\pi q_y)\le a(y)$ by (P2). If the
inequality were strict at some $y\in P$, \cref{lem:strict-weight} with $S=P$, $y\mapsto q_y$, $a$,
$V$ and $y_0=y$ (its hypotheses hold by (P1), Step 2 and (P2)) would give a $\tau$ that contradicts
(B). Consequently $\fw y=V\sin(\pi q_y)$ for every $y\in P$, since
$V\sin(\pi q_y)\le\fw y\le a(y)$.

(P5) Every $i$ with $w_i>0$ has $x_i\in P$. Suppose $w_i>0$ and $x_i\notin P$. Then $r(x_i)=z_*$,
and every $l$ with $x_l=z_*$ has $r(x_l)=z_*$; moreover $x_i\ne z_*$ because $z_*\in P$. So the set
$\{l:r(x_l)=z_*\}$ contains $i$ and the set $\{l:x_l=z_*\}$, which does not contain $i$, and as
$w\ge0$, $a(z_*)\ge w_i+\fw{z_*}$. By (P4), $a(z_*)=\fw{z_*}$, so $w_i\le0$, a contradiction.
Hence $Y\subseteq P$, and $P\subseteq Y$ by Step 3: $Y=P$.

(P6) Write $P=\{z_0,z_1,z_2\}$ with pairwise distinct $z_0,z_1,z_2$ and let $y=(z_0,z_1,z_2)$, so
$Y=\{y_0,y_1,y_2\}$. By \cref{prop:normal-cones}(d), $\{y_0,y_1,y_2\}$ is not collinear, so $y$ is
affinely independent. Every $y_j$ is a point of $x$, and $x_i\in\conv Y=\conv\{y_0,y_1,y_2\}$ for
every $i$ by Step 3. \Cref{prop:normal-cones}(f) gives $q_{y_j}=(\pi-\alpha_j)/(2\pi)$ with
$\alpha_j=\pang{y_{j+1}}{y_j}{y_{j+2}}$, and by (P4)
\[
\fw{y_j}=V\sin\Bigl(\pi\,\frac{\pi-\alpha_j}{2\pi}\Bigr)=V\sin\Bigl(\frac\pi2-\frac{\alpha_j}2\Bigr)
=V\cos\bigl(\tfrac12\alpha_j\bigr)
\]
for every $j\in\nset3$. So (ii) holds.
\end{proof}

\begin{proposition}\label{prop:sufficiency}
Let $k\in\N$ with $k\ge1$, $w\colon\nset k\to\R$ with $w_i\ge0$ for every $i\in\nset k$, and
$x\colon\nset k\to E$, and let $\fw y=\sum_{i\in\nset k,\ x_i=y}w_i$ for $y\in E$.
\begin{enumerate}[label=(\alph*)]
\item Let $y_1,y_2\in E$ with $y_1\ne y_2$ such that $x_i\in\conv\{y_1,y_2\}$ for every
$i\in\nset k$, $x_i=y_1$ or $x_i=y_2$ for every $i$ with $w_i>0$, and
$\min(\fw{y_1},\fw{y_2})=\bbv w$. Then $\med wx=\bbv w\,\iv x$.
\item Let $y\colon\nset3\to E$ be affinely independent, such that $x_i\in\conv\{y_0,y_1,y_2\}$ for
every $i\in\nset k$, $x_i\in\{y_0,y_1,y_2\}$ for every $i$ with $w_i>0$, and
$\fw{y_j}=\bbv w\cos\bigl(\tfrac12\pang{y_{j+1}}{y_j}{y_{j+2}}\bigr)$ for every $j\in\nset3$,
where $j+1$ and $j+2$ are taken modulo $3$. Then $\med wx=\bbv w\,\iv x$.
\item Assume $x_i\in\conv\wpts wx$ for every $i\in\nset k$, and that either there are
$y_1,y_2\in E$ with $y_1\ne y_2$, $\wpts wx=\{y_1,y_2\}$ and $\min(\fw{y_1},\fw{y_2})=\bbv w$, or
there is an affinely independent $y\colon\nset3\to E$ with $\wpts wx=\{y_0,y_1,y_2\}$ and
$\fw{y_j}=\bbv w\cos\bigl(\tfrac12\pang{y_{j+1}}{y_j}{y_{j+2}}\bigr)$ for every $j\in\nset3$. Then
$\med wx=\bbv w\,\iv x$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $V=\bbv w$; then $V\ge0$ by \cref{lem:criterion}(e). In (a) and (b) the inequality
$\med wx\le V\,\iv x$ is \cref{prop:upper}, and we prove $V\,\iv x\le\med wx$.

(a) Let $q=(y_1,y_2,y_2)\colon\nset3\to E$, and let $\beta(i)=0$ if $x_i=y_1$ and $\beta(i)=1$
otherwise. If $w_i>0$, then $x_i=q_{\beta(i)}$: for $x_i=y_1$ this is $q_0=y_1$, and otherwise
$x_i=y_2=q_1$. By \cref{lem:median-mono}(b), $\med wx=\med w{(q_{\beta(i)})_{i\in\nset k}}$. Let
$e=(y_2-y_1)/\nrm{y_2-y_1}$, a unit vector since $y_1\ne y_2$, and $F=(-Ve,\,Ve,\,0)$. Then
$F_0+F_1+F_2=0$. Next $\nrm{F_0}=V\le\fw{y_1}\le\bsum w\beta0$, by the hypothesis on the minimum and
by \cref{lem:block-sums}(a), since $x_i=y_1$ implies $\beta(i)=0$. Likewise
$\nrm{F_1}=V\le\fw{y_2}\le\bsum w\beta1$, since $x_i=y_2$ implies $x_i\ne y_1$ and so
$\beta(i)=1$. Finally $\nrm{F_2}=0\le\bsum w\beta2$. \Cref{prop:attain}(a) gives
\[
\sum_{j\in\nset3}\ip{F_j}{q_j}\le\med w{(q_{\beta(i)})_i}=\med wx .
\]
The left side is $\ip{Ve}{y_2-y_1}=V\nrm{y_2-y_1}$. Since $\{y_1,y_2\}=\{q_0,q_1,q_2\}$,
\cref{lem:mu-const}(d) with the family $q$ gives
$\iv x\le\frac12(\nrm{y_1-y_2}+0+\nrm{y_2-y_1})=\nrm{y_2-y_1}$. Hence
$V\,\iv x\le V\nrm{y_2-y_1}\le\med wx$.

(b) The family $y$ is injective. Let $\beta(i)=\vlab y{x_i}$. If $w_i>0$, then
$x_i\in\{y_0,y_1,y_2\}$, so $x_i=y_{\beta(i)}$ by \cref{lem:vertex-label}(b); by
\cref{lem:median-mono}(b), $\med wx=\med w{(y_{\beta(i)})_{i\in\nset k}}$. For $a,b\in\nset3$
with $a\ne b$ put $u_{ab}=(y_b-y_a)/\nrm{y_b-y_a}$, so that $u_{ba}=-u_{ab}$, and let
\[
F_j=-\tfrac V2\bigl(u_{j,j+1}+u_{j,j+2}\bigr)\qquad(j\in\nset3),
\]
with $j+1$ and $j+2$ taken modulo $3$; these are different from $j$. By \cref{lem:unit-sum} for
$y_{j+1}-y_j$ and $y_{j+2}-y_j$,
\[
\nrm{F_j}=\tfrac V2\cdot2\cos\bigl(\tfrac12\vang{y_{j+1}-y_j}{y_{j+2}-y_j}\bigr)
=V\cos\bigl(\tfrac12\pang{y_{j+1}}{y_j}{y_{j+2}}\bigr)=\fw{y_j}\le\bsum w\beta j ,
\]
the last step by \cref{lem:block-sums}(a), since $x_i=y_j$ implies $\beta(i)=j$
(\cref{lem:vertex-label}(a)). The six vectors $u_{ab}$ occurring in $F_0+F_1+F_2$ cancel in pairs,
so $F_0+F_1+F_2=0$. For $a\ne b$,
$\ip{u_{ab}}{y_a}+\ip{u_{ba}}{y_b}=-\ip{u_{ab}}{y_b-y_a}=-\nrm{y_b-y_a}$, and grouping the six terms
of $\sum_j\ip{F_j}{y_j}$ by pairs gives
\[
\sum_{j\in\nset3}\ip{F_j}{y_j}=\tfrac V2\bigl(\nrm{y_1-y_0}+\nrm{y_2-y_1}+\nrm{y_0-y_2}\bigr).
\]
By \cref{lem:mu-const}(d), $\iv x\le\frac12(\nrm{y_0-y_1}+\nrm{y_1-y_2}+\nrm{y_2-y_0})$, and
\cref{prop:attain}(a) gives $\sum_j\ip{F_j}{y_j}\le\med w{(y_{\beta(i)})_i}=\med wx$. As $V\ge0$,
$V\,\iv x\le\med wx$.

(c) In the two-point case, $\conv\wpts wx=\conv\{y_1,y_2\}$, and every $i$ with $w_i>0$ has
$x_i\in\wpts wx=\{y_1,y_2\}$; apply (a). In the triangle case, $\conv\wpts wx=\conv\{y_0,y_1,y_2\}$
and every $i$ with $w_i>0$ has $x_i\in\{y_0,y_1,y_2\}$; apply (b).
\end{proof}

We prove \cref{thm:C}. Let $d,k\in\N$, $w\colon\nset k\to\R$ and $x\colon\nset k\to\R^d$ with
$w_i\ge0$ for every $i$, $\bbv w>0$ and $\iv x>0$, and take $E=\R^d$. By \cref{lem:mu-const}(a),
$k\ge1$. If $\med wx=\bbv w\,\iv x$, \cref{prop:necessity} gives condition (a) of \cref{thm:C} and
either a pair $y_1\ne y_2$ as in the two-point alternative of (b) or a family $y$ as in the triangle alternative;
forgetting $y_1\ne y_2$ gives (b). Conversely, assume (a) and (b). In the triangle alternative of
(b), \cref{prop:sufficiency}(c) gives $\med wx=\bbv w\,\iv x$. In the two-point alternative,
$\wpts wx=\{y_1,y_2\}$; if $y_1=y_2$, then $\conv\wpts wx=\{y_1\}$, so $x_i=y_1$ for every $i$ by
(a), against \cref{lem:mu-const}(c). Hence $y_1\ne y_2$, and \cref{prop:sufficiency}(c) gives
$\med wx=\bbv w\,\iv x$. This proves \cref{thm:C}.

\begin{corollary}\label{cor:coplanar}
Let $d,k\in\N$, $w\colon\nset k\to\R$ and $x\colon\nset k\to\R^d$ with $w_i\ge0$ for every
$i\in\nset k$, $\bbv w>0$, $\iv x>0$ and $\med wx=\bbv w\,\iv x$. Then the linear span of the
vectors $x_i-x_l$, $i,l\in\nset k$, has dimension at most $2$.
\end{corollary}

\begin{proof}
By \cref{thm:C}, conditions (a) and (b) of \cref{thm:C} hold. In both alternatives of (b),
$\wpts wx$ is contained in a set $\{p_0,p_1,p_2\}$ of at most three points, so the linear span $L$
of the vectors $a-b$, $a,b\in\wpts wx$, is contained in the span of $p_1-p_0$ and $p_2-p_0$ and
has dimension at most $2$. By \cref{lem:mu-const}(a), $k\ge1$, so $\wpts wx$ is nonempty by (a).
Let $A$ be the affine span of $\wpts wx$, the smallest affine subspace of $\R^d$ containing it.
Since $\wpts wx$ is nonempty, the set $\{a-b:a,b\in A\}$ of differences of points of $A$ is $L$.
Moreover $A$ contains $\conv\wpts wx$, hence every $x_i$ by (a). So every $x_i-x_l$ lies in $L$, and the span
of these vectors has dimension at most $2$.
\end{proof}

\subsection{Odd numbers of unit weights and proof of Theorem~D}\label{sec:equality-odd}

For $2m+1$ unit weights $\bbv{\mathbf 1}=D_m$ (\cref{prop:odd}(d)), and the weight carried by a
point is the number of indices at that point. In the triangle case of \cref{prop:necessity} the
three weight identities imply that the multiplicities $n_j$, positive integers with sum $2m+1$,
satisfy $\sum_j\arcsin(n_j/D_m)=\pi$; the strict convexity of $\arcsin$ then determines the
multiplicities, and the weight identities determine the angles.

\begin{lemma}\label{lem:arcsin-strict}
The function $\arcsin$ is strictly convex on $[0,1]$: the set $[0,1]$ is convex, and for all
$x,y\in[0,1]$ with $x\ne y$ and all real $a,b$ with $a>0$, $b>0$ and $a+b=1$,
$\arcsin(ax+by)<a\arcsin x+b\arcsin y$.
\end{lemma}

\begin{proof}
A function that is continuous on a convex subset of $\R$ and differentiable on its interior with
a strictly increasing derivative there is strictly convex on the set. The function $\arcsin$ is
continuous on $[0,1]$, and on the interior $(0,1)$ its derivative is $x\mapsto1/\sqrt{1-x^2}$. For
$0<x<y<1$ we have $0<1-y^2<1-x^2$, hence $\sqrt{1-y^2}<\sqrt{1-x^2}$ and
$1/\sqrt{1-x^2}<1/\sqrt{1-y^2}$.
\end{proof}

\begin{lemma}\label{lem:odd-angles}
For every real $m\ge1$, $2\arcsin(m/D_m)+\arcsin(1/D_m)=\pi$.
\end{lemma}

\begin{proof}
Let $r=\sqrt{m^2-1/4}$. Since $m^2-1/4>0$, $r>0$ and $r^2=m^2-1/4<m^2$, so $r<m$. Then
$m/D_m=r/m$ and $1/D_m=r/m^2$, and $0\le r/m<1$. Let $\vartheta=\arcsin(r/m)\in[0,\pi/2]$. Then
$\sin\vartheta=r/m$ and
\[
\cos\vartheta=\sqrt{1-r^2/m^2}=\sqrt{1/(4m^2)}=\frac1{2m}.
\]
We have $\vartheta\ge\pi/4$: otherwise, since the cosine is strictly decreasing on $[0,\pi]$,
$\cos\vartheta>\cos(\pi/4)=\sqrt2/2$, whereas $\sqrt2/2>1/2\ge1/(2m)$. Hence
$\pi-2\vartheta\in[0,\pi/2]$, and
$\sin(\pi-2\vartheta)=\sin2\vartheta=2\sin\vartheta\cos\vartheta=r/m^2$. Since the arcsine inverts
the sine on $[-\pi/2,\pi/2]$, $\arcsin(1/D_m)=\arcsin(r/m^2)=\pi-2\vartheta$, which is the claim.
\end{proof}

\begin{lemma}\label{lem:odd-counts}
Let $m\in\N$ with $m\ge1$ and $n\colon\nset3\to\N$ with $n_j\ge1$ for every $j\in\nset3$,
$n_0+n_1+n_2=2m+1$ and
\[
\sum_{j\in\nset3}\arcsin(n_j/D_m)=\pi .
\]
Then there is $j_0\in\nset3$ with $n_{j_0}=1$ and $n_j=m$ for every $j\ne j_0$.
\end{lemma}

\begin{proof}
Write $D=D_m$. By \cref{prop:odd}(a), $m<D$, so $D>0$ and $m/D<1$. For every $j\in\nset3$, the
indices $j,j+1,j+2$ (modulo $3$) are $0,1,2$ in some order, so
$\sum_l\arcsin(n_l/D)=\arcsin(n_j/D)+\arcsin(n_{j+1}/D)+\arcsin(n_{j+2}/D)$ and
$n_j+n_{j+1}+n_{j+2}=2m+1$.

We show that $n_j\le m$ for every $j$. Otherwise $n_j\ge m+1$ for some $j$, and
$n_{j+1}+n_{j+2}\le m$. The numbers $n_{j+1}/D$ and $n_{j+2}/D$ are nonnegative with sum at most
$m/D<1$, so by \cref{lem:arcsin}(b) and the monotonicity of $\arcsin$,
\[
\arcsin(n_{j+1}/D)+\arcsin(n_{j+2}/D)\le\arcsin\bigl((n_{j+1}+n_{j+2})/D\bigr)\le\arcsin(m/D)<\pi/2,
\]
the last inequality because $m/D<1$. As $\arcsin(n_j/D)\le\pi/2$, the sum of the three arcsines
is less than $\pi$, a contradiction.

If $m=1$, then $1\le n_j\le1$ for every $j$, and $j_0=0$ works.

Let $m\ge2$. The numbers $1/D$ and $m/D$ lie in $[0,1]$ and are different. For every real $t$,
\[
\frac{m-t}{m-1}\cdot\frac1D+\frac{t-1}{m-1}\cdot\frac mD=\frac tD,\qquad
\frac{m-t}{m-1}+\frac{t-1}{m-1}=1 .
\]
For $j\in\nset3$ we have $1\le n_j\le m$, so both coefficients are nonnegative for $t=n_j$, and
\cref{lem:arcsin}(a) gives the chord bound
\begin{equation*}
\arcsin(n_j/D)\le\frac{m-n_j}{m-1}\arcsin(1/D)+\frac{n_j-1}{m-1}\arcsin(m/D), \tag{H}
\end{equation*}
which is strict if $1<n_j<m$, by \cref{lem:arcsin-strict}, both coefficients being positive then.
Since $n_0+n_1+n_2=2m+1$, the coefficients of $\arcsin(1/D)$ in the three bounds (H) add up to
$(3m-2m-1)/(m-1)=1$ and those of $\arcsin(m/D)$ to $(2m+1-3)/(m-1)=2$. So the sum of the right
sides of (H) is $\arcsin(1/D)+2\arcsin(m/D)=\pi$, by \cref{lem:odd-angles}. If $1<n_j<m$ for some
$j$, summing (H) gives $\pi=\sum_j\arcsin(n_j/D)<\pi$. Hence $n_j\in\{1,m\}$ for every $j$. If $c$
of the three numbers equal $m$ and the others $1$, then $cm+(3-c)=2m+1$, that is
$(c-2)(m-1)=0$; as $m\ge2$, $c=2$. So exactly one $n_{j_0}$ equals $1$, and the two others equal
$m$.
\end{proof}

\begin{lemma}\label{lem:half-angle}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $m,\alpha$ be real numbers with $m\ge1$, $0\le\alpha\le\pi$ and
$\sin(\alpha/2)=1/(2m)$. Then $\cos(\alpha/2)=\sqrt{m^2-1/4}/m$ and $D_m\cos(\alpha/2)=m$.
\item Let $m,\alpha$ be real numbers with $m\ge1$, $0\le\alpha\le\pi$ and $D_m\cos(\alpha/2)=m$.
Then $\sin(\alpha/2)=1/(2m)$.
\item Let $m,\alpha_0,\alpha_1,\alpha_2$ be real numbers with $m\ge1$, $0\le\alpha_0\le\pi$,
$0\le\alpha_1\le\pi$, $\sin(\alpha_0/2)=1/(2m)$, $\sin(\alpha_1/2)=1/(2m)$ and
$\alpha_0+\alpha_1+\alpha_2=\pi$. Then $D_m\cos(\alpha_2/2)=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $r=\sqrt{m^2-1/4}$, so $r>0$, $r^2=m^2-1/4$ and $D_m=m^2/r$.

(a) Since $\alpha/2\in[0,\pi/2]$, $\cos(\alpha/2)\ge0$, and
$\cos^2(\alpha/2)=1-\sin^2(\alpha/2)=1-1/(4m^2)=r^2/m^2$. Both $\cos(\alpha/2)$ and $r/m$ are
nonnegative, so $\cos(\alpha/2)=r/m$, and $D_m\cos(\alpha/2)=(m^2/r)(r/m)=m$.

(b) The hypothesis gives $\cos(\alpha/2)=m/D_m=r/m$. Since $\alpha/2\in[0,\pi/2]$,
$\sin(\alpha/2)\ge0$, and $\sin^2(\alpha/2)=1-r^2/m^2=1/(4m^2)$; so $\sin(\alpha/2)=1/(2m)$.

(c) Since $\alpha_2/2=\pi/2-(\alpha_0/2+\alpha_1/2)$, by the addition formula and (a),
\[
\cos(\alpha_2/2)=\sin\bigl(\alpha_0/2+\alpha_1/2\bigr)
=\sin\tfrac{\alpha_0}2\cos\tfrac{\alpha_1}2+\cos\tfrac{\alpha_0}2\sin\tfrac{\alpha_1}2
=2\cdot\frac1{2m}\cdot\frac rm=\frac r{m^2},
\]
and $D_m\cos(\alpha_2/2)=(m^2/r)(r/m^2)=1$.
\end{proof}

\begin{proposition}\label{prop:odd-equality}
Let $m\in\N$ with $m\ge1$ and $x\colon\nset{2m+1}\to E$ with $\iv x>0$. Then
$\med{\mathbf 1}x=D_m\,\iv x$ if and only if there is an affinely independent
$y\colon\nset3\to E$ such that $x_i=y_0$ for exactly $m$ indices $i\in\nset{2m+1}$, $x_i=y_1$ for
exactly $m$ indices, $x_i=y_2$ for exactly one index, and
\[
\sin\bigl(\tfrac12\pang{y_1}{y_0}{y_2}\bigr)=\frac1{2m},\qquad
\sin\bigl(\tfrac12\pang{y_0}{y_1}{y_2}\bigr)=\frac1{2m}.
\]
\end{proposition}

\begin{proof}
Write $D=D_m$ and, for $y\in E$, $n(y)$ for the number of indices $i$ with $x_i=y$. By
\cref{prop:odd}(d) and (a), $\bbv{\mathbf 1}=D>m\ge1>0$. All weights are $1>0$, so
$\wpts{\mathbf 1}x=\{x_i:i\in\nset{2m+1}\}$, and $\fw y=n(y)$ for every $y\in E$. All angles lie
in $[0,\pi]$. We use the angle sum of a triangle, a classical fact: for
points $a,b,c$ of $E$ with $a\ne b$, $\pang bac+\pang acb+\pang cba=\pi$.

Only if. Let $\med{\mathbf 1}x=D\,\iv x$. \Cref{prop:necessity} applies, with $\bbv{\mathbf 1}=D$.

In its case~(i) there are $y_1\ne y_2$ with $\{x_i\}=\{y_1,y_2\}$ and
$\min(n(y_1),n(y_2))=D$. Every $x_i$ is $y_1$ or $y_2$, so the indices with $x_i=y_2$ are those
with $x_i\ne y_1$, and $n(y_1)+n(y_2)=2m+1$. One of the two natural numbers is at most $m$, so
$\min(n(y_1),n(y_2))\le m<D$, a contradiction.

In its case (ii) there is an affinely independent, hence injective, $y\colon\nset3\to E$ with
$\{x_i\}=\{y_0,y_1,y_2\}$ and $n_j=n(y_j)=D\cos(\alpha_j/2)$ for every $j$, where
$\alpha_j=\pang{y_{j+1}}{y_j}{y_{j+2}}$. Every $x_i$ lies in $\{y_0,y_1,y_2\}$, and $n_j\ge1$
because $y_j$ is a point of $x$. Let $\beta(i)=\vlab y{x_i}$. By \cref{lem:vertex-label},
$\beta(i)=j$ if and only if $x_i=y_j$: if $\beta(i)=j$ then $x_i=y_{\beta(i)}=y_j$ by (b), and if
$x_i=y_j$ then $\beta(i)=j$ by (a). The three sets $\beta^{-1}(j)$ partition $\nset{2m+1}$, so
$n_0+n_1+n_2=2m+1$. For every $j$, $\pi/2-\alpha_j/2\in[0,\pi/2]$, so
\[
\arcsin(n_j/D)=\arcsin\bigl(\cos(\alpha_j/2)\bigr)=\arcsin\bigl(\sin(\pi/2-\alpha_j/2)\bigr)
=\pi/2-\alpha_j/2 .
\]
Since $y_0\ne y_1$, the angle sum gives
$\pang{y_1}{y_0}{y_2}+\pang{y_0}{y_2}{y_1}+\pang{y_2}{y_1}{y_0}=\pi$, that is
$\alpha_0+\alpha_2+\alpha_1=\pi$. Hence $\sum_j\arcsin(n_j/D)=3\pi/2-\pi/2=\pi$.
\Cref{lem:odd-counts} gives $j_0$ with $n_{j_0}=1$ and $n_j=m$ for $j\ne j_0$. For $j\ne j_0$,
$D\cos(\alpha_j/2)=m$, and \cref{lem:half-angle}(b) gives $\sin(\alpha_j/2)=1/(2m)$.

It remains to relabel the vertices so that the vertex carrying one index is the last one. Let
$y'_j=y_{j+j_0+1}$ for $j\in\nset3$, indices modulo $3$; the family $y'$ is $y$ composed with a
bijection of $\nset3$, hence affinely independent. Then $y'_2=y_{j_0}$ and $y'_0,y'_1$ are the two
other vertices, so $n(y'_0)=n(y'_1)=m$ and $n(y'_2)=1$. If $j_0=2$, then $y'=y$, and
$\pang{y_1}{y_0}{y_2}=\alpha_0$ and $\pang{y_0}{y_1}{y_2}=\pang{y_2}{y_1}{y_0}=\alpha_1$. If
$j_0=0$, then $y'=(y_1,y_2,y_0)$, and $\pang{y'_1}{y'_0}{y'_2}=\pang{y_2}{y_1}{y_0}=\alpha_1$ and
$\pang{y'_0}{y'_1}{y'_2}=\pang{y_1}{y_2}{y_0}=\pang{y_0}{y_2}{y_1}=\alpha_2$. If $j_0=1$, then
$y'=(y_2,y_0,y_1)$, and $\pang{y'_1}{y'_0}{y'_2}=\pang{y_0}{y_2}{y_1}=\alpha_2$ and
$\pang{y'_0}{y'_1}{y'_2}=\pang{y_2}{y_0}{y_1}=\pang{y_1}{y_0}{y_2}=\alpha_0$. In each case the two
angles are $\alpha_j$ with $j\ne j_0$, whose halves have sine $1/(2m)$. So $y'$ has the required
properties.

If. Let $y$ be as in the statement; it is injective. Let $\beta(i)=\vlab y{x_i}$. By
\cref{lem:vertex-label}(a), $\{i:x_i=y_j\}\subseteq\beta^{-1}(j)$ for every $j$. The left sides
have $m$, $m$ and $1$ elements, which add up to $2m+1$, and the sets $\beta^{-1}(j)$ partition
$\nset{2m+1}$, so their sizes also add up to $2m+1$. Hence each inclusion is an equality. In
particular every $i$ lies in $\{l:x_l=y_{\beta(i)}\}$, so every $x_i$ is one of $y_0,y_1,y_2$;
and each $y_j$ is a point of $x$, since $n(y_j)\ge1$. Therefore
$\wpts{\mathbf 1}x=\{x_i\}=\{y_0,y_1,y_2\}$, and $x_i\in\wpts{\mathbf 1}x\subseteq\conv\wpts{\mathbf 1}x$
for every $i$.

We check the weights. With $\alpha_0=\pang{y_1}{y_0}{y_2}$, \cref{lem:half-angle}(a) gives
$D\cos(\alpha_0/2)=m=n(y_0)$. With $\alpha_1=\pang{y_2}{y_1}{y_0}=\pang{y_0}{y_1}{y_2}$,
\cref{lem:half-angle}(a) gives $D\cos(\alpha_1/2)=m=n(y_1)$. Since $y_0\ne y_1$, the angle sum
gives $\pang{y_1}{y_0}{y_2}+\pang{y_0}{y_2}{y_1}+\pang{y_2}{y_1}{y_0}=\pi$, that is
$\alpha_0+\alpha_1+\alpha_2=\pi$ with $\alpha_2=\pang{y_0}{y_2}{y_1}$, and
\cref{lem:half-angle}(c) gives $D\cos(\alpha_2/2)=1=n(y_2)$. So
$\fw{y_j}=\bbv{\mathbf 1}\cos(\alpha_j/2)$ for every $j$, and \cref{prop:sufficiency}(c), in its
triangle case, gives $\med{\mathbf 1}x=\bbv{\mathbf 1}\,\iv x=D\,\iv x$.
\end{proof}

We prove \cref{thm:D}. Let $m,d\in\N$ with $m\ge1$ and $x\colon\nset{2m+1}\to\R^d$ with
$\iv x>0$. Since $D_m=m^2/\sqrt{m^2-1/4}$, \cref{prop:odd-equality} for $E=\R^d$ is the
statement of \cref{thm:D}.

\subsection{Consequences}\label{sec:equality-consequences}

In the cases that \cref{thm:C} excludes, every configuration gives equality.

\begin{corollary}\label{cor:trivial-equality}
Let $d,k\in\N$, $w\colon\nset k\to\R$ with $w_i\ge0$ for every $i\in\nset k$, and
$x\colon\nset k\to\R^d$.
\begin{enumerate}[label=(\alph*)]
\item $\bbv w>0$ if and only if there are $i,j\in\nset k$ with $i\ne j$, $w_i>0$ and $w_j>0$.
\item If $k\ge1$, then $\iv x>0$ if and only if there are $i,l\in\nset k$ with $x_i\ne x_l$.
\item If $\bbv w=0$ or $\iv x=0$, then $\med wx=\bbv w\,\iv x$ and $\bbv w\,\iv x=0$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Suppose that no two distinct indices carry positive weight, and let
$\beta\colon\nset k\to\nset3$. If some $w_i>0$, every other weight is $0$, so every block other
than $\beta(i)$ has sum $0$; if no weight is positive, all block sums are $0$. In both cases two of
the three block sums vanish, and with $\tau$ from \cref{lem:criterion}(c) the two smallest sorted
sums are $0$, so $\bv w\beta=\obv(s,0,0)=0$ for the largest sum $s\ge0$, by
\cref{lem:criterion}(b). Hence $\bbv w\le0$. Conversely, let $i\ne j$ with $w_i>0$ and $w_j>0$,
and let $\beta(i)=0$ and $\beta(l)=1$ for $l\ne i$. The block sums satisfy
$\bsum w\beta0\ge w_i>0$, $\bsum w\beta1\ge w_j>0$ and $\bsum w\beta2=0$, so
\cref{lem:criterion}(e) gives $0<\min(\bsum w\beta0,\bsum w\beta1)=\bv w\beta\le\bbv w$.

(b) If $\iv x>0$, \cref{lem:mu-const}(c) with $y=x_0$ gives $l$ with $x_l\ne x_0$. If $x_i\ne x_l$,
then $0<\nrm{x_i-x_l}\le\iv x$ by \cref{lem:mu}(d).

(c) The product $\bbv w\,\iv x$ is $0$. If $k=0$, the sum defining $\med wx$ is empty and
$\med wx=0$. If $k\ge1$, then $0\le\med wx\le\bbv w\,\iv x=0$ by \cref{lem:median}(c) and
\cref{prop:upper}.
\end{proof}

For $2m+1$ unit weights the following corollary gives the shape of the triangles of \cref{thm:D} and one of them.

\begin{corollary}\label{cor:odd-shape}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $m,d\in\N$ with $m\ge1$, and let $x\colon\nset{2m+1}\to\R^d$ satisfy $\iv x>0$ and
$\med{\mathbf 1}x=(m^2/\sqrt{m^2-1/4})\,\iv x$. Then there is an affinely independent
$y\colon\nset3\to\R^d$ such that $x_i=y_0$ for exactly $m$ indices, $x_i=y_1$ for exactly $m$
indices, $x_i=y_2$ for exactly one index, and
\[
\pang{y_1}{y_0}{y_2}=\pang{y_0}{y_1}{y_2}=2\arcsin\frac1{2m},\qquad
\pang{y_0}{y_2}{y_1}=\pi-4\arcsin\frac1{2m},\qquad
\nrm{y_2-y_0}=\nrm{y_2-y_1}.
\]
\item For every $d\in\N$ and every $x\colon\nset3\to\R^d$, $\iv x>0$ and
$\med{\mathbf 1}x=(2/\sqrt3)\,\iv x$ hold if and only if $x_0\ne x_1$, $x_1\ne x_2$, $x_2\ne x_0$
and $\nrm{x_0-x_1}=\nrm{x_1-x_2}=\nrm{x_2-x_0}$.
\item Let $m\in\N$ with $m\ge1$, let $t=1/(2\sqrt{m^2-1/4})$ and $h=t/(1-t^2)$, and let
$y\colon\nset3\to\R^2$ be given by $y_0=(-1/2,0)$, $y_1=(1/2,0)$ and $y_2=(0,h)$. Then the family
$y\circ\oddsp m\colon\nset{2m+1}\to\R^2$ satisfies $\iv{y\circ\oddsp m}>0$ and
\[
\med{\mathbf 1}{y\circ\oddsp m}=\frac{m^2}{\sqrt{m^2-1/4}}\,\iv{y\circ\oddsp m}.
\]
\end{enumerate}
\end{corollary}

\begin{proof}
We use three classical facts on points $a,b,c$ of $\R^d$, all proved in Mathlib: the angle sum
$\pang bac+\pang acb+\pang cba=\pi$ for $a\ne b$; if $\pang abc=\pang acb$ and $\pang bac\ne\pi$,
then $\nrm{a-b}=\nrm{a-c}$; and $\{a,b,c\}$ is collinear if and only if $a=b$, or $c=b$, or
$\pang abc=0$, or $\pang abc=\pi$. Every angle lies in $[0,\pi]$, so for an angle $\alpha$ the
number $\alpha/2$ lies in $[0,\pi/2]$, where the arcsine inverts the sine.

(a) \Cref{thm:D} gives an affinely independent, hence injective, $y$ with the three counts and
with $\sin(\alpha/2)=1/(2m)$ for $\alpha=\pang{y_1}{y_0}{y_2}$ and for
$\alpha=\pang{y_0}{y_1}{y_2}$; so both angles equal $2\arcsin(1/(2m))$. Since $y_0\ne y_1$, the
angle sum gives $\pang{y_1}{y_0}{y_2}+\pang{y_0}{y_2}{y_1}+\pang{y_2}{y_1}{y_0}=\pi$, and
$\pang{y_2}{y_1}{y_0}=\pang{y_0}{y_1}{y_2}$, so $\pang{y_0}{y_2}{y_1}=\pi-4\arcsin(1/(2m))$. This
angle differs from $\pi$ because $\arcsin(1/(2m))>0$, and
$\pang{y_2}{y_0}{y_1}=\pang{y_2}{y_1}{y_0}$; the second fact, with $a=y_2$, $b=y_0$ and $c=y_1$,
gives $\nrm{y_2-y_0}=\nrm{y_2-y_1}$.

(b) For $m=1$, $m^2/\sqrt{m^2-1/4}=1/\sqrt{3/4}=2/\sqrt3$. Suppose $\iv x>0$ and
$\med{\mathbf 1}x=(2/\sqrt3)\,\iv x$. \Cref{thm:D} with $m=1$ gives an injective $y$ such that
each $y_j$ equals $x_i$ for exactly one index $i$, and with $\sin(\alpha/2)=1/2=\sin(\pi/6)$ for
$\alpha=\pang{y_1}{y_0}{y_2}$ and $\alpha=\pang{y_0}{y_1}{y_2}$; so both angles equal $\pi/3$, and
the angle sum gives $\pang{y_0}{y_2}{y_1}=\pi/3$. The second fact, applied at $y_2$ and at $y_0$,
gives $\nrm{y_2-y_0}=\nrm{y_2-y_1}$ and $\nrm{y_0-y_1}=\nrm{y_0-y_2}$, so all distances between
distinct $y_j$ are equal. The three indices are distinct because $y$ is injective, so
$i\mapsto x_i$ is a bijection of $\nset3$ onto $\{y_0,y_1,y_2\}$; hence $x_0,x_1,x_2$ are
pairwise distinct and $\nrm{x_0-x_1}=\nrm{x_1-x_2}=\nrm{x_2-x_0}$.

Conversely, let $x_0,x_1,x_2$ be pairwise distinct with equal mutual distances. If $p,q,r$ is an
ordering of them, then $\nrm{p-r}^2=\nrm{p-q}^2+\nrm{r-q}^2-2\ip{p-q}{r-q}$ and the equal
distances give $\ip{p-q}{r-q}=\nrm{p-q}\,\nrm{r-q}/2$, so $\cos\pang pqr=1/2=\cos(\pi/3)$, and
$\pang pqr=\pi/3$ because the cosine is injective on $[0,\pi]$. So
$\pang{x_1}{x_0}{x_2}=\pang{x_0}{x_1}{x_2}=\pi/3$, and both halves have sine $1/2$. By
\cref{lem:mu}(d), $\iv x\ge\nrm{x_0-x_1}>0$. By the third fact $\{x_0,x_1,x_2\}$ is not
collinear, since $x_0\ne x_1$, $x_2\ne x_1$ and $\pang{x_0}{x_1}{x_2}=\pi/3$; so $x$ is affinely
independent. Each $x_j$ is $x_i$ for exactly one index $i$, and \cref{thm:D} with $m=1$ and $y=x$
gives $\med{\mathbf 1}x=(2/\sqrt3)\,\iv x$.

(c) Let $s=\sqrt{m^2-1/4}>0$, so $s^2=m^2-1/4$ and $2ts=1$. Then $t>0$,
$t^2(4m^2-1)=4t^2s^2=1$, and $t^2=1/(4m^2-1)\le1/3<1$. Put $L=(1+t^2)/(2(1-t^2))>0$. Then
$1/4+h^2=L^2$, since $(1-t^2)^2+4t^2=(1+t^2)^2$. From the coordinates,
$\nrm{y_1-y_0}=1$, $\nrm{y_2-y_0}=\nrm{y_2-y_1}=L$ and
$\ip{y_1-y_0}{y_2-y_0}=\ip{y_0-y_1}{y_2-y_1}=1/2$. So $\alpha=\pang{y_1}{y_0}{y_2}$ satisfies
$\cos\alpha=(1/2)/L=(1-t^2)/(1+t^2)$, and
\[
\sin^2(\alpha/2)=\frac{1-\cos\alpha}2=\frac{t^2}{1+t^2}=\frac1{4m^2},
\]
the last equality being $t^2\cdot4m^2=1+t^2$; as $\sin(\alpha/2)\ge0$, $\sin(\alpha/2)=1/(2m)$.
The same computation applies to $\pang{y_0}{y_1}{y_2}$. The points $y_0,y_1$ are distinct, so are
$y_1,y_2$, and $\cos\pang{y_0}{y_1}{y_2}=(1-t^2)/(1+t^2)$ lies strictly between $-1$ and $1$
because $0<t^2<1$; so this angle is neither $0$ nor $\pi$, and by the third fact $y$ is affinely
independent, hence injective. Therefore $y_{\oddsp m(i)}=y_j$ exactly when $\oddsp m(i)=j$, and by
the definition of $\oddsp m$ the three counts are $m$, $m$ and $1$. By \cref{lem:mu}(d) at the
indices $0$ and $2m$, $\iv{y\circ\oddsp m}\ge\nrm{y_0-y_2}>0$. The if part of \cref{thm:D} with
$d=2$ gives the equality.
\end{proof}

For an even number of unit weights only the two-point alternative of \cref{thm:C} remains.

\begin{corollary}\label{cor:even-equality}
Let $m,d\in\N$ with $m\ge1$, let $\mathbf 1$ be the family of $2m$ unit weights, and let
$x\colon\nset{2m}\to\R^d$ satisfy $\iv x>0$. Then $\bbv{\mathbf 1}=m$, and
$\med{\mathbf 1}x=m\,\iv x$ if and only if there are $y_1,y_2\in\R^d$ with $y_1\ne y_2$ such that
$x_i=y_1$ for exactly $m$ indices $i$, $x_i=y_2$ for exactly $m$ indices $i$, and $x_i=y_1$ or
$x_i=y_2$ for every $i\in\nset{2m}$.
\end{corollary}

\begin{proof}
By \cref{lem:half-weight}(d), $\bbv{\mathbf 1}\le m$. Let $\beta(i)=0$ for $i<m$ and $\beta(i)=1$
for $m\le i<2m$; the block sums are $m$, $m$ and $0$, so \cref{lem:criterion}(e) gives
$m=\bv{\mathbf 1}\beta\le\bbv{\mathbf 1}$. Hence $\bbv{\mathbf 1}=m>0$. All weights are positive,
so $\wpts{\mathbf 1}x=\{x_i:i\in\nset{2m}\}$, and $\fw y$ is the number $n(y)$ of indices $i$ with
$x_i=y$. \Cref{thm:C} applies.

Only if. In the two-point alternative of \cref{thm:C}(b), $\{x_i\}=\{y_1,y_2\}$ and
$\min(n(y_1),n(y_2))=m$. If $y_1=y_2$, all $x_i$ would be equal, against \cref{lem:mu-const}(c).
So $y_1\ne y_2$, every $x_i$ is $y_1$ or $y_2$, $n(y_1)+n(y_2)=2m$, and both counts are at least
$m$; hence both equal $m$. In the triangle alternative there is an affinely independent $y$ with
$n(y_j)=m\cos(\alpha_j/2)$, where $\alpha_j=\pang{y_{j+1}}{y_j}{y_{j+2}}$. Each $\alpha_j$ lies in
$(0,\pi)$ by \cref{lem:angle-pos}, and $\alpha_0+\alpha_1+\alpha_2=\pi$ by the angle sum, used as
in the proof of \cref{prop:odd-equality}. For $0<\alpha<\pi$ the number $\pi/2-\alpha/2$ lies in
$(0,\pi/2)$, and the strict form of Jordan's inequality used in the proof of
\cref{cor:half-sharp} gives $\cos(\alpha/2)=\sin(\pi/2-\alpha/2)>(2/\pi)(\pi/2-\alpha/2)=1-\alpha/\pi$.
Hence $\sum_jn(y_j)>m(3-1)=2m$. But the sets $\{i:x_i=y_j\}$, $j\in\nset3$, are pairwise disjoint
because $y$ is injective, so $\sum_jn(y_j)\le2m$, a contradiction.

If. Let $y_1,y_2$ be as stated. Every $x_i$ lies in $\wpts{\mathbf 1}x\subseteq\conv\wpts{\mathbf 1}x$.
Since $n(y_1)=n(y_2)=m\ge1$, both points occur, so $\wpts{\mathbf 1}x=\{y_1,y_2\}$, and
$\min(n(y_1),n(y_2))=m=\bbv{\mathbf 1}$. \Cref{thm:C} gives $\med{\mathbf 1}x=m\,\iv x$.
\end{proof}

\section{An open question}\label{sec:open}

Let $\operatorname{proj}_K$ denote the metric projection of $\R^d$ onto a nonempty closed convex
cone $K$, and let $G$ be a standard Gaussian vector in $\R^d$. For $d\ge3$ and $0<p<1/2$, what is
the infimum of $\nrm{\Exp\operatorname{proj}_K(G)}$ over the closed convex cones $K\subseteq\R^d$ with $\gauss d(K)=p$?

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{clareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, batch B0049 at commit 6bbe245c and batch B0068 at commit 31707707},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/yifen9/math}
}

@article{Eldan2015,
  author     = {Eldan, Ronen},
  title      = {A two-sided estimate for the {G}aussian noise stability deficit},
  journal    = {Inventiones Mathematicae},
  volume     = {201},
  number     = {2},
  pages      = {561--624},
  year       = {2015},
  doi        = {10.1007/s00222-014-0556-6},
  eprint     = {1307.2781v3},
  eprinttype = {arxiv}
}

@misc{Heilman2026Propeller,
  author     = {Heilman, Steven},
  title      = {On the Propeller Conjecture},
  date       = {2026-10-23},
  eprint     = {2610.32158v1},
  eprinttype = {arxiv},
  eprintclass = {cs.CC}
}

@misc{vanRijn2026,
  author       = {van Rijn, Roy},
  title        = {Quantitative {G}aussian Simplex Stability at Small Positive Correlations},
  howpublished = {Hexagon preprint hexagon:2611.01281v1},
  date         = {2026-11-29},
  url          = {https://hexagonmath.org/2611.01281v1}
}

@article{KhotNaor2009,
  author     = {Khot, Subhash and Naor, Assaf},
  title      = {Approximate kernel clustering},
  journal    = {Mathematika},
  volume     = {55},
  number     = {1-2},
  pages      = {129--165},
  year       = {2009},
  doi        = {10.1112/S002557930000098X},
  eprint     = {0807.4626v2},
  eprinttype = {arxiv}
}

@incollection{Kuhn1967,
  author    = {Kuhn, Harold W.},
  title     = {On a pair of dual nonlinear programs},
  booktitle = {Nonlinear Programming},
  editor    = {Abadie, J.},
  publisher = {North-Holland},
  address   = {Amsterdam},
  pages     = {37--54},
  year      = {1967},
  url       = {https://zbmath.org/?q=an:0183.22804}
}

@article{KabluchkoZaporozhets2016,
  author     = {Kabluchko, Zakhar and Zaporozhets, Dmitry},
  title      = {Intrinsic volumes of {S}obolev balls with applications to {B}rownian convex hulls},
  journal    = {Transactions of the American Mathematical Society},
  volume     = {368},
  number     = {12},
  pages      = {8873--8899},
  year       = {2016},
  doi        = {10.1090/tran/6628},
  eprint     = {1404.6113v2},
  eprinttype = {arxiv}
}

@article{Sudakov1979,
  author  = {Sudakov, V. N.},
  title   = {Geometric problems in the theory of infinite-dimensional probability distributions},
  journal = {Proceedings of the Steklov Institute of Mathematics},
  volume  = {141},
  pages   = {1--178},
  year    = {1979},
  note    = {Russian original: Trudy Mat. Inst. Steklov 141 (1976), 3--191},
  url     = {http://geodesic.mathdoc.fr/item/TM_1976_141_a0/}
}

@article{Tsirelson1986,
  author  = {Tsirel'son, B. S.},
  title   = {A geometric approach to maximum likelihood estimation for an infinite-dimensional {G}aussian location. {II}},
  journal = {Theory of Probability and Its Applications},
  volume  = {30},
  number  = {4},
  pages   = {820--828},
  year    = {1986},
  doi     = {10.1137/1130102},
  note    = {Russian original: Teor. Veroyatnost. i Primenen. 30(4) (1985) 772--779}
}

@misc{Zhou2026,
  author      = {Zhou, Huanyi},
  title       = {Asymptotic Spectral Geometry and the Complexity of Tensors},
  date        = {2026-12-07},
  eprint      = {2611.38525v3},
  eprinttype  = {arxiv},
  eprintclass = {cs.CC}
}

@misc{AlmanMichalekVassilevskaWilliams2026,
  author       = {Alman, Josh and Micha{\l}ek, Mateusz and Vassilevska Williams, Virginia},
  title        = {Upper and lower bounds for the universal asymptotic rank exponent},
  howpublished = {Hexagon preprint hexagon:2611.01211v1},
  date         = {2026-11-29},
  url          = {https://hexagonmath.org/2611.01211v1}
}

@misc{Tomar2026,
  author       = {Tomar, Tejasvi Singh},
  title        = {Euclidean prices for tensors and graphs},
  howpublished = {Hexagon preprint hexagon:2612.00226v8},
  date         = {2026-12-21},
  note         = {Version~1 posted 2026-12-02},
  url          = {https://hexagonmath.org/2612.00226v8}
}

@misc{YanGan2026,
  author       = {Yan, Ruiqing and Gan, Ting},
  title        = {A three-group formula for the universal asymptotic rank exponent of tensors},
  howpublished = {Hexagon preprint hexagon:2612.05934v1},
  date         = {2026-12-22},
  url          = {https://hexagonmath.org/2612.05934v1}
}

@misc{AlmanConnerMichalekVassilevskaWilliams2026,
  author       = {Alman, Josh and Conner, Austin and Micha{\l}ek, Mateusz and Vassilevska Williams, Virginia},
  title        = {The sharp universal exponent for asymptotic tensor rank},
  howpublished = {Hexagon preprint hexagon:2612.05793v1},
  date         = {2026-12-22},
  url          = {https://hexagonmath.org/2612.05793v1}
}

@misc{Liu2026,
  author       = {Liu, Yilin},
  title        = {The universal asymptotic rank exponent in every order},
  howpublished = {Hexagon preprint hexagon:2612.05939v1},
  date         = {2026-12-22},
  url          = {https://hexagonmath.org/2612.05939v1}
}

@misc{OpenAI2026Euclidean,
  author       = {{OpenAI}},
  shortauthor  = {{OpenAI}},
  title        = {Euclidean geometry in the asymptotic spectrum of tensors},
  howpublished = {Manuscript, OpenAI Math repository, revision 92b516ef},
  date         = {2026-11-24},
  url          = {https://github.com/openai/math/blob/92b516ef8e2abf66c3db7aa31438d3010bc7956f/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026/paper.pdf}
}

@misc{OpenAI2026Propeller,
  author       = {{OpenAI}},
  shortauthor  = {{OpenAI}},
  title        = {The {G}aussian propeller bound in every dimension},
  howpublished = {Manuscript, OpenAI Math repository, revision adc7f124},
  date         = {2026-09-24},
  url          = {https://github.com/openai/math/blob/adc7f1241b42e322a6451854ab7e4b4c146bf78a/preprints/The-Gaussian-Propeller-Bound-in-Every-Dimension-September-24-2026/main.pdf}
}

@misc{Zhang2026,
  author       = {Zhang, Yongxian},
  title        = {Equal {G}aussian cells: the sharp simplex first-moment theorem},
  howpublished = {Preprint, version 2.0, Zenodo},
  date         = {2026-10-08},
  doi          = {10.5281/zenodo.23250730}
}

@misc{Liu2026Uniform,
  author       = {Liu, Yilin},
  title        = {A uniform exponent bound for asymptotic tensor rank},
  howpublished = {Hexagon preprint hexagon:2611.00972v1},
  date         = {2026-11-24},
  url          = {https://hexagonmath.org/2611.00972v1}
}

@article{AbiKhuzam2015,
  author  = {Abi-Khuzam, Faruk},
  title   = {Geometry of the weighted {F}ermat--{T}orricelli problem},
  journal = {Journal of Geometry},
  volume  = {106},
  number  = {3},
  pages   = {443--453},
  year    = {2015},
  doi     = {10.1007/s00022-014-0256-9}
}

@article{Uteshev2014,
  author     = {Uteshev, Alexei Yu.},
  title      = {Analytical solution for the generalized {F}ermat--{T}orricelli problem},
  journal    = {The American Mathematical Monthly},
  volume     = {121},
  number     = {4},
  pages      = {318--331},
  year       = {2014},
  doi        = {10.4169/amer.math.monthly.121.04.318},
  eprint     = {1208.3324v1},
  eprinttype = {arxiv}
}

@misc{Zachos2014,
  author      = {Zachos, Anastasios N.},
  title       = {Two new analytical solutions and two new geometrical solutions for the weighted {F}ermat--{T}orricelli problem in the {E}uclidean plane},
  date        = {2014-06-24},
  eprint      = {1406.6230v1},
  eprinttype  = {arxiv},
  eprintclass = {math.OC}
}

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the principal declarations corresponding to the numbered definition or result,
including definitions and auxiliary declarations where the printed statement combines several
facts, and the files that contain them; definitions supplied by Mathlib are not listed
exhaustively. For \cref{thm:A,thm:B} they are declarations of batch \texttt{B0049} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}} and of the Lake project
\texttt{papers/P0015/lean} of \cite{li2026math}; for
\cref{cor:arcsin,cor:sector-cone,cor:whole-space,cor:dim-one,cor:mills-nonzero,lem:W-threshold,lem:half-weight,cor:half-weight,lem:three-weights,cor:half-sharp}
they are declarations of that Lake project together with declarations of batch \texttt{B0049}. For \cref{thm:C,thm:D} they are declarations of batch \texttt{B0068} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\revB}{8}} and of the Lake project
\texttt{papers/P0015/lean-equality} of \cite{li2026math}, together with definitions of batch
\texttt{B0049}; for \cref{cor:coplanar,cor:trivial-equality,cor:odd-shape,cor:even-equality} they are
declarations of that Lake project, supplemented where appropriate by declarations of batches
\texttt{B0068} and \texttt{B0049}; for the other
numbered statements of \cref{sec:equality} they are declarations of batch \texttt{B0068},
supplemented where appropriate by declarations of batch \texttt{B0049}. For all other numbered statements they are
declarations of batch \texttt{B0049}. A path such as
\texttt{B0049/Statements/Main.lean} denotes the file
\texttt{batches/B0049/B0049/Statements/Main.lean} of \cite{clarelab2026math} at commit
\texttt{\rev}, the commit of the tag \texttt{B0049}, and the names in it are relative to the
namespace \texttt{B0049}. A path such as \texttt{P0015/Theorems.lean} denotes the file
\path{papers/P0015/lean/P0015/Theorems.lean} of \cite{li2026math}, and the names in it are
relative to the namespace \texttt{P0015}. A path such as \texttt{B0068/Statements/Main.lean}
denotes the file \texttt{batches/B0068/B0068/Statements/Main.lean} of \cite{clarelab2026math} at
commit \texttt{\revB}, the commit of the tag \texttt{B0068}, and the names in it are relative to
the namespace \texttt{B0068}; batch \texttt{B0068} uses the declarations of batch \texttt{B0049}
through an unchanged copy, in \texttt{batches/B0068/B0049}, of the files of batch \texttt{B0049}
that it uses, and paths
\texttt{B0049/...} keep the meaning given above. A path such as \texttt{P0015Equality/Theorems.lean} denotes the file
\path{papers/P0015/lean-equality/P0015Equality/Theorems.lean} of \cite{li2026math}, and the
names in it are relative to the namespace \texttt{P0015Equality}. In
the Lean development the real vector spaces and the real
inner product spaces of the general statements range over the types of universe~$0$ or over the types of every universe, according to the
statement; the spaces $\R^d$ are types of universe~$0$.

\input{leanmap}

\end{document}